\documentclass[a4paper,10pt]{amsart}
\usepackage[a4paper,textwidth=160mm,textheight=231mm,headsep=6mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\usepackage{fvextra,embedfile}
\newcommand{\sourcefile}[3][py]{%
  \embedfile[filespec={#2.#1.txt},mimetype={text/plain},desc={#3}]{\jobname-#2.txt}%
  \ifdefined\PrintPrograms
    \par\medskip\begingroup\raggedright
    \VerbatimInput[breaklines=true,breakanywhere=true,fontsize=\scriptsize]{\jobname-#2.txt}%
    \endgroup
  \fi}
\bookmarksetup{open,openlevel=1,depth=2}
\hypersetup{pdftitle={Improved power bounds for the sum-free subset problem},
 pdfauthor={Dongchun Han and Qinghai Zhong},
 pdfsubject={Quantitative bounds for the excess over one third},
 pdfkeywords={sum-free subsets, Schur triples, Fourier analysis, probabilistic constructions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theoremA}{Theorem A}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\e}{\mathrm e}
\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathcal Q}

\newcommand{\ls}{\lesssim}
\newcommand{\gs}{\gtrsim}
\newcommand{\ssim}{\asymp_*}

\newcommand{\eps}{\varepsilon}
\newcommand{\J}{\mathcal J}
\newcommand{\avD}{\mathcal D}
\DeclareMathOperator{\lcm}{lcm}

\newcommand{\head}[1]{\par\medskip\needspace{3.5\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedend}{\unskip\nobreak\hfill\penalty50\hskip1em\hbox{}\nobreak\hfill\qedsymbol}

\allowdisplaybreaks[1]
\title[Improved power bounds for the sum-free subset problem]{Improved power bounds for the sum-free subset problem}
\author{Dongchun Han}
\address{School of Mathematics, Southwest Jiaotong University, Chengdu 610031, China}
\email{han-qingfeng@163.com}
\author{Qinghai Zhong}
\address{Institute of Mathematics and Interdisciplinary Sciences, Xidian
University,\newline Xi'an 710126, China}
\email{zhong@xidian.edu.cn}
\date{}
\begin{document}
\begin{abstract}
Let $\mathsf S(N)$ be the largest integer $k$ such that every set of
$N$ positive integers contains a sum-free subset of size $k$.
We obtain $N^{1/94}<\mathsf S(N)-N/3\ll N^{140/269}$.

\end{abstract}
\maketitle

\section{Introduction}

A set of integers is \emph{sum-free} if it contains no solution to
$x+y=z$, where $x$ and $y$ need not be distinct. For a finite set
$A$ of positive integers, let $\alpha(A)$ denote the largest size of
a sum-free subset of $A$. For each positive integer $N$, define
\[
 \mathsf S(N)=\min\{\alpha(A):A\subseteq\N,\ |A|=N\},
\]
where $\N$ denotes the set of positive integers.

In 1965, Erd\H{o}s~\cite{Erdos} proved that $\mathsf S(N)\ge N/3$.
What is the largest constant $\sigma$ such that $\mathsf S(N)\ge\sigma N$
for every $N$? The example $\{2,3,4,5,6,8,10\}$ due to Klarner
(see~\cite{Erdos}) shows that $\sigma\le3/7$.
Alon and Kleitman~\cite{ak} lowered this upper bound to $12/29$
in 1990 and Lewko~\cite{lew} to $11/28$ in 2010.
In 2014, Eberhard, Green, and Manners~\cite{egm} settled the question
by proving that $\mathsf S(N)=N/3+o(N)$. Eberhard~\cite{fol} later
obtained the same asymptotic formula using multiplicative F{\o}lner
sequences.

The remaining question is the order of magnitude of
$\mathsf S(N)-N/3$. Alon and Kleitman~\cite{ak} proved that this
excess is at least $1/3$. Bourgain~\cite{bou} improved the lower
bound to $2/3$ for $N\ge3$ in 1997 (see also Shakan~\cite{sha}).
In 2025, Bedert~\cite{bed} proved that the excess tends to infinity
by establishing the lower bound $\mathsf S(N)-N/3\gg\log\log N$.
In 2026, we improved this bound to
$\mathsf S(N)-N/3\gg\sqrt{\log N}$ in~\cite{han}.
A subsequent preprint submitted by Hokanson~\cite{hok} announced
a lower bound of $\exp((\log N)^a)$ for every fixed $0<a<1/5$.

For every sufficiently large $N$, Zhang~\cite{zhang} constructed an $N$-element set
$A\subseteq\{1,\ldots,N^2\}$ with $\alpha(A)-N/3\ll N/\log N$.

For related results on sum-free sets in finite abelian groups,
see Diananda and Yap~\cite{dy} and Green and Ruzsa~\cite{gr}.
Jing and Wu~\cite{jw,jw2} studied the analogous problem for
$(k,\ell)$-sum-free subsets, which contain no solution to
$x_1+\cdots+x_k=y_1+\cdots+y_\ell$ for fixed integers $k>\ell\ge1$.

In our earlier work we proved the following power bounds.

\begin{theoremA}[Han and Zhong {\cite[Theorem~1.1]{power}}]
There exist absolute constants $0<c_1<c_2<1$ such that
\[
 N^{c_1}\le\mathsf S(N)-\frac N3\le N^{c_2}
\]
for every sufficiently large positive integer $N$.
\end{theoremA}

In fact, the proof of Theorem~A shows that
\[
 N^{1/10000}\le\mathsf S(N)-\frac N3\ll N^{64/65}.
\]
How far can one increase $c_1$ and decrease $c_2$?
Building on the refinement announced in~\cite[Remark~1.2]{power},
we further develop our methods with the assistance of artificial
intelligence and improve both exponents.

\begin{theorem}\label{main}
There exists an absolute constant $C>0$ such that
\[
 N^{1/94}<\mathsf S(N)-\frac N3\le C N^{140/269}
\]
for every sufficiently large positive integer $N$.
\end{theorem}

\begin{remark}
The proof of Theorem~\ref{main} allows any fixed exponent
$0<c<30/2819$ in place of $1/94$ in the lower bound.
The order of magnitude of $\mathsf S(N)-N/3$ remains open.
We will record subsequent improvements by ourselves and others at
\url{https://addcombin.github.io/sum-free/}.
\end{remark}

Sections~\ref{overview:lo} and~\ref{overview:up} outline the two
proofs and explain the choice of exponents. The proofs are independent.
Appendices~\ref{wing} and~\ref{saddle} establish two estimates used
in the upper bound. Appendix~\ref{programs} contains the programs
for the finite calculations.

Both proofs start from the same observation. Let
$I=[1/3,2/3)\subset\T=\R/\Z$. For $\theta\in\T$, define
$A_\theta=\{a\in A:a\theta\in I\}$. Since $I$ is sum-free,
so is $A_\theta$. For $|A|=N$, the mean of $|A_\theta|$ over
$\theta\in\T$ is $N/3$. Now let $p\equiv2\pmod3$ be prime.
Of the $p$ points $r/p$ with $0\le r<p$, exactly $(p+1)/3$ lie
in $I$, and none of these is zero. Hence
\begin{equation}\label{grid-first}
 \frac1{p-1}\sum_{r=1}^{p-1}|A_{r/p}|-\frac N3
       =\frac{2N-(p+1)|A\cap p\Z|}{3(p-1)} .
\end{equation}
For $p=5$, for instance, each element of $A$ not divisible by $5$
belongs to exactly two of the four sets $A_{r/5}$, whereas no multiple
of $5$ belongs to any of them. Thus the average is at most $N/3$
only if at least $N/3$ elements of $A$ are divisible by $5$.
More generally, if $p\to\infty$ and $\alpha(A)-N/3=o(N/p)$,
then \eqref{grid-first} implies that $|A\cap p\Z|\ge(2-o(1))N/p$.
For the lower bound, we exploit the constraints that these inequalities
impose on $A$ as $p$ varies. For the upper bound, we construct a set
that meets these constraints for many primes simultaneously.

Throughout, $\e(t)=\exp(2\pi i t)$, $[d]=\{1,\ldots,d\}$, and $\chi$
is the nonprincipal character modulo three. We normalize Haar measure
on compact groups and counting measure in finite averages to have
total mass one. We write $U\ls V$ if $U\ll_\gamma N^\gamma V$ for
every fixed $\gamma>0$, $U\gs V$ if $V\ls U$, and $U\ssim V$ if both
relations hold. Thus a fixed negative power of $N$ absorbs the
losses allowed by $\ls$.

\section{Why the multiples force a gain}\label{overview:lo}

Suppose that $\alpha(A)\le N/3+R$, where $R=N^c$. We shall
take primes congruent to $2$ modulo three in $(P,2P]$, where
$P$ is a power of $R$ and $PR=o(N)$. The number of multiples forced by \eqref{grid-first}
looks large, but divisibility on its own gives no contradiction.
We could multiply every element of $A$ by the product of all
the primes in question without changing a single additive relation.

\head{Removing the freedom to dilate.}
Replace the elements by distinct positive integers, keeping each
relation $x+y=z$ up to a permutation of its terms. A sum-free subset
of the new set pulls back to one of the same size in the old one,
even if the new labels create extra triples. We can arrange that
$\log(2\max A)\ls R$. Thus a nonzero difference of two labels has at most $RN^{o(1)}$
distinct prime factors. The same bound holds for nonzero
differences after multiplying the labels by polynomially bounded integers.

Here and in the rest of the argument, the useful form of the hypothesis
is that $N/3+R-|A_\theta|$ is nonnegative for \emph{every} $\theta$,
and has integral $R$. The nonconstant Fourier coefficients of the
middle-third test, with a change of sign and scale, are $\chi(j)/j$.
A dilation by a prime $p\equiv2\pmod3$, given weight $1/p$,
therefore cancels the terms at multiples of $p$. After a finite
approximation we obtain a weight $w$ on the integers with
\[
 w\ge\one_X,\qquad w(0)\ls R,\qquad \sum_n w(n)\ls N,\qquad
 W(\theta):=\sum_n w(n)\e(n\theta)\ge0,\qquad X=A\cup(-A).
\]
In particular there is no cost in moving a progression to the origin
when estimating a weighted exponential sum on it. Indeed, projecting onto a residue class amounts to averaging
translates of $W$ against complex numbers of modulus one. Taking
absolute values removes these factors and leaves the projection
onto the zero class.

The height bound uses the same positivity. If there were many
independent coordinates, we could choose a long list of points
$x$ with disjoint coordinate supports. Integrate the product of
$1-2\xi\cos(2\pi x\theta)$ over such a list against $W$, with $\xi$
small. The linear terms alone would make the integral negative.
The compensating terms put many sums of the chosen points in the
support of $w$, hence among dilates of $X$. Dividing back gives
a new distribution on $X$ in which each individual point has
smaller mass. Iteration would give every point mass less than
$1/|X|$. The same argument bounds the number of primes needed
to clear denominators. This is the content of
Sections~\ref{lo:weight} and~\ref{lo:height}.

\head{Two uses of the primes.}
Divide the primes under consideration into two families. We use
$q$ in the first family as a denominator and $p$ in the second
as a coefficient in an equation. Put $B(t)=\sum_{x\in X}\e(xt)$.
The first family gives the identity
\[
 \sum_{r=1}^{q-1}\int_\T \overline{B(t)}B(t+r/q)\,dt
           =q|X\cap q\Z|-|X|.
\]
By \eqref{grid-first} the right side is at least $(1-o(1))|X|$.
On the other hand $\|B\|_1\ls R$, by inversion of the
middle-third expansion. Thus the correlation must come from a small part of the circle.
A large value of $B$ there must be accompanied by large values
at rational translates.

We need the same frequencies to contribute at many of these points.
The order of choice matters. We first allow the removal of a small
part of $X$, and then choose the translates. The correlation estimate
survives the removal. Minimax gives a distribution of choices that
works for every removal. If the contribution were still concentrated
on a small set, we could remove it and repeat. Independent signs
combine the contributions of disjoint sets in square mean, so only
a few repetitions are possible. This gives a large set $Y\subset X$
on which one choice of phases works throughout. In concrete terms,
on $Y$ we can majorize $1$ by a power of $R$ times an average of
terms of the form $|\E_{q,r}\varepsilon_{q,r}\e(rx/q)|^2$,
with $|\varepsilon_{q,r}|=1$. When the differences of $Y$ themselves
have many prime divisors in the first family, we also obtain such
sums directly from their residue counts (Section~\ref{lo:translate}).

Let $\mathcal V$ be a large set of primes in the second family.
Return to the cancellation defining the weight. Leave out the
factor for $p\in\mathcal V$, calling the resulting nonnegative
function $G_p$. Restoring the factor gives one function
$G(t)=G_p(t)+p^{-1}G_p(pt)$ independent of $p$.
For $B_Y(t)=\sum_{u\in Y}\e(ut)$ we have
\[
 \int G(t)|B_Y(pt)|^2\,dt
 \ge \frac1p\int G_p(t)|B_Y(t)|^2\,dt
 \ge \frac{|\int G_p B_Y|^2}{p\int G_p}
 \gs \frac{|Y|^2}{PR}.
\]
Indeed $G_p$ still has a large coefficient at every point of $Y$.
On the left the square tests the frequencies $p(u-x)$ of $G$.
But these frequencies, apart from a negligible tail and the
constant term, are dilates $jv$ of points of $X$. Summing over
$p$ gives, for a \emph{single} multiplier $j$,
\begin{equation}\label{guide:edges}
 \#\{(x,u,p,v):x,u\in Y,\ p\in\mathcal V,\ v\in X,\ p(u-x)=jv\}
                       \gs |Y|^2/R .
\end{equation}
The multipliers have total weight $O(\log N)$, so one may take
a maximizing $j$ coprime to all the primes in use. In particular
$p\mid v$. The same choice will let us replace membership in
$X$ by the weight $w$ (Lemma~\ref{lo:multiplier}).

\head{A count in which the starting point disappears.}
Place $(p,v)$ in row $x$ if it occurs in \eqref{guide:edges},
and call $u=x+jv/p$ its endpoint. A pair of positions in one row
satisfies
\[
              pu-p'u'=(p-p')x+j(v-v').
\]
The right side depends only on the row and the difference
$(b,d)=(p-p',v-v')$. Thus three pairs with the same difference
in the same row give
\[
        p_1u_1-p_2u_2=p_3u_3-p_4u_4=p_5u_5-p_6u_6.
\]
This is the quantity we count twice. In a row, many pairs are
forced to have the same difference. In the opposite count we choose
the endpoints first. One pair costs at most the maximum number of
representations of a given value. Cauchy--Schwarz on the other two
brings in the mean square. This is the reason for taking three pairs.

To see the sizes in this comparison, temporarily suppress factors
bounded above and below by fixed powers of $R$. We normalize the
weighted count by dividing by $s^3$, where $s$ is the degree at
one prime in the class of edges we keep. Denote the result by
$\mathcal C=\mathcal T/s^3$ in the notation of \eqref{lowT}.
Counting by rows gives a lower bound of scale $N^5/P^2$.
Indeed \eqref{guide:edges} gives a lower bound of scale $N^3$
on the number of pairs of positions in the same row. A priori
there might be $N^2$ different values of $d$. The weight $w$
reduces the effective number to $N$. For any list $v_1,\ldots,v_m$
in $X$, Cauchy--Schwarz with respect to $W(t)\,dt$ gives
\[
 \sum_{i,k}w(v_i-v_k)
 =\int W(t)\left|\sum_i\e(v_i t)\right|^2\,dt
 \ge \frac{\big(\sum_i w(v_i)\big)^2}{w(0)}
 \ge \frac{m^2}{w(0)} .
\]
Thus a large weighted count remains, although the total mass of
$w$ is at most $N^{1+o(1)}$. With $O(P)$ choices of $b$ and $O(N)$ rows,
H\"older's inequality gives a third moment of scale
$(N^3)^3/(N\cdot P\cdot N)^2$.

For the reverse count the decisive saving comes from the rational
phases on $Y$. Two solutions of $pu-p'u'=r$ differ by
$(p'\ell,p\ell)$. Expand a phase square and move the resulting
progression to the origin. For distinct denominators $q,q'$ the
phase in $\ell$ is now of the form $p'(r_1/q-r_2/q')$.
As $p'$ varies it visits distinct points of the $qq'$-grid.
Positivity allows us to complete this sum to the whole grid.
A nonzero frequency survives only if both primes divide it. The height bound makes
this rare. Section~\ref{lo:prime} gives the resulting estimates for
the maximum and the mean square. For the latter we keep the row
variable until after squaring. This leaves differences $jz/p$
with $z$ fixed. For $z\ne0$ these account for at most
$\tfrac12|Y|\log_2|Y|$ unordered pairs, summed over the primes.
Indeed, reducing modulo the full power of $p$ in $z$
separates exactly the pairs indexed by $p$. Induction inside the
residue classes gives the bound (Lemma~\ref{lo:graph}).

Here is how these savings combine. Once $p_1,p_2,p_3,p_5$ are fixed, the common difference
$p_1-p_2$ fixes $p_4,p_6$. The two endpoint estimates each supply a factor of scale $N/P^2$,
after the mean square is divided by $|Y|^2$. For the remaining
row sum, two divisibility conditions give scale $N/P^2$ and
three successive prime averages each save a factor $P$ in the
main term. The last averaging error has scale $P$. Including
the factor $P$ for restriction to multiples of a reference prime,
Sections~\ref{lo:count} and~\ref{lo:compare} thus give the upper scale
\[
   P^4\cdot P\cdot N^2\left(\frac{N}{P^2}\right)^2
       \left(\frac{N}{P^5}+P\right)
          =\frac{N^5}{P^4}+N^4P^2.
\]
The first term gains two powers of $P$ over the row count.
The second loses four powers of $P$ but gains one power of $N$.

Restoring all the powers of $R$, the comparison is
\begin{equation}\label{guide:comparison}
               1\ls \frac{R^{1093/30}}{P^2}
                         +\frac{P^4 R^{211/10}}{N}.
\end{equation}
For $R=N^{1/94}$ take $P=R^{18.22}$. The two terms are
$R^{-1/150}$ and $R^{-1/50}$. Both tend to zero even after the losses allowed by $\ls$.
More generally, the interval
$R^{1093/60}<P<(N/R^{211/10})^{1/4}$ has room for a fixed
power saving at both ends precisely when $c<30/2819$.

\section{How to offset a gain on an interval}\label{overview:up}

From $[H]$ we can take the upper half or all the odd numbers.
Both choices remain available in a random sample from $[H]$.
Now require the sum-free set to contain one small even integer $u$.
From each pair $x,x+u$ it may take at most one element. This
restriction affects both of the preceding choices.

We sample $N+O(N/J)$ distinct integers, some from a long interval
$[H]$, the others from much shorter arithmetic progressions.
Here $J$ is the reciprocal of the error in density that we can
afford. The short points have two functions. As forbidden differences
they determine the shape of a large sum-free set on the long
interval. Once this shape is known, we can estimate the number
of short points that the set can contain.

\head{Why a rotation appears.}
Consider a sum-free subset $F$ of the sample of size at least $N/3$.
We cover it, apart from a small exceptional set, by a set $C\subset[H]$
in which each element occurs in few Schur triples. We can do this
with few choices for $C$ by recording just a list of elements of
$F$ and the exclusions they force. This is a simple instance of
the container method \cite{bms,ST}. We can now discuss the density
of $C$ on the whole interval.

The short sample alone admits a preliminary upper bound $1/3+\eta$ on
the proportion we can take, for a sufficiently small fixed $\eta$.
Thus the long part must be nearly a third full. We also arrange
that the short points are all divisible by the same sufficiently
large fixed integer. A short point of $F$ in $C$ supplies a shift
by which $C$ nearly misses itself. Section~\ref{sec:shifts} shows
that these facts put $C$ close to a rotated middle third.

Here is how the fraction $1/3$ determines the shape.
In the limit we have a density $d_a$ on each fibre
over a point $a$ recording the position in the interval and
the residues modulo fixed integers. The short shift acts within
fibres and bounds each density by $1/2$. The absence of triples
and the sumset inequality on a connected group give
$d_a+d_b+d_{a+b}\le1$. The time coordinates $s,t$ of $a,b$
range over the triangle $s,t>0$, $s+t<1$. A uniform average would
weight the beginning of the interval too heavily. Instead give
the triangle density $3(s+t)$. The three marginal densities of
$s,t,s+t$ at $x$ then add up to
\[
             \tfrac32(1-x^2)+\tfrac32(1-x^2)+3x^2=3.
\]
The average on the left of the fibre inequality is three times
the original density. At density $1/3$ there is equality almost
everywhere. Now compute $d_{a+b+c}$ in two ways. Grouping $a,b$
first gives $d_a+d_b-d_c$, while grouping $b,c$ first gives
$d_b+d_c-d_a$. Thus $d_a=d_c$. All fibres have density $1/3$
up to null sets. Equality in the sumset inequality gives parallel
arcs, and addition determines their centres. Together they form
a single rotation.

\head{The two comparisons.}
Write $1/3+\tau$ for the density on the long interval, temporarily
ignoring sampling errors. At the first step we may take the densest
of a family of long prefixes. If $u$ is a short point of $F$ in $C$,
then, up to a small error, the angle just found satisfies
\begin{equation}\label{guide:packing}
                       \|u\theta\|\ge 1/3+\tau .
\end{equation}
Here $\|\cdot\|$ denotes distance to the nearest integer.
To see the inequality, split $C$ at phase $1/2$ and translate
one part by $-u$, choosing the sign of $\theta$ suitably.
The two parts hardly overlap and fit into an arc of length
$\|u\theta\|$. This arc has a special length. Its two ends differ
by the phase of the translation itself, so its counting error
telescopes.

Suppose first that $\tau>0$ is appreciable. A middle third on
a fine grid can contain only a third of the grid, up to its mesh.
An approximate rotation allows points just outside the arc, but
reflection about a selected point then forces holes inside it.
Lemma~\ref{reflect} makes the same mesh bound valid in this case.
Consequently $\theta$ is close to a rational of denominator
$q\ll1/\tau$. We choose the short progressions so that at every
such angle the proportion in $I$ is at most $1/3-c_\star/q$,
up to the allowed error. By \eqref{guide:packing} the selected
short points must lie in $I$. Their loss is at least a fixed
multiple of $\tau$.

Suppose next that $\tau<0$. The short points can now use two
extra strips of width about $|\tau|$. We put equal mass on $M$
progressions with the same step and successively doubled lengths.
Two indices in one exterior strip have their sum in the next
progression, just inside the opposite end of $I$. If we choose
$r$ such indices, their sums occupy at least $2r-1$ places.
The next progression has half the mass per place. Thus, apart
from rounding, every gain is lost in the next progression.
Only the last one can keep a gain. Section~\ref{sec:balance}
proves the sampled version, including the case when a rational
grid puts many points exactly at the endpoints.

Let $b$ be the proportion taken from the short sample, measured
relative to its prescribed size. At precision $s\ge 1/J$ the two
comparisons give
\[
 b-\tfrac13\le
 \begin{cases}
    -c_\star\tau/2+O(s), & \tau\ge0,\\
    (15/M+o(1))(-\tau)+O(s), & \tau<0 .
 \end{cases}
\]
Choose $M$ large, then choose the ratio $L_0$ of long to short
mass strictly between $15/M$ and $c_\star/2$. This is possible
because $c_\star$ is independent of $M$. Adding $L_0\tau$ leaves
a loss of at least $c|\tau|-O(s)$ for some fixed $c>0$ on either
side of zero. In particular, near equality forces $|\tau|=O(s)$.

\head{Choosing a common difference.}
It remains to explain how the short progressions can lose mass
at \emph{every} troublesome rational. At the angle $a/q$ in
lowest terms, multiplication by $Z$ reduces the grid from $q$
points to $q/g$ points, where $g=(q,Z)$. For an index $n$ uniform
modulo $q$ the exact deficit is
\begin{equation}\label{guide:grid}
        \frac13-\Prob(nZa/q\in I)=\frac{g}{3q}\chi(q/g).
\end{equation}
For example, if $q$ is prime and $q\equiv2\pmod3$, the deficit
is $-1/(3q)$ when $q\nmid Z$, and $1/3$ when $q\mid Z$.
A probability of order $1/q$ of including $q$ can reverse the sign.
For composite denominators the same rule must hold simultaneously
at all their divisors.

Moving the angle by $\beta$ introduces a drift of size
$|\beta|Z$ per term. Write $Z=DL$ and start with a progression
of length about $B/L$. Its total drift is of order $|\beta|BD$.
Measured in the mesh of the reduced grid this is $q|\beta|BD/g$.
A random choice of the length turns the factor $1/3$ in
\eqref{guide:grid} into a decreasing function of this quantity.
Indeed if $G$ has density proportional to $x^2e^{-x^2/2}$ on
the positive axis, a uniform point of $[0,G]$ has density
proportional to $\int_x^\infty t e^{-t^2/2}\,dt=e^{-x^2/2}$.
As the scale of the Gaussian increases, its mass in $I$ modulo one tends
monotonically to $1/3$.
This explains both the random length and the form of the
estimate we need for the step,
\[
          \E\left[\frac{g}{q}\chi(q/g)f(uD/g)\right]
                        \ge -O(1/J)
\]
for decreasing $0\le f\le1$, with a positive lower bound of order
$1/q$ for the Gaussian deficit in the relevant range after the
small prime factors have been dealt with. It suffices to consider
all cutoffs on $D/g$.

\head{Why two weights occur.}
To meet these cutoffs, give a prime of logarithmic length $t$
a mark of length $t$ or $2t$, and keep products with a prescribed
sum of marks. If the marks add up to $2a$, the actual length is
between $a$ and $2a$. This lets us bound both the length and the
diameter of the progression in terms of the same parameter. Consider first a prime
$p\equiv2\pmod3$ occurring
once in $q$. Give the two ways of including $p$ relative weights
$8/p$ and $2/p$. The factor $g$ cancels $1/p$, while omitting
$p$ gives a minus sign. After normalization the basic signed
test acts on a function $h$ of the remaining length by
\[
      \frac{-h(x)+8h(x-t)+2h(x-2t)}9 .
\]
These coefficients give exactly $h(x-4t/3)$ when $h$ is quadratic.
This suggests a way to find the weights. For coefficients proportional
to $-1,u,v$, this requires $(u+2v)^2=(u+4v)(u+v-1)$,
or $(u-4)(v-1)=4$. Taking $v=2$ gives $u=8$. Small factors thus act, to second order,
like a single translation.
A large factor can move us across the cutoff. We allow an extra
prime in the product to handle this case. When it divides $q$,
its cost in the cutoff disappears because $(q,pZ)=p(q/p,Z)$.
In a narrow range near the smallest possible product we also need a
second distribution. The same exponential weight bounds the possible
loss from the first distribution and the compensating gain from the
second. A fixed mixture therefore suffices even when both are small.

Proposition~\ref{law} implements this choice. Lemma~\ref{gausslaw}
passes from the ideal grid to integers. One difficulty remains
in sampling. A rational grid can put a whole residue class at
each endpoint. Balancing just these two classes would still
allow a sum-free set to favour the odd positions or the upper
half. Section~\ref{sec:templates} shows why these four possibilities
suffice. Sections~\ref{sec:newshort} and~\ref{sec:balance} balance
their counts while assigning each sampled integer to just one role.

\head{Why the error is a power.}
A rotation of fixed accuracy suffices to begin. Once the set lies in the
middle third enlarged by $\lambda$, every triple within this
enlargement lies close to the endpoints in all three coordinates.
Only $O(\lambda H)$ places remain to be considered. The number of
choices in the covering argument decreases accordingly. Moreover
we can estimate the sampled count by comparison with the old arc.
The variance of the difference is $O(N\lambda)$,
since the two sets differ on only $O(\lambda)$ of the mass.

Ignoring logarithmic factors, at precision $s$ comparable to
$\lambda$ the covering argument on the endpoint strips records
at most about $\sqrt{sH}$ labels. Each label takes $O(\log H)$
bits to specify. On the other hand, the concentration exponent
at error $Ns$ has size $(Ns)^2/(N\lambda)$, about $Ns$.
At the last step $s=1/J$ the requirement is therefore
$\sqrt{JH}<N$, with a power to spare. Near equality in the
two comparisons fills almost all of the next arc. A point well
outside it would forbid many pairs of sampled points inside it.
Section~\ref{sec:finish} uses this observation to pass to a
narrower enlargement and repeat.

Finally write $N=J^d$. We want $B>N$ so that individual points
are lightly loaded, $B/L>J$ for the grid approximation, and
$BD<H$ so that the shifts are short. Concentration requires
$H<J^{2d-1}$. The step distribution permits both $L$ and $D$
to be bounded by $J^t$ with
$t=1.085252(1+10^{-6})$, up to $J^{o(1)}$. If $B$ is just above
$J^d$, the two restrictions on the progression both reduce,
to first order, to $t<d-1$. With the margins specified in
\eqref{eq:range} we can take $d=269/129$. The error in cardinality is
\[
                       N/J=N^{1-1/d}=N^{140/269}.
\]

\par\medskip
\begingroup
\small\linespread{1}\selectfont
\newcommand{\entry}[2]{\noindent\hyperref[#1]{%
\makebox[1.7em][r]{\ref*{#1}.}\hspace{.6em}#2\hfill
\pageref*{#1}}\par}
\centerline{\scshape The proofs}\smallskip
\noindent
\begin{minipage}[t]{.475\linewidth}
\textit{Lower bound}\par\smallskip
\entry{lo:weight}{A positive definite weight}
\entry{lo:height}{Relabeling the integers}
\entry{lo:translate}{Rational translates}
\entry{lo:prime}{Averages over primes}
\entry{lo:edge}{A common multiplier}
\entry{lo:count}{Three representations}
\entry{lo:compare}{The exponents}
\end{minipage}\hfill
\begin{minipage}[t]{.475\linewidth}
\textit{Upper bound}\par\smallskip
\entry{sec:shifts}{Short shifts and rotations}
\entry{sec:graph}{Covering sum-free sets}
\entry{arith}{Choosing the step}
\entry{integertransfer}{From grids to progressions}
\entry{sec:templates}{The two endpoint classes}
\entry{sec:newshort}{A deficit at rational angles}
\entry{sec:balance}{Balancing the short sample}
\entry{sec:finish}{The long interval}
\end{minipage}
\par\medskip
\noindent
\begin{minipage}[t]{.475\linewidth}
\entry{wing}{The translated fourth power}
\entry{programs}{The finite calculations}
\end{minipage}\hfill
\begin{minipage}[t]{.475\linewidth}
\entry{saddle}{The Laplace estimate}
\end{minipage}
\endgroup

\clearpage
\bookmarksetup{startatroot}
\part*{The lower bound}
We use the bound on all rotations of $A$ twice, first to choose
small labels and then to count representations of a difference.
Throughout this part $R=N^c$ with $c>0$ fixed. When comparing
exponents deduced from $\ls$ or $\gs$, we suppress additive
$o(1)$ terms, uniformly in the parameters in question. Thus
$R^u\ls R^v$ gives $u\le v+o(1)$. We keep exact inequalities
when using a weight to majorize an indicator.

\section{A positive definite weight of finite support}\label{lo:weight}

Let $I=[1/3,2/3)\subset\T$. Since $(I+I)\cap I=\varnothing$, the elements $a\in A$
with $at\in I$ form a sum-free set for every $t$. Their number has mean $N/3$ and
is everywhere at most $\alpha(A)$. We shall use the difference between this number
and its upper bound. For a convenient normalization put
\[
 K=1+\frac{2\pi}{\sqrt3}\bigl(\alpha(A)-N/3\bigr),\qquad
 f(t)=\frac{2\pi}{\sqrt3}\bigl(1/3-\one_I(t)\bigr).
\]
Write $\chi$ for the real character modulo $3$ with $\chi(2)=-1$. With the
convention $\widehat f(j)=\int f(t)\e(-jt)\,dt$, direct integration gives
$\widehat f(0)=0$ and $\widehat f(j)=\chi(j)/j$ for $j\ne0$. The normalization
makes the coefficient at $1$ equal to one.

We shall change coordinates in Section~\ref{lo:height}, so we record the same
observation for vectors. Let $v_a$ be nonzero vectors in a finite dimensional
rational space, distinct up to sign, such that $v_a+v_b=v_c$ whenever $a+b=c$ in
$A$. Choose a rational basis and scale all coordinates by a common denominator to
make them integral. Write
\[
 X=\{\pm v_a:a\in A\},\quad m=2N,\quad L=m^{20},\quad J=16L^2,\quad
 B(t)=\sum_{x\in X}\e(x\cdot t).
\]
On the corresponding torus the original elements for which $v_a\cdot t\in I$ still form a sum-free set. Thus
\begin{equation}\label{F}
             F(t)=K+\sum_{a\in A}f(v_a\cdot t)\ge1,\qquad \int F=K .
\end{equation}

The function $F$ is nonnegative, but its Fourier coefficients can have either
sign. We want a polynomial $W$ for which both $W$ and $\widehat W$ are
nonnegative. We can afford a logarithmic increase in the mean if we keep the
coefficient at each $x\in X$ at least one.

\begin{lemma}[The weight]\label{lo:weightlemma}
There is a trigonometric polynomial
\begin{equation}\label{W}
 \begin{gathered}
 W(t)=k+\sum_{j=1}^J c_j B(jt)\ge0,\\
 c_j\ge0,\quad c_1\ge1,\quad 1\le k\ll K\log L,\quad
 \sum_j c_j\ll\log^2 L .
 \end{gathered}
\end{equation}
Write $w=\widehat W$. Thus $w$ is even, $w\ge\one_X$, $w(0)=k$ and $\sum_n w(n)\ll
m\log^2 L$. Let $\J$ consist of the positive integers $j\le L$ whose prime factors
are all $1$ modulo $3$. In particular $1\in\J$. Then
\begin{equation}\label{wn}
 w(n)=\sum_{j\in\J}\frac{\one_{jX}(n)}j+O(mL^{-1/2})\quad(n\ne0),
 \qquad \max_{n\ne0} w(n)\ll\log L.
\end{equation}
Here $jX=\{jx:x\in X\}$. For every prime $q\le\sqrt L$ we also have
\begin{equation}\label{qm}
                  \sum_{\substack{1\le j\le J\\q\mid j}} c_j
                         \ll \frac{\log^2 L}{q}.
\end{equation}
\end{lemma}

\begin{proof}
A negative coefficient at multiplier $j$ comes from a prime $p\equiv2\pmod 3$
dividing $j$. Adding the dilation by $p$ with weight $1/p$ cancels that
coefficient. To carry this out with finite sums we first majorize $f$ by a
polynomial. We then make the cancellations up to $L$ and cover the remaining
negative coefficients. We work with multipliers separately, so coincidences among
the frequencies $jx$ cause no difficulty.

Let $f_L$ be the Fourier partial sum through order $L$. Write $\|u\|_{\T}$ for
distance to the nearest integer. Taking the difference of two translated sawtooth
series gives
\[
 |f(t)-f_L(t)|\ll\sum_{\rho\in\{1/3,2/3\}}
                \min\{1,(L\|t-\rho\|_{\T})^{-1}\}.
\]
For distance greater than $1/L$ this follows by summation by parts in the sine
tail. At distance at most $1/L$ the first $L$ sine terms, with their reciprocal
weights, have absolute sum $O(L\|t-\rho\|_{\T})$, and the sawtooth is bounded. The
estimate includes the two discontinuities.

Let $H_M(t)=M^{-1}|\sum_{0\le i<M}\e(it)|^2$ be the Fej\'er kernel. For a
sufficiently large absolute $C_0$ we have
\[
 E_L(t)=\frac{C_0}{L}\sum_{\substack{M=2^i\le L\\i\ge0}}
 \bigl(H_M(t-1/3)+H_M(t-2/3)+2H_M(t)\bigr)\ge |f(t)-f_L(t)|.
\]
Indeed $H_M(u)\gg M$ for $\|u\|_{\T}\le1/(2M)$, so for each distance take the
largest admissible power of two. Adding $2H_M(t)$ makes all Fourier coefficients
nonnegative, since the factor at $j$ is $2+2\cos(2\pi j/3)$. Also $\int
E_L\ll(\log L)/L$ and $E_L(0)\ll1$.

We now add the dilations. Let $\mathcal S$ consist of $1$ and the squarefree $2\le
s\le L$ whose prime factors are all $2$ modulo $3$. By \eqref{F},
\[
 W_0(t)=\sum_{s\in\mathcal S}\frac1s
 \left(K+\sum_{a\in A}(f_L+E_L)(s v_a\cdot t)\right)\ge1 .
\]
The $f_L$ part is $\sum_{j\le L^2}d_jB(jt)$, with
\[
 d_j=\frac1j\sum_{\substack{s\in\mathcal S,\ s\mid j\\j/s\le L}}\chi(j/s).
\]
For $j\le L$, every term vanishes if $3\mid j$. If a prime $p\equiv2\bmod 3$
divides $j$, pair $s$ prime to $p$ with $ps$. The terms cancel even when $p^2\mid
j$. Thus $d_j=\one_{\J}(j)/j$ in this range. For $j>L$ we use $|d_j|\le\tau(j)/j$,
where $\tau$ counts positive divisors.

It remains to correct the tail. For $D=L,2L,4L,\ldots<L^2$ put
\[
 P_D(t)=\frac8D\sum_{d\le\sqrt{2D}}H_{\lceil4D/d\rceil}(dt),\qquad
 W(t)=W_0(t)+\sum_{a\in A}\sum_D P_D(v_a\cdot t).
\]
For $D<j\le2D$, at least half the divisors $d\mid j$ are at most $\sqrt{2D}$. Each
contributes at least $4/D$ at frequency $j$ since $j/d\le2D/d$. This covers any
negative coefficient. On the other hand
\[
 \int P_D\ll D^{-1/2},\qquad P_D(0)\ll\log(2D),\qquad
 \deg P_D\le 4D+\sqrt{2D}.
\]
The correcting terms have total mean $O(m/\sqrt L)$, which also bounds each of
their Fourier coefficients in absolute value. This includes $O(m\log^2 L/L)$ from
the $E_L$ terms. Evaluating the corrections at zero and using $\sum_{s,i\le
L}1/(si)\ll\log^2 L$ proves \eqref{W}. For fixed $n\ne0$ each $x\in X$ permits at
most one $j$ with $jx=n$. Using $\tau(j)\le2\sqrt j$ for $j>L$ proves \eqref{wn}.

Finally, for \eqref{qm} restrict the sum of $1/(si)$ to $q\mid s$ or $q\mid i$.
For the $E_L$ terms with $q\mid s$ use $E_L(0)\ll1$. Otherwise there are at most
$L/q$ positive frequencies to count, each with coefficient $O(\log L/L)$. In $P_D$
the terms with $q\mid d$ contribute $O(\log(2D)/q)$ in all. For each remaining $d$
there are at most $4D/(dq)$ positive indices divisible by $q$ in the kernel.
Multiplication by $8/D$ and summation over $d$ give the same bound. Summing over
$D$ proves \eqref{qm}.
\end{proof}

\section{From the excess to a height bound}\label{lo:height}

Later we shall need a bound on the number of primes that can divide a difference
of two elements. Although the original integers can be arbitrarily large, we are
free to relabel them provided every original Schur triple survives.

\begin{lemma}[Height]\label{lo:heightlemma}
For every fixed $0<\eta<1$ there is a bijection from $A$ onto a set $A'$ of
positive integers preserving every original triple $a+b=c$ up to permutation, with
\begin{equation}\label{height}
                \log(2\max A')\ll_\eta K N^\eta .
\end{equation}
In particular $\alpha(A')\le\alpha(A)$. New triples are allowed.
\end{lemma}

\begin{proof}
It suffices to treat large $N$. For each fixed $N$ there are only finitely many
patterns of triples, and for each realizable pattern we can use one fixed
realization.

We shall express the elements of $A$ in rational coordinates. We need to control
both the number of coordinates and the common denominator. The two bounds have the
same proof. In each case, if there were too many independent choices, positivity
of $W$ would force more points than $X$ contains.

Fix $0<\eps<\eta/3$ throughout this section. Put
\[
 b=\lceil12/\eps\rceil,\qquad l=\lceil5/\eps\rceil,\qquad
 r_i=b^i,\qquad C=1000(l+1)r_l,\qquad H_*=\lfloor N^C\rfloor .
\]
The large constant $C$ allows us to clear denominators a bounded number of times.
Here are the two assertions we need.

\head{A. Number of coordinates.}Suppose $\lambda_1,\ldots,\lambda_d\in A$ satisfy
\begin{equation}\label{ind}
 \sum_{u=1}^d n_u\lambda_u=0,\quad n_u\in\Z,\quad |n_u|\le H_*
 \quad\Longrightarrow\quad n_1=\cdots=n_d=0 .
\end{equation}
Then $d<K N^\eps$ for all sufficiently large $N$.

\head{B. Primes in the denominators.}In the vector setting of
Section~\ref{lo:weight}, let $\Lambda$ be a finitely generated additive subgroup
spanning the rational vector space $V$. Write $q(x)$ for the order of $x$ in
$V/\Lambda$. If $q(x)\le H_*$ for all $x\in X$, their orders together have only
$O_\eps(KN^\eps)$ distinct prime divisors. In choosing integral coordinates we
transform $\Lambda$ along with the vectors, preserving orders in the quotient.

\head{Labels for the two assertions.}The only property we need at first is that a
sum of points with disjoint labels determines which labels occurred. In A the
labels are coordinate indices. In B they are primes.

In A take $X=\pm A$ and use $[d]$ as labels. At step $i$ the points in use have representations
\begin{equation}\label{reps}
 x=\sum_{u\in I(x)}\frac{\sigma_u}{h_u}\lambda_u,\qquad
 1\le |I(x)|\le r_i,\quad \sigma_u\in\{\pm1\},\quad
 h_u\in\Z,\quad 1\le h_u\le J^i .
\end{equation}
Within the bounds for step $l$ this representation is unique, and a nonempty
representation cannot give zero. Comparing two representations requires clearing
at most $2r_l$ denominators. The resulting integer coefficients have size at most
$2J^{2lr_l}\le H_*$ since $J\le N^{50}$ for large $N$. Apply \eqref{ind}. The
initial points are $\pm\lambda_u$.

In B omit primes at most $N^\eps$. Each order contains at most $r_*=\lceil
C/\eps\rceil$ remaining primes. For each remaining prime $p$ choose $x_p\in X$
with $p\mid q(x_p)$ and draw arrows from $p$ to the other large prime divisors of
$q(x_p)$. In the underlying graph every induced subgraph has average degree at
most $2r_*$. Successively removing a vertex of degree at most $2r_*$ and coloring
in reverse order uses at most $2r_*+1$ colors. Take a largest color class as the
labels and call its size $d$. Each initial point $\pm x_p$ has only the label $p$
among the chosen primes.

In B we may delete labels as we proceed. Let $I(x)$ consist of the labels still
present that divide $q(x)$. The images of $X$ generate a finite abelian group in
the quotient. If points have pairwise disjoint label sets, each prime component in
use receives exactly one nonzero summand. Thus the labels of their sum are
precisely the union of their label sets.

\head{Spreading the mass.}Start with one pair of points for each label. At each
step we shall replace a distribution on these points by one on $X$ with much
smaller individual masses. We also keep each label rare, so that at the next step
we can still choose many points with disjoint labels.

Suppose in either case that $d\ge KN^\eps$. Put $r=\max\{r_l,r_*\}$. Constants may
depend on $\eps$, hence also on $r$. We will construct symmetric probabilities
$\mu_i$ on $X$, for $0\le i\le l$, whose atoms have nonempty label sets and
satisfy
\begin{equation}\label{atom}
  \max_x\mu_i(x)\le a_i=d^{-1}N^{-i\eps/2},\qquad
  \max_u\Pr_{\mu_i}(u\in I(x))\le\delta_i=D_i/d,
  \qquad D_i=(64r^2)^i.
\end{equation}
The uniform distribution on the $d$ initial pairs of opposite points gives step
zero. Step $l$ is impossible since $2Na_l<1$. It remains to pass from $i$ to
$i+1$.

Fix $i<l$ and write $\mu=\mu_i$, $\delta=\delta_i$. Denote the current label set
by $\mathcal U$. For $U\subseteq\mathcal U$, let $p_{s,U}(z)$ be the probability
that $s$ independent samples from $\mu$ have pairwise disjoint label sets
contained in $U$ and sum to $z$. For $s\le b$ this sum is nonzero and determines
the union of the labels. In A this follows from $sr_i\le r_{i+1}$ and uniqueness
in \eqref{reps}, and in B from the prime components. Consequently
\begin{equation}\label{atom2}
                        p_{s,U}(z)\le a_i(rs\delta)^{s-1}.
\end{equation}
Each of the first $s-1$ samples must meet one of at most $rs$ prescribed labels.
The last sample is then determined.

\head{Finding sums in the support of the weight.}We need sums of at least two
points. In the product below the linear terms have a large negative integral
against $W$. Since the product is nonnegative, the higher terms must compensate.
These terms give precisely the sums we seek.

Take $W$ from \eqref{W} and put $M=8k$. We claim that for $L_1=C_1\log(2N)$ with
$C_1$ depending only on $\eps$, every $U$ missing at most $1/(4\delta)$ labels
satisfies
\begin{equation}\label{produce}
        \sum_{s=2}^b M^{s-1}L_1^s\sum_z p_{s,U}(z)w(z)\ge1 .
\end{equation}

Draw $m_0=\lfloor1/(8r\delta)\rfloor$ points successively from $\mu$, conditioning
each draw to use only labels in $U$ disjoint from the earlier ones. The excluded
mass is at most $1/4+m_0r\delta\le3/8$. For any specified $s$ positions the joint
law is bounded pointwise by $2^s\mu^{\otimes s}$. Indeed, whatever the intervening
draws, conditioning at a specified position increases probabilities by at most a
factor two.

In every realization $x_1,\ldots,x_{m_0}$ there is a sublist $Q$ of size at least
$m_0/(C_2\log(2N))$ admitting no nontrivial relation with coefficients in
$\{0,\pm1,\pm2\}$. In B use the whole list. For any nonzero coefficient, choose a
label of its point. This prime is odd, so multiplication by $\pm1$ or $\pm2$
leaves the corresponding component nonzero. All other points have zero component
there.

In A we clear denominators separately within each $x_j$, by a positive integer
$q_j\le J^{lr_l}$. The $2^{m_0}$ subset sums of the $q_jx_j$ are distinct. Indeed
disjoint supports bound each coordinate in the difference of two subset sums by
$J^{lr_l}$, so \eqref{ind} applies. Take a maximal sublist $Q$ with the required
independence. Every $2x_j$ is an integer combination of members of $Q$ with
coefficients of size at most four. For a point outside $Q$, scale the relation
preventing its addition so its coefficient becomes two. Counting the doubled
subset sums by their coordinates in these combinations gives
\[
                  2^{m_0}\le (8m_0J^{lr_l}+1)^{|Q|}.
\]
This proves the size bound since the disjoint labels give $m_0\le N$ and
$J^{lr_l}$ is bounded by a fixed power of $N$.

Choose $Q$ by any fixed rule. Put $\xi=M/|Q|$. Since $\xi\ll_\eps K\log^2(2N)/d$,
we have $\xi\le N^{-3\eps/4}$ for sufficiently large $N$. Consider
\[
            0\le\int W(t)\prod_{x\in Q}(1-2\xi\cos(2\pi x\cdot t))\,dt .
\]
The constant term contributes $k$ and the linear terms contribute $-2\xi\sum_{x\in
Q}w(x)\le-2M$. All signed subset sums are distinct since their differences have
coefficients of size at most two. Hence degrees above $b$ contribute in absolute
sum at most $\xi^b\sum w=o(1)$. Consequently the terms of degrees two through $b$
contribute at least $2M-k-o(1)\ge M$ in absolute sum.

Take expectations in this lower bound. Use $\xi\le C_2M\log(2N)/m_0$ and enlarge
the choices from $Q$ to all $m_0$ positions. For $s$ positions and fixed signs the
expected contribution without $\xi^s$ is at most $2^s\sum_z p_{s,U}(z)w(z)$, by
symmetry of $\mu$ and invariance of labels under sign changes. There are $2^s$
choices of signs and at most $m_0^s$ choices of positions. Dividing by $M$ gives
\eqref{produce} with $C_1=4C_2$.

\head{Returning to $X$.}By \eqref{W}, a nonzero $z$ can contribute to
\eqref{produce} only if $z=jy$ for some $y\in X$. Transfer its mass to $y$,
keeping the union $S$ of the labels used in the sum. Precisely, for $2\le s\le b$,
$j\le J$ and $y\in X$, assign mass
\[
                   2M^{s-1}L_1^s c_j p_{s,\mathcal U}(jy)
\]
to $(y,S)$, ignoring zero terms. In A divide the representation of the sum by $j$
termwise. This gives \eqref{reps} at step $i+1$ with $I(y)=S$. In B we have
$S=I(jy)\subseteq I(y)$, and division may introduce extra labels. In either case
$S$ is nonempty.

Call the resulting symmetric measure $\nu$. For every $U$ missing at most
$1/(4\delta)$ labels, \eqref{produce} gives $\nu\{S\subseteq U\}\ge2$, since
$p_{s,U}(z)$ keeps exactly the terms whose union is contained in $U$. On the other
hand, \eqref{atom2} gives
\[
 \max_y\sum_S\nu(y,S)
 \le 2a_i\left(\sum_{j\le J}c_j\right)
        \sum_{s=2}^b (rsM\delta)^{s-1} L_1^s
 \le a_i N^{-3\eps/4}.
\]
Here $M\delta\ll_\eps N^{-\eps}\log(2N)$ and $b,r,l$ are fixed.

It remains to prevent any one label from accumulating too much mass. Choose a
symmetric submeasure of $\nu$ of maximum mass subject to total mass at most one
and mass at most $4r\delta$ on each event $u\in S$. Such a maximum exists by
finite dimensional compactness. If its mass were below one, counting incidences
would give fewer than $1/(4\delta)$ saturated labels. On their complement $\nu$
assigns mass at least two to the pairs using only that complement. We could add a
small symmetric pair, a contradiction. We have obtained a probability.

In A take the $y$-marginal. In B delete all labels with $\Pr(u\in
I(y))>32r^2\delta$ under this probability. There are at most $1/(32r\delta)$ of
them because $|I(y)|\le r$. Thus $S$ meets a deleted label with probability at
most $1/8$. Keep the pairs avoiding that event, normalize and take the
$y$-marginal. Every point still has a nonempty label set. Each surviving label has
incidence at most $64r^2\delta$, and each point has mass at most
$(8/7)a_iN^{-3\eps/4}\le a_{i+1}$. This proves the induction step in \eqref{atom}.

It follows that $d<KN^\eps$ in both cases. Restoring the other color classes and
the small primes proves B. The largest power of each prime involved is at most
$H_*$, so
\begin{equation}\label{lcm}
               \log\lcm_{x\in X} q(x)\ll_\eps KN^\eps\log(2N).
\end{equation}

\head{Constructing the new integers.}We now use A to find the coordinates and B to
clear their denominators. There is a small complication. A relation among the
integers need not hold among the coordinate vectors we find for them. We impose
all the required relations by passing to a quotient.

Choose a maximal list $\lambda=(\lambda_1,\ldots,\lambda_d)$ in $A$ satisfying
\eqref{ind}. By A we have $d<KN^\eps$. Maximality gives, for each $a\in A$,
\[
 a=u_a\cdot\lambda,\qquad u_a=r_a/h_a,\quad r_a\in\Z^d,\quad
 \|r_a\|_\infty\le H_*,\quad 1\le h_a\le H_*,\quad h_a\in\Z.
\]
For members of the list take the coordinate vectors. For any other $a$, a relation
preventing its addition to the list must have a nonzero coefficient at $a$ by
\eqref{ind}. Solve this relation for $a$ to obtain $u_a$. Quotient $\Q^d$ by the
rational span of the rows $u_a+u_b-u_c$ corresponding to original triples. Write
$\pi$ for the quotient map and $V$ for the quotient. The functional $\lambda$
descends to $V$, so the $v_a=\pi(u_a)$ are nonzero and distinct up to sign. With
$\Lambda=\pi(\Z^d)$ we have $q(v_a)\mid h_a$. Let $D$ be the least common multiple
of these orders, bounded by \eqref{lcm}.

It remains to find a small integral vector $y$ orthogonal to the rows that
separates the points up to sign. First multiply each row by the product of its
three denominators. Entries are now bounded by $3H_*^3$. Choose a minor of full
rank. Set one free coordinate at a time to its determinant and all other free
coordinates to zero. Cramer's rule gives a basis over $\Q$ of integral solutions
of height at most $(3dH_*^3)^d$. For rank zero use the standard basis. There are
at most $N^2$ forbidden equations $u_a\cdot y=0$ and $(u_a\pm u_b)\cdot y=0$ for
$a\ne b$. None holds identically, as witnessed by $\lambda$. In a combination of
this basis with independent uniform coefficients from $[3N^2]$, each equation
holds with probability at most $1/(3N^2)$. We can therefore avoid all of them with
\[
                    \|y\|_\infty\le 3dN^2(3dH_*^3)^d .
\]
The functional $y$ takes integral values on $\Lambda$, and $D\pi(u_a)\in\Lambda$.
Hence all $Du_a\cdot y$ are integers. Take their absolute values to form $A'$. If
three nonzero numbers sum to zero with signs, one absolute value is the sum of the
other two. This includes $a+a=c$. Finally
\[
 \log(2\max A')\ll_\eps (d+KN^\eps)\log(2N)\ll_\eta KN^\eta ,
\]
as required.
\end{proof}

\section{Choosing rational translates after deletions}\label{lo:translate}

We now argue by contradiction. Fix $0<c<30/2819$ and suppose that
$\alpha(A)-N/3\le N^c$ along a sequence with $N\to\infty$. We shall use primes of
size $P$. The last comparison will give two constraints on their size, one from
each term of an upper bound. To meet both, choose
\[
            1093/60<\sigma<\min\{18.23,(1/c-211/10)/4\}.
\]
This is possible since $2(1093/30)+211/10=2819/30$. For $c=1/94$ one may take $\sigma=18.22$. Set
\begin{equation}\label{param}
      R=N^c,\qquad P=R^\sigma,\qquad \alpha(A)-N/3\le R .
\end{equation}
Among all relabelings preserving the original triples up to permutation, take one
minimizing the largest element. This is still a counterexample. The advantage of
minimizing is that the same set satisfies the height bound of
Lemma~\ref{lo:heightlemma} for every fixed $\eta\in(0,1)$. Continue to call it $A$
and redefine all functions of Section~\ref{lo:weight} for this set, with $v_a=a$
and $X=\pm A$. Thus
\[
                  K\ll R,\qquad \log(2\max A)\ls R .
\]
In particular every integer $n$ with $0<|n|\le 2J\max A$ has $\ls R$ distinct
prime divisors. This covers all nonzero elements of $X$ and of the support of $w$,
as well as their nonzero divisors.

Our aim is to find a large $Y\subseteq X$ on which many rational translates
reinforce one another. We first look for large values of $B$ on grids of prime
order. The delicate point is to ensure that the same few frequencies do not
account for every large value. We shall let a small set of frequencies be deleted
before choosing the grids.

\head{Recovering the exponential sum from $F$.}Write $B_C(t)=\sum_{x\in C}\e(xt)$,
so $B=B_X$ is real. With $\mu$ the M\"obius function we have
\begin{equation}\label{inversion}
 B(t)=\sum_{s\le L}\frac{\mu(s)\chi(s)}s\bigl(F(st)-K\bigr)+E(t),
 \qquad \|E\|_2\ll m L^{-1/4}.
\end{equation}
Indeed the contribution of a starting frequency $x\in X$ to the finite sum at $jx$, for $j\ge1$, is
\[
                 \frac{\chi(j)}j\sum_{\substack{s\mid j\\s\le L}}\mu(s).
\]
This equals $\one_{\{1\}}(j)$ for $j\le L$. For $j>L$ its modulus is at most
$\tau(j)/j\ll j^{-3/4}$. The elementary bound $\tau(j)\ll j^{1/4}$ follows by
using $a+1\le p^{a/4}$ for large primes and allowing a constant for each of the
finitely many small primes. Apply Parseval separately for each $x$ and then the
triangle inequality to get \eqref{inversion}. Positivity and $\int F=K$ give
\begin{equation}\label{lone}
                              \|B\|_1\ls R .
\end{equation}

\head{Choosing the primes.}The mean size of a residue class of $X$ modulo $q$ is
$m/q$. For the primes we shall use, the class of zero contains at least twice this
many, up to a lower order term. Let $q$ be a prime in $(P,2P]$ with
$q\equiv2\bmod3$ and put $m_q=|X\cap q\Z|$. For a uniformly chosen nonzero residue
$u$ modulo $q$, the probability that $au/q\in I$ on the circle is $(q+1)/(3(q-1))$
if $q\nmid a$, and zero otherwise. By \eqref{param},
\[
 \left(N-\frac{m_q}2\right)\frac{q+1}{3(q-1)}\le\frac N3+R,
 \qquad
 m_q\ge\frac{2m}{q+1}-6R .
\]
Hence $qm_q\ge(2-o(1))m$ since $PR=o(N)$. The prime number theorem in progressions
modulo $3$ gives $\gg P/\log P$ such primes. On the other hand $\sum_q m_q\ls Rm$.
Discard primes for which $qm_q/m$ exceeds twice its average, group the remainder
dyadically by this ratio and take a largest group. We obtain a set $\PP$ and
$H=R^h$ with
\begin{equation}\label{primes}
 |\PP|\ssim P,\qquad 0\le h\le1,\qquad
 qm_q\ssim Hm,\qquad qm_q-m\gs Hm\quad(q\in\PP).
\end{equation}
If the lower endpoint of the chosen interval exceeds $R$, replace it by $R$, losing at most $N^{o(1)}$.

Split $\PP$ into two parts as equal as possible. Reserve one part, denoted by
$\mathcal P_{\rm dir}$, for the primes specifying directions in the last count.
Call the other part $\PP_{\rm den}$. We write $\PP=\PP_{\rm den}$ for the rest of
this section. All estimates in \eqref{primes} hold on each part with the same $H$.
Disjointness ensures that a prime used as a direction is invertible modulo every
denominator.

\head{Two exponential sums at once.}Averaging over the nonzero translates in a
grid detects the excess of multiples of its denominator. We want an estimate that
persists as we use up denominators. For any $\mathcal A\subseteq\PP$ with
$|\mathcal A|\ge|\PP|/2$, consider the self-adjoint operator
\[
 \avD_{\mathcal A} g(t)=\E_{q\in\mathcal A}\sum_{u=1}^{q-1}g(t+u/q),
 \qquad d_{\mathcal A}(x)=\E_{q\in\mathcal A}q\one_{q\mid x}.
\]
Its multiplier is $d_{\mathcal A}(x)-1$. On $X$ we have $0\le d_{\mathcal A}\le
2d_{\PP}\ls R$, and $\sum_X d_{\PP}\ls Hm$. By \eqref{primes},
\[
 \langle B,\avD_{\mathcal A}B\rangle\gs Hm,\qquad
 \|\avD_{\mathcal A}B\|_2^2\ls mRH .
\]
Where the product is positive, sort the two absolute values into dyadic ranges.
Discarding points where either factor is below $mN^{-5}$ costs $o(1)$ since both
factors are bounded by $2Pm$. Among the remaining $O(\log^2 N)$ classes one has
\begin{equation}\label{overlap}
 \int_{E_{\mathcal A}} B\avD_{\mathcal A}B\gs Hm,\qquad
 |B|\asymp mR^{-\tau},\qquad
 |\avD_{\mathcal A}B|\asymp mR^{-\xi}\quad\text{on }E_{\mathcal A}.
\end{equation}
Bounding the second factor by its maximum on the class gives $Hm\ls mR^{1-\xi}$ by
\eqref{lone}. Cauchy--Schwarz gives
\[
 H^2m^2\ls \left(mR^{-\tau}\|B\|_1\right)\|\avD_{\mathcal A}B\|_2^2
          \ls m^2HR^{2-\tau}.
\]
Thus $\xi\le1-h$ and $\tau\le2-h$. The two factors have the same sign on this class, so
\[
   \left|\sum_{x\in X} d_{\mathcal A}(x)\e(xt)\right|
   =|B(t)+\avD_{\mathcal A}B(t)|\ge|\avD_{\mathcal A}B(t)|.
\]

We also need an upper bound on the total contribution of any one grid. For every
$q\in\PP$ and almost all $t$,
\begin{equation}\label{wholegrid}
 \sum_{u\bmod q}|B(t+u/q)|
       \le C_3 (qm_q+m)\log L
               +\sum_{u\bmod q}|E(t+u/q)| .
\end{equation}
Here $C_3$ is absolute, and the first term is $\ls Hm$ by \eqref{primes}. Indeed
comparison of Fourier coefficients gives $\sum_{u\bmod q} f(t+u/q)=-f(qt)$ almost
everywhere, since $\chi(q)=-1$. Thus for $q\nmid s$ the sum $\sum_u F(s(t+u/q))$
is $qK+O(qm_q+m)$, counting terms with $q\mid a$ directly. For $q\mid s$ use
$O(q(K+m))$, as these $s$ have total weight at most $(1+\log L)/q$. Now use
$|F-K|\le F+K$ in \eqref{inversion} and $qK=o(m)$ to get \eqref{wholegrid}.

\head{Allowing deletions.}We may remove a fraction $f_0(x)$ of each coefficient of
$B$. Allowing fractions makes the set of deletions convex, which will be useful
when we apply minimax. Put
\[
       \delta=11/30,\qquad M_0=mR^{-1+h-\delta}/D_N,
\]
where $D_N=N^{o(1)}$ tends to infinity fast enough to absorb the factors implicit
in $\ls$ in the next two estimates. Fix any function $f_0:X\to[0,1]$ of sum at
most $M_0$.

For each $\mathcal A$ and its class \eqref{overlap}, put $u_*=2-h-\tau$. This
measures how much larger $|B|$ is on the class than the lower bound $mR^{h-2}$
would require. Remove from that class all points where
\[
    \left|\sum_{x\in X} f_0(x)\e(xt)\right|>|B(t)|/2 .
\]
The loss in \eqref{overlap} is at most $2\sqrt{M_0}\|\avD_{\mathcal A}B\|_2
 \ls mH R^{-\delta/2}$. If $u_*<\delta$, remove also the points where
\[
    \left|\sum_{x\in X} d_{\mathcal A}(x) f_0(x)\e(xt)\right|
                       >|\avD_{\mathcal A}B(t)|/2 .
\]
By Parseval and Cauchy--Schwarz the additional loss is
\[
 \ls \big(mR^{1-\tau}\big)^{1/2}R\sqrt{M_0}
    =mH R^{(u_*-\delta)/2}/\sqrt{D_N}.
\]
Here the first factor bounds the $L^2$ norm of $B$ on the original class
up to a factor $N^{o(1)}$. One may
take $D_N$ to be a sufficiently large fixed power of $\log(2N)$ times the sixth
power of the largest uniform loss factor in the estimates for \eqref{overlap},
$\|B\|_1$ and $\max_X d_{\mathcal A}$, enlarging that factor to at least one. Both
losses are then negligible uniformly. Continue to call the remaining class
$E_{\mathcal A}$. At every point in it the corresponding signed real parts with
weights $1-f_0$ retain at least half of the original lower bounds $|B|$ and, when
$u_*<\delta$, $|\avD_{\mathcal A}B|$.

\head{Disjoint groups of denominators.}We now want a single centre from which many
translates land in the surviving class. We obtain it by moving the averaging
operator to the other factor in \eqref{overlap}. Put $B_*=B\one_{E_{\mathcal A}}$.
By self-adjointness, $\langle B,\avD_{\mathcal A}B_*\rangle\gs Hm$. Exclude the
null sets in \eqref{wholegrid} and omit points $t$ where $\sum_{u\bmod
q}|E(t+u/q)|>m$ for some $q\in\PP$. Their measure is $O(P^2\|E\|_2/m)$. Since
$|B|\le m$ and $|\avD_{\mathcal A}B_*|\le2Pm$, the loss in the inner product is
$O(P^3m^2 L^{-1/4})=o(1)$. By \eqref{lone} some remaining $t_0$ satisfies
\[
       \E_{q\in\mathcal A}\sum_{u=1}^{q-1}|B_*(t_0+u/q)|\gs Hm/R .
\]
Each inner sum is $\ls Hm$ by \eqref{wholegrid}. Group the denominators by the
number of nonzero terms, taking dyadic ranges. Keep the class
$\QQ\subseteq\mathcal A$ of largest contribution and thin each list to the lower
endpoint $J_0$ of its range. Thus each $q\in\QQ$ has $J_0$ nonzero numerators with
$t_0+u/q\in E_{\mathcal A}$, and
\[
        \frac{|\QQ|}{P} J_0 R^{-\tau}\gs H/R,\qquad
                      J_0 R^{-\tau}\ls H .
\]
Start from $\mathcal A=\PP$, remove the selected $\QQ$ and repeat on the remaining
set until at least half the primes have been removed. The estimates are uniform
throughout. Classify the groups by the two dyadic levels in \eqref{overlap}, by
$J_0$ and by the dyadic range of $|\QQ|$. There are $O(\log^4 N)$ possibilities.
Keep the class containing the most primes in total and thin each group to the same
size $Q$, losing at most half. Denote the resulting disjoint groups by $\QQ_i$ for
$1\le i\le I_0$. Write $t_i,\mathcal A_i,U_q$ for the corresponding starting
points, sets of available primes and lists of numerators. Put
\[
 Q=P R^{-b_0},\qquad J_0=R^\nu,\qquad I_0\ssim P/Q=R^{b_0}.
\]
We have
\begin{equation}\label{num}
 0\le b_0\le1,\quad 0\le\tau\le2-h,\quad
 0\le\nu\le h+\tau\le2,\quad \nu\ge b_0+h+\tau-1 .
\end{equation}
For $q\in\QQ_i,\ u\in U_q$, write $\varepsilon_{q,u}$ for the sign of $B(t_i+u/q)$. Put
\begin{equation}\label{phases}
 D_i(v)=\E_{q\in\QQ_i}\E_{u\in U_q}\e(uv/q),\qquad
 D_{1,i}(v)=\E_{q\in\QQ_i}\E_{u\in U_q}\varepsilon_{q,u}\e(uv/q).
\end{equation}
Write $\Phi(v)=\E_i|D_{1,i}(v)|$ with $i$ uniform in this collection of groups.
Using the signs above and expanding the exponential sums at $t_i+u/q$ gives
\[
 \sum_{x\in X}(1-f_0(x))\Phi(x)\gg m R^{-\tau},\qquad
 \sum_{x\in X}d_{\PP}(x)(1-f_0(x))\Phi(x)\gg m R^{-\xi}
                      \quad\text{if }u_*<\delta .
\]
Indeed, in the second calculation the signed average for group $i$ is the real
part of $\sum_x d_{\mathcal A_i}(x)(1-f_0(x))\e(xt_i)D_{1,i}(x)$, and $d_{\mathcal
A_i}\le 2d_{\PP}$.

\head{One distribution for all deletions.}Use the \emph{restricted} choice if
\[
 (b_0\le .62\ \text{and}\ u_*<11/30)
 \quad\text{or}\quad (b_0>.62\ \text{and}\ u_*<.15).
\]
The choice determines which of the two preceding bounds we use. The second one
lets us restrict $X$ to a class of frequencies with many prime divisors. The
cutoffs come from the comparison in Section~\ref{lo:compare}. In the unrestricted
case put $X_0=X$, $K_0=mR^{-\tau}$. In the restricted case
$u_*<\delta$. Partition the positive values of $d_{\PP}$ into
dyadic intervals $[D,2D)$ starting at $1$, since each such value
is at least $P/|\PP|\ge1$. Take the class $X_0$ contributing
most to the second sum and set
\begin{equation}\label{eq:capnorm}
 R^\theta=\min\{D,R\},\qquad K_0=mR^{h-1-\theta}.
\end{equation}
Then $0\le\theta\le1$ and on $X_0$ we have
$R^\theta\le d_{\PP}(x)\ls R^\theta$. For $D>R$ the upper
estimate follows from $d_{\PP}(x)\ls R$. The lower inequality
is exact in both cases. Summing it over $X_0$ gives
$|X_0|\ls mR^{h-\theta}$. There are $O(\log N)$ classes,
so the upper estimate and $\xi\le1-h+o(1)$ give, in either case,
\begin{equation}\label{afterdelete}
       K_0^{-1}\sum_{x\in X_0}(1-f_0(x))\Phi(x)\gs1 .
\end{equation}

Call the groups, lists, signs and parameter classes a \emph{system}. We can forget
the centres $t_i$, so there are only finitely many systems. So far we have chosen
one system for each deletion. We want to choose a distribution first and then
allow any deletion.

\begin{lemma}[A common distribution]\label{lo:minimax}
There is a probability distribution on systems with fixed dyadic parameters such
that the expectation of the left side of \eqref{afterdelete} is $\gs1$ for every
deletion of mass at most $M_0/L'$, where $L'\ll\log^5(2N)$.
\end{lemma}

\begin{proof}
Regard the left side of \eqref{afterdelete} as a payoff, affine in $f_0$. The
admissible functions $f_0$ form a polytope. By the finite minimax theorem applied
to its vertices, there is a probability distribution on systems whose expected
payoff is $\gs1$ for \emph{every} admissible $f_0$.

We may fix the dyadic parameters. Indeed, partition the systems by the two levels
in \eqref{overlap}, by $Q,J_0$ and, when applicable, the original interval $[D,2D)$
in \eqref{eq:capnorm}. Distinct intervals are kept separate even if they
give the same $\theta$.
There are $L'\ll\log^5(2N)$ classes. In each class of positive probability
minimize the conditional expected payoff with a deletion of mass at most $M_0/L'$.
The pointwise maximum of these deletions has mass at most $M_0$. As each payoff
decreases with deletion, the weighted average of the conditional minima is $\gs1$.
Fix a class whose minimum is at least this large.
\end{proof}

From now on, choosing $i$ means sampling a system from this conditional law and
then a uniform group in it. Indices and lists in different systems are kept
separate even when a prime occurs in both. Thus \eqref{afterdelete} holds for the
new $\Phi$ for every deletion of mass at most $M_0/L'$. Within a system the groups
are disjoint and $I_0\ssim P/Q$ uniformly. In particular the marginal probability
of each denominator is $\ls 1/P$. All later counting arguments involving
disjointness are applied within one system and then averaged.

\head{Choosing many frequencies at once.}Suppose a small set accounts for most of
the sum in \eqref{afterdelete}. Delete it and try again. By Lemma~\ref{lo:minimax}
we can continue until we have removed many frequencies. We show that only a few
steps are possible, so at least one of the sets we remove must be large.

In $D_{1,i}$ in \eqref{phases}, allow a unit complex phase at each column $(q,u)$,
independently in each group. Write $\Phi_\varepsilon$ for the resulting average of
$|D_{1,i}|$. For a nonempty set $Z\subseteq X_0$ let
\[
 \Lambda(Z)=\max_{\varepsilon,\,\varnothing\ne Y\subseteq Z}
       |Y|\min_{x\in Y}\Phi_\varepsilon(x).
\]
The maximum exists by compactness. For any phases the $r$th largest value on $Z$
is at most $\Lambda(Z)/r$. In particular
\begin{equation}\label{weak}
     \sum_{x\in Z}\Phi_\varepsilon(x)\ll\log(2m)\Lambda(Z).
\end{equation}
\begin{lemma}[Combining disjoint sets]\label{lo:blocks}
For any disjoint nonempty sets $Y_1,\ldots,Y_k\subseteq Z$ and separate phase
choices giving values $K_s=|Y_s|\min_{Y_s}\Phi_{\varepsilon_s}$, we have
\begin{equation}\label{block}
       \left(\sum_{s=1}^k K_s^2\right)^{1/2}\ll \log(2m)\Lambda(Z).
\end{equation}
\end{lemma}

\begin{proof}
Each set $Y_s$ may use its own column phases. We first move the absolute values to
the column side of the sum and then combine the sets using independent signs.

Choose unit numbers $a_{i,x}$ for $x\in Y_s$ so that multiplying the inner signed
column average at $x$ by $a_{i,x}$ gives its absolute value for the phases of
block $s$. Write
\[
 C_s(i,q,u)=\sum_{x\in Y_s}a_{i,x}\e(ux/q).
\]
Then $\E_{i,q,u}|C_s|\ge K_s$ by the triangle inequality. Give the blocks
independent random signs $\eta_s$. For each realization,
\[
 \E_{i,q,u}\left|\sum_s\eta_s C_s\right|\ll\log(2m)\Lambda(Z).
\]
Indeed choose a column phase to align the sum at each $(i,q,u)$, expand, and apply
\eqref{weak} on the disjoint union of the blocks. Averaging the signs and using
Khintchine's inequality gives the same upper bound for
$\E_{i,q,u}(\sum_s|C_s|^2)^{1/2}$. The triangle inequality for the Euclidean norm
gives
\[
 \left(\sum_s K_s^2\right)^{1/2}
 \le\left(\sum_s(\E_{i,q,u}|C_s|)^2\right)^{1/2}
 \le \E_{i,q,u}\left(\sum_s|C_s|^2\right)^{1/2},
\]
which proves \eqref{block}.
\end{proof}

Start with $Z=X_0$. Take a maximizing set, remove it and repeat on the remainder
until at least $M_0/L'$ points have been removed. At the start of each step the
deleted points are an admissible deletion in \eqref{afterdelete}. Thus
$\Lambda(Z)\gs K_0$ by \eqref{weak}, so the procedure cannot run out of points
prematurely. There are $O(\log(2m))$ dyadic levels of these nonincreasing maxima.
For each level use \eqref{block} on the remainder just before the first step at
that level. All sets removed at that level have values within a factor two of this
first maximum, so there are $O(\log^2(2m))$ of them. Some maximizing set $Y$
therefore has size $\gs mR^{-1+h-\delta}$. Keep its phases and the set $Z$ at the
start of its step. Use this $Z$ as the initial set $X_0$ in \eqref{weak} from now
on.

Write
\[
     y=|Y|=mR^{-e_0},\qquad \lambda_0=\min_Y\Phi=R^{-a_0},
          \qquad v_*=2-h-e_0-a_0.
\]
As $y\lambda_0\gs K_0$ and $e_0\le1-h+\delta$, we have
\begin{equation}\label{Y}
 \begin{gathered}
   e_0,a_0,v_*\ge0,\qquad a_0+v_*\ge1-\delta,\\
   v_*\ge u_*\quad\text{in the unrestricted case},\qquad
   a_0\le1,\quad \theta\ge1-v_*\quad\text{in the restricted case}.
 \end{gathered}
\end{equation}
For the last two assertions use $e_0+a_0\le1-h+\theta$ and $e_0\ge\theta-h$.

\head{A second source of numerators.}Pass to a subsequence on which the choice is
always restricted or always unrestricted. In the unrestricted case we keep $Y$ and
its lists. In the restricted case we ask how often two points of $Y$ agree modulo
a denominator prime. Few agreements give a better mean square estimate later. Many
agreements give a new collection of rational translates directly from $Y$.

For this test temporarily abbreviate $(a_0,e_0,v_*)$ to $(a,e,v)$. Let $d(n)$
count the distinct denominator primes dividing $n$, including all of them if
$n=0$. Define
\[
 V_Y(n)=|Y\cap(Y+n)|/y,\qquad
 \epsilon=(a-1/2)_+,\qquad r=1-2\epsilon.
\]
Thus $r\ge1-a$ and, if $\epsilon>0$, $r=2-2a$.
The quantity $y\sum_n d(n)V_Y(n)$ counts triples $(x,x',q)$ with $x,x'\in Y$ and
$q\mid x-x'$. Pass to a further subsequence on which
$\log_R(\sum_n d(n)V_Y(n)/y)-r$ has a limit in the extended reals.
If the limit is nonpositive, then
\begin{equation}\label{smallmoment}
                        \sum_n d(n)V_Y(n)\ls yR^r .
\end{equation}
Keep all choices already made. We call this the retained case. It includes
$\epsilon=0$ since $d(n)\ls R$ for nonzero $n\in Y-Y$, $\sum_n V_Y(n)=y$ and
$d(0)\le 2P\ls y$. This estimate will improve the mean square bound in
Section~\ref{lo:prime}.

If the limit is positive, the left side exceeds $yR^r$ by a fixed power of $R$. In
particular $\epsilon>0$ eventually, so $r=2-2a$. We now replace the lists. Let
$W_1$ be the polynomial whose coefficients are
\[
          w_1(n)=w(n)d_{\PP_{\rm den}}(n)/R^\theta ,
\]
where $\PP_{\rm den}$ denotes all denominator primes and the count in the
numerator is weighted as in the definition of $\avD$. The denominator
$R^\theta$ is the scale in \eqref{eq:capnorm}. Projection to multiples of a
prime averages over its grid of translates. Thus $W_1\ge0$, while
$w_1\ge\one_Y$ follows from $d_{\PP_{\rm den}}(x)\ge R^\theta$ on $Y$.
We have
\begin{equation}\label{cap}
 W_1(0)\ls yR^{1-a},\qquad
 \sum_{z\bmod q} W_1(z/q)=q\sum_{q\mid n} w_1(n)\ls yR^{2-a}
                           \quad(q\in\PP_{\rm den}).
\end{equation}
In fact $\sum_{q\mid n}w(n)\ls NH/P$ by \eqref{W}, \eqref{qm} and \eqref{primes},
splitting the multipliers according to divisibility by $q$. This gives the first
bound on summing the weighted counts, since $NH R^{-\theta}\ls yR^{1-a}$. For the
second, $w_1\ls R^{1-\theta}w$ off zero and $qw_1(0)\ls P^2R^{1-\theta}$ is
negligible.

For $q$ uniform among the denominator primes, orthogonality gives
\[
 \E_q\sum_{z\bmod q}\overline{B_Y(z/q)}W_1(z/q)
   =\E_q q\sum_{x\in Y}\sum_{n\equiv x\ (q)}w_1(n)
   \gg y\sum_n d(n)V_Y(n).
\]
The zero numerators contribute $yW_1(0)\ls y^2R^r$, negligible by our case
assumption. For every $q$ keep the $\lceil R\rceil$ nonzero numerators giving the
largest $|B_Y(z/q)|$. Let $A_q$ be the mean of these $\lceil R\rceil$ values. Then
\[
 \sum_{z\ne0\bmod q}|B_Y(z/q)|W_1(z/q)
 \le A_q\left(\lceil R\rceil W_1(0)+\sum_{z\bmod q}W_1(z/q)\right)
 \ls A_q yR^{2-a}.
\] Indeed the first $\lceil R\rceil$ weights are at most $W_1(0)$, and the
remaining absolute values are at most that mean. Both parts are covered by
\eqref{cap}. The overall mean of the retained absolute values is therefore $\gs
yR^{r+a-2}$.

Use these lists as a single group and choose phases aligning these values.
Maximize the same quantity as before, taking $Y$ as the new initial set. We only
need \eqref{weak} for these new lists, so no deletion argument is required here.
With primes on the replacement parameters this gives
\[
  y'\lambda_0'\gs yR^{r+a-2},\qquad
  v_*'\ge v,\qquad e_0'\ge e,\qquad a_0'\le 2-a-r=a.
\]
Indeed $e_0'+a_0'\le e+2-a-r=e+a$.
We keep $\theta$ and the weight $w_1$ unchanged. From now on drop the primes on
the new parameters and call the original $v$ in this case $\bar v$. Thus in the
replacement case
\begin{equation}\label{replY}
 b_0=0,\quad \nu=1+o(1),\quad u_*:=0,\quad
 \theta\ge1-\bar v,\quad v_*\ge\bar v,\quad
 \bar v\ge0,\quad a_0\le1 .
\end{equation}
We write $b_0=0$ since $|\PP_{\rm den}|/P=R^{o(1)}$. Here $u_*=0$ simply records
the bound $\nu\ge1+b_0-u_*$ up to $o(1)$. No further hypothesis on the original
peak heights is required in this case. Both the retained and the replacement cases
will be called restricted. The matrix argument below uses \eqref{weak} for the
actual choice of lists and its own initial set, including after replacement.

\head{Two columns from the same group.}The lists and the set $Y$ are now fixed. We
know that one choice of phases gives a large sum at every $x\in Y$. Maximality of
$Y$ also gives an upper bound for the correlations between columns, which we shall
need when averaging over the primes.

Draw $i$ according to the system and group law above (there is just one group for
the replacement lists), then choose two independent uniform columns
$(q,u),(q',u')$ of this group. Put $\beta=u/q-u'/q'$ and
\[
 r_i=\left(\E\left[\left.|B_Y(\beta)/y|^2\,\right|i\right]\right)^{1/2}.
\]
We shall need $\E_i r_i\ls\lambda_0$. It is important that the phases were allowed
to vary independently from group to group.

\begin{lemma}[Column correlations]\label{lo:matrix}
For a complex $l\times d$ matrix $M$ with entries of modulus at most one put
\[
            \Lambda=\max_{|z_j|=1}\sum_{i=1}^l
                    \left|\sum_{j=1}^d M_{ij}z_j\right|.
\]
Then
\[
             \operatorname{tr}((M^* M)^2)
                   \ll \log^2(2l+2d)\,\Lambda^2.
\]
\end{lemma}

\begin{proof}
We first replace the scalar phases by unit vectors. Maximize $\Re\sum
M_{ij}\langle u_i,v_j\rangle$ over unit vectors, with inner product conjugate
linear in the first entry. Dimension $l+d+1$ suffices by taking spans. The maximum
$H$ is $O(\log(2l+2d)\Lambda)$. Indeed project all these vectors onto a standard
complex Gaussian vector. The expected products of the resulting scalar
coordinates, conjugating the first one, give their inner products. The expected
squared maximum modulus is $O(\log(2l+2d))$ by the union bound and the Gaussian
tail. After division by the largest modulus the scalar expression is bounded by
$\Lambda$, since the maximum over closed unit disks occurs on their boundaries.

At a maximizer let $r_i,s_j$ be the real row and column sums of the objective, so
that each list sums to $H$. They are nonnegative by changing the sign of a vector.
Let $v$ be a unit vector orthogonal to all of them. Perturb $u_i$ to $(u_i+t x_i
v)/(1+t^2|x_i|^2)^{1/2}$ and $v_j$ in the same way with $y_j$. The coefficient of
$t^2$ must be nonpositive. Rotating and rescaling $x$ gives
\[
  2\Re(x^*My)\le\sum r_i|x_i|^2+\sum s_j|y_j|^2,\qquad
  |x^*My|^2\le\left(\sum r_i|x_i|^2\right)\left(\sum s_j|y_j|^2\right).
\]
Thus $M=DTE$ with $D=\operatorname{diag}(\sqrt{r_i})$,
$E=\operatorname{diag}(\sqrt{s_j})$ and $\|T\|_{\rm op}\le1$. Zero weights give
zero rows or columns and can be omitted. By cyclicity of trace and Cauchy--Schwarz
for matrix entries,
\[
 \operatorname{tr}((M^*M)^2)
   =\operatorname{tr}((EM^*DT)^2)
   \le\|EM^*DT\|_{\rm HS}^2\le\sum_{i,j}r_i s_j |M_{ij}|^2\le H^2 .
\]
The Hilbert--Schmidt norm here is the square root of the sum of the squared moduli of the entries.
\end{proof}

Apply Lemma~\ref{lo:matrix} in group $i$ to $\e(xu/q)$ with rows $x\in Y$ and
columns $(q,u)$. Dividing the trace by $l^2d^2$ gives $r_i^2$. Choose the
maximizing column phases separately in each group. The corresponding
$\Lambda/(ld)$ is $\E_{x\in Y}|D_{1,i}(x)|$. With these phases, \eqref{weak} on
the initial set for the maximization gives
\[
 \E_i r_i\ls \E_{x\in Y}\Phi_\varepsilon(x)
 \ls \Lambda(X_0)/y=\lambda_0.
\]
Here $X_0$ is the set on which the current $Y$ was chosen. In the replacement case
it is the previous $Y$. Now discard these auxiliary phases and return to the
phases defining $Y$.

\head{Choosing weights after the phases.}For any numbers $0<\sigma_i\le1$ with
$K_\sigma=\E_i\sigma_i^{-1}\ls1$, Cauchy--Schwarz gives
\begin{equation}\label{flex}
 \lambda_0^2\le\Phi(x)^2\le K_\sigma\E_i\sigma_i |D_{1,i}(x)|^2
                     \quad(x\in Y).
\end{equation}
This is the advantage of using the first absolute moment in $\Phi$. Each
application may use its own weights. For now set
\[
 \sigma_i=(1+r_i/\lambda_0)^{-1},\quad
 \Psi(n)=\E_i\sigma_i|D_i(n)|^2,\quad
 \Psi_1(n)=K_\sigma\E_i\sigma_i|D_{1,i}(n)|^2 .
\]
Then $K_\sigma\ls1$, $\Psi(n)=\E[\sigma_i\e(n\beta)]\ge0$, and
\begin{equation}\label{anchor}
 \sum_{x,x'\in Y}\Psi(x-x')
   =\E[\sigma_i |B_Y(\beta)|^2]
   =y^2\E_i\sigma_i r_i^2\ls y^2\lambda_0^2 .
\end{equation}

\section{Averages over prime dilations}\label{lo:prime}

From now on $\PP$ denotes the reserved direction primes $\mathcal P_{\rm dir}$.
The denominator primes and the lists from Section~\ref{lo:translate} stay fixed.

The count in Section~\ref{lo:count} will involve pairs $x,x'\in Y$ satisfying
$px-vx'=s$, with $p,v\in\PP$. We need both a bound for the largest number of
representations of a single $s$ and a bound for the sum of the squares of these
numbers. The estimates are stated in \eqref{paircounts} and \eqref{pairavg}. We
first give the averaging argument common to the two bounds.

\head{Progressions through zero.}For any integers \(a,r\), \(r>0\), and real
\(t\), orthogonality and \(W\ge0\) give
\begin{equation}\label{progression}
 \left|\sum_{n\in\Z}w(a+rn)\e(nt)\right|
 \le \frac1r\sum_{h\bmod r}W((t+h)/r)
 =\sum_{\ell\in\Z}w(r\ell)\e(\ell t)=:U_r(t).
\end{equation}
Indeed projecting to residue \(a\) only inserts factors \(\e(-a(t+h)/r)\) in the average. We need the bounds
\begin{equation}\label{wt4}
 \sum_{n\in q\Z} w(n)\lesssim N H/P,\qquad
 \max_r |X\cap(r+q\mathbb Z)|\lesssim NH/P\quad(q\text{ in either part}). \end{equation}
By \eqref{W} and \eqref{qm}, the first sum is at most \(k+m_q\sum_j
c_j+m\sum_{q\mid j}c_j\ls NH/P\). For the second bound apply \eqref{progression}
at \(t=0\), using \(w\ge\one_X\).

We shall use \eqref{progression} also for two weights. For $r,s>0$,
\begin{equation}\label{twoW}
 \left|\sum_n w(a+rn)w(b-sn)\e(nt)\right|
 \le \sum_n w(rn)w(sn)\e(nt).
\end{equation}
Indeed the polynomial on the left before taking absolute values is the convolution
of the two separate polynomials. Apply \eqref{progression} to each, using evenness
for the second, and convolve the two bounds.

\head{One averaging step.}Recall that $\beta=u/q-u'/q'$ comes from two independent
columns of one random group. For distinct denominators, $\beta$ belongs to a grid
of order $qq'$. As the direction prime $v$ varies, the points $v\beta$ spread over
this grid. We shall bound the contribution of one occurrence of each point by a
first moment and that of repeated occurrences by a second moment.

Put
\[
 d_0=2+b_0-2\nu,\qquad
 g(z)=\max\{d_0,1+b_0/2-z/2\},\qquad
 \gamma_0=\min\{2+b_0-\nu,g(0)\}.
\]
\begin{lemma}[Averaging over directions]\label{lo:average}
Let $a(\ell)$ be nonnegative, supported on $|\ell|\le J\max A$, with
\[
 U(t)=\sum_{\ell} a(\ell)\e(\ell t)\ge0,\qquad M=U(0),\qquad
 a(0)\ls A_0,\quad \max_{\ell\ne0}a(\ell)\ls A_1.
\]
Take $v$ uniformly on $\PP$, independently of the group and the choices defining
$\beta$. The estimate holds also on any subset of $\PP$ of size $\ssim P$. Suppose
an integer $c_*$ is coprime to every denominator. Let $0\le\eta\le1$ depend on the
group and its two chosen columns, independently of $v$. Assume that for some $0\le
z\le4$ we have
\begin{equation}\label{conditional}
 \E_{i,q,q'}\big(\E_{u,u'}[\eta\mid i,q,q']\big)^2\ls R^{-z}.
\end{equation}
The stronger condition $\E\eta^2\ls R^{-z}$ suffices. If an exponent exceeds $4$
by $o(1)$, we truncate it to $4$ throughout the estimate, which changes each power
by at most $R^{o(1)}$. Then
\begin{equation}\label{iter}
 \E_{v,\beta}\eta U(vc_*\beta)
 \ls \frac{R^{g(z)}}P M+P\big(A_0 R^{-2\nu}+A_1 R^{-z-g(z)}\big).
\end{equation}
For $\eta=1$ we also have
\begin{equation}\label{coarse}
              \E_{v,\beta}U(vc_*\beta)\ls R^{\gamma_0} M/P+P(A_0+A_1).
\end{equation}
\end{lemma}

\begin{proof}
Let $d(n)$ count the prime divisors of $n$ belonging to the entire denominator
half of the original family, including those never selected for the groups. Thus
$d(0)\ssim P$, but $d(n)\ls R$ for $0<|n|\le2J\max A$. Write $\mathcal A$ for the
average over the group and ordered pair of denominators, retaining only $q\ne q'$
with the original normalization. For $0<|n|\le 2J\max A$ condition first on a
single system $\mathcal S$. Its disjoint groups give
\[
 \mathcal A_{\mathcal S}\one_{qq'\mid n}
 \le\frac1{I_0Q^2}
   \left(\sum_i\#\{q\in\QQ_i:q\mid n\}\right)^2
 \ls d(n)^2R^{b_0}/P^2\ls R^{2+b_0}/P^2 .
\]
Here $\mathcal A_{\mathcal S}$ denotes the conditional average. The final bound is
uniform in the system, so it holds for $\mathcal A$ as well. Sum over a complete
grid $\rho \bmod qq'$. Orthogonality gives
\begin{equation}\label{gridmom}
 \begin{aligned}
 \mathcal A\sum_\rho  U(\rho /(qq')) &\ls P^2A_0+R^{2+b_0} M,\\
 \mathcal A\sum_\rho  U(\rho /(qq'))^2
   &\ls P^2(A_0^2+A_1 M)+R^{2+b_0}M^2 .
 \end{aligned}
\end{equation}
Here $a$ is fixed before choosing the group and the denominators. The first sum
before averaging is $qq'\sum_{qq'\mid\ell}a(\ell)$. For the second use the modulus
squared. The diagonal costs $qq'\sum_\ell a(\ell)^2$ and every other term requires
$qq'\mid\ell-\ell'$. The height bound covers all nonzero differences in this sum.

In the average in \eqref{iter}, the terms $q=q',u=u'$ cost at most $M/(QJ_0)\ls M
R^{d_0}/P$ since $\nu\le2$. When $q=q'$ but $u\ne u'$, drop $\eta\le1$ and
complete the average over $v$ to the full grid modulo $q$. The map $v\mapsto
c_*(u-u')v\bmod q$ is injective on the direction set $\mathcal V\subseteq\mathcal
P_{\rm dir}$. On averaging over $q$ the cost is
\[
 \ls Q^{-1}\left(A_0+(R/P)M\right)
 \ls A_0 R^{b_0}/P+M R^{1+b_0}/P^2 .
\]
Here we used $\E_q\sum_{q\mid\ell}a(\ell)\ls a(0)+(R/P)M$ by height. The last term
fits \eqref{iter} since $g(z)\ge-1$.

Fix distinct denominators. Both are coprime to every direction prime. A triple
$v,u,u'$ gives a point $vc_*\beta=\rho /(qq')$. Its multiplicity is at most $J_0$,
since $\rho ,u$ determine $v\bmod q$ and hence $v$, and then $u'$ is fixed.
Moreover, for fixed four numerators the number of ordered pairs of distinct
triples giving the same point is $O(1)$. Indeed the two primes $v,v'$ must be
distinct, and their ratio is prescribed modulo $qq'$. Relative to one such pair
$v_0,v'_0$ we have
\[
                 vv'_0-v'v_0=dqq',\qquad |d|\le4 .
\]
For each $d$, since $v'_0$ is coprime to $v_0$, reduction modulo $v_0$ determines
$v$ in an interval shorter than $v_0$, and then determines $v'$.

At each occupied point count one representation of largest weight by the first
line of \eqref{gridmom}, dividing by $|\mathcal V|J_0^2$. Its total contribution
over all points is
\[
                  \ls MR^{d_0}/P+P A_0 R^{-2\nu}.
\]
Let $b_\rho $ be the sum of the remaining weights there. For decreasing
nonnegative weights $c_1,c_2,\ldots$ we have $(\sum_{l\ge2} c_l)^2\le\sum_{l\ne m}
c_l c_m$, since $c_l^2\le c_1c_l$ for $l\ge2$. The preceding count with four fixed
numerators therefore gives
\[
 \sum_\rho  b_\rho ^2\ll
  \left(\sum_{u,u'}\eta\right)^2,\qquad
 \mathcal A\sum_\rho  b_\rho ^2\ls J_0^4 R^{-z}.
\]
Here the last bound uses \eqref{conditional}. By Cauchy--Schwarz jointly over
pairs and grid points, the second line of \eqref{gridmom} gives a contribution
from all these remaining weights of at most
\[
 \ls R^{-z/2}\left(A_0+\sqrt{A_1M}\right)
               +MR^{1+b_0/2-z/2}/P .
\]
By $2xy\le x^2+y^2$, the square-root term is at most
$(M R^{g(z)}/P+P A_1 R^{-z-g(z)})/2$. As $P>R^{18}$ and $\nu\le2$, this proves
\eqref{iter}. When $\eta=1$, one can instead use multiplicity at most $J_0$ in the
first grid sum, giving the alternative exponent $2+b_0-\nu$ at a cost $\ls P A_0$.
Taking the better bound proves \eqref{coarse}.
\end{proof}

\head{Retaining the divisor count.}When the frequencies with many prime divisors
have small total weight, using the maximum of $d(n)$ loses information. We record
two refinements of the preceding proof. Set
\[
 M_d=\sum_\ell d(\ell)a(\ell),\qquad
 M_{dd}=\sum_{\ell\ne0}d(\ell)^2a(\ell).
\]
In the bound for $P\E_{v,\beta}\eta U(vc_*\beta)$ the first grid contribution
$R^{d_0}M$ can be replaced by $R^{b_0-2\nu}M_{dd}$. The equal-numerator term from
$q=q'$ must then be kept as $R^{b_0-\nu}M$. In the second grid, for every $q$,
\[
  \sum_{\ell'\equiv\ell\ (q)}a(\ell')\le\sum_{q\mid\ell'}a(\ell')
\]
by projection of the nonnegative polynomial $U$ as in \eqref{progression}. Thus
\[
 \sum_{\ell\ne\ell'}a(\ell)a(\ell')d(\ell-\ell')^2
   \ls R\sum_{\ell,\ell'}a(\ell)a(\ell')d(\ell-\ell')
   \le R M M_d .
\]
Consequently the second grid term $R^{1+b_0/2-z/2} M$ can be replaced by
$R^{(1+b_0-z)/2}\sqrt{M M_d}$. For reference the full estimate is
\begin{equation}\label{fine}
\begin{aligned}
 P\E_{v,\beta}\eta U(vc_*\beta)
 &\ls R^{b_0-2\nu}M_{dd}+ R^{b_0-\nu}M+
        R^{(1+b_0-z)/2}\sqrt{M M_d}\\
 &\quad +P^2 A_0 R^{-2\nu}+P R^{-z/2}\sqrt{A_1 M}.
\end{aligned}
\end{equation}
The second term absorbs $M R^{1+b_0}/P$. The fourth absorbs both $P A_0 R^{-z/2}$
and $A_0R^{b_0}$ since $b_0\le1$ and $\nu\le2$. Either refinement may be used
alone.

\head{A count of prime multiples.}If $f$ is supported on a small set, the sums
$\sum_p f(pt)$ cannot be large at too many points of the same set. The reason is
the following elementary observation.

A set of $l$ nonzero integers contains at most $l\log_2 l$ ordered pairs $(n,pn)$
with $p$ prime. Split the set by sign if possible, and otherwise split at a prime
valuation threshold which separates two of its members. The crossing pairs form a
matching, since only the splitting prime can cross. Induction proves the
assertion, as
$(r+s)\log_2(r+s)-r\log_2 r-s\log_2 s\ge\min(r,s)$.

For nonnegative weights $f_1,f_2$ of combined support size $l$ on the nonzero
integers, each bounded by $C$, this implies
\begin{equation}\label{mult}
 \sum_{p\ {\rm prime}}\sum_{n\ne0} f_1(pn)f_2(n)
 \le C\log_2(2+l)\left(\sum f_1+\sum f_2\right).
\end{equation}
Majorize the product by $C$ times the minimum and integrate over the level sets of $\max(f_1,f_2)$.

Here is a consequence we shall use repeatedly. Suppose $f\ge0$ is supported off
zero on at most $N^{50}$ integers, $f\le C$, and let
\[
 L_f(t)=\sum_{p\in\PP}f(pt),\qquad
 \mathcal H_f=\{t:L_f(t)>1000 C\log_2(2N)\}.
\]
Then for each fixed nonnegative integer $j$,
\begin{equation}\label{heavy}
 \sum_{t\in\mathcal H_f} d(t)^j L_f(t)
             \ls \sum_{t\ne0}d(t)^j f(t),
\end{equation}
where $d^0=1$. Indeed $d(pt)=d(t)$ for direction primes. Restrict $f/C$ and
$\one_{\mathcal H_f}$ to one dyadic range of $d$ at a time, treating $d=0$
separately. Use \eqref{mult} on the restricted functions. The term from the second
function is absorbed by the threshold defining $\mathcal H_f$, since $|\mathcal
H_f|\le PN^{50}$. Multiplying back by $C$ and summing proves \eqref{heavy}.

\head{Two endpoint estimates.}For the unrestricted choice put $w_1=w$. For the restricted choice put
\[
 w_1(n)=w(n)d_{\PP_{\rm den}}(n)/R^\theta ,
\]
where $\PP_{\rm den}$ is the denominator half and $d_{\PP_{\rm den}}$ denotes the
weighted divisor count of Section~\ref{lo:translate}.
By \eqref{eq:capnorm}, $R^\theta\le D$ for the original class.
Hence $w_1\ge\one_Y$ in both cases.
The polynomial with coefficients $w_1$ is nonnegative, since restriction to
multiples of a prime replaces $W$ by an average of translates. In the restricted
case
\begin{equation}\label{restricted}
 \max_{n\ne0}w_1(n)\ls R^{1-\theta},\quad
 w_1(0)\ls PR^{1-\theta},\quad
 \sum_n w_1(n)\ls NH R^{-\theta}.
\end{equation}
The last assertion follows from \eqref{wt4}.

For $p,v\in\PP$ define
\[
 \begin{aligned}
 L_p(v)&=K_\sigma\sum_\ell w_1(p\ell)w(v\ell)\Psi(v\ell),\\
 J_p(v)&=\sum_\ell V(p\ell)V(v\ell),\qquad
 V(t)=r_Y(t)/y=|Y\cap(Y+t)|/y .
 \end{aligned}
\]
If $p\ne v$ let $m_{p,v}(s)$ count the solutions of $px-vx'=s$ in $Y^2$. Then
\begin{equation}\label{paircounts}
 \max_s m_{p,v}(s)\le\lambda_0^{-2}L_p(v),
 \qquad \sum_s m_{p,v}(s)^2=y^2 J_p(v).
\end{equation}
Indeed any solutions have the form $(x_0+vn,x'_0+pn)$. Majorize their indicator by
$\lambda_0^{-2}\Psi_1(x_0+vn)w(x_0+vn)w_1(x'_0+pn)$. Expand the phase square and
apply \eqref{twoW}, which holds equally for these two different even weights.
Removing the phases gives the first estimate. For the second, count pairs of
solutions with difference $(v\ell,p\ell)$.

Put
\begin{equation}\label{pairparam}
 \begin{aligned}
 \epsilon_*&=\max\{\tfrac12(1-e_0-h)_+,\,\epsilon\},\quad
 g_2=\max(d_0-\epsilon_*,1+b_0/2-a_0),\quad C=2a_0+g_2,\\
 \gamma&=
 \begin{cases}
  v_*+\min(u_*,b_0/2)&\text{retained},\\
  \bar v&\text{replacement},\\
  \min(\gamma_0,\Gamma)&\text{unrestricted}.
 \end{cases}
 \end{aligned}
\end{equation}
Here $\epsilon$ is as in \eqref{smallmoment} in the retained case and zero otherwise. Put
\[
  \Gamma=\max\{2/3+b_0/2,\,2u_*-b_0-1/2,\,(1+2u_*)/3\}.
\]
\begin{lemma}[Endpoint estimates]\label{lo:endpoints}
There is a set $\mathcal V\subseteq\PP$ containing at least half its primes such that
\begin{equation}\label{pairavg}
 \max_{p\in\mathcal V}\E_{v\in\mathcal V} L_p(v)
 \ls \frac{NH R^\gamma}{P^2},\qquad
 \max_{p\in\mathcal V}\E_{v\in\mathcal V} J_p(v)
 \ls \frac{y R^C}{P^2}.
\end{equation}
\end{lemma}

\begin{proof}
It suffices to bound the averages over both $p,v$ in $\PP$. For each bound discard
the primes $p$ with corresponding average over $v$ larger than four times the
overall average. This leaves at least half the primes. Restricting $v$ to the same
set costs at most another factor of two. We prove the two average bounds next.

\head{The supremum estimate.}When we sum $L_p(v)$ over both primes, the two prime
sums separate at each $\ell$. We shall use \eqref{heavy} to handle large values of
the first sum and Lemma~\ref{lo:average} to control the second. Write
\[
 L(\ell)=\sum_{p\in\PP}w_1(p\ell),\qquad
 Q(\ell)=\sum_{p\in\PP}w(p\ell)\Psi(p\ell),\qquad M=NH.
\]
Define
\[
 U=\sum LQ,\quad Z=\sum dLQ,\qquad V_0=\sum LQ^2,\quad V_1=\sum dLQ^2 ,
\]
with sums over all integers. The sum of $L_p(v)$ over $p,v$ is $K_\sigma U$, so we
need $U\ls M R^\gamma$. Note that $\sum Q\ls M$ by \eqref{wt4}. All the sequences
occurring as products here have nonnegative coefficients and nonnegative Fourier
polynomial. This follows from projection, convolution and the expression for
$\Psi$ as a positive average of characters. The additional factor $d$ just sums
restrictions to multiples of primes.

First apply \eqref{coarse} with $a=LQ$ and $c_*=1$. To insert another $Q$ we may
bound $w(p\ell)\ls1$ at nonzero $\ell$, use $\sigma_i\le1$ with the nonnegative
polynomial, and count zero separately. This gives
\begin{equation}\label{UU}
 V_0\ls R^{\gamma_0} U+N .
\end{equation}
Indeed $a(0)\ls P^3 R^2$, $a(\ell)\ls P^2 R$ off zero, and $Q(0)\le Pk$. After
multiplying \eqref{coarse} by the number of directions the error is $\ls P^2(P^3
R^2+P^2 R)$. The separate contribution of $\ell=0$ is $\ls P^4 R^3$. Both are $\ls
N$. For $w_1=w$ the same estimates hold with $a=dLQ$, giving $V_1\ls
R^{\gamma_0}Z+N$. The height cutoff follows from the support of $w$.

In the restricted case take $f=w_1$ off zero with the bound
$C_0=\max(1,\max_{n\ne0}w_1(n))\ls R^{1-\theta}$. On $\mathcal H_f$ from
\eqref{heavy}, $\sum_{\mathcal H_f} L\ls M R^{-\theta}$. On the other nonzero
indices $L\ls C_0$. Thus, by Cauchy--Schwarz on $\mathcal H_f$,
\[
 U\ls M R^{1-\theta}+\sqrt{M R^{-\theta} V_0}.
\]
The zero term is negligible. By \eqref{UU}, $U\ls M R^{\max(1,\gamma_0)-\theta}$.
In the replacement case $\gamma_0=1+o(1)$ and $1-\theta\le\bar v$. In the retained
case $\theta\ge1-v_*$ and $d_0\le2u_*-b_0\le1$. Since $\gamma_0\le1+u_*$ and
$g(0)=1+b_0/2$, we obtain $\max(1,\gamma_0)-\theta\le v_*+\min(u_*,b_0/2)$, as
required.

For the unrestricted choice, \eqref{coarse} applied directly to $w(p\ell)$ gives
$U\ls MR^{\gamma_0}$, by dropping the second $w$ off zero. For the further bound
use \eqref{heavy} for $f=w$ off zero with $j=0,1$. We have $\sum d(n)w(n)\ls M$ by
\eqref{wt4}. Hence
\[
 U\ls M+\sqrt{M V_0},\qquad Z\ls R M+\sqrt{M V_1}.
\]
For the second estimate use $d\ls R$ off zero in the range where $L\ls1$, and
apply Cauchy--Schwarz with weight $d$ on the remaining nonzero indices. Thus $Z\ls
MR^{G}$ with $G=\max(1,\gamma_0)$.

Repeat the estimate for $V_0$ with \eqref{fine} in place of \eqref{coarse}. Take
the sequence $LQ$, $z=0$, $c_*=1$, so $M_d=Z$ and $M_{dd}\ls R Z$. We obtain
\[
 V_0\ls R^{d_0-1}Z+(1+R^{b_0-\nu})U+
                   R^{(1+b_0)/2}\sqrt{U Z}+N .
\]
Indeed $P\sqrt{A_1 U}\ll U+P^2 A_1$ and $P^2(A_0+A_1)\ls N$. Squaring the bound on
$U$ and dividing by $M^2$ gives, for $x=U/M$,
\[
 x^2\ls 1+R^{d_0-1+G}+(1+R^{b_0-\nu})x
                          +R^{(1+b_0+G)/2}\sqrt x.
\]
Hence $x\ls R^{\max(0,b_0-\nu,(d_0-1+G)/2,(1+b_0+G)/3)}$.
Use $b_0-\nu\le u_*-1\le(1+2u_*)/3$ and
$d_0\le2u_*-b_0$. When $2u_*-b_0\le1+b_0/2$, both entries involving $G$ are at
most $2/3+b_0/2$. Otherwise $G\le2u_*-b_0$, and they are at most $2u_*-b_0-1/2$
and $(1+2u_*)/3$, respectively. This proves the bound with $\Gamma$.

\head{The mean square estimate.}Here $J_p(v)$ is a correlation of two copies of
the same function. Summing over both primes therefore gives a second moment. As in
the preceding estimate, we can control the large values by going up one moment.
Write $D(\ell)=\sum_{p\in\PP}V(p\ell)$ and $S_i=\sum_\ell D(\ell)^i$. We need
$S_2\ls yR^C$. We have $S_1\ls Ry$ by height. Also $\sum_{q\mid t}V(t)\ls NH/P$
for each prime in either family by \eqref{wt4}, counting pairs of equal residues.
It follows that
\[
      S_1+\sum_t d(t)V(t)\ls NH\ls y R^{e_0+h}.
\]
Use \eqref{heavy} for $V$ off zero and $C_0=1$, writing $\mathcal H$ for the
resulting set. Then $\sum_{\mathcal H} D\ls y$. Thus
\begin{equation}\label{S2}
     S_2\ls yR+\sqrt{y S_3}
\end{equation}
by Cauchy--Schwarz, with the zero term $|\PP|^2$ absorbed. Moreover
$\sum_{\mathcal H}d^4 D\ls y R^{4-2\epsilon_*}$ by \eqref{heavy} with $j=4$, since
$\sum_{t\ne0} d(t)^4 V(t)\ls R^3\min(Ry,NH)$, and in the retained case
\eqref{smallmoment} also bounds it by $yR^{3+r}=yR^{4-2\epsilon}$. Therefore
\begin{equation}\label{S2d}
 \sum_{\ell\ne0}d(\ell)^2D(\ell)^2
    \ls R^{2-\epsilon_*}\sqrt{y S_3}
          +y R^{2+\min(1,e_0+h)} .
\end{equation}
On $\mathcal H$ use Cauchy--Schwarz with $d^2\sqrt D$ and $D^{3/2}$. Elsewhere use
$D\ls1$ and the two bounds for $S_1$.

To estimate $S_3$ apply the grid argument to $a(\ell)=(D(\ell)/|\PP|)^2$. Its
polynomial is nonnegative since $V$ has polynomial $|B_Y|^2/y$, and we can take
$A_0=A_1=1$. In the last factor use $\lambda_0^2V(t)\le \E_{x\in Y}\Psi_1(x+t)$.
This gives the weight $\eta=\sigma_i|B_Y(\beta)|/y$ after expansion and removal of
phases. Its second moment is $\ls R^{-2a_0}$ by \eqref{anchor}. Explicitly,
writing $U$ for the polynomial with coefficients $a(\ell)$, we obtain
\[
 S_3=|\PP|^3\E_{v\in\PP}\sum_\ell a(\ell)V(v\ell)
     \ls P^3R^{2a_0}\E_{v,\beta}\eta U(v\beta).
\]
Use \eqref{fine} with $z=2a_0$ and $c_*=1$, retaining the divisor count only in
the first grid sum. We obtain
\begin{align*}
 S_3 &\ls R^{2a_0+b_0-2\nu}\sum_{\ell\ne0}d(\ell)^2 D(\ell)^2
             +R^C S_2 + P^4 R^{2a_0+1}\\
     &\ls yR^{2C}+ R^C\big(S_2+\sqrt{yS_3}\big).
\end{align*}
In the first line, $b_0-\nu\le u_*-1\le 1+b_0/2-a_0$ by \eqref{Y} or
\eqref{replY}. Use $2xy\le x^2+y^2$ for the last term of \eqref{fine} as in
\eqref{iter}, with $g_2$ in place of $g(z)$. In the second line use \eqref{S2d},
$C\ge1+a_0$, $\min(1,e_0+h)+\epsilon_*\le1+a_0$ and $P^4R^{2a_0+1}\ls y$.
Combining with \eqref{S2} gives $S_3\ls yR^{2C}$ and hence $S_2\ls yR^C$. This
proves \eqref{pairavg}.
\end{proof}

\section{Edges with a common multiplier}\label{lo:edge}

We have a set $Y$ of frequencies and a set $\mathcal V$ of primes for which the
endpoint estimates hold. We next produce many edges
\[
                  x\longrightarrow u=x+jv/p,\qquad
         x,u\in Y,\quad p\in\mathcal V,\quad v\in X\cap p\Z,
\]
all with the same positive integer $j$. An edge with $v=pt$ corresponds to a
difference $jt$ in $Y$. Write $r_Y(n)=|Y\cap(Y+n)|$. For each positive integer $j$
coprime to every direction prime and every denominator put
\[
    S(j)=\sum_{p\in\mathcal V}\sum_{\substack{t\ne0\\pt\in X}}r_Y(jt).
\]

\begin{lemma}[A common multiplier]\label{lo:multiplier}
One can choose such a $j$ with
\begin{equation}\label{stable}
 S_0:=S(j)\gs y^2/R,\qquad
 \sum_{p\in\mathcal V}\sum_t w(pt) r_Y(jt)\ls S_0 .
\end{equation}
\end{lemma}

\begin{proof}
The second inequality allows us to replace the condition $pt\in X$ by the weight
$w(pt)$ later. We obtain it by maximizing $S(j)$. To prove that the maximum is
large, we return to the cancellation used in Lemma~\ref{lo:weightlemma}, this time
setting one prime aside.

Put \(b=\one_X\). The operator product below runs over primes.

For each \(p\in\PP\) let \(G_p=\prod_{\ell\le L,\ \ell\equiv2\ (3),\,\ell\ne
p}(1+\mathcal T_\ell/\ell)F\), where \(\mathcal T_\ell F(t)=F(\ell t)\), and
\(G=(1+\mathcal T_p/p)G_p\) (independent of \(p\)). Both \(G_p\) and \(G\) are
nonnegative. Their means are \(\lesssim R\), and \(\widehat G_p(x)\ge 1/2\) for
\(x\in X\), since the negative terms through multiplier \(L\) are divisible by
\(p\) and cost at most \((1+\log L)/p\), with at most \(m/L\) further error. For
the bounds on the means use Mertens' estimate \(\prod_{\ell\le L}(1+1/\ell)\ll\log
L\) over primes.  For \(n\ne0\),
\[
 \widehat G(n)=\sum_{j\in\mathcal J,\ j\mid n} b(n/j)/j+O(m/L).
\]
Indeed, for each starting \(x\in X\), a factor \(1+\mathcal T_\ell/\ell\) cancels
the coefficient at every multiplier divisible by \(\ell\), including repeated
powers, since \(\chi(\ell)=-1\). The remaining coefficients at multiplier \(j\)
have modulus at most \(1/j\). For fixed nonzero frequency there is at most one
such \(j\) for each \(x\), giving the tail bound above. From \(G_p\ge0\) and
Cauchy--Schwarz we get
\[
 \sum_n \widehat G(pn)r_Y(n)=\int G(t)|B_Y(pt)|^2\,dt
 \ge p^{-1}\int G_p(t)|B_Y(t)|^2\,dt\gtrsim |Y|^2/(P R).
\]
Here \(G\ge p^{-1}G_p(p\,\cdot)\), and \(\int G_p B_Y=\sum_{y\in Y}\widehat
G_p(-y)\ge |Y|/2\). Removing \(n=0\) costs \(\lesssim R|Y|\), negligible since
\(PR^2/|Y|\ls PR^5/N=o(1)\). The tail error per prime is at most \(O(m|Y|^2/L)\).
Since \(p\nmid j\) for \(j\in\J\), the equality \(pn=jx\) forces \(p\mid x\).
Summing over $\mathcal V$ gives $\sum_{j\in\J}S(j)/j\gs y^2/R$. Choose $j$
maximizing $S(j)$ over \emph{all} allowed integers. A maximum exists since
$S(j)=0$ for $j>2\max A$. Since every member of $\J$ is allowed and
$\sum_{d\in\J}1/d\ll\log L$, this gives the first inequality in \eqref{stable}.
For the second use \eqref{wn}. When $pt=dx$ with $d\in\J$, we have $p\mid x$ and
$t=dx/p$. Thus the left side is at most
\[
 |\mathcal V|ky+\sum_{d\in\J}S(jd)/d+O(PmL^{-1/2}y^2)\ls S_0 .
\]
\end{proof}

Fix this $j$. There is no size restriction on $j$ in later applications of the
grid estimate. It occurs in a phase as a unit modulo the denominators, or in a
second weight on a support already bounded independently of $j$.

\head{Orienting the edges.}For each $p\in\mathcal V$, join $x\in Y$ to
$u=x+jv/p\in Y$ when $v\in X\cap p\Z$. We count directed edges, keeping different
primes separate. Reversal replaces $v$ by $-v$, and the total count is $S_0$.
Write $d_p(x)$ for the degree in this graph and $d_{\rm tot}(x)=\sum_p d_p(x)$.
Among the edges with $d_p(x)\le d_p(u)$, at least half the total, take a largest
class according to the dyadic ranges of $d_p(x),d_p(u),d_{\rm tot}(x),d_{\rm
tot}(u)$. Denote its size by $S\ssim S_0$ and the four lower endpoints by
\[
       s,\quad s'=sR^z,\quad (S/y)R^t,\quad (S/y)R^{t'} .
\]
Here $z\ge0$ and $t,t'\ge0$ up to $o(1)$ by counting the edges from each end. Put
\begin{equation}\label{degrees}
  s=\frac{yR^\zeta}{PR},\qquad
  0\le\zeta\le 1+h+e_0,\qquad T=\max(t,t'-z).
\end{equation}
The bounds on $\zeta$ follow from $S\le2s|\mathcal V|y$ and $s\le m_p\ls NH/P$ at any prime in use.

At either end, the ratio of the two degree bounds controls the number of primes at
which a vertex can occur in that role. We place the end with the larger ratio of
total to individual degree bounds first. Thus if $t'-z>t$, reverse the whole
class. Write $s_m,(S/y)R^{t_m}$ for the two lower degree bounds at the new initial
vertex. Then
\[
             t_m\ge T,\qquad s_m R^{-t_m}=sR^{-T}.
\]
For each prime let $E_p$ be the union of both ends of all its selected edges. Put
$n_p$ equal to the number of such edges. We have
\begin{equation}\label{sets}
 \sum_p |E_p|\le S_0/s,\qquad n_p\le 2s|E_p|,\qquad
 \max_x\sum_p\one_{E_p}(x)\le \frac{4S}{ys}R^T.
\end{equation}
The first assertion uses $d_p(x)\ge s$ at both ends and the second counts in the
original orientation. In the original orientation a vertex can be an initial
vertex for at most $2(S/y)R^t/s$ primes and a terminal vertex for at most
$2(S/y)R^{t'}/s'$ primes. This gives the last assertion.

\head{Marking one position in a pair.}A row is a vertex $x$ with selected outgoing
edges. Its positions are the corresponding $(p,v)$. Let $y'$ be the number of
rows, $M_x$ the number of positions in row $x$, and $M_*=S/(2y')$. By the total
degree bounds
\[
  y'\le \frac{S_0 y}{S R^{t_m}}\ls yR^{-T},\qquad
  M_*\gs (y/R)R^{t_m}.
\]
Rows with $M_x\ge M_*$ carry at least half the positions. At a fixed prime any row
has at most $2s_m$ positions.

In the final count we need pairs of positions in a row. We shall discard pairs on
which the endpoint estimates are weak. The weight $w(v-v')$ ensures that the
remaining pairs have enough repeated differences.

Let $C_w=\max_{n\ne0}w(n)\ls1$. Define
\[
  F_*=\frac{128 k C_w s_m|\mathcal V|}{M_*}\ls R^{1+\zeta-T}.
\]
Choose positive upper bounds $B_1,B_2$ for the respective left sides of
\eqref{pairavg}, equal to the right sides up to factors $R^{o(1)}$, and put
\begin{equation}\label{tests}
 T_0=R^{1+\zeta-T+o(1)} NH R^\gamma/P^2,\qquad
 T_2=R^{1+\zeta-T+o(1)} yR^C/P^2,
\end{equation}
taking the factors $R^{o(1)}$ large enough that $T_0\ge F_* B_1$ and $T_2\ge F_*
B_2$. Call two positions $(p,v),(p',v')$ in this order admissible if
\[
   v\ne v',\qquad p\ne p',\qquad L_p(p')\le T_0,\qquad J_p(p')\le T_2 .
\]
For fixed $p$, the last two tests exclude at most $2|\mathcal V|/F_*$ primes.
Hence the weight $w(v-v')$ lost to inadmissible partners of any position is at
most
\[
 k|\mathcal V|+2C_w s_m(1+2|\mathcal V|/F_*)\le M_* /(8k).
\]
Indeed for equality of values there is at most one partner at each prime. Also
$s_m\ls NH/P$ and $M_*\gs N/R^3$, which give ample room for the first two terms.

For any multiset $E$ of positions, even across different rows, Cauchy--Schwarz with measure $W(t)\,dt$ gives
\begin{equation}\label{gram}
       \sum_{i,j\in E}w(v_i-v_j)\ge
          \frac1k\left(\sum_{i\in E}w(v_i)\right)^2\ge |E|^2/k .
\end{equation}
Here $v_i$ is the value at position $i$. In each row with $M_x\ge M_*$ mark all
positions whose admissible partners have total weight at least $M_x/(4k)$. At
least half the row is marked. Indeed, for the unmarked set $E$ the left side of
\eqref{gram} is at most $|E|(M_x/(4k)+M_* /(8k))$.

\head{A reference prime.}The marked positions still come from many primes. To
compare them on one progression we shall choose a single prime $p_0$ and measure
how often a marked value differs from a value at $p_0$ by an integer of large
weight.

Let $\mathcal M$ be the marked positions, so $|\mathcal M|\ge S/4$. We want a
prime $p_0$ with two properties. Its endpoint set $E=E_{p_0}$ must satisfy
\begin{equation}\label{good}
 \E_{i,\beta}\,\sigma_i\, \frac{|B_E(\beta)|^2}{|E|^2}\ls R^{T+\zeta}\lambda_0^2,\qquad
 \sum_t w(p_0t)r_Y(jt)\ls s|E|.
\end{equation}
We explain how to enforce these requirements without losing more than $S/8$ of the
positions available as references.

First omit primes with $|E_p|<S/(64s|\mathcal V|)$, at a cost of at most $S/32$ by
\eqref{sets}. Since $\Psi$ is pointwise nonnegative, \eqref{sets} and
\eqref{anchor} give
\[
 \sum_p\E_{i,\beta}\,\sigma_i\,|B_{E_p}(\beta)|^2
    =\sum_p\sum_{x,x'\in E_p}\Psi(x-x')
    \ls \frac{S R^T}{ys}y^2\lambda_0^2.
\]
On the remaining primes $n_p/|E_p|^2\ll s^2P/S$. Hence
\[
 \sum_{p\ {\rm remaining}} n_p\,\E_{i,\beta}\,\sigma_i\,
       \left|\frac{B_{E_p}(\beta)}{|E_p|}\right|^2
     \ls sPy R^T\lambda_0^2\ls S R^{T+\zeta}\lambda_0^2.
\]
For the second requirement the sum of the ratios $\sum_t w(pt)r_Y(jt)/(s|E_p|)$
weighted by $n_p$ is $\ls S$ by \eqref{stable} and \eqref{sets}. For each
requirement omit primes where the ratio in question exceeds $32$ times its
weighted sum divided by $S$. This costs at most $S/32$ positions each and gives
\eqref{good} for every remaining prime.

Apply \eqref{gram} to marked positions on the remaining primes. There are at least
$S/8$ of them. Enlarge the first position to all marked positions and the second
to all selected positions on the remaining primes. Group the second position by
its prime. Since $\sum_p |E_p|\ls S/s$, some remaining $p_0$ with $E=E_{p_0}$
satisfies
\begin{equation}\label{repl}
     \sum_{i\in\mathcal M}D_*(v_i)\gs Ss/k,\qquad
     D_*(v)=\frac1{|E|}\sum_{\substack{\text{selected positions}\\\text{at }p_0}}w(v-z),
\end{equation}
where $z$ is the value of the position in the sum. Write $z=p_0r$. Each such
position comes from two members of $E$ differing by $jr$. Therefore
\begin{equation}\label{transfer}
 D_*(v)\le\sum_r w(v-p_0r)H_E(r),\qquad
 H_E(r)=\frac{|E\cap(E+jr)|}{|E|}.
\end{equation}
This is why we kept \emph{both} endpoints. The function $H_E$ is the Fourier
transform of a probability measure. More explicitly,
\[
 H_E(r)=\int\e(r\theta)\,d\mu(\theta),\qquad
 \mu=\text{image of } |B_E(t)|^2\,dt/|E|\ \text{under } t\mapsto jt .
\]

\needspace{10\baselineskip}\section{A difference with three representations}\label{lo:count}

For an admissible pair of positions in the same row $x$, put $b=p-p'$ and $d=v-v'$. The endpoints satisfy
\[
                     pu-p'u'=bx+jd .
\]
We shall count triples of pairs with the same $(b,d)$ in the same row. The lower
bound \eqref{lowT} comes from the number of marked positions. For the upper bound
we eliminate $x$ by equating the three expressions on the left. We can then use
the endpoint estimates. To count the possible rows accurately, we keep one pair
inside a mean square until the row variable has been summed.

Two weights enter this count. The first compares marked positions with the
reference prime $p_0$. The second keeps a few exceptional values of $b$ from
dominating the upper bound.

\head{The reference weight.}Choose $L_0\ssim NH/P$ with $L_0\ge\sum_r w(p_0r)$ by \eqref{wt4}. Put
\begin{equation}\label{omega}
 \begin{aligned}
  \omega(\theta)&=U_{p_0}(\theta)/L_0,\\
  A_*(t)&=\lambda_0^2\int\omega(\theta)\e(t\theta)\,d\mu(\theta)
        =\frac{\lambda_0^2}{L_0}\sum_r w(p_0r)H_E(t+r).
 \end{aligned}
\end{equation}
Thus $0\le\omega\le1$ and $0\le A_*(t)\le A_*(0)$. Since $|E|H_E(r)\le r_Y(jr)$, \eqref{good} implies
\begin{equation}\label{A0}
 A_*(0)\ls \lambda_0^2 s/L_0\ls R^{-B_*},
 \qquad B_*=2a_0+1+h+e_0-\zeta.
\end{equation}
In particular $2a_0\le B_*\le5$, since $\zeta\le 1+h+e_0$ and
$B_*=3+a_0-v_*-\zeta$ with $0\le a_0\le2$ and $v_*\ge0$ by \eqref{Y} or
\eqref{replY}.

\head{A second choice of group weights.}A long list of numerators is useful even
before we average over direction primes. To see how much we gain, first compare
two numerators chosen independently from the same list. Put $\delta_1=(\nu-1)_+$
and
\[
 z_q=\E_{u,u'\in U_q}\omega\big(j(u-u')/q\big),\qquad
 z_i^*=\E_{q\in\QQ_i}z_q .
\]
These numbers lie in $[0,1]$. Choose $q$ by choosing its group first. Since $j$ is
invertible modulo $q$ and each difference of numerators occurs at most $J_0$
times, nonnegativity gives
\[
 \E_i z_i^*\le \frac1{J_0L_0}\E_q\sum_{z\bmod q} U_{p_0}(z/q)
     =\frac1{J_0L_0}\E_q q\sum_{q\mid r}w(p_0r)\ls R/J_0.
\]
In each system there are $\ssim P$ different denominators, of which $\ls R$ divide
any nonzero contributing $r$. The term $r=0$ costs $\ls PR/(J_0L_0)$. Thus $\E_i
z_i^*\ls R^{-\delta_1}$. Define
\[
 \widetilde\sigma_i=(\sigma_i^{-1}+R^{\delta_1} z_i^*)^{-1},
       \qquad \eta=\widetilde\sigma_i\,\omega(j\beta)|B_E(\beta)|/|E|.
\]
The new weights are allowed in \eqref{flex} since $\E_i\widetilde\sigma_i^{-1}\ls1$. We claim that
\begin{equation}\label{Delta}
 \E_{i,q,q'}\big(\E_{u,u'}[\eta\mid i,q,q']\big)^2\ls R^{-\Delta},
 \qquad \Delta=\max(2\delta_1,2a_0-\zeta-T).
\end{equation}
In fact, writing $D_q^*(r)=\E_{u\in U_q}\e(ur/q)$ gives
\[
 0\le\E_{u,u'}[\omega(j\beta)\mid i,q,q']
    =\frac1{L_0}\sum_r w(p_0r)D_q^*(jr)\overline{D_{q'}^*(jr)}
    \le\sqrt{z_qz_{q'}}
\]
by Cauchy--Schwarz. Thus after squaring and averaging over the two independent
denominators in group $i$, we get at most $\widetilde\sigma_i^2(z_i^*)^2\le
R^{-2\delta_1}$ for the conditional means of $\eta$. For the other bound use
Jensen's inequality, $\widetilde\sigma_i^2\le\sigma_i$ and \eqref{good}.

Here is the form in which the grid estimate will be used. We insert one new factor
$A_*$ into a product, leaving all previous factors unchanged.

\begin{lemma}[Inserting the reference weight]\label{lo:insert}
For any sequence $a(\ell)$ and polynomial $U$ as in Lemma~\ref{lo:average}, we have
\begin{equation}\label{fresh}
 \E_{p\in\mathcal V}\sum_\ell a(\ell) A_*(p\ell)
 \ls \E_{p,i,\beta}\eta\,U(pj\beta).
\end{equation}
\end{lemma}

\begin{proof}
Whenever $x,x+jt\in E$, the bound \eqref{flex} applies at $x+jt$ since $E\subseteq Y$. Averaging gives
\[
 \lambda_0^2 H_E(t)\le
 K_{\widetilde\sigma}\E_{x\in E}\E_i\widetilde\sigma_i |D_{1,i}(x+jt)|^2 .
\]
Insert this only in the new factor in \eqref{omega}. On expanding the phase
square, the sum over $r$ supplies $\omega(j\beta)$ and the average over $E$ has
modulus $|B_E(\beta)|/|E|$. As $U\ge0$, we can take absolute values termwise in
the expectation.
\end{proof}

Multiplication of coefficients by $A_*(p\ell)$ preserves nonnegativity both of the
coefficients and of their polynomial, by the two formulas in \eqref{omega}.

\head{A graph of differences.}We now prepare the weight on $b$. The mean square in
the count will introduce differences of the form $jz/p$. Holding $z$ fixed as $p$
varies gives a much stronger estimate than counting all prime divisors of $z$.

\begin{lemma}[Differences indexed by primes]\label{lo:graph}
For $z\ne0$ we have
\begin{equation}\label{cut}
         \sum_{\substack{p\in\mathcal V\\p\mid z}} V(jz/p)
                    \le \tfrac12\log_2 y .
\end{equation}
Only $p\ge5$ and $p\nmid j$ are needed here.
\end{lemma}

\begin{proof}
Join two points of $Y$ by an undirected edge of colour $p$ if their absolute
difference is $j|z|/p$. There are exactly $yV(jz/p)$ such edges.

Pick an edge, say of colour $p$, and let $p^a$ be the exact power of $p$ dividing
$z$. Partition $Y$ modulo $p^a$. Only colour $p$ crosses between classes, and
every edge of that colour crosses. On the residues, addition of $j|z|/p$ gives
disjoint cycles of length $p$. Between successive classes of sizes $m_i,m_{i'}$
there are at most $\min(m_i,m_{i'})$ edges, since the translation is injective.

For each $r\ge1$ mark the $k_r$ classes containing at least $r$ points. The number
of adjacent marked pairs is at most $\tfrac12 k_r\log_2 k_r$. For $k_r=1,2,3$ it
is at most $0,1,2$ respectively, since $p\ge5$. For $k_r\ge4$ it is at most $k_r$.
Summing over the nonempty levels counts each adjacent pair of classes
$\min(m_i,m_{i'})$ times. Now
\[
   \sum_r k_r\log_2 k_r \le y\log_2 y-\sum_i m_i\log_2 m_i .
\]
Indeed, for a uniformly chosen point, record its class and its rank in any
ordering within that class. The left side divided by $y$ is the entropy of the
class given the rank. The right side divided by $y$ is the entropy of the class.
Conditioning can only decrease entropy. By induction the edges inside classes
number at most $\tfrac12\sum_i m_i\log_2 m_i$. Adding the crossing edges proves
\eqref{cut}. The induction starts with a graph without edges.
\end{proof}

Equality is possible. Take $z$ to be a product of distinct primes in $\mathcal V$
and let $Y$ consist of all subset sums of $jz/p$ over these primes. Reduction
modulo each $p$ recovers the corresponding bit. Changing one bit gives $y/2$ edges
of that colour.

To use the graph bound, set
\[
 U(p,p')=\frac1{T_2}\sum_{t\in\Z} V(pjt)V(p'jt)w(pp't)
 \quad (p,p'\in\mathcal V).
\]
Put $\rho=1+\zeta-T$ and $\kappa=1+C+\rho-\zeta$. Then
\begin{equation}\label{bridge}
             \E_{p,p'} U(p,p')\ls R^{-\kappa}.
\end{equation}
Indeed, put $z=pp't$ in the nonzero terms. By \eqref{cut} and \eqref{stable},
\begin{align*}
 T_2\sum_{p,p'}U(p,p')
 &\le |\mathcal V|^2 k+
     \sum_{z\ne0}w(z)\left(\sum_{\substack{p\in\mathcal V\\p\mid z}}V(jz/p)\right)^2\\
 &\ls P^2 k+\sum_p\sum_r w(pr)V(jr)
   \ls S/y .
\end{align*}
In the second line we used \eqref{cut} to remove one copy of the divisor sum, then
\eqref{stable} for the other. Here $P^2 k\ls y/R$ and $S\ls Pys$ by the original
orientation. Dividing by $|\mathcal V|^2 T_2$ gives
\[
 \E_{p,p'}U(p,p')\ls \frac{s}{PT_2}
     \ls R^{\zeta-1-C-\rho},
\]
as claimed. Both the graph bound and this calculation allow arbitrary coincidences among the primes.

\head{A weight on differences of primes.}For a fixed difference $b$ the upper
bound will involve two sums, one from each endpoint estimate. Either sum may be
unusually large on the same values of $b$. We divide by a quantity that dominates
both sums after normalization. Write $l(p,p')=\min(1,L_p(p')/T_0)$ and extend $l$
and $U$ by zero outside $\mathcal V^2$. For $|b|\le P$ put
\begin{equation}\label{bweight}
 u_b=\frac1P\sum_{p\in\mathcal V}
        \big(R^\rho l(p,p-b)+R^\kappa U(p,p-b)\big),
        \qquad \tau_b=(1+u_b)^{-1}.
\end{equation}
By \eqref{pairavg}, \eqref{tests} and \eqref{bridge}, $\sum_b u_b\ls P$. Consequently
\begin{equation}\label{Davg}
 \sum_b\tau_b^{-1/2}\ls P,\qquad
 \E_{p_1,p_2,p_3}\tau_b\,l(p_3,p_3-b)U(p_1,p_2)\ls R^{-\rho-\kappa},
 \qquad b=p_1-p_2 .
\end{equation}
The three primes in this average are independent and uniform in $\mathcal V$. For
fixed $b$, the two sums over $p_1$ and $p_3$ give a product bounded by
$P^2R^{-\rho-\kappa}u_b^2$. Now use $\tau_b u_b^2\le u_b$. Thus even if a few
differences occur much more frequently than others, we can use both average bounds
together.

\head{The lower bound.}For each $x,b,d$ let $C_x(b,d)$ be the sum of $D_*(v)$ over
admissible pairs in row $x$ whose first position is marked and whose difference
$(p-p',v-v')$ equals $(b,d)$. By the definition of the marks and \eqref{repl},
\[
       \sum_{x,b,d}C_x(b,d)w(d)
         \ge \frac{M_*}{4k}\sum_{i\in\mathcal M} D_*(v_i)
         \gs \frac{S^2 s}{y' k^2}.
\]
Since $\sum_{d\ne0}w(d)^{3/2}\le C_w^{1/2}\sum_d w(d)\ls N$, H\"older's inequality gives
\begin{equation}\label{lowT}
 \mathcal T:=\sum_{x,b,d}\tau_b C_x(b,d)^3
  \gs\frac{(S^2s/(y'k^2))^3}{(y'PN)^2}
  \gs\frac{N^5s^3}{P^2}R^{-7e_0-12+5T}.
\end{equation}
Here the other factor in H\"older's inequality before cubing is
$(\sum_{x,b,d\ne0}\tau_b^{-1/2}w(d)^{3/2})^{2/3}$, summed over the $y'$ rows and
$|b|\le P$, with only $d$ required to be nonzero.

On expanding the cube we count six positions in the same row, with weights $\tau_b
D_*(v_1)D_*(v_3)D_*(v_5)$, satisfying the equations below. Each pair is admissible
with marked first position. Different pairs may repeat.
\begin{equation}\label{quad}
 \begin{aligned}
        p_1-p_2&=p_3-p_4=p_5-p_6=b,\\
        v_1-v_2&=v_3-v_4=v_5-v_6=d .
 \end{aligned}
\end{equation}
\head{Keeping a pair of endpoints in the count.}Fix the four primes
$p_1,p_2,p_3,p_5$, which also fixes $p_4,p_6$. Retain only primes in $\mathcal V$
with all three ordered pairs passing the prime tests for admissibility, including
inequality of the two primes. Write $u_i=x+jv_i/p_i$. Eliminating $x$ in
\eqref{quad} gives
\begin{equation}\label{labels}
      p_1u_1-p_2u_2=p_3u_3-p_4u_4=p_5u_5-p_6u_6.
\end{equation}
The common value is $bx+jd$. For each possible value we shall use the supremum
bound for the middle pair. The two outside pairs are interchangeable, so
Cauchy--Schwarz reduces their contribution to a single mean square. We keep the
row weight in that square.

For this purpose put
\[
      D(v)=\frac{\lambda_0^2}{L_0}\sum_r w(v-p_0r)H_E(r)
\]
so that $D_*\le (L_0/\lambda_0^2)D$ and $D(p_0t)=A_*(t)$. The sequence $D$
introduced here is nonnegative and positive definite. Indeed its Fourier
polynomial is the product of $W$ and the nonnegative polynomial $\sum_r
H_E(r)\e(p_0rt)$, times $\lambda_0^2/L_0$. In particular $D(v)\le D(0)\ls
R^{-B_*}$.

Use $w(x)$ to count rows. At positions $1,3,5$ use the upper bound just obtained
for $D_*$, and at $2,6$ use $w(v_i)\ge1$. At position $4$ keep only the endpoint.
In the other five positions keep $j\mid u_i-x$ and set $v_i=p_i(u_i-x)/j$. Enlarge
the sum to all $x\in\Z$ and all endpoints in $Y$ satisfying these divisibilities
and \eqref{labels}. This is an upper bound since all the weights are nonnegative
and the row and endpoints determine the positions.

\head{Summing over the row.}Each factor involving $u_i-x$ has a Fourier
representation by a positive measure. This lets us sum over $x$ while retaining
the dependence among the endpoints. Write $C_i=D$ for $i=1,3,5$ and $C_i=w$ for
$i=2,6$. Take positive measures $\mu_i$ on $\T$ with
\[
 \int \e(r\phi_i)\,d\mu_i(\phi_i)=
 \begin{cases} C_i(p_i r/j)& j\mid r,\\ 0&j\nmid r.\end{cases}
\]
To construct them, start with the nonnegative Fourier polynomial of $C_i$ as
density, map the variable by multiplication by $p_i$, then choose uniformly one of
the $j$ preimages under multiplication by $j$. Set $\phi_4=0$ and write $d\pi$ for
the product of the five measures. Define
\[
 M_{ik}(s)=
 \sum_{\substack{u,u'\in Y\\p_i u-p_k u'=s}}\e(u\phi_i+u'\phi_k).
\]
After removing $\tau_b(L_0/\lambda_0^2)^3$, our enlarged sum equals
\[
 \int W\big(\textstyle\sum_i\phi_i\big)
               \sum_s M_{12}(s)M_{34}(s)M_{56}(s)\,d\pi .
\]
Indeed the sum over $x$ supplies $W$ by evenness. By \eqref{paircounts} and the prime tests,
$|M_{34}(s)|\le\lambda_0^{-2} T_0 l(p_3,p_4)$.
Use $2|M_{12} M_{56}|\le |M_{12}|^2+|M_{56}|^2$. The two terms give equal sums
over the primes by interchanging the two outside pairs, including their measures.
Hence it suffices to retain the first square with coefficient one in the sum over
primes.

Two representations of the same $s$ in the first pair differ by $(p_2d,p_1d)$ for some $d\in\Z$. Thus
\[
 \sum_s |M_{12}(s)|^2
  =y^2\sum_d V(p_1d)V(p_2d)\e\big(d(p_2\phi_1+p_1\phi_2)\big).
\]
On expanding $W$ in the integral, its index must be a multiple $jn$ of $j$, by
integration at position $3$. Integration at position $1$ then forces $j\mid d$
since $(p_2,j)=1$. Writing $d=jt$ gives the sequence
\begin{equation}\label{inner}
 H_{12}(n)=\frac1{T_2}\sum_t V(p_1jt)V(p_2jt)
      w\big(p_2(n+p_1t)\big)D\big(p_1(n+p_2t)\big).
\end{equation}
In fact, the integral of $W(\sum_i\phi_i)\sum_s |M_{12}(s)|^2$ divided by $y^2T_2$ equals
\begin{equation}\label{rowfull}
        \sum_n w(jn)H_{12}(n)D(p_3n)D(p_5n)w(p_6n).
\end{equation}
The index $n=0$ is particularly useful. Both $w$ and $D$ in \eqref{inner} are then
evaluated at $p_1p_2t$. This is the common multiple $z$ for which we proved the
graph estimate in Lemma~\ref{lo:graph}. A bound for the mean square uniform in the
phases would have lost these two factors.

\head{Two bounds from positivity.}For the error term we need a pointwise bound on
$H_{12}$. For the main term we need a bound on its weighted sum. We shall get both
by summing the same function of two variables in different orders.

The summand in \eqref{inner} is a nonnegative positive definite function on $\Z^2$
in $(n,t)$. Each factor is the pullback of such a function under a homomorphism.
Products preserve positive definiteness, as is seen by multiplying the character
integrals. The product has finite support, by the factors $V(p_1jt)$ and
$w(p_2(n+p_1t))$. Summing over either variable preserves positive definiteness in
the other, since it sets the corresponding Fourier variable to zero. It follows
first that
\begin{equation}\label{Hcap}
       0\le H_{12}(n)\le H_{12}(0)\ls R^{-B_*}U(p_1,p_2).
\end{equation}
In the opposite order, for any finitely supported nonnegative positive definite sequence $a$,
\begin{equation}\label{Hmass}
 \sum_\ell a(\ell) H_{12}(p_0\ell)
   \le \sum_\ell a(\ell) w(p_0p_2\ell) A_*(p_1\ell).
\end{equation}
Indeed, the sum over $\ell$ of
$a(\ell)w(p_2(p_0\ell+p_1t))D(p_1(p_0\ell+p_2t))$
is positive definite in $t$, hence at most its value at zero. The remaining sum of
$V(p_1jt)V(p_2jt)/T_2$ is at most $J_{p_1}(p_2)/T_2\le1$ by admissibility.

In \eqref{rowfull} the term at zero is $\ls R^{2-3B_*}U(p_1,p_2)$. At all nonzero
$n$ drop $w(p_6n)\ls1$. Restore the zero term in the remaining sum, whose summand
is again nonnegative and positive definite. For any such finitely supported
sequence $c$,
\[
                       \sum_n c(n)\le p_0\sum_\ell c(p_0\ell)
\]
by summing its nonnegative polynomial over the $p_0$-grid. We have thus bounded
\eqref{rowfull} by $R^{o(1)}$ times
\[
 R^{2-3B_*}U(p_1,p_2)+p_0 M_3,\qquad
 M_3=\sum_\ell w(jp_0\ell)H_{12}(p_0\ell)A_*(p_3\ell)A_*(p_5\ell).
\]
The prime $p_5$ can now be averaged freely.

\head{Averaging the primes.}Put $g_\Delta=g(\Delta)$ and $L_*=\min(2\nu,2+b_0/2)$.
In the following expectations the four primes $p_1,p_2,p_3,p_5$ are independent
and uniform in $\mathcal V$. Put
\[
     D_{123}=\tau_b l(p_3,p_3-b)
         \one_{\{p_1\ne p_2,\,J_{p_1}(p_2)\le T_2\}},
        \qquad b=p_1-p_2 .
\]
We have dropped the other prime tests, which is legitimate after the expansion
into nonnegative terms. Let $M_2$ and $M_1$ denote $M_3$ with first the $p_5$
factor and then also the $p_3$ factor deleted.
\begin{lemma}[Average over the four free primes]\label{lo:row}
With the preceding notation,
\begin{equation}\label{rowavg}
 \E D_{123}\left(M_3+P^{-1}R^{2-3B_*}U(p_1,p_2)\right)
 \ls \frac{NH R^{3g_\Delta}}{P^5}
             + P R^{1-2B_*-L_*-\rho-\kappa}.
\end{equation}
\end{lemma}

\begin{proof}
We first average the factor at $p_5$, then the one at $p_3$. At each step
\eqref{Hcap} controls the error. After these two steps we use \eqref{Hmass} to
separate the remaining primes $p_1,p_2$.

For $i=1,2$ the sequence in $M_i$ is nonnegative and positive definite and the
supporting interval is as required in Section~\ref{lo:prime} by the factor
$w(jp_0\ell)$. By \eqref{Hcap} and \eqref{A0} its coefficients are bounded, up to
factors $R^{o(1)}$, by
\[
        A_1=R^{-iB_*}U(p_1,p_2) \text{ off zero},\qquad A_0=R A_1\text{ at zero}.
\]
Thus \eqref{fresh} and \eqref{iter} with $c_*=j$ and $z=\Delta$ give
\begin{equation}\label{Mstep}
 \E_{\rm next}M_{i+1}\ls M_i R^{g_\Delta}/P+
             P R^{1-iB_*-L_*}U(p_1,p_2).
\end{equation}
Indeed $1+\Delta+g_\Delta\ge2+b_0/2$. Apply this first with $i=2$. The error gives
the second term of \eqref{rowavg} by \eqref{Davg}. In the main term discard
$\tau_b l(p_3,p_3-b)\le1$ and apply \eqref{Mstep} for $i=1$. Its error, now
averaged by \eqref{bridge}, is at most the preceding error bound times
$R^{g_\Delta+B_*+\rho+o(1)}/P$. This ratio tends to zero since $g_\Delta\le3$,
$B_*\le5$ and $\rho\le 5$.

For $M_1$ use \eqref{Hmass} with $a(\ell)=w(jp_0\ell)$, then drop the test on
$p_1,p_2$. To insert $A_*(p_1\ell)$ apply \eqref{fresh} and \eqref{iter} to the
sequence $w(jp_0\ell)w(p_0p_2\ell)$ with $A_0=R^2$, $A_1=1$. Its expected total
mass over $p_2$ is
\[
 \ls R^2+\frac1P\sum_t w(p_0t)\ls NH/P^2 .
\]
For this use \eqref{mult} on the nonzero indices with $f_1(t)=w(p_0t)$ and
$f_2(t)=w(jp_0t)$. Both support sizes are at most $Jm$, both maxima are $\ls1$,
and the second sum is at most the first. We obtain
\[
 \E_{p_1,p_2}\one_{\{p_1\ne p_2,\,J_{p_1}(p_2)\le T_2\}} M_1
   \ls NH R^{g_\Delta}/P^3+P R^2 .
\]
After two factors $R^{g_\Delta}/P$ this gives the main term in \eqref{rowavg} and
an error $\ls R^{2+2g_\Delta}/P$. It is absorbed since
\[
 1+2g_\Delta+2B_*+L_*+\rho+\kappa<36 .
\]
Indeed $L_*\le 2.5$, $C\le7$, and $2B_*+2\rho=8+2a_0-2v_*-2T\le12$ by \eqref{Y}
and \eqref{replY}. The separate zero term in \eqref{rowavg} is also absorbed by
\eqref{Davg}, since $R^{1-B_*+L_*}\ll P^2$. This proves \eqref{rowavg}.
\end{proof}

\section{Comparing the counts}\label{lo:compare}

There are at most $(2P)^4$ choices of the four free primes. Restricting to
multiples of $p_0$ costs another factor at most $2P$. Each of the three marked
positions contributes $L_0/\lambda_0^2$. The middle pair contributes
$T_0/\lambda_0^2$ after its normalized weight $l$ is included in $D_{123}$, and
the mean square contributes $y^2 T_2$. Thus Lemma~\ref{lo:row} gives
\[
 \mathcal T\ls
 P^5L_0^3 R^{8a_0}y^2 T_0T_2
   \left(\frac{NH R^{3g_\Delta}}{P^5}
               +P R^{1-2B_*-L_*-\rho-\kappa}\right).
\]
With $g_2$ as in \eqref{pairparam}, use $L_0/s\ls R^{1+h+e_0-\zeta}$ and
\eqref{tests}, then compare with \eqref{lowT}. We get
\begin{equation}\label{two}
 \begin{aligned}
  1&\ls R^{E_1}/P^2+P^4 R^{E_2}/N,\\
  E_1&=17+7e_0+10a_0+5h-\zeta+\gamma+g_2+3g_\Delta-7T,\\
  E_2&=E_1+1-h-3g_\Delta-2B_*-L_*-\rho-\kappa .
 \end{aligned}
\end{equation}
For instance, the first exponent is the sum of $12+7e_0-5T$ from the lower bound,
$3(1+h+e_0-\zeta)$ from $L_0/s$, $8a_0-2e_0$ from the phase and size factors,
$h-e_0+\gamma+2a_0+g_2+2\rho$ from the tests, and $h+3g_\Delta$ from the row
average.

\head{Checking the exponents.}Our targets are $E_1\le1093/30$ and $E_2\le211/10$.
These make both terms in \eqref{two} tend to zero by the choice of $\sigma$. We
first simplify the two expressions and bound $E_2$ in all three cases. We then
treat $E_1$ separately for each choice of lists.

Abbreviate $(a_0,e_0,b_0,u_*,v_*)$ to $(a,e,b,u,v)$. Thus $v=2-h-e-a$ and
$u=2-h-\tau$ except that $u=0$ in the replacement case. By \eqref{num},
\eqref{replY} and \eqref{Delta},
\[
 \nu\ge1+b-u,\quad d_0\le2u-b,\quad \gamma_0\le1+u,
 \quad \Delta\ge 2(b-u).
\]
Substitute $B_*=3+a-v-\zeta$, $\rho=1+\zeta-T$ and $\kappa=1+2a+g_2+\rho-\zeta$ into \eqref{two}. This gives
\begin{align*}
 E_1&=31+3a-\zeta-2h-7v+\gamma+g_2+3g_\Delta-7T,\\
 E_2&=23-a-3h-5v+\gamma-5T-L_* .
\end{align*}
In particular the mean square exponent $g_2$ has disappeared from $E_2$. Since $L_*\ge 2+b/2-2u$, we have
\[
 E_2\le21-a-3h-5v+\gamma-b/2+2u\le 211/10 .
\]
In the replacement case $b=u=0$ and $\gamma=\bar v\le v$, giving $E_2\le21$.
Otherwise \eqref{Y} gives $a+v\ge1-11/30$. In the retained case $\gamma\le v+b/2$
and $u<11/30$, giving $E_2\le20+3(11/30)=211/10$. In the unrestricted case
$\gamma\le1+u$ and $v\ge u\ge .15$, giving $E_2\le21+11/30-u-b/2$. If $u\ge11/30$
this is at most $21$. Otherwise $b>.62$, so it is again less than $21$.

We shall use the two alternatives for each of $g_\Delta,g_2$,
\[
 \begin{array}{c|cc}
    &\text{first}&\text{second}\\ \hline
 g_\Delta&1+b/2-\Delta/2&\le2u-b\\
 g_2&1+b/2-a&\le2u-b-\epsilon_* .
 \end{array}
\]
The column labelled \emph{second} applies when the maximum defining that quantity
is attained by the entry involving $d_0$. When $g_\Delta$ takes the first value,
use $2a-\zeta\le\Delta+T$ to get
\begin{equation}\label{onecase}
 E_1\le34+a+\gamma+g_2+1.5b-\Delta/2-2h-7v-6T .
\end{equation}

\head{Replacement lists.}Here $u=b=0$, $a\le1$, $v\ge\bar v$ and $\gamma=\bar v$.
We have $g_2\le(1-a)_+$. If $g_\Delta$ takes its first value, \eqref{onecase}
gives
\[
 E_1\le34+\max(1,a)+\bar v-7v\le35 .
\]
Otherwise $g_\Delta\le0$ and $E_1\le31+3a+(1-a)_++\bar v-7v\le34$.
\head{Retained lists.}Here $a\le1$, $\gamma\le v+\min(u,b/2)$ and either
$u<11/30,\ b\le .62$ or $u<.15,\ b>.62$. For $E_1$ the four bounds are
\[
 \begin{array}{c|cc}
  &g_2\ \text{first}&g_2\ \text{second}\\ \hline
  g_\Delta\ \text{first} &35+2u+b&35+3u\\
  g_\Delta\ \text{second}&34+6u-2b&31+3a+8u-3.5b-\epsilon .
 \end{array}
\]
In the first row use \eqref{onecase} and $-\Delta/2\le u-b$. Use $\gamma\le v+u$
for the first entry and $\gamma\le v+b/2$ for the other three. In the last entry
$3a-\epsilon\le 5/2$ by the definition before \eqref{smallmoment}. All four
entries are at most $1093/30$, with $33.5+8(11/30)=1093/30$ in the last one.

\head{Unrestricted choice.}We have $v\ge u$, $\gamma\le1+u$, and either
$u\ge11/30$ or $b>.62,\ u\ge .15$. Suppose first that $g_\Delta$ takes its first
value. When $g_2$ also takes its first value, \eqref{onecase} yields
$E_1\le36+2b-6u-\Delta/2\le36+b-5u\le36.25$.
Otherwise use $\zeta\le1+h+e=3-a-v$, which implies $3a\le3+\Delta+T-v$. Hence
\[
 E_1\le36+b/2-\Delta/6+3u-7v\le36.25 .
\]
It remains to consider the second alternative for $g_\Delta$, so
$g_\Delta\le2u-b$. When $g_2=1+b/2-a$, use $a\le2-h-v$ to obtain
$E_1\le37-2u-2.5b\le1093/30$. In the last case substitute $a=2-h-e-v$ to get
\[
 E_1\le37-3e-5h-\epsilon_*+\gamma-2u-4b
      \le36.5+\Gamma-2u-4b .
\]
Here $3e+5h+\epsilon_*\ge1/2$. The three terms defining $\Gamma$ give respectively
\[
 37+1/6-2u-3.5b,\qquad 36-5b,\qquad
 36.5+1/3-4u/3-4b .
\]
All are at most $1093/30$ in the stated ranges.

Thus $E_1\le1093/30+o(1)$ and $E_2\le211/10+o(1)$. By \eqref{two},
\[
            1\ls R^{1093/30-2\sigma}+R^{211/10+4\sigma-1/c}.
\]
Taking $\sigma$ larger reduces the first term and increases the second.
Both exponents are strictly negative precisely when
$1093/60<\sigma<(1/c-211/10)/4$. The extra restriction $\sigma<18.23$
leaves room to choose such a $\sigma$ for every $c<30/2819$. The preliminary
size requirements hold throughout this range. In particular $5\sigma+2<93.15<1/c$,
and $4\sigma+5+2<1/c$ gives $P^4R^5\ls y$ even at $e=2$. This contradiction proves
the lower bound.\qedend

\clearpage
\bookmarksetup{startatroot}
\part*{The upper bound}
We start afresh with the notation of Section~\ref{overview:up}.
For $S\subseteq[H]$ let $R_S(z)$ count $x$ with $x,x+z\in S$
and let $r_S(z)$ count ordered pairs $(x,y)\in S^2$ with $x+y=z$.
The number of Schur triples in $S$ is
$T(S)=\sum_{z\in S}R_S(z)=\sum_{z\in S}r_S(z)$.
We write $\|t\|$ for distance to the nearest integer.

\section{Short shifts on an interval}\label{sec:shifts}
Suppose that nearly a third of an interval has been selected.
If a short integer \(u\) is also selected, sum-freeness forbids us
to select both \(n\) and \(n+u\). We need a version of this
observation that allows a small number of violations. The first
step identifies a rotation at a fixed accuracy. Lemma~\ref{short}
then estimates the phase of \emph{every} short shift with small
overlap. Lemma~\ref{reflect} works in the other direction, using
the angle to bound the density of the selected set.

\begin{proposition}[Rigidity at fixed accuracy]\label{rigid}
Write \(I=[1/3,2/3)\). Given \(\Delta>0\) there are
\(Q\in\mathbb N\) and \(\rho,\eta,\kappa>0\) with the following
property. Suppose \(A\subset[H]\), \(|A|\ge(1/3-\rho)H\),
\(T(A)\le\eta H^2\), and \(1\le t\le\kappa H\) is a multiple of
\(Q\) with \(R_A(t)\le\eta H\). Then some real \(\theta\) satisfies
\[
 \|t\theta\|\ge1/4,\qquad
 |A\triangle\{n\in[H]:n\theta\in I\}|\le\Delta H.
\]
On every subinterval of \([H]\) this rotation counts every circle
arc to within \(\Delta H\) of its length times the interval size.
\end{proposition}
\begin{proof}
The inverse theorem for popular sumsets on connected compact
abelian groups \cite{tao} will identify the rotation. To apply
it we first pass to a limit in which both the forbidden shift
and the constraint of lying in an interval are visible.

\smallskip\noindent\emph{The limit group.}
If the assertion fails, there are counterexamples indexed by \(j\) with
\(Q=j!\) and \(\rho=\eta=\kappa=1/j\). Delete the lower endpoint
of each occupied pair at distance \(t_j\), changing \(o(H_j)\)
entries. Extend the resulting indicator \(f_j\) by zero to the prime
group \(\mathbb Z/p_j\), \(3H_j<p_j<6H_j\). Pass to a subsequence
with \(H_j/p_j\to h\). All Fourier transforms below use probability
measure. Record the frequencies in decreasing order of
\(|\widehat f_j|\), and also each rational \(a/b\), represented by
\(ab^{-1}\bmod p_j\) once defined. Diagonalize so that every fixed
integer relation between these sequences eventually holds or
eventually fails. Take limits of all their Fourier coefficients
(including those of integer combinations) and their values as
characters at \(t_j\). The group \(\Gamma\) they generate modulo the
eventual relations is countable and torsion-free since \(p_j\to\infty\).
It contains \(\mathbb Q\), which splits off by restricting a linear
projection of \(\Gamma\otimes\mathbb Q\) onto this rational line.
Thus \(\widehat\Gamma=G=\widehat{\mathbb Q}
\times K\), with \(K\) compact connected.

Map the prime groups to the product of the recorded circles.
By character orthogonality their uniform measures converge to Haar
measure \(m\) on \(G\), and their \(f_j\)-weighted measures to
\(f\,dm\), \(0\le f\le1\). Indeed the character tests are precisely
the integer combinations above and determine weak convergence.
The images of \(t_j\) tend to \(v=(0,v_K)\) because every fixed \(b\)
eventually divides \(t_j\), and \(t_j/p_j\to0\).
The disjoint translates give \(f+f(\cdot+v)\le1\) by testing against
nonnegative continuous functions. Also
\(\int f(x)f(y)f(x+y)\,dm(x)dm(y)=0\). The finite integrals are
\(o(1)\) since \(p_j>3H_j\). In the Fourier expansions before and
after the limit the terms outside the first \(k\) recorded ranks have
absolute sum at most \(k^{-1/2}\), by Parseval and the coefficient
bound \(k^{-1/2}\) off those ranks.

\smallskip\noindent\emph{The density on each slice.}
Put \(P=\widehat{\mathbb Q/\mathbb Z}\). The coordinate at the character
\(1\in\mathbb Q\) confines \(f\) to \([0,h]\) up to null endpoints.
There write the \(\widehat{\mathbb Q}\)-coordinate as
\(r\mapsto rhs+z(r+\mathbb Z)\), \(a=(z,s)\in P\times(0,1)\).
Here \(s\) is the position in the original interval, scaled to
unit length. Haar measure in these coordinates is \(h\,dm_P(z)\,ds\).
Call two base points admissible if their times sum to less than
one. For such points addition is coordinatewise. Since the shift
\(v\) acts within each slice, we can write \(d_a=\int_K f(a,x)\,dx\le1/2\) and
\(U_a=\{x:f(a,x)>0\}\). For almost every admissible \(a,b\),
\[
                    d_a+d_b+d_{a+b}\le1.
\]
If one density vanishes, use the half bound. Otherwise the positive
convolution support of \(1_{U_a}*1_{U_b}\) misses \(U_{a+b}\) up to
null sets, by the zero triple integral. On a connected group its
measure is at least \(\min(1,|U_a|+|U_b|)\) by
\cite[Corollary~1.2]{tao}, letting the threshold decrease to zero. This proves
the inequality. When the three densities are positive, the same
inequality holds with the three support measures in their place.

We choose the distribution of the two times so that the three
terms, taken together, give a uniform average.
Integrate using Haar on \(P^2\) and density \(3(s+t)\) on
\(s,t>0,\ s+t<1\). The measure has total mass $3\int_0^1 x^2\,dx=1$.
The three time marginals at \(x\) sum to
\(2\cdot3(1-x^2)/2+3x^2=3\). Since \(\int d_a\,da\ge1/3\),
equality holds almost everywhere. Computing \(d_{a+b+c}\) by both
associations yields \(2d_a=2d_c\) for almost every triple of time
sum less than one. Fubini first gives this equality for almost all
pairs of time sum less than one, then for almost all pairs by
comparison with a third slice of sufficiently small time. Hence
\(d_a=1/3\) almost everywhere. Since $|U_a|\ge d_a$, equality in the support inequality gives
$|U_a|=1/3$, so $f(a,\cdot)=1_{U_a}$ almost everywhere.

\smallskip\noindent\emph{A common character.}
For almost every admissible pair the positive convolution support
has measure exactly \(2/3\). The inverse theorem \cite[Theorem~1.5]{tao}, with accuracy
tending to zero, makes \(U_a,U_b\) parallel inverse images of arcs
up to null sets. Indeed all three nondegeneracy parameters are
\(1/3\), and every positive threshold sumset has measure at most
\(2/3\). For a fixed slice, each approximating character has Fourier
coefficient of modulus tending to \(\sqrt3/(2\pi)\). Parseval
leaves finitely many choices. Fixing the character and taking limits
of arcs gives the exact assertion. For an arc of length \(1/3\) the first harmonic
strictly dominates every higher harmonic, so its character is unique
up to sign. Comparison through a common short-time slice as above
gives one character \(\chi\ne0\) on \(K\) for almost every slice.
Write \(f(a,x)=1_I(\chi(x)-b(a))\), with \(b\) measurable from its
first Fourier coefficient. Since \(I+I\) equals the complement of
\(I\) up to endpoints, the vanishing triple integral forces
\(b(a+a')=b(a)+b(a')\) almost everywhere on admissible pairs.

\smallskip\noindent\emph{Lifting the phase.}
Put \(u=\exp(2\pi i b)\). On times \(s<1-e\)
it equals almost everywhere the normalized average of
\(u(a+a')\overline{u(a')}\) on \(a'\in P\times(0,e)\).
This correlation is continuous by continuity of translations in
\(L^2(P\times\mathbb R)\), extending by zero. These representatives
agree on overlaps and the local homomorphism identity now holds
everywhere. Comparing \((z,s)+(0,t)=(0,s)+(z,t)\) shows that
\(b(z,s)-b(0,s)\) is independent of \(s\) and is a character of
\(P\). The continuous local character \(b(0,s)\) has the form
\(\lambda s\bmod 1\). Thus \(b(z,s)=z(r+\mathbb Z)+\lambda s\)
for some \(r\in\mathbb Q\). The full phase \(\chi(x)-b(z,s)\)
equals the character \(\chi-\mathrm{ev}_r\) of \(G\) plus
\((r-\lambda/h)hs\), where \(\mathrm{ev}_r\) denotes evaluation
at \(r\). The character is represented by a sequence of recorded
integer combinations, say \(\xi_j\bmod p_j\). Its correction on
the original interval is \((r-\lambda/h)n/p_j\). We therefore
take \(\theta_j=(\xi_j+r-\lambda/h)/p_j\).

The model boundary is Haar null since \(\chi\) is surjective.
Testing the two weak convergences on the model set gives the
same limit for its density and for the density of its intersection
with the original set, namely \(\int f\,dm\). The symmetric
difference is \(o(H_j)\). The disjoint translates force
\(\|t_j\theta_j\|\ge1/3-o(1)\), since arcs of length \(1/3\)
with disjoint interiors have centres at least \(1/3\) apart and
\(t_j/p_j\to0\). For fixed \(k\ge1\), eventually \(k\mid t_j\),
whence \(H_j\|k\theta_j\|\ge(kH_j/t_j)\|t_j\theta_j\|\to\infty\).
The geometric sum bound on every interval and the Erd\H{o}s--Tur\'an
inequality give uniform arc discrepancy \(o(H_j)\). This contradicts
the counterexamples.
\end{proof}

\begin{lemma}[The phase of a short shift]\label{short}
There are absolute \(\rho>0,Q_0\in\mathbb N\), and \(c>0\) with the
following property for all sufficiently small \(s>0\) and \(H\ge s^{-6}\).
Let \(C\subseteq[H]\), \(|C|=(1/3+\sigma)H\ge(1/3-\rho)H\), with
\(R_C(z),r_C(z)\le3sH\) for every \(z\in C\).
Call \(1\le u\le csH\) good if \(R_C(u)\le sH\).
If a good multiple of \(Q_0\) exists, some \(\theta\in\mathbb R\)
satisfies
\[
             \|u\theta\|\ge1/3+\sigma-2s\quad(u\ {\rm good}).
\]
At this angle \(C\) is contained in the closed \(10^{-3}\)-enlargement of \(I\).
\end{lemma}
\begin{proof}
We first exclude isolated points far from the arc. Then an
interval of phases of exactly the required length will give
the sharper estimate for shifts.
Set \(\delta=10^{-3},\,c=10^{-8}\), and apply Proposition~\ref{rigid}
at \(\Delta=\delta/100\), shrinking \(\rho<\delta\) if necessary.
Indeed \(T(C)\le3sH^2\), and the assumed shift meets all its hypotheses
for small \(s\). Write \(C_0=\{n\le H:n\theta\in I\}\).
Every \(z\in C\) has phase in \(I_\delta=[1/3-\delta,2/3+\delta]\).
Otherwise the circular correlation of \(I\) with its translate by
\(z\theta\), and its convolution with itself at \(z\theta\), both
have value at least \(\delta\). If \(z\le H/2\) count shifts on
\([H-z]\), and if \(z>H/2\) count sums on \([z-1]\).
In either case the count is at least
\(\delta(H/2-1)-2\Delta H-2|C\triangle C_0|>3sH\).
The phase intersection is a union of at most two arcs.

\smallskip\noindent\textit{Short shifts.}\enspace
For a good \(u\) choose the sign of \(\theta\) temporarily so that
\(b'=\{u\theta\}=\|u\theta\|\). If \(b'<1/4\), the phases of
\(C\) and \(C-u\) lie in a common arc of length at most
\(1/3+2\delta+1/4\). On \([H-u]\) their overlap is at least
\(2|C|-2u-(1/3+2\delta+1/4)H-\Delta H>sH\).
For \(b'\ge1/4\) retain the part of \(C\) of phase below \(1/2\)
and translate its complementary part by \(-u\). On \([H-u]\)
both lie in \([1/2-b',1/2)\), and their sizes add to at least
\(|C|-2u\). An arc \([x,x+b')\) has at most \(Hb'+u\) hits there. To see this,
subtract \(b'\) from its indicator at \(n\theta\) to obtain
\(\{(n-u)\theta-x\}-\{n\theta-x\}\) and telescope. Hence
\(sH\ge R_C(u)\ge |C|-Hb'-3u\), as required.
\end{proof}

\begin{lemma}[Reflection on a rational grid]\label{reflect}
Let \(B\subseteq[H]\) lie in the \(10^{-3}\)-enlargement of \(I\)
at angle \(\theta\), and suppose \(r_B(z)\le3sH\) for \(z\in B\).
Let \((a,h)=1\), \(1000<h\le P\), \(h\le H/100\), and
\(|\theta-a/h|\le1/(hP)\). For every \(M\in[\lfloor4H/5\rfloor,H]\),
\begin{equation}\label{prefix}
 \frac{|B\cap[M]|}{M}-\frac13
 \le \frac{4}{3h}+O(s+P^{-1}+h/H).
\end{equation}
Suppose further that \(h^{-1}+P^{-1}+h/H=O(s)\) and
\(|B\cap[M]|\ge M/3-O(sH)\) for one such \(M\).
Set \(V=[\lceil H/8\rceil,\lfloor3H/4\rfloor]\cap\mathbb Z\).
There is an angle \(\phi\) for which
\[
 \big|\{n\in V:n\phi\in I\}\setminus B\big|=O(sH).
\]
On every subinterval of \([H]\), its counts in any circle arc differ
from arc length times interval size by \(O(sH)\).
\end{lemma}
\begin{proof}
The reflection \(n\mapsto z-n\) gives an upper bound for each
half of the next block in terms of the opposite half of the
prefix. The sum of the two bounds controls density. Their
difference will determine a small change of angle.

On a block of \(h\) consecutive integers the phases lie within
\(1/P\) of a translated \(h\)-grid. Thus a closed arc of length
\(\ell\) costs at most \(h(\ell+d)\) positions, where
\(d=1/h+2/P\). At multiples \(m\) of \(h\) write the lower and
upper half-arc counts of \(B\cap[m]\) as \(m/6+L_m,m/6+R_m\),
assigning phase \(1/2\) to the upper half. Put
\[
 S_m=L_m+R_m,\qquad D_m=R_m-L_m,\qquad W_0=3sH+h(1+d).
\]
If \(z\in B\cap(m,m+h]\) has upper phase \(x\), the lower prefix
and its reflection \(n\mapsto z-n\) lie in \([m+h]\) with phases
in \([x-1/2,1/2]\). Their intersection has at most \(r_B(z)\) points.
Hence \(2(m/6+L_m)\le3sH+(m+h)(1-x+d)\).
Reflecting the phases gives the lower bound on \(x\) for a
lower-half point. The two allowable widths measured from \(1/2\) are
\[
 \ell_+=1/6+d+(W_0-2L_m)/m,\qquad
 \ell_-=1/6+d+(W_0-2R_m)/m .
\]
Both are nonnegative since \(L_m,R_m\le(.001+d)m\). Count each
half of the next block by \(h(\ell_\pm+d)\), and denote the unused
parts of these two bounds by \(E_m^\pm\ge0\).
For \(V_m=4dm/3+2W_0-S_m\) the two counts give
\begin{align*}
 V_{m+h}&=(1-2h/m)V_m+E_m^++E_m^-+2hW_0/m,\\
 D_{m+h}&=(1+2h/m)D_m+E_m^--E_m^+ .
\end{align*}
Since \(V_{2h}\ge0\), the first recurrence gives \(V_m\ge0\)
for all \(m\ge2h\). Thus \(S_m\le4dm/3+2W_0\).
A last incomplete block costs at most \(h\), proving \eqref{prefix}.

Under the additional hypotheses put \(T=h\lfloor M/h\rfloor\).
Now \(d=O(s), W_0=O(sH)\) and \(0\le V_T=O(sH)\).
For \(H/9\le m\le T\) the product of the forward factors \(1-2h/j\)
from \(m\) to \(T-h\) is bounded below by an absolute constant,
by telescoping \(\prod(i-2)/i\). Consequently
\[
 |S_m|+\sum_{m\le j<T}(E_j^++E_j^-)=O(sH)
\]
on these block boundaries. Divide the second recurrence by
\((m+h)(m+2h)\) and telescope backwards. This gives
\(D_m/m=\beta(m+h)+O(s)\), where
\(\beta=D_T/[T(T+h)]=O(1/H)\).
In particular, the two widths become
\(\ell_\pm=1/6\pm\beta(m+h)+O(s)\). Throughout the next
block we may replace \(\beta(m+h)\) by \(\beta n\), since
\(h|\beta|=O(s)\). Thus \(B\cap V\) lies in the
\(O(s)\)-enlargement of \(I\) at \(\phi=\theta-\beta\).
The bound on \(S_m\) gives \(|B\cap V|=|V|/3+O(sH)\).
At \(\phi\) a full block lies within \(1/P+h|\beta|=O(s)\) of a
translated grid. Summing the complete blocks and allowing two
incomplete blocks proves the discrepancy bound, and hence the
assertion about missing points.
\end{proof}

\section{Covering sum-free sets by recording forbidden pairs}\label{sec:graph}
A sum-free subset can be chosen after the random sample is known.
To use concentration inequalities we cover all possible subsets
by a small deterministic family. Each member consists of a set
\(C\) to which the interval estimates apply and a short list \(E\)
of exceptions.

\begin{lemma}[Covering sum-free sets]\label{graph}
Let \(W\subseteq[H]\), \(m=|W|\ge1\), \(1\le d\le H\).
Put \(P=1+\sqrt m+m^{3/2}/d\). There is a family of at most
\((2H)^{O(P)}\) pairs \(C,E\subseteq W\) with \(|E|=O(P)\).
Every sum-free \(F\subseteq W\) is contained in \(C\cup E\) for
some pair. For every \(z\in C\) one has \(R_C(z)\le d\) and
\(r_C(z)\le 2d+1\).
\end{lemma}
\begin{proof}
Use two initially full sets of labels \(U,V\subseteq W\), with
fixed tie breaking. A label \(z\in U\) joins distinct \(x,y\in V\)
if \(x+y=z\) or \(|x-y|=z\). Each graph has maximum degree three,
and a pair has at most two possible labels. Remove a label with
the most edges whenever this number exceeds \(d\). If it belongs
to \(F\), mark it and save its graph. Once \(q=\lceil\sqrt m\rceil\)
graphs have accumulated, their union has more than \(qd/2\) edges
and degree at most \(3q\). Repeatedly remove a vertex of maximum
degree from \(V\) until the remaining graph has at most \(qd/4\)
edges. If the vertex belongs to \(F\), mark it and remove its
neighbours as well. They are outside \(F\), since all saved labels
are in \(F\). Discard the graphs and resume the label search.

A completed round removes at least \(d/12\) vertices of \(V\).
Each marked vertex in the deletion part has at least \(qd/(2m)\)
neighbours, permanently removed. Thus there are at most
\(q(1+12m/d)\) marks in the label search and \(2m^2/(qd)\) in the
vertex deletions. The two lists reconstruct all decisions since
the choice of the next label or vertex is deterministic and
membership in its list decides whether to mark it.
Take \(C=U\cap V\) at termination and \(E\) the set of marks.
The remaining graphs give the required counts, with one possible
diagonal in \(r_C(z)\).
\end{proof}

We shall also need a first, coarse upper bound for the density
on short progressions. The following average uses a fixed
number of scales. A point from any later progression
provides the short shift needed to rule out excess density on
an earlier one.

\begin{lemma}[An average at fixed accuracy]\label{fixedcap}
Given \(0<\eta<1/10\), there are fixed positive integers
\(t_i\) and constants \(c_i>0\), \(0\le i<k\), with \(t_ic_i\le1\),
such that the following holds. If \(m\to\infty\), \(S\subseteq[\lfloor m\rfloor]\),
and \(R_S(z)=o(m)\) uniformly for \(z\in S\), then
\[
 \frac1k\sum_{i<k}
 \frac{|\{n\le\lfloor c_i m\rfloor:t_i n\in S\}|}{\lfloor c_i m\rfloor}
 \le 1/3+\eta
\]
for all sufficiently large \(m\), uniformly once the \(o(m)\) bound is specified.
\end{lemma}
\begin{proof}
Use Proposition~\ref{rigid} at \(\Delta=\eta/10\), with constants
\(Q,\rho',\eta',\kappa'\). Set \(t_i=Q^i\), \(c_i=\gamma^i\),
where \(0<Q\gamma<\min(\kappa'/4,1/2)\), and take \(k>2/\eta\).
If some row has density \(>1/3+\eta/2\), take the first, say \(i\).
A selected point in a later row, divided by \(t_i\), gives a positive
multiple \(u\) of \(Q\) with \(u\le (Q\gamma)c_i m\). In the
\(i\)-th row this shift has overlap \(o(m)\), since its physical
label is in \(S\). Its row also has \(o(m^2)\) triples, by summing
the pointwise bounds there. Rigidity and arc discrepancy bound its
density by \(1/3+2\Delta\), a contradiction. Thus every later row
is empty. All earlier rows obey the proposed cap with \(\eta/2\), and
the one offending row costs at most \(1/k\) in the average.
\end{proof}

\head{Arcs and Fourier coefficients.}
Write \(e(t)=\exp(2\pi it)\). For coefficients \(c_1,\ldots,c_K\),
any angle \(\theta\) and any arc \(V\) one has
\begin{equation}\label{arctest}
 \left|\sum_{n:\,n\theta\in V}c_n\right|
 \ll\log(2K)\max_{\substack{1\le q\le2K\\0\le a<q}}
       \left|\sum_{n=1}^K c_ne(na/q)\right|.
\end{equation}
This reduces a continuum of tests to a polynomial number of
Fourier coefficients. Indeed the circular order of
\(0,\theta,\ldots,K\theta\) changes only at
fractions of denominator at most \(K\). At a breakpoint use that
fraction. Between two consecutive breakpoints use their mediant.
Its denominator is at most \(2K\), and the same indices are picked
out by an interval of this grid. An interval on the \(q\)-grid
has Fourier \(\ell^1\)-norm \(O(\log(2q))\) by the geometric sum
formula. This proves \eqref{arctest}, also with endpoint ties.
A single residue class modulo any \(q\) has Fourier norm one.

\section{A signed divisor test}\label{arith}
Why should divisibility govern the choice of a step \(Z\)?
At a reduced angle \(a'/q\), multiples of \(Z\) run through a
grid with \(m=q/(q,Z)\) points. Its proportion in \(I\) is
\(1/3-\chi(m)/(3m)\), where \(\chi\) is the nonprincipal character
modulo three. Thus sharing a prime with \(q\) can change both
the sign and the size of the deficit. Near the rational angle,
drift attenuates this deficit. We build a law for \(Z\) that
allows any decreasing attenuation of the form below. The
precise formula for Gaussian drift is given in
Lemma~\ref{gausslaw}.

Throughout this section set
\[
 a=1.085252,\quad T=2a,\quad \eta=10^{-6},\quad
 T_0=2.1705,\qquad P_0=\sqrt{\log Y}.
\]
\begin{proposition}[A distribution of steps]\label{law}
For all sufficiently large \(Y\) there is a random positive integer
\(Z=DL\) with \(L=Y^a\), \(D\) real, satisfying
\[
 Y^{a-.000013}\le Z\le Y^{2a+o(1)},\qquad n\Pr(Z=n)\le Y^{o(1)} .
\]
For \(g=(q,Z)\), all \(q\ge1,\ u\ge0\) and all nonincreasing
\(f:[0,\infty)\to[0,1]\) we have
\begin{equation}\label{signed}
 \E\left[\frac{g}q\chi(q/g)f(uD/g)\right]\ge -Y^{-1+o(1)} .
\end{equation}
For \(q\le Y\) the lower bound is zero. If also \(q\) is free of
primes up to \(P_0\), then for any fixed nonincreasing \(f\)
continuous at zero with \(f(0)>0\), and \(0\le u\le Y^{-.085}\),
the lower bound can be replaced by \(c_f/q\), with \(c_f>0\).
\end{proposition}

Only Proposition~\ref{law} is used in the construction that follows.
Its proof occupies the rest of this section. We first state two
analytic estimates proved in the appendices. We then reduce
\eqref{signed} to a family of cutoff tests. The main distribution
passes the tests with room to spare when the cutoff is large.
Near the lower end of its support a small negative error is
possible. We bound that error and then add a second distribution
whose contribution is positive on the same scale.

\head{The two analytic estimates.}
We describe first how the two choices of mark lead to a
fourth power. Write $u,v$ for the total ordinary lengths of
the primes marked once and twice, respectively, outside $q$.
The weights $8/p,2/p$ and the restriction $p\equiv2\pmod3$
give limiting intensities $4\,dt/t$ and $dt/t$.
The respective densities on the range we use are proportional
to $u^3$ and $1$. At a given marked length $x=u+2v$, the
condition $u+v\le b$ leaves $0\le u\le\min(x,2b-x)$.
Integrating $u^3$ gives the fourth power below.
We justify this calculation in \eqref{eq:tent-limit}.

In the basic model a prime of logarithmic length \(t\)
occurring once in \(q\) gives the three shifts of
Section~\ref{overview:up}.
Their coefficients are those for quadratic interpolation at
\(4t/3\) using \(0,t,2t\). Reversing the order of the three
shifts interchanges the two operators below.
Write \(S_t f(x)=f(x-t)\), \(f_j(x)=(x_+)^j\), and
\[
 U_t=(-1+8S_t+2S_{2t})/9,\quad V_t=(2+8S_t-S_{2t})/9,
 \quad \Psi_b(x)=\min(x,2b-x)_+^4 .
\]
For a list \({\mathcal X}\) of positive lengths of sum \(s_0\le1\),
including the empty list, write \(U,V\) for the respective products.
Put \(z=w+2s_0\).
Set \(\kappa(t)=0\) below .38. On \(h/100\le t<(h+1)/100\)
put \(\kappa(t)=k_h/100\), including 1 in the last interval.
Take \(k_{38}=21,\ k_{39}=25\). The table gives the remaining integers in order from \(h=40\) through 99.
\[
\begin{array}{c|rrrrrrrrrr}
40\text{--}49&28&35&44&53&62&72&84&98&108&113\\
50\text{--}59&116&122&129&135&141&147&155&162&168&174\\
60\text{--}69&183&192&197&202&207&213&220&228&235&242\\
70\text{--}79&250&259&269&278&287&297&308&319&330&341\\
80\text{--}89&352&364&377&389&402&414&428&442&455&469\\
90\text{--}99&482&497&512&526&540&554&570&586&601&613
\end{array}
\]
Write \(d\nu(t)=\kappa(t)\,dt/(2t)\) on \((0,1]\).
Since each interval has mass at most \(k_h/(200h)\), summation gives
\[
 \nu([0,1])<1.11,\quad \nu([0,.40))<.03,\quad
 \nu([0,.60))<.24,\quad \nu([0,.74))<.49 .
\]
The reason for these choices is given in the long-length calculation
in Appendix~\ref{wing}.

Define
\begin{align}
 H_{\mathcal X}(w,b)&=(U\Psi_b)(z),\nonumber\\
 H^*_{\mathcal X}(w,b)&=H_{\mathcal X}(w,b)
    +\int H_{\mathcal X}(w-t,b-t)\,d\nu(t),\label{extra-test}\\
 \mathcal H_{\mathcal X}(w,b)&=H^*_{\mathcal X}(w,b)
    +\sum_{i:\,t_i\ge.38}\frac{\kappa(t_i)}{9}
               H_{\mathcal X\setminus\{t_i\}}(w+t_i,b).\nonumber
\end{align}
Here deleting a length removes just one occurrence. In the
probability law we will be free to insert one additional prime.
The integral represents choices outside the denominator. The
last sum, of at most two terms, represents the choices that
divide it.
Appendix~\ref{wing} proves, for \(w\ge .1705+.50(1-s_0),\ z\le 2.4\),
\begin{equation}\label{eq:tent-input}
 \mathcal H_{\mathcal X}(w,b)\ge 2\cdot10^{-12}
 \qquad\text{if}\qquad
              2b-w\ge .81-.51(1-s_0).
\end{equation}

For \(R(t)=(2+8e^{-t}-e^{-2t})/9\) put
\[
 D_{\mathcal X}(e)=\inf_{\lambda\ge0}
 e^{2\lambda e}\prod_{t\in{\mathcal X}}R(\min(\lambda t,5)).
\]
With \(z\ge T_0-1.50(1-s_0)\), put \(w=z-2s_0,\ y=2b-w\).
For \(z\le2.4,\ 0<y\le .811,\ y\le2e\), Appendices~\ref{wing} and~\ref{saddle} give
\begin{equation}\label{eq:low-edge}
 \mathcal H_{\mathcal X}(w,b)\ge-36\cdot10^{-45}\sqrt{D_{\mathcal X}(e)}.
\end{equation}
Indeed \eqref{low-full} uses
\(12\cdot10^{-45}\sqrt{E_{\mathcal X}(y)}\), where
\[
 E_{\mathcal X}(y)=\inf_{\lambda>0}
 \lambda^{-4}\exp(\lambda y)\prod_{t\in\mathcal X}R(\min(\lambda t,5)).
\]
For \(\lambda\ge1\), the expression inside this infimum is
bounded above by the corresponding expression defining
\(D_{\mathcal X}(e)\). For \(0\le\lambda<1\), the product is at
least \(\exp(-2s_0/3)\) by logarithmic convexity, whereas
\(E_{\mathcal X}(y)\le\exp(1)\) by taking \(\lambda=1\).
Hence \(E_{\mathcal X}(y)\le9D_{\mathcal X}(e)\).

\head{Reduction to cutoff tests.}
Let \(Y\) tend to infinity. In this section write
\(|n|=\log_Y n\) for the length of a positive integer. Call a
prime eligible if it exceeds \(P_0=\sqrt{\log Y}\) and is \(2\bmod3\).
For a finite nonnegative measure on products \(Z\) of eligible
primes write its signed test at an eligible product \(q\le Y\) as
\begin{equation}\label{eq:main-test}
   \mathbb E\big[g(-1)^{\Omega(q/g)}
                   \mathbf1_{\{|Z/g|\le b\}}\big],\qquad g=(q,Z).
\end{equation}
Here \(\Omega\) counts prime factors with multiplicity and
\(\mathbb E\) denotes integration against the measure, which
need not yet have mass one. Either endpoint convention is
permitted. Since \(D=Z/L\), the level sets of \(f(uD/g)\) are
exactly of this form, allowing also empty and full sets. We
return to general denominators after constructing the measure.

Our main measure, including the correction below, is
supported on \(a-\eta/2\le |Z|\le 2a\). Its signed test in the
units defined below is bounded absolutely and has a positive
uniform lower bound for \(b+|q|\ge a+.405\).

\head{The common normalization.}
Set \(C=10^8\), \(c=C-1\).
Choose \(\delta>0\) small after \(a,\eta\). Call eligible primes
of length at most \(\delta\) tiny. Write \(q=mP\), with \(m\)
the tiny part. For \(j\ge0\) write
\[
 p_j=\sum_{i=0}^j(-1)^{j-i}C^i,\quad
 B(q)=\prod_{p^j\parallel m}p_j\,
              9^{\omega_1(P)}10^{\Omega(P)-\omega_1(P)}
              (\log Y)^{\Omega(P)-\omega(P)},
\]
where \(\omega_1(P)\) counts the primes occurring exactly once
and \(\omega(P)\) counts all distinct prime factors.
Here \(p_j\ge c^j\) by \(p_0=1,p_1=c\) and
\(p_j=c p_{j-1}+C p_{j-2}\).
All comparisons of signed expectations will be made in units of
\(B(q)\). In particular, factors of the form \((1+O(1/c))^{\Omega(m)}\)
would be too costly.

\head{The main measure.}
Use independent exponents at eligible primes of length at most \(T\).
For a tiny prime \(p\), give exponent \(j\) probability
\((1-C/p)(C/p)^j\). Mark each occurrence independently with a
length \(t=|p|\) or \(2t\), with probabilities \(101/200,99/200\).
For all other primes give exponent \(j\) probability proportional to
\[
           10^j p^{-j} (\log Y)^{(j-1)_+}.
\]
A single occurrence receives length \(t,2t\) with probabilities
\(4/5,1/5\), respectively. When \(j\ge2\) every occurrence
receives length \(3t/2\). Let \(Z\) be the product, \(X\) the sum
of marked lengths. We use \(X\) to select products of suitable
size. Each marked length is between one and two times its
ordinary length, so \(X/2\le |Z|\le X\).
Weight this probability measure by \(\psi(X)\),
where \(\psi\) is smooth, nonnegative, of integral one and supported
on \([T-\eta,T]\). We leave the resulting measure unnormalized for
now. On its support
\[
             a-\eta/2\le |Z|\le T.
\]
The atom bound \(n\Pr(Z=n)\le Y^{o(1)}\) follows since at most \(T/\delta\) factors
are not tiny and \(\Omega(Z)\le T\log Y/\log P_0\).

\head{The local factors.}
Because the signs in \eqref{eq:main-test} alternate, the sum
of the absolute coefficients may grow with \(\Omega(q)\).
Instead, for a finite sum of translations in the marked length
variable we use the supremum of its Fourier multiplier as norm.
This lets us multiply arbitrarily many factors of norm at most
one without loss.
At a tiny prime write \(W=C(101S_t+99S_{2t})/200\) and
\(P_j=\sum_{i=0}^j(-1)^{j-i}W^i\).
Both \(W/C\) and \((W-1)/c\) are contractions. In fact on \(|z|=1\)
the difference between \((C-1)^2\) and
\(|C((1-\theta)z+\theta z^2)-1|^2\) equals
\[
 2C(1-\Re z)\{C\theta(1-\theta)-(1-\theta)-2\theta(1+\Re z)\},
\]
nonnegative for \(\theta=99/200\) and large \(C\), and also for
\(C=10,\theta=1/5\). Since
\(P_j=(W-1)P_{j-1}+W P_{j-2}\), each \(P_j/p_j\) is a contraction.

For a prime \(p^j\parallel q\), the factor \(g\) in the test cancels
the first \(j\) powers of \(1/p\) in the atom weights, and the sign
alternates until exponent \(j\). Thus its exact local factor,
after extracting the probability of exponent zero, is
\begin{equation}\label{eq:tiny-local}
        P_j+\sum_{k\ge1} p^{-k}W^{j+k} S'_{kt}
\end{equation}
for tiny \(p\). Here \(S'_u\) means a positive contribution \(u\)
to the residual length \(|Z/g|\), the argument of the cutoff.
The total mass of \eqref{eq:tiny-local} is
\(A_j=p_j+C^j\sum_{k\ge1}(C/p)^k\).
After division by \(A_j\) we may regard the factor as a random
choice of contractions \(P_j/p_j,(W/C)^{j+k}\) with their indicated
residual lengths. The product over tiny divisors of
\((1-C/p)A_j/p_j\) is bounded above and below by fixed positive
constants. Indeed each ratio is \(1+O_c(1/p)\), and
\(\sum_{p\mid q,\ p>P_0}1/p=O(1)\), by Mertens' theorem up to
\(\log Y\) and the bound \(\omega(q)=O(\log Y)\) above it.

For \(p^j\parallel P\) there are boundedly many possibilities
for \(j\), with bounds depending only on \(\delta\). If \(j=1\)
the terms of exponents 0 and 1, divided by 9, give
\((-1+8S_t+2S_{2t})/9\). If \(j\ge2\), division by
\(10^j(\log Y)^{j-1}\) leaves \(S_{3jt/2}\) from exponent \(j\).
In either case the discarded terms, including the error from the
normalizer, have total variation
\(O_\delta(1/\log Y+(\log Y)/Y^\delta)\).
To apply such estimates in the presence of many tiny factors,
write \(\psi(X)\) by Fourier inversion in \(X\), leaving the cutoff
in the residual length unchanged. Conditional on the choices
in \eqref{eq:tiny-local}, the remaining tiny multipliers have
modulus at most one. Integration against the absolutely integrable
transform of \(\psi\) thus costs a bounded factor.

\head{Replacing the tiny marks by a translation.}
The total extra residual length in \eqref{eq:tiny-local}
has expectation \(O_c(\sum_{p\mid q}t/p)=o(1)\). To see the last
estimate split at \(p=\log Y\) and use
\(\sum_{p\le\log Y}(\log p)/p=O(\log\log Y)\).
Write \(h_jt\) for the mean of the signed factor \(P_j/p_j\).
Summing its geometric coefficients gives
\[
        1.49j\le h_j\le 1.50j,\qquad h_j=1.495j+O_c(1).
\]
Indeed the numerator for \(h_j/1.495\) lies between
\(jC^j-(j-1)C^{j-1}\) and \(jC^j\), the denominator between
\(C^j-C^{j-1}\) and \(C^j\), and subtraction of \(j\) leaves
a geometric series with coefficients \(i-j\).
The absolute second moment about \(h_jt\), taken with total
variation, is \(O_c(jt^2)\). Conditional on the power \(W^i\)
the mark is a sum of \(i\) independent variables of variance
at most \(t^2\), and the absolute weights at \(i=j-l\) are
\(O_c(C^{-l})\). At frequency \(\xi\), Taylor's inequality therefore
allows this normalized factor to be replaced by translation by
\(h_jt\) with error \(O_c(\xi^2jt^2)\). The extra branches
\((W/C)^{j+k}\) have means differing from \(h_jt\) by
\(O_c((k+1)t)\) and variance \(O((j+k)t^2)\). Averaging over
the branches, using contraction to telescope and
\(\sum_{p^j\parallel m}jt^2\le\delta\), gives the translation by
\(\sum_{p^j\parallel m}h_jt\) with error
\(O_c(\xi^2\delta)+o_\xi(1)\) for each fixed frequency.
These estimates still hold after multiplication by the residual
cutoff. Indeed, conditional on the extra branches, the cutoff is
independent of the signed marks and has modulus at most one.

\head{The primes outside the denominator.}
Delete the primes dividing \(q\). For the remaining primes let
\(U,V\) denote the total ordinary lengths of the single and double
colours, respectively, so that their contributions to the two
variables are \(U+2V,U+V\). As \(Y\) tends to infinity and then
\(\delta\) to zero, their joint law converges, uniformly in \(q\),
to that of two independent Poisson sums of jumps on \((0,T]\)
of intensities \(4\,dt/t\) and \(dt/t\). These intensities come
from the weights \(8/p,2/p\) and the restriction to one of the
two nonzero classes modulo three. Indeed tiny primes have
expected total length \(O_c(\delta)+o(1)\) and prime factors of
multiplicity at least two above \(Y^\delta\) have total probability
\(O_\delta((\log Y)/Y^\delta)\). On the remaining primes the
log Laplace transform at \(v,w\ge0\) becomes
\[
   \sum_{Y^\delta<p\le Y^T,\ p\equiv2\ (3)}
       \frac{8(e^{-v t}-1)+2(e^{-w t}-1)}p+o(1)
   \ \longrightarrow\
   \int_0^T (4(e^{-vt}-1)+(e^{-wt}-1))\,\frac{dt}{t},
\]
by the prime number theorem modulo three. Omitting primes dividing
\(q\) costs \(o(1)\) by the preceding bound on \(\sum_{p\mid q}t/p\).
These statements about successive limits mean that the limsup of
the error as \(Y\to\infty\) tends to zero as \(\delta\downarrow0\).

For a sum of intensity \(k\,dt/t\) the distribution on \([0,T]\)
has density a positive constant times \(x^{k-1}\).
Indeed the largest jump equals \(T R\), with
\(\Pr(R\le r)=r^k\) for \(0\le r\le1\). Conditional on this jump
the other jumps have sum \(R Z'\) where \(Z'\) is an independent
copy of the original sum. Thus the law is that of \(R(T+Z')\).
In particular it has no atoms anywhere. For each fixed \(\xi\),
the integrals of \(e^{i\xi(U+2V)}\mathbf1_{U+V\le b}\) converge
uniformly in \(b\), by subdivision at marginal quantiles of
\(U+V\) and weak convergence. For the same reason the extra
residual lengths of mean \(o(1)\) may be dropped uniformly, for
either choice of endpoint. Integration against
\(|\widehat\psi(\xi)|\) now justifies all the replacements above
by dominated convergence.

In the limiting unmarked integral \(u=U,v=V\), the condition
\(\psi(u+2v+\text{shift})\ne0\) before taking signed combinations
restricts both coordinates to \([0,T]\), since every shift is
nonnegative. Changing variables to \(x=u+2v\) gives density under
the restriction \(u+v\le b\) proportional to
\[
 \int_0^{\min(x,2b-x)_+} u^3\,du
           = \tfrac14\min(x,2b-x)_+^4.
\]
Let \(s_*\) be the total ordinary length in \(q\) of tiny factors
and of nontiny prime powers with exponent at least two. They give
a total translation \(d_*\) with \(1.49s_*\le d_*\le1.50s_*\).
For the other factors write \(t_i\) for their lengths. Thus the
main signed expectation divided by \(B(q)\) is, after division also by
\(A=\prod_{p^j\parallel m}(1-C/p)A_j/p_j\), equal to
\begin{equation}\label{eq:tent-limit}
  K\int\psi(z)\left[
     \prod_i\frac{-1+8S_{t_i}+2S_{2t_i}}9\right]
   \min(x,2b-x)_+^4\big|_{x=z-d_*}\,dz
\end{equation}
plus an error tending uniformly to zero in the successive limits.
The signed expectation in these units is bounded absolutely for all
\(b\), directly by Fourier inversion in the shell variable before
passing to the limit.

Here \(K\) is the product of the two density coefficients divided
by eight. For intensity \(k\,dt/t\) the coefficient is
\(k\E(T+Z')^{-k}\), between \(k/((k+1)T)^k\) and \(k/T^k\) by
Jensen's inequality. Hence \(10^{-6}<K<1\).

\head{One additional prime.}
The extra prime has two effects. When it lies outside the
denominator, it uses some of both the marked length and the
cutoff. When it divides the denominator, the gcd absorbs its
entire contribution to the cutoff.
In addition to the main measure just analysed, take for each
eligible prime \(p\) of length \(.38\le t\le1\) the measure on
\(pZ\) with weight \((\kappa(t)/p)\psi(X+t)\), using the original
law before weighting. Sum these measures. No two additional primes
are chosen together. The support still satisfies the same length
bounds, since
\[
        (T+t-\eta)/2\le |pZ|\le T .
\]
The atom bound follows by summing over divisors of the atom.

If \(p\nmid q\), the test simply uses the original law with the
two arguments reduced by \(t\), namely the shell argument \(z-d_*\)
and the cutoff \(b\). If \(p\mid q\), we have identically
\[
   (q,pZ)=p(q/p,Z),\qquad
   \frac{pZ}{(q,pZ)}=\frac{Z}{(q/p,Z)} .
\]
This holds even when \(p\mid Z\). Thus the original test at \(q/p\)
applies with the shell shifted by \(t\) and no cost in the cutoff.
The normalizing factor \(A\) is unchanged. For \(p^j\parallel q\)
the coefficient in the common units is
\[
 \kappa(t)\frac{B(q/p)}{B(q)}=
 \kappa(t)\begin{cases}
  1/9 & j=1,\\
  9/(100\log Y)&j=2,\\
  1/(10\log Y)&j>2 .
 \end{cases}
\]
Only the first case contributes to the limit. Indeed the
normalized translated tests are uniformly bounded for fixed
\(\delta\), and at most two distinct prime divisors have length at least
.38. We take \(\delta<.38\).
Writing \(s=|q|\), let \({\mathcal X}\) consist of the \(t_i\)
in \eqref{eq:tent-limit}, so \(s_0=s-s_*\). The new expression for
the whole main test in units \(AB(q)\) is therefore
\begin{equation}\label{sum-shell}
 K\int\psi(z)\mathcal H_{\mathcal X}(z-d_*-2s_0,b)\,dz+o(1).
\end{equation}
Indeed \(\sum_p 1/p=O(1)\) on the additional range, and all
previous approximation errors are uniform under translation of
\(\psi\) by \(t\) in this range. In the Fourier argument this only
introduces a factor of modulus one. In the sum over \(p\nmid q\),
the prime number theorem modulo three gives the integral in
\eqref{extra-test}. For fixed \(\delta\) the number of translations
is bounded, so the integrands are uniformly bounded and piecewise Lipschitz on the fixed weight intervals
in \(t\) on this compact interval, independently of \(b,q\).
Here one can clip \(b\) above at \(T\). Omitting at most two
primes dividing \(q\) from this integral approximation costs
\(O_\delta(Y^{-.38})\).

\head{A common density factor.}
At this point divide the whole main measure, including its
additional-prime terms, by \(K\). This number depends only on
\(T\). In particular it depends on neither the denominator nor the
cutoff. By \eqref{sum-shell} this division removes the density
factor both from the positive bound and from the possible negative
error. Retaining the factor on just one side of that comparison
would require a much larger event in the auxiliary measure.
All estimates below for the main measure refer to this rescaling.

For \(b+s\ge a+.405\), use \(s=s_0+s_*\) and
\(1.49s_*\le d_*\le1.50s_*\) on the support of \(\psi\). Then
\[
 z-d_*\ge T_0-1.50(1-s_0),\qquad
 2b-z+d_*+2s_0\ge .81-.51s_*\ge .81-.51(1-s_0).
\]
Thus by \eqref{eq:tent-input} the main test divided by \(AB(q)\)
is at least \(2\cdot10^{-12}-o(1)\).
All errors in this section, unless specified otherwise, refer to
\(Y\to\infty\) followed by \(\delta\downarrow0\).

\head{Two bounds near the lower cutoff.}
Suppose now
\[
 a-\eta/2\le b+s\le a+.405,\qquad e=b+s-a+.000002,
 \qquad D_*=D_{\mathcal X}(e).
\]
Then \(y=2b-z+d_*+2s_0\le 2e<.811\).
If \(y\le0\) the integrand vanishes.
By \eqref{eq:low-edge} and \eqref{sum-shell} the normalized
main test is bounded below by
\begin{equation}\label{risk1}
              -36\cdot10^{-45}\sqrt{D_*}-o(1).
\end{equation}
The error in \eqref{risk1} tends to zero in two successive
limits. If \(D_*\) is very small, this gives no control relative
to \(\sqrt{D_*}\). A second bound will have an error tending to
zero with \(\delta\) fixed.

For fixed \(\delta\), drop the nontiny marked error terms as before,
at cost \(o_Y(1)\) uniformly, and keep all the other factors in
their original form. The absolute value in these units is at most
\begin{equation}\label{risk2}
                 C_\psi D_*+o_Y(1)
\end{equation}
with \(C_\psi\) independent of \(\delta\).
To see this, invert \(\psi(X)e^{-\lambda(X-T+\eta)}\) in the marked
coordinate for any \(\lambda\ge0\). Its Fourier integral norm is
\(O_\psi((1+\lambda)^2)\) by two integrations by parts.
The restoring exponential is bounded on the unmarked part by
the exponential of twice its ordinary length times \(\lambda\).
Conditional on the residual branches at tiny primes, each
normalized polynomial of degree \(2j\) in \(S_t\) is bounded on
the circle of radius \(e^{\lambda t}\) by \(e^{2j\lambda t}\),
by the maximum principle applied to its reversal. An extra \(k\)
costs \(e^{2k\lambda t}\) and uses up \(kt\) of the residual budget.
The same estimate for each simple nontiny mark gains the factor
\(R(\lambda t)\) by reversal and the circle maximum for \(V_t\)
in Appendix~\ref{wing}. The total bound is therefore
\[
 O_\psi((1+\lambda)^2)
  \exp(\lambda(2b+2s-T+\eta))
       \prod_{t\in{\mathcal X}} R(\lambda t).
\]
The gap \(2e-(2b+2s-T+\eta)=.000003\) absorbs the polynomial.
For an additional prime of length \(t\) we replace \(T\) by \(T-t\)
in the restoring factor, with unchanged inversion norm. If the prime
does not divide \(q\), the available \(b\) drops by \(t\).
For a simple factor dividing \(q\), the exact gcd identity lowers \(s\) by \(t\)
and removes one factor \(R(\lambda t)\ge2/9\).
Thus either case costs at most a further factor
\((9/2)e^{-\lambda t}\) before the already bounded weights.
The discarded nontiny terms are removed before tilting and their
summed error is still \(o_Y(1)\). Taking the infimum proves \eqref{risk2}.

\head{A lower tail with the same exponential weight.}
We now compare the possible error with an ordinary probability.
In the auxiliary distribution a length \(t\) will be lost with
probability \(1/3\). We can afford a total loss at most \(e\).
For independent indicators \(I_t\) of mean \(1/3\), one for each
occurrence in the list, we claim
\begin{equation}\label{berntail}
     \Pr\left(\sum_{t\in{\mathcal X}}tI_t\le e\right)
                   \ge 10^{-4}\sqrt{D_*}.
\end{equation}
Change their probabilities to \(p(x)=1/3-x/9\) for \(0\le x\le2\)
and zero for \(x>2\), at \(x=\lambda t\).
Increase \(\lambda\) from zero until the new mean of the sum
is at most \(e\). At a jump, switch tied coordinates off one at a
time. Thus either \(\lambda=0\) or the undershoot times \(\lambda\)
is at most \(2/9\). Both choices at \(x=2\) are allowed.

Under the new law the mean is at most the threshold, and the
probability of the event is at least \(1/56\).
Indeed the nonconstant centred sum, divided by its standard
deviation, has fourth moment at most \(3+81/8<14\) by independence,
since each nonzero variance of an indicator is at least \(8/81\).
For this standardized variable \(W\), interpolation gives
\(\E|W|\ge1/\sqrt{14}\). Apply Cauchy--Schwarz to
\(\E W_-=\E|W|/2\). A constant sum presents no problem.
By Cauchy--Schwarz on the likelihood ratio the original probability
is at least \(56^{-2}\prod (1+\tfrac92(p(x)-1/3)^2)^{-1}\).
For each coordinate
\[
 \log(1+\tfrac92(p(x)-1/3)^2)
      \le -\tfrac12\log R(\min(x,5))-xp(x).
\]
For \(x\le2\) use \(\log R(x)\le-2x/3+x^2/9\).
Indeed its derivative is \(-2/3+4(1-r)^2/(3(2+8r-r^2))\)
with \(r=e^{-x}\). The derivative comparison follows from
\(x\ge2(1-r)/(1+r)\) and \(r\ge e^{-2}>1/8\).
For the zero choice use \(R(2)<4/9\).
Multiplying and allowing the factor \(e^{-2/9}\) for the
undershoot gives \eqref{berntail}.

\head{An auxiliary colouring.}
Keep exactly the same probability law for the integer \(Z\)
before weighting. Give it two additive marks \(B',X'\).
A pair \((i,j)\) at a prime of length \(t\) contributes
\((it,jt)\). The following elementary choice is useful because
one projection cancels an identity operator and the joint
operator is still a contraction.

Use \(c'=C\) at tiny primes and \(c'=10\) elsewhere. Give one
occurrence weight \(c'-4\) at \((1,1)\) and weight \(8/3^j\)
at \((0,j)\) for \(j\ge1\). Denote the corresponding sum of
translations by \(W\). The total weight is \(c'\), so divide by \(c'\) to obtain
probabilities. On the second coordinate the terms of first
mark zero have generating function
\[
 \mathcal P(z)=\frac{8z}{3-z},\qquad
 \frac{\mathcal P(z)-1}{3}=\frac{3z-1}{3-z}.
\]
The last quotient has modulus one on the unit circle. This
explains the choice of a geometric law. In particular
\((W-1)/(c'-1)\) is a contraction, since the translation at
\((1,1)\) contributes at most \(c'-4\) to the numerator norm.
The second mark has unbounded support. At any fixed exponent
the signed measures below have finite total variation and finite
absolute first moment, by the geometric decay and finite convolution.

At tiny primes colour independently at each occurrence.
At a nontiny prime use unnormalized mark measures \(W_0=1\),
\(W_1=W\) and, for \(j\ge2\),
\[
 W_j=\mathcal P_t W_{j-1}+
       (w_j-4w_{j-1})S_{(jt,jt)},\qquad
 w_j=10^j(\log Y)^{(j-1)_+}.
\]
Here \(\mathcal P_t\) is the sum of the translations with first mark zero
and the displayed weights, \(S\) translates by a pair, and the law at
exponent \(j\) is \(W_j/w_j\). This choice preserves
\[
      B'\le |Z|\le X'.
\]
Weight the law by
\[
         \mathbf1_{\{B'\ge a-.000013\}}\,(T-X')_+ .
\]
The first condition enforces the lower bound on the size of
\(Z\). The linear taper enforces the upper bound while allowing
us to estimate the signed contribution from the mean of \(X'\).

After fixing the residual lengths and first marks in the signed
test, the second marks are mixtures of signed laws of mass one.
Each has nonnegative support and Fourier multiplier of modulus at
most one. More precisely, let \(l=|Z/g|+s\), with \(s=|q|\).
Think of \(l\) as a length available for colouring, including a
slot for each prime in \(q\) even if it is absent from \(Z\).
An ordinary factor of length \(t\) uses either the full first
mark and second mark \(t\), or first mark zero and second mark
of law \(\mathcal P_t/4\). In a signed term \(W-1\) replace the latter
by \((\mathcal P_t-1)/3\), using respective masses \(c'-4,3\).
The respective means are \(3t/2\) and \(2t\), since
\(\mathcal P'(1)=6\). The latter law acts by a contraction.
For a tiny prime the recurrence for \(P_j\) in the main construction
decomposes its alternating sum into positive combinations of
products of \(W-1\) and \(W\). In the term \(W P_{j-2}\) one
unused slot gets both marks zero. For nontiny factors use
\[
 W_j-W_{j-1}=(\mathcal P_t-1)W_{j-1}+(w_j-4w_{j-1})S_{(jt,jt)}
\]
for \(j\ge2\) and pair the alternating terms from the top down,
again giving zero marks to unused slots. Extra powers above the
exponent in \(q\) have positive sign and use their ordinary laws.
These decompositions only fix nonnegative mixture coefficients,
leaving any signs inside the indicated contractions.
Thus the conditional signed mean \(m'\) of the second mark satisfies
\[
                   m'\le B'+2(l-B').
\]
For each such signed law, with multiplier
\(\phi(\xi)=\E\exp(i\xi X')\), the signed expectation satisfies
\[
 \frac{T-m'}{2}\le\E(T-X')_+\le T .
\]
For the lower bound use \(2x_+=x+|x|\) and the identity
\[
 \E|T-X'|=\frac2\pi\int_0^\infty
 \frac{1-\Re(\exp(-i\xi T)\phi(\xi))}{\xi^2}\,d\xi\ge0.
\]
The finite absolute first moment justifies the interchange.
For the absolute upper bound note that for \(x\le T\),
\((x)_+=(\mathbf1_{[0,T]}*\mathbf1_{[0,T]})(x)\). Apply this at
\(x=T-X'\) and use \(|\phi|\le1\) and Plancherel.
If \(b+s\le a+.405\) and the lower cutoff holds, then \(l\le b+s\)
and
\[
             T-m'\ge a-2(.405)-.000013>.27 .
\]
Consequently the auxiliary test is exactly nonnegative in this
range and each admitted conditional law contributes at least .10
times its mass. For all cutoffs the upper bound on the absolute
value is \(T+o_Y(1)\) in units of \(AB(q)\), by the same ramp
contraction. Indeed the total mixture mass before restrictions
equals one in these units up to \(o_Y(1)\), since the integer law
is unchanged and the nontiny normalizers are asymptotically exact.

\head{The compensating probability.}
In the range of \eqref{risk1}, the auxiliary test in units of
\(AB(q)\) is at least
\begin{equation}\label{auxgain}
                 5\cdot10^{-29}\sqrt{D_*}-o_Y(1)
\end{equation}
for all sufficiently small fixed \(\delta\). Here it matters
that the last error tends to zero with \(\delta\) held fixed.
Keep the leading nontiny factors at cost \(o_Y(1)\).
In the \(B'\) projection these are probability measures.
Repeated factors give their full length. Each simple factor
loses its length with probability \(1/3\), independently.
By \eqref{berntail} their total loss is at most \(e\) with
probability at least \(10^{-4}\sqrt{D_*}\).

For the tiny primes, with probability at least \(1/2\), extra
residual length is at most .000001 and the loss relative to the
tiny length in \(q\) is at most .000001. Indeed the former has
mean \(o_Y(1)\). In the first-mark projection of \(P_j/p_j\) the expected
loss from \(jt\) is at most
\[
 t\sum_{i=0}^j\frac{C^i}{p_j}(j-i+4i/C)
                 \le 7jt/C .
\]
The loss here is nonnegative. On an extra branch one may
ignore all extra marks, giving the bound \(4jt/C\) on the
expected positive part. Summing and applying Markov's inequality
bounds the probability of excessive loss by \(7\cdot10^6/C=.07\).

Finally on primes outside \(q\) request ordinary lengths \(u,v\)
of the two classes \(i=1,0\) in the ranges
\[
    a-s+e-.000011\le u\le a-s+e-.000008,\qquad 0\le v\le .000003,
\]
counting only single occurrences above \(Y^\delta\).
Require no repetitions there and total tiny length outside
\(q\) at most .000001. These events together have probability
at least \(2\cdot10^{-23}\), uniformly for small fixed \(\delta\)
and then large \(Y\). Indeed the same limit argument as for
\eqref{eq:tent-limit} gives independent intensities \(3,2\).
The limiting probability is at least
\[
       \frac{3(.085)^2(.000003)}{(4T)^3}
              \left(\frac{.000003}{3T}\right)^2> 2.09\cdot10^{-23}.
\]
The tiny length has mean \(O_C(\delta)+o_Y(1)\).
These choices give
\[
 \begin{gathered}
 |Z/g|\le a-s+e-.000008+.000003+.000001+.000001<b,\\
 B'\ge a-.000011-.000001>a-.000013 .
 \end{gathered}
\]
Multiplying these three probabilities and the factor .10 proves \eqref{auxgain}.

\head{Combining the two measures.}
Add \(2\cdot10^{-13}\) times the auxiliary measure to the main measure.
The leading constant in \eqref{auxgain} then becomes \(10^{-41}\),
larger than the coefficient \(36\cdot10^{-45}\) in \eqref{risk1}.
For \(b+s\ge a+.405\) the normalized test is strictly positive
by the bounds \(2\cdot10^{-12}-o(1)\) and \(T+o_Y(1)\).
Below $a-\eta/2$ the main measure contributes zero and the
auxiliary test is nonnegative.

In the intermediate range we choose $d_0$ first, then $\delta$,
and finally $Y$. Fix $d_0>0$ with $C_\psi\sqrt{d_0}<10^{-45}$.
When $D_*\ge d_0$, the gain left by \eqref{auxgain} after
\eqref{risk1} is at least
$(10^{-41}-36\cdot10^{-45})\sqrt{d_0}$ before the limiting
errors. Take $\delta$ small and $Y$ large to absorb these errors.
When $D_*<d_0$, use \eqref{risk2} instead. Its main term is
at most $10^{-45}\sqrt{D_*}$, and its error tends to zero with
$\delta$ fixed. Since the list has at most $1/\delta$ entries,
$D_*\ge(2/9)^{1/\delta}$. Increasing $Y$ now gives a uniform
positive lower bound in both cases.
At \(q=1,\ b=\infty\) we see that the total mass is bounded
above and below by positive constants. Normalize to a probability.

\head{All denominators.}
Multiply the resulting integer independently by \(D_0\), the
product of primes \(p\le P_0,\ p\equiv2\bmod3\), each included
independently with probability \(1/(p+1)\). This costs
\(D_0\le Y^{o(1)}\) and preserves the atom bound by the divisor
bound. Continue to write \(Z\) for the result. For \(q\le Y\)
a factor three gives zero, and primes \(1\bmod3\) may be deleted
from \(q\) in the test before dividing by \(q\). A small prime
\(2\bmod3\) in \(q\) cancels exactly, since including it
multiplies \(g\) by \(p\), reverses the sign and leaves \(Z/g\)
unchanged. Otherwise condition on \(D_0\).
The remaining tests are the prefixes already proved, with a
shift of \(\log_Y D_0=o(1)\) in the cutoff. By layer cake this
proves the assertion for nonincreasing functions. For the strict
assertion, all level sets with levels in \((0,f(0)/2)\) include
the prefix before multiplication by \(D_0\) up to \(b=a+.084\).
The intermediate range also gives a fixed positive bound here,
since \(\delta\) has already been fixed. Each such level has a uniform
positive lower bound since \(A\gg1\) and
\(B(q)\ge1\). For \(q>Y\), the atom bound gives
\(\E g\le\sum_{r\mid q}r\Pr(r\mid Z)\le \tau(q)Y^{o(1)}\)
by summing a harmonic series. Dividing by \(q\) and using
\(\tau(q)=q^{o(1)}\) gives \(Y^{-1+o(1)}\) uniformly in \(q>Y\).
This proves Proposition~\ref{law}.
\hfill\(\square\)

\section{From a rational grid to integer progressions}\label{integertransfer}
We now return to a general step \(z=DL\). On a progression of
length about \(T/L\), the displacement caused by an error
\(\eta\) in the angle is of order \(|\eta|TD\). If the rational
part is \(a/q\), the grid spacing is \(g/q\), with \(g=(q,z)\).
Their ratio is precisely the argument of \(f\) in
\eqref{retain-grid}. The point is to use the \emph{same} fraction
\(a/q\) for all steps, so that we can average by \eqref{signed}.

\begin{lemma}[Integer transfer by spacing of reduced fractions]\label{gausslaw}
Let \(I=[1/3,2/3)\), let \(\chi\) be the nonprincipal character
modulo three, and let \(A,\kappa,\delta\) be fixed with
\(\kappa\ge0,\ \delta>0\). Suppose \(D,L\) are positive real random variables with
\(z=DL\le J^A\) integral, with \(m\Pr(z=m)\le J^{\kappa+o(1)}\).
Assume, for every positive integer \(q\), every \(u\ge0\) and every
nonincreasing \(f:[0,\infty)\to[0,1]\), that
\[
  \mathbb E\left[\frac{g}{q}\chi(q/g)f(uD/g)\right]\ge-O(J^{-1}),
  \qquad g=(q,z).
\]
Take \(T>0\) with \(b=T/L\ge b_*=J^{1+\kappa+\delta}\) on the support.
Draw \(G\) independently with density proportional to \(x^2e^{-x^2/2}\)
on \([J^{-1/3},\log J]\), then draw \(n\) uniformly from
\(\{1,\ldots,\lfloor bG\rfloor\}\). Uniformly in \(\theta\),
\[
                   \Pr(nz\theta\bmod1\in I)\le1/3+O(J^{-1}).
\]
More precisely, let \(a/q\) be nearest to \(\theta\) among reduced
fractions of denominator at most \(J^{1+\kappa+\delta/2}\), and
put \(\eta=\theta-a/q\). With \(f(t)=1/3-\Pr(tX\bmod1\in I)\)
for a standard normal \(X\), one has
\begin{equation}\label{retain-grid}
 \Pr(nz\theta\bmod1\in I)
 \le\frac13-\E\left[\frac{g}{q}\chi(q/g)
                    f(q|\eta|TD/g)\right]+O(J^{-1}).
\end{equation}
No independence between \(D,L\) is needed.
\end{lemma}
\begin{proof}
\emph{The ideal grid.}
Let \(X\) be standard normal with density \(\varphi\).
The deficit \(f(t)=1/3-\Pr(tX\bmod1\in I)\) decreases from \(1/3\)
to zero. Indeed the wrapped normal density \(K_v\) at variance \(v>0\)
decreases on \([0,1/2]\) by Jacobi's triple product, whose variable
factors are \(1+2r^{2j-1}\cos(2\pi x)+r^{4j-2}\) with
\(r=e^{-2\pi^2v}\). The heat equation gives
\(\partial_v\int_I K_v=-K'_v(1/3)\ge0\).
If \(V\) is uniform modulo \(q\) and \((a,q)=1\), then the deficit of
\[
                     azV/q+\eta zb|X|\pmod1
\]
conditional on \(D,L\) equals
\((g/q)\chi(q/g) f(q|\eta|TD/g)\).
Indeed a uniform \(m\)-grid translated by \(y\) has deficit
\(\chi(m)(1/3-\mathbf1_I(my))/m\), by counting integers in
\([m/3-my,2m/3-my)\). Use \(m=q/g\) and symmetry at nonzero drift.
Thus the assumed signed estimate bounds the average probability
of the ideal test by \(1/3+O(J^{-1})\). It remains to compare
this grid with the actual progression.

\smallskip\noindent\emph{A discrete Gaussian.}
The choice of \(G\) makes the initial segment approximate a
half-normal law. Given \(D,L\), use the signed integer \(Y\) with
masses proportional
to \(b^{-1}\varphi(j/b)\). Its absolute value differs in total
variation from \(n\) by \(O(J^{-1})\). Before truncation, a uniform
point of \([0,G]\) has density \(H=2\varphi\) on the positive half-line,
by integration. The discarded tails cost \(O(J^{-1})\), rounding up
the point in \([0,bG]\) costs \(O(\mathbb E(1/G)/b)=O(1/b)\)
relative to an integer prefix, and the decreasing density has total
Riemann sum error \(O(1/b)\). For any angle, replacing \(|Y|\) by
\(Y\) in the half-open test costs \(O(1/b)\). Only opposite endpoint
classes can differ, and their positive masses differ by \(O(1/b)\)
by interlacing and monotonicity. This holds for either half-open
convention. Poisson summation gives, uniformly in \(t\),
\[
 \mathbb E(e^{2\pi i tY}\mid D,L)
   =e^{-2\pi^2 b^2\|t\|^2}+O(e^{-c b^2}).
\]

Set \(Q=J^{1+\kappa+\delta/2}\) and choose a nearest rational
\(a/q\) to \(\theta\) with \(q\le Q\), reduced. Put
\(\eta=\theta-a/q,\ \gamma=|\eta|zb,\ m=q/g\).
\smallskip\noindent\emph{Drift at most one grid spacing.}
Suppose \(m\gamma\le1\). For the pure rational part the
discrete law of \(azY/q\) is uniform on the \(m\)-grid up to
\(O(m e^{-c(b/m)^2})\) by finite Fourier inversion. This settles
zero drift. Otherwise in the residue \(j\bmod m\), write
\(y_j=azj/q\bmod1,\ \sigma=\operatorname{sgn}\eta\), and subtract
the limiting rational test to form
\[
           u_j(x)=\mathbf1_I(y_j+\sigma\gamma x)
                      -\mathbf1_I(y_j+\sigma 0^+),\qquad x>0 .
\]
The subtracted test uses \(I\) for positive drift and
\((1/3,2/3]\) for negative drift. The two grids give the same count
by reflection. The corrections for \(|Y|\) and for the ideal law
are, respectively,
\[
 \frac1b\sum_{j\bmod m}\sum_{\substack{n>0\\n\equiv j\bmod m}}
       H(n/b)u_j(n/b)+O(1/b),\qquad
 \frac1m\sum_{j\bmod m}\int_0^\infty H(x)u_j(x)\,dx .
\]
The error between the discrete and continuous drift corrections is
at most \(O(1/b)+b^{-1}\sum_j\operatorname{Var}(H u_j)\), by the
Riemann sum estimate on meshes of spacing \(m/b\), extending by zero
to \(x\le0\). Here \(\operatorname{Var}\) denotes total variation.
At each \(x\) only \(O(1+m\gamma x)\) residues can have crossed
an endpoint, so variation of the density costs
\(O(\int_0^\infty(1+m\gamma x)(-H'(x))\,dx)=O(1)\).
For each endpoint the jump locations across all residues have spacing
\(1/(m\gamma)\), hence total \(H\)-weight \(O(1+m\gamma)=O(1)\).
The comparison therefore costs \(O(1/b)\).

\smallskip\noindent\emph{Larger drift.}
When \(m\gamma>1\) use signed normals in both laws. The ideal
periodized density is bounded by an absolute constant, since its
nonconstant coefficients are zero off multiples of \(m\) and on
\(km\) are \(e^{-2\pi^2(km\gamma)^2}\). Apply the degree
\(\lfloor J\rfloor\) Selberg interval majorant \cite{vaaler} to the discrete law.
Its integral excess against the ideal density is \(O(J^{-1})\)
and the Fourier weights are \(O(1/l)\) for \(1\le l\le J\).
At \(v=lz\), the two coefficients to compare are, up to
\(O(e^{-cb^2})\),
\[
            e^{-2\pi^2 b^2\|v\theta\|^2},\qquad
            \mathbf1_{q\mid v}e^{-2\pi^2 b^2(v\eta)^2}.
\]
If \(\|v\theta\|>\log J/b\) both are negligible.
Otherwise reduce the nearest numerator divided by \(v\) to \(r/s\).
If \(s\le Q\), the choice of \(a/q\) gives \(|v\eta|\le\|v\theta\|\),
so \(\|va/q\|\le2\log J/b<1/q\). Hence \(q\mid v\), and the
two coefficients agree.

An error is therefore possible only when a second, larger
denominator approximates \(\theta\) very closely. We bound the
total mass of the affected indices, using the atom bound for
\(z\). Fix dyadic \(V_0\le v<2V_0,\ S\le s<2S\), with
\(S>Q/2\). The reduced fractions lie within
\((\log J)/(b_* V_0)\) of \(\theta\) and are \(1/(4S^2)\)-separated.
Each accounts for \(O(V_0/S)\) multiples. Thus the proportion of
possible indices \(v\) is
\[
 O\left(\frac1S+\frac{S\log J}{b_*V_0}\right)=O(Q^{-1}).
\]
The total weight at \(v\) is
\(\sum_{l\mid v,\ l\le J}\Pr(z=v/l)/l\le J^{\kappa+o(1)}/V_0\)
by the divisor bound. Summing over \(O_A(\log^2 J)\) boxes costs
\(J^{\kappa+o(1)}/Q=o(1/J)\). This proves \eqref{retain-grid} with one and the same ideal law
and hence the assertion.
\end{proof}

\section{Four extremal sets on the two endpoint classes}\label{sec:templates}
Near a rational angle the two ends of \(I\) can each contain a
whole residue class of a progression. After division by a common
factor, these are the two nonzero classes modulo three. A
sum-free set may use points of both classes. We shall control
its size by balancing the counts on just four explicit sets.

On \(W_m=[3m]\setminus3\mathbb Z\) take as templates the two individual
classes modulo three, the odd elements, and the elements above \(3m/2\).
Each is sum-free and has \(m\) elements.

\begin{lemma}[Four templates]\label{robustfour}
There is an absolute \(\epsilon>0\) with the following property.
Let \(3m\le H\) and let \(Z_-\subseteq Z_+\subseteq W_m\) be coupled
Bernoulli samples of rates \(p_-\ge(1-\epsilon)p\) and \(p>0\),
respectively, with independent pairs across sites. For any fixed
\(A>0\), except with probability \(O_A(H^{-A})\),
simultaneously for every \(Z_-\subseteq Z\subseteq Z_+\),
\[
 \alpha(Z)\le\max_T|Z\cap T|+O_A\big(p^{-8}\log^8(2H)\big).
\]
\end{lemma}
\begin{proof}
\emph{Coarse location.}
We first verify that if \(C\subseteq W_m\) has \(o(m^2)\) Schur triples
and \(|C|\ge m-o(m)\), then \(|C\triangle T|=o(m)\) for some template.
Use signed representatives \(x=|3i+1|\), \(-m\le i<m\), and let \(B\)
be the index set of \(C\). A triple \(i+j+k=-1\) gives a Schur triple
of absolute values, including repeated entries. The multiplicity is
bounded. In the prime group of order \(P\) just above \(3m\), this
equation modulo \(P\) is still the integer equation, and \(P\sim3m\)
by the prime number theorem.

Apply the Fourier limit argument of Proposition~\ref{rigid} to \(1_B\),
recording also frequency \(1\) and the image \(v\) of \(-1\).
The limit is \(0\le f\le1\) of mass at least \(1/3\) on a compact
connected group, with
\(\int f(x)f(y)f(v-x-y)\,dx\,dy=0\).
Indeed the Fourier tails have the same Parseval bound \(r^{-1/2}\)
off the first \(r\) frequencies, the translation introducing only
unit factors. For \(S=\{f>0\}\), the positive convolution support
of \(1_S*1_S\) misses \(v-S\) up to null sets. By
\cite[Corollary~1.2 and Theorem~1.5]{tao} it follows first that
\(2|S|\le1-|S|\), whence \(|S|=1/3\) and \(f=1_S\), and then that
\(S\) is the inverse image of a third arc by a character, up to null
sets. As in Proposition~\ref{rigid}, Parseval leaves finitely many
approximating characters, so one can pass to the exact arc.
Testing weak convergence on this continuity set and lifting its
nonzero frequency, we get
\[
 |B\triangle Q|=o(m),\qquad Q=a+d[0,n-1]\pmod P,\qquad n\sim P/3 .
\]

Here is why only four possibilities remain. In coordinates divided
by \(P\) the limiting support of \(Q\) lies in \([-1/3,1/3]\).
Some fixed \(k>0\) has \(kd=b\bmod P\) with a fixed nonzero integer
\(b\) along a subsequence. Otherwise all nonconstant Fourier
coefficients of the uniform measures on \(Q\) tend to zero by the
geometric sum bound, contradicting this support. Cancel common
factors and reverse if needed so \(b>0\). Separating progression
indices modulo \(k\) gives \(k\) limiting arcs of length \(b/(3k)\)
with equally spaced starts. Indeed \(kd=b+jP\), \((j,k)=1\), and
each subsequence advances by \(b/P\) for \(n/k+O(1)\) terms.
The largest gap therefore has length \((3-b)_+/(3k)\ge1/3\).
Thus \(b+k\le3\), leaving three cases.
For \(d=1\) the limiting arc of length \(1/3\) cannot contain zero
in its interior, since a centred interval of length \(\gg m\)
contains \(\gg m^2\) triples of sum \(-1\) and \(o(m)\) deletions
destroy only \(o(m^2)\) triples. This gives the two sign halves.
For \(d=2\) the progression lifts to a parity class across
\([-m+o(m),m+o(m)]\), since the limiting arc fills the entire
allowed interval. Odd indices are impossible by the same triple
count using odd \(i,j\in[1,m/10]\), so we get the odd labels.
For \(2d=1\bmod P\) the two half-spaced arcs must be
\([-1/3,-1/6]\) and \([1/6,1/3]\). The two subsequences have
integer step one, giving the upper-half template up to \(o(m)\)
points. This subsequence argument proves the coarse assertion.

Put \(u_0=p^{-8}\log^8(2H)\). We can assume \(m\ge u_0\).
For any fixed \(\eta>0\), by taking \(\epsilon\) sufficiently small,
every maximizer \(F\) on every intermediate sample then satisfies
\(|F\setminus T|\le\eta pm\) for some \(T\), with the stated probability.
Indeed, apply Lemma~\ref{graph} on \(W_m\) at threshold
\(\lfloor m/\log(2H)\rfloor\). The log family size and the discarded
set sizes are \(O(\sqrt m\log^2(2H))=o(pm)\). Each candidate \(C\)
has \(o(m^2)\) triples. By Chernoff, counts of \(Z_+\) on every \(C\)
and \(C\setminus T\), and of \(Z_-\) on each template, differ from
their means by at most \(\epsilon pm\) simultaneously. Thus
\(|F|\ge(1-2\epsilon)pm\) gives \(|C|\ge(1-4\epsilon)m\).
The coarse assertion, in its fixed-accuracy form, gives
\(|C\setminus T|\le\eta m/2\) for small enough \(\epsilon\).
The count on this difference proves the claim.

\smallskip\noindent\emph{Counting the omissions forced by exceptions.}
To improve the coarse estimate, we associate omissions inside
\(T\) with the selected points outside \(T\). We use separate
colours for two ways of forcing an omission, to avoid double
counting.
For each template separately, colour sites of \(T\cap Z_-\) red,
blue or unused with independent extra randomness so that red and
blue have unconditional probabilities \(3p/4,p/5\) and are disjoint.
We use \(\epsilon<1/100\). Split possible exceptions into the blocks
below of scale \(u\). Each block has \(O(u)\) sites. We discard
scales \(u<u_0\), at total cost \(O(u_0)\). The geometry will give
two arguments according to the number \(k\) of selected
exceptions in a block.

In a dense block, the exceptions have integer coordinates in an
interval of length \(O(u)\). Their pairwise sums, up to a fixed
translation, are forbidden template sites. In a sparse block,
each exception forbids \(\gg u\) pairs of distinct template sites
in intervals of size \(O(u)\), forming a graph of bounded degree.
Each pair belongs to one of a bounded number of equations
\(y=\pm x\pm a+c\), where \(a\) is the exception and \(x,y\) are
template coordinates, with a constant shift per equation.

In each coordinate domain for the exceptions, red targets and blue
witnesses, all Fourier coefficients of the corresponding centred
indicators of \(Z_+\), red or blue, have unnormalized magnitude
\(O_A(\sqrt{u\log(2H)})=:D_u\), by Hoeffding and a polynomial union
bound. Use a cyclic group of size \(100H\), extending by zero.
Consequently, for arbitrary source sets \(S,V\), the error in
counting sampled outputs \(\pm S\pm V+c\) with multiplicity is at
most \(D_u\sqrt{|S||V|}\), by Fourier inversion and Cauchy--Schwarz.
The mean counts only outputs in the stated domain.

Fix a small absolute \(\delta>0\). If \(k\ge\delta pu\), use the sums of
exceptions. Take the smallest \(l=\lceil u^{2/3}\rceil\) selected
coordinates as \(S\) and all but the largest \(l\) as \(V\).
For the set \(W\) of red outputs of these sums, counting forwards
and then counting backwards using that \(V\) belongs to the upper
sample gives
\[
 \tfrac34p\,l|V|-D_u\sqrt{l|V|}
       \le p\,l|W|+D_u\sqrt{l|W|}.
\]
Reverse both orders to obtain disjoint outputs, since the two
sumsets lie strictly on opposite sides of the sum of the \(l\)-th
smallest and \(l\)-th largest coordinates. Thus at least
\(3k/2-O_A(p^{-1}u^{2/3}\sqrt{\log(2H)})>k\) red sites are missing
from \(F\). Here and below \(u\ge u_0\) makes the errors negligible.

If \(0<k<\delta pu\), use the forbidden pairs. Each exception has
\(\gg p^2u\) blue pairs simultaneously, by taking a matching of
size \(\gg u\) in its graph and applying Chernoff. If \(W\) consists
of the missing blue points in this block's witness domains, every
blue pair hits \(W\). Count all pairs with multiplicity over the
\(k\) exceptions, starting at a vertex of \(W\) and applying the
Fourier bound to the other vertex. This gives
\[
 p^2uk\ll pk|W|+D_u\sqrt{k|W|}.
\]
If \(|W|\le10k\) the right side is
\(O(\delta p^2uk)+o(p^2uk)\), impossible for a sufficiently small
absolute \(\delta\). All estimates hold with failure \(O_A(H^{-A})\)
after union over the blocks and sites, without conditioning on \(F\).

\smallskip\noindent\emph{The blocks.}
Write \(X_i=3i+1,Y_i=3i+2\), \(0\le i<m\), and \(h_X=0,h_Y=1\).
Two labels of class \(P\) add to the opposite class \(Q\) at index
\(i+j+h_P\) if in range. Use dyadic depths \([u,2u)\), starting
at \(u=1\) and ignoring depth zero.

For a single-class template \(Q\), use depth \(a=i\) on \(P\).
Sum indices lie in \([2u+h_P,4u-2+h_P]\). Blue pairs in \(Q\)
have indices \(j,a-j-h_Q\), \(u/4\le j\le u/3\), both in \([u/4,2u]\).

For the upper half the cuts are \(c_X=\lceil m/2\rceil\),
\(c_Y=\lfloor m/2\rfloor\). Use separate blocks for each \(P\)
with depth \(a=c_P-i\). Measure outputs in \(Q\) from the top,
at distance \(m-1-j\). Red sums now have distances
\(a+a'+\gamma_P\), where \(\gamma_P=m-1-2c_P-h_P\in\{-2,-1\}\).
Blue pairs join \(P\) at index \(c_P+t\) to \(Q\) at top distance
\(a-t+\gamma_P\), \(u/4\le t\le u/2\).
The latter site has index \(i+c_P+t+h_P\ge c_Q\) and top distance
in \([u/4,2u]\). All blue pairs in either construction are valid
for large \(u\) and give matchings of size \(\gg u\) per exception.
Red outputs are valid whenever \(8u+8\le m\), which holds for
\(k\ge\delta pu\) by coarse location with \(\eta<\delta/20\).
Their intervals are disjoint across dyadic scales, and across
classes in the upper-half case. Each blue site occurs in at most
ten blocks, since each of its possible distances from a cut or
from the top lies in \([u/4,2u]\) for at most four dyadic scales.

For the odd template all even exceptions form one block \(u=m\),
necessarily sparse. If \(a\le3m/2\), take odd \(j\le3m/2\) with
\(j\equiv a\bmod3\), using \(j,j+a\). Otherwise take odd
\(j\in[a/4,a/3]\) with \(j\equiv2a\bmod3\), using \(j,a-j\).
These pairs have degree at most two and there are \(\gg m\)
of them for each \(a\).

The red omissions from different blocks are disjoint.
A blue omission can occur in at most ten blocks, and each
sparse block forces more than ten omissions per exception.
Since the colours are disjoint and all omitted sites belong to
\(Z_-\), we have \(|F\setminus T|\le |(Z\cap T)\setminus F|+O(u_0)\). This proves
the bound simultaneously for
all intermediate samples.
\end{proof}

\section{A quantitative deficit at short denominators}\label{sec:newshort}

We now choose the parameters of the example. The aim is a
distribution \(\nu\) on short progressions whose mass in every
rotated middle third is at most \(1/3+o(1/J)\), with an explicit
saving near rational angles. We first obtain the saving for a
single random progression in \eqref{eq:population}. Then we
replace the distribution by a finite list, keeping the saving
and controlling the number of progressions of each size.

\head{Choosing the scales.}
Use Proposition~\ref{law} with
\[
 \begin{gathered}
 N=J^d,\quad d=269/129,\quad Y=J^{1+\vartheta},\quad \vartheta=10^{-6},\\
 B=J^b,\quad b=d+.000014,\quad H=\lceil J^h\rceil,\quad h=2d-1-.000001.
 \end{gathered}
\]
Write \(t=1.085252(1+\vartheta)\), so \(D\le J^{t+o(1)}\)
and \(L=J^t\) deterministically. From now on reuse \(a\) for
the row exponent. We have
\begin{equation}\label{eq:range}
 \begin{gathered}
 d>2,\qquad d<b,\qquad 1<a:=b-t<d-1,\\
 b+t<h<2d-1,\qquad t>1,\qquad
 b-d>.000013(1+\vartheta).
 \end{gathered}
\end{equation}
For instance \(a>1.00003\) and \(h-b-t>.000003\).
The strict assertion in Proposition~\ref{law} for the Gaussian
deficit of Section~\ref{integertransfer} gives, for
\(q_1\le J\) prime to all primes \(\le P_0\), \(0\le u\le J^{-.0852}\),
\begin{equation}\label{eq:strict-law}
 \E\big[g_1\chi(q_1/g_1)f(uD/g_1)\big]\ge c_{\rm ar}>0,\qquad
 g_1=(q_1,DL).
\end{equation}

\head{An auxiliary factor for the small primes.}
Proposition~\ref{law} gives a strict deficit only after the
small prime divisors have been removed. We multiply the step
by an independent integer \(V\) and divide the length by the
same amount. This keeps the drift unchanged. With probability
of order \(1/v_0\), the small part \(v_0\) of the denominator
divides \(V\). The new denominator is then smaller by a factor
of at least \(v_0\), compensating for this probability.

Fix \(\epsilon=\vartheta/100\). In particular \(a>(1+2\epsilon)(1+\epsilon)\),
\(Y>J^{1+3\epsilon}\) and \(h>b+1+\epsilon+.0852\).
Let \(V_0\) have independent geometric
prime exponents of ratios \(1/p\) on the primes \(p\le P_0\),
and no other factors. The number of possible values up to
\(J^{1+\epsilon}\) is \(J^{o(1)}\), since each exponent has
\(O(\log J)\) possibilities and \(P_0=O(\sqrt{\log J})\).
Write \(V\) for this law conditioned on \(V_0\le J^{1+\epsilon}\).
Then \(\E V=J^{o(1)}\), since \(n\Pr(V_0=n)\le1\) and
\(\E\log V_0=\sum_{p\le P_0}\log p/(p-1)=o(\log J)\).
For \(v_0\le J\) supported on these primes,
\begin{equation}\label{eq:smallguard}
 \Pr(v_0\mid V,\ V/v_0\le J^\epsilon)
 \ \ge\ v_0^{-1}\Pr(V_0\le J^\epsilon)
 = (1-o(1))/v_0 .
\end{equation}
This follows by multiplying every admissible value of \(V_0\)
by \(v_0\), which divides its mass by \(v_0\).

Take \(V\) independent of \(D,L\).
Conditional on \(V\) put \(J_V=J^{1+2\epsilon}/V\ge J^\epsilon\)
and take the width \(G\) of Section~\ref{integertransfer} with
\(J_V\) in place of \(J\). In particular \(\E(G^{-1}\mid V)\ll1\).
For positive constants \(C_1,C_2\) with \(C_1\) an integer, take a
uniform point of the progression
\[
                 C_1DLV[\lfloor C_2 BG/(VL)\rfloor] .
\]
Write \(p_\theta\) for the probability that its phase at \(\theta\)
belongs to \(I\). Then, for an absolute \(c_{\star}>0\),
\begin{equation}\label{eq:population}
 p_\theta\le 1/3-\Gamma(\theta)+o(J^{-1}),\qquad
 \Gamma(\theta)=
 c_{\star}\max_{\substack{q\le J,\ (a',q)=1\\
        |\theta-a'/q|\le J^{1+\epsilon}/(qH)}}\frac1q ,
\end{equation}
with empty maximum zero. The constant \(c_{\star}\) is independent of
\(C_1,C_2\), with the threshold in \(J\) allowed to depend on them.

Indeed, condition on \(V\), and apply the integer transfer to
angle \(C_1V\theta\) at scale \(C_2 B/V\) and precision
\(J_V\), taking \(\kappa=0,\ \delta=\epsilon\).
The row parameter is \(\gg J^a/V\ge J_V^{1+\epsilon}\) up to a
factor tending to infinity. The size and atom estimates carry over
since \(J^\epsilon\le J_V\le J^{1+2\epsilon}\).
By \eqref{retain-grid}, the deficit of the ideal grid can be
retained with additive error \(O(1/J_V)\). The proof of
\eqref{signed} gives error \(J^{o(1)}/Y\),
hence \(o(J_V^{-1})\). The error \(O(J_V^{-1})\)
averages to \(o(1/J)\).

If \(q\) occurs in \eqref{eq:population}, let \(v_0\) be its full
part supported on primes \(\le P_0\) and impose the event in
\eqref{eq:smallguard}. The angle \(C_1Va'/q\) has reduced
denominator \(q_1=q/(q,C_1V)\), prime to all primes up to \(P_0\).
Since \(V\le v_0 J^\epsilon\), we have
\(q_1\le q/v_0\le J^{1+\epsilon}/V\le J_V\).
Its distance from \(C_1V\theta\) is at most
\[
 \frac{C_1 V J^{1+\epsilon}}{qH}
 \ll\frac{J^{1+2\epsilon}}{q_1H}
 =o\!\left(\frac1{q_1 J_V^{1+\epsilon/2}}\right).
\]
Since distinct reduced fractions of denominators \(q_1,q_2\)
are separated by at least \(1/(q_1q_2)\), this is precisely
the nearest rational used by the transfer lemma.
The argument \(u\) in its ideal deficit is at most
\[
 q_1\frac{C_1 V J^{1+\epsilon}}{qH}\frac{C_2B}{V}
 \ll J^{1+\epsilon+b-h}\le J^{-\zeta}
\]
with \(\zeta=.0852\).
Then \eqref{eq:strict-law} gives
deficit at least \(c_{\rm ar}/q_1\ge c_{\rm ar}v_0/q\) before the transfer error.
Averaging with \eqref{eq:smallguard} proves \eqref{eq:population}
with \(c_{\star}=\min(c_{\rm ar}/2,1/4)\).

\head{The short progressions.}
Choose \(0<L_0<\min(c_{\star}/4,1/12)\), an integer \(M>30/L_0\),
and \(Q_*=\operatorname{lcm}(Q_0,1,\ldots,1000)\), where \(Q_0\)
is from Lemma~\ref{short}. Take the constants
\(t_i,c_i\), \(0\le i<k\), from Lemma~\ref{fixedcap} at accuracy
\(\eta/4\), where \(0<\eta<L_0\rho/10\). A tuple \(e=(D,L,V,G)\)
carries equal weights on the \(kM\) progressions
\begin{equation}\label{eq:shortrows}
 Q_*DLVt_i [\lfloor c_i2^jBG/(VL)\rfloor],\qquad 0\le j<M.
\end{equation}
Denote this mixture by \(\nu_e\), and put
\(K_e=\lfloor2^{M-1}BG/(VL)\rfloor\).
All lengths are comparable to \(K_e\) with fixed factors.
The preceding estimate applies to every row of this mixture.
Every label \(y\) satisfies for some fixed \(\delta>0\)
\begin{equation}\label{eq:guardheight}
 y\ll BD(\log J)\le HJ^{-\delta}.
\end{equation}

\begin{lemma}[A finite list of progressions]\label{up:list}
There is a finite list of tuples, allowing repetitions, with positive weights \(\pi_e\)
summing to one and mixture \(\nu=\sum_e\pi_e\nu_e\) satisfying,
uniformly for \(A_\theta=\{y\in[H]:y\theta\in I\}\),
\begin{align}
 \nu(A_\theta)&\le 1/3-\Gamma(\theta)+o(1/J),\label{eq:guardcap}\\
 N\max_y\nu(\{y\})&=o(1),\qquad
 \sum_e K_e^v\le J^{d-(1-v)a+o(1)}
       \quad(v=0,1/2,2/3).\label{eq:rowcost}
\end{align}
The sums of powers are unweighted. Moreover
\(N\pi_e/K_e\asymp P\) for one \(P=J^{-o(1)}\) tending to zero.
\end{lemma}
\begin{proof}
We choose more copies of a tuple when its rows are short.
This makes the sampling rate per position comparable across
all the rows. The issue is to round the numbers of copies to
integers without losing the deficit on any arc.

Group tuples by \(V\) and by dyadic intervals
\(t'\le G<2t'\). Each group, called a bin below, has mass
\(\pi=\pi_V\pi_{G\mid V}\) and typical length \(K_0=Bt'/(VL)\). Choose \(P=R_*^{-10}\),
where \(R_*=J^{o(1)}\) exceeds \(\log H\), the bin count, all
divisor counts up to \(H^2\), and the deterministic rounding
discrepancies for the list below. These discrepancies are independent of \(P\).
Discard bins with \(\pi N/(PK_0)<R_*^2\). Their total mass
is \(o(J^{-1})\) since \(K_0\ll J^{a}\log J\).
Renormalize the other bins and take \(m=\lceil\pi N/(PK_0)\rceil\)
tuples per bin, up to the rounding error below. For each fixed row
type let \(r,K,v=rK\) be the step, length and last term
\emph{after dividing the progression by \(V\)}. The Fourier test then uses \(V\alpha\),
which keeps denominator at most \(2H\), and the step estimate is
independent of \(V\).
Within a bin the conditional law \(\mu_0\) satisfies
\[
 \max_r r\Pr_{\mu_0}(\mathrm{step}=r)\le J^{o(1)},\qquad
 \Pr_{\mu_0}(DL=w)\le J^{o(1)}/w.
\]
These follow directly from the atom bound for \(DL\)
and the independence of \(D,L\) from the pair \((V,G)\).

We use the following consequences of Bansal's rounding theorem
\cite[Theorems~1.2 and 5.1]{bansal}. If the constraints retained
on the fractional variables at each step have rank at most a fixed
fraction less than one of their number, they can be respected
until release while the final rounding of a vector \(x\) has, for
any fixed real test \(a\) with \(\|a\|_\infty\le1\), deviation
\(O(\sqrt{u\sum_i a_i^2 x_i(1-x_i)}+u)\) with failure \(O(e^{-u})\).
In particular a matrix of maximum absolute column sum \(t\)
admits rounding with row discrepancies \(O(t)\) and this concentration.

Round \(m\mu_0\) on the finite space of distinct tuple data (keeping
only the integer length vector for \(G\)). Protect the total mass,
each singleton \(DL=w\), and for every row type all intersections
\[
  \{s\mid r,\ r\in B_1,\ v\in B_2\},
\]
where \(s\ge1\) and the \(B_i\) are nodes of the binary interval
tree on a power-of-two interval containing \([H]\). Each column
meets \(J^{o(1)}\) rows by the divisor bound. Apply Bansal's
column-sparse rounding theorem \cite[Theorem~5.1]{bansal} to the
fractional parts, with slack \(1/2\), restoring the integer parts.
The count discrepancy is \(J^{o(1)}\) on all protected sets.
For polynomially many additional fixed tests \(0\le f\le1\) the
rounded sums are simultaneously \(O(m\mu_0(f)+\log H)\) with high
probability, by the same theorem's Bernstein estimate.
The actual total \(m'=m+O(R_*)\) satisfies \(m'\sim m\), and
normalization by \(m'\) costs \(O(R_*/m)\) on bounded means.
Assign weight \(\pi/m'\) per occurrence, adjusted by the common
renormalization.

Here are the details for the arc tests. Work on a dyadic block
\(R\le r<2R\). For any rational \(\alpha\) of denominator at most
\(2H\) choose its last convergent \(a'/s\) with \(s\le4R\).
Then \(|r(\alpha-a'/s)|<1/(2s)\).
Off \(s\mid r\), the normalized exponential sum of the progression
at \(\alpha\) is bounded by \(\min(1,1/(2K\|r\alpha\|))\).
The reciprocal distances on this block sum to \(O(R\log H)\):
they are bounded by \(2/\|ra'/s\|\), and \(s\le4R\).
The test formed by these bounds, zero on multiples of the convergent
denominator in each block, has mean
\(O(J^{o(1)}/(K_0))\). Its empirical mean is
\(O(J^{o(1)}(1/(K_0)+1/m))\) by the extra tests above.

On \(s\mid r\), the normalized sum is
\(\psi((\alpha-a'/s)v)+O(1/K)\), where
\(\psi(x)=\int_0^1 e^{2\pi i xu}\,du\). This follows by subtracting
the integral from the geometric sum, using boundedness of
\(e^{2\pi i u}/(e^{2\pi i u}-1)-1/(2\pi i u)\) for
\(|u|\le1/2\) with the removable value at zero.
The variation in \(v\) is \(O(\log H)\), since
\(|\psi'(x)|\ll(1+|x|)^{-1}\).
Initial intervals in \(v\) split into \(O(\log H)\) nodes each.
Partial summation and the protected tests thus bound the
Fourier error per bin by \(J^{o(1)}(1/(K_0)+1/m)\).
By \eqref{arctest} the same bound holds for every arc. Summation
with the bin weights costs
\[
 J^{o(1)}\left(J^{-a}\E(V/G)+J^{a-d}\right)=o(J^{-1}).
\]
Indeed the first term comes from summing \(\pi/K_0\), which costs
\(J^{-a+o(1)}\sum_{V,t'}\pi_V\pi_{G\mid V}V/t'\).
The population comparison now proves \eqref{eq:guardcap}.

For a fixed integer \(y\), only steps with \(DL\mid y\) can contribute.
The protected singleton counts give its expected load at most
\[
 J^{o(1)}\sum_{V,t'}\frac{N\pi}{K_0 Y^{1.085252-.000013}}
    +O(P)\,(\text{bin count})(\text{divisor bound})(\text{discrepancy}).
\]
The first term is \(O(J^{d-b+.000013(1+\vartheta)+o(1)}\E(V/G))\) and the second is
\(O(PR_*^3)=o(1)\). Finally \(m\asymp\pi N/(PK_0)\), so summing
\(mK_0^v\) and using \(\E[(V/G)^{1-v}]\le J^{o(1)}\) for \(0\le v\le1\)
proves \eqref{eq:rowcost}. Every retained length is at least
\(J^{a-1-2\epsilon}\), since
\(G\ge J_V^{-1/3}\) and \(V\le J^{1+\epsilon}\).
\end{proof}

\section{Balancing the short progressions}\label{sec:balance}
Two rows can contain the same integer. We shall assign each
integer to at most one row, or to the long sample, or leave it
unused. We want the counts on the four templates of
Lemma~\ref{robustfour} to agree much more closely than independent
sampling would allow. We also need concentration for other
statistics, including arc counts. To get both properties, we
first assign most sites independently and leave a small fraction
free to correct the template counts.

\head{The sampling rates.}
Take \(v=(1+1/J)N,\ w'=v/(1+L_0),\ w=L_0w'\), with \(L_0\) chosen above.
Write \(m_0=\lfloor4H/5\rfloor,\ t=J^{-50/H}\), and put
\[
 g(n)=t^{(|n|-m_0)_+},\qquad
 \mu(n)=\frac{g(n)}{\sum_{i=1}^H g(i)}\quad(1\le n\le H).
\]
This weight is constant up to \(m_0\) and decreases geometrically
thereafter. It is a mixture of uniform measures on \([m]\),
\(m_0\le m\le H\), with mixing coefficients
\(m(\mu(m)-\mu(m+1))\), where \(\mu(H+1)=0\).

In particular \(\max\mu=O(1/H)\). Let \(Z(C)\) count the long
points sampled in \(C\).
The long probability at \(y\) is \(w\mu(y)\). A short row of length
\(K\) from tuple \(e\) has desired rate \(p=w'\pi_e/(kMK)\asymp P\)
at each of its points. The sum of all rates at a site is \(o(1)\)
by \eqref{eq:rowcost}. A site may receive at most one role.

\head{The rounding.}
At each physical site mark it flexible with probability
\(\rho_*=\gamma P\) independently, with \(\gamma>0\) sufficiently
small. At a nonflexible site choose one short role at its desired
rate, the long role at rate \(w\mu(y)/(1-\rho_*)\), or the empty
role with the remaining probability, independently across sites.
At flexible sites set the long rate to zero and put the prescribed
fractional values \(p\) on the short roles. Thus the long indicators
already have their independent laws. In each short row the final
sample \(Z\) will lie between the nonflexible sample \(Z_-\) and its
union \(Z_+\) with the flexible sites. These two envelopes have
independent pairs across that row, with respective rates
\((1-\rho_*)p\) and \((1-\rho_*)p+\rho_*\).
Choose \(\gamma\) so that Lemma~\ref{robustfour} applies.

For every row in \([K]\)-coordinates consider all
\[
 E_t=\{n\le K:t\mid n,\ 3\nmid n/t\},\qquad 1\le t\le K.
\]
The four template subsets are defined after division by \(t\):
the two individual nonzero residues modulo three, the odd numbers,
and the upper half. Endpoints of an incomplete group of three
cost at most two positions. We balance all template counts with
subpower error. In a row let \(A\) be their incidence matrix. The column
degrees are at most \(\Delta=4\max_{n\le H}\tau(n)=J^{o(1)}\)
because only divisors of the coordinate can occur as \(t\).
Some template constraints can be linearly dependent. We
therefore adjoin auxiliary columns \(rI\) and normalize the
rows by
\[
 r=(1+\Delta)P^{-4}\log^2(2H),\quad
 C=(AA^*+r^2I)^{-1/2},\quad U_1=CA,\quad V_1=rC .
\]
Thus \(U_1U_1^*+V_1V_1^*=I\), and every column \(u_i\)
of \(U_1\) has squared norm at most \(L=\Delta/r^2\).
Let \(f,n\) index the flexible and nonflexible sites respectively.
By the matrix Bernstein inequality \cite{tropp}, except with probability \(O_A(H^{-A})\)
for any fixed exponent \(A\),
\[
 G_*=(U_1)_f(U_1)_f^*+\rho_*V_1V_1^*
      =\rho_* I+O_A\big(\sqrt{\rho_*L\log(2H)}+L\log(2H)\big)
\]
in operator norm. Indeed the centered summands have norm at most \(L\)
and the sum of their second moments is bounded by \(\rho_* LI\).
The error is \(o(\rho_*)\), so \(\|G_*^{-1}\|\le2/\rho_*\).

Condition on all flexible marks. Write \(x_n\) for the actual short
indicators on the nonflexible positions of the row, and
\(b_*=(U_1)_n(x_n-p\mathbf1)\). On its flexible positions subtract
\((U_1)_f^*G_*^{-1}b_*\) from the initial allocation. The vector
of residual errors in the template counts is exactly
\[
 C^{-1}\big(I-(U_1)_f(U_1)_f^*G_*^{-1}\big)b_*
                  =r\rho_* V_1^*G_*^{-1}b_* .
\]
Each physical correction has coefficient norm at most
\(2\sqrt L/\rho_*\) on the independent centered indicators of this
row. Each residual has coefficient norm at most \(2r\).
Hoeffding and a polynomial union bound thus give corrections
\(O(\sqrt{L\log(2H)}/\rho_*)=o(P)\) and errors
\(O(r\sqrt{\log(2H)})=J^{o(1)}\), simultaneously. At each label
there are \(O(1/P)\) roles, so all allocations remain feasible.

Give each flexible site a dummy role to bring its total to one.
Round all the flexible sites jointly using the slack rounding
theorem \cite[Theorem~1.2]{bansal}. Retain every site total, and
retain each template constraint while it meets more than
\(4\Delta\) floating entries. Site totals use at most half the
floating rank since a fractional site has at least two fractional
entries. The other constraints use at most a quarter by incidence
counting. This gives absolute slack, preserves exclusivity and
changes the template counts by at most \(4\Delta\) on release.
On a failed feasibility check one may leave all flexible sites empty.
All estimates refer to the common successful event.

For later use, a fixed linear statistic of the final short sample,
with coefficients of modulus at most one supported on \(m\) roles,
differs from its prescribed mean by at most
\[
 O\big((1+2/\rho_*)\sqrt{m u}+u\big)
 \quad\text{except with probability }O(e^{-u})
 \qquad(u\ge1)
\]
on that event. Indeed, conditional on the flexible marks, the
correction inflates its coefficient norm by at most
\(1+2/\rho_*\), by the formula above and \(\|U_1\|\le1\)
on each row. At a nonflexible site the squared range of the
categorical contribution is at most four times the sum of squares
of the coefficients there. Use Hoeffding over sites before imposing
the feasibility check. For the final integral rounding use Bansal's
Bernstein estimate with absolute slack, conditionally on the
fractional allocation. Real and imaginary parts can be treated
separately. Thus any fixed polynomial-size family of tests of support
size \(m\) has error \(J^{o(1)}\sqrt{m+1}\) simultaneously. In particular
exact-arc counts cost \(J^{o(1)}\sqrt N=o(N/J)\)
by \eqref{eq:rowcost} and \(p\asymp P\). All arc patterns are
polynomial in number, as follows also from \eqref{arctest}'s proof.

By Lemma~\ref{robustfour} on the two envelopes, applied
after dividing \(E_t\) by \(t\), for every row and every \(t\)
simultaneously we have
\begin{equation}\label{eq:res-balanced}
 \alpha(Z\cap E_t)\le
 |Z\cap\{j\le K:j/t\equiv i\bmod3,\ t\mid j\}|+J^{o(1)}
 \qquad(i=1,2).
\end{equation}
Indeed truncate the divided interval to \(3\lfloor K/(3t)\rfloor\)
before applying the lemma. This changes every count by \(O(1)\),
including that for the upper half, whose cutoff moves by at most one.
The four template cardinalities differ by \(O(1)\), their
counts differ from their targets by \(J^{o(1)}\), and the envelope
error \(O(P^{-8}\log^8(2H))\) has this same order.

For a sum-free subset \(F\) of the final sample let \(F_c,F_f\)
denote its long and short parts. We record the two bounds we
shall need for \(F_f\). The first requires no information about
a rotation. The second retains the rational deficit even when
the arc is slightly enlarged.

\begin{lemma}[The size of the short part]\label{up:shortpart}
With probability tending to one, every such \(F\) satisfies
\begin{equation}\label{eq:fixed-short}
 |F_f|/w'\le1/3+\eta .
\end{equation}
Take \(I_\xi=[1/3-\xi,2/3+\xi]\). On the same event,
uniformly in \(\theta\), \(0\le\xi\le1/48\) and \(F\),
\begin{equation}\label{eq:combined-short}
 \frac{|\{y\in F_f:y\theta\in I_\xi\}|}{w'}
 \le\frac13-\Gamma(\theta)+\frac{15}{M}\xi+o(\xi+J^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
\emph{The bound without an angle.}
For a tuple and fixed \(j\), the parent interval in units
of \(Q_*DLV\) is \([K]\), \(K=\lfloor 2^jBG/(VL)\rfloor\).
Apply Lemma~\ref{graph} to the pullback of \(F\) at threshold
\(\lfloor K/\log(2H)\rfloor\). The family has logarithmic size
\(O(\sqrt K\log^2(2H))\) and each candidate has \(o(K)\)
difference representations at every retained label.
Lemma~\ref{fixedcap} therefore bounds the prescribed mean on
the \(k\) roles of a candidate by \(1/3+\eta/4\) times their
total expected count. The linear-statistic estimate with
\(u=C\sqrt K\log^2(2H)\) costs \(J^{o(1)}K^{3/4}=o(PK)\)
uniformly, since \(K\ge J^{a-1-2\epsilon}\). This also absorbs all
marked labels. Sum over the tuples and copies.

\smallskip\noindent\emph{The cost of enlarging the arc.}
Compare \(F_f\) with the sampled points of the exact arc \(I\).
Fix a tuple and an index \(i\) in \eqref{eq:shortrows}. The
\(M\) rows indexed by \(j\) have the same step and their lengths
roughly double at each stage. The sum of two indices in a row
belongs to the next row. Within either exterior band
\(I_\xi\setminus I\), the sum of two phases belongs to \(I\).
We will show that, up to a small error, every gain in a row
forces at least the same number of omissions from \(I\) in the
next row. Only the last row will contribute to the coefficient
of \(\xi\).

Let \(\alpha\) be the common physical step times \(\theta\),
\(K\) the length of the last row and \(\mu_*\) the common
expected count per row.
Take a reduced fraction \(a'/q\) with \(q\le\lceil K/4\rceil\)
and \(q|\beta|\le4/K\), where \(\beta=\alpha-a'/q\).
First suppose \(q\xi<1/6\) and \(qK|\beta|<1/6\).
The only rational phases which can enter the exterior bands
\(I_\xi\setminus I\) are the exact rational endpoints, since
the others have distance at least \(1/(3q)\) from them.
These endpoints occur only if \(3\mid q\), and together they
correspond to \(E_{q/3}\). Exactly one of its two classes
lies in the exact arc on every row, according to the sign of
\(\beta\) and the half-open convention at zero. By
\eqref{eq:res-balanced}, this case costs \(J^{o(1)}\) per row.

In the other case, both exterior bands and their doubled images
contain \(O(\xi K+1)\) positions in \([K]\). More precisely the
two exterior bands together have at most \(15\xi K+O(1)\) positions.
Here is a direct count. On complete \(q\)-blocks
the rational grid shifted by the drift at the start of the block
costs at most \(2q\xi+4q^2|\beta|+2\) positions, and the same bound
holds on the last partial block. For the complete blocks one can
also compare with a uniform \(q\)-grid shifted by \(\beta V\),
where \(V\) is independently uniform on \([0,K)\). Indeed,
retaining just the complete blocks and drawing the residue
independently changes phases by at most \(q|\beta|\).
Drop the restriction on \(V\) for an upper bound.
If \(q\xi\ge1/6\), the expanded exterior probability is at most
\(2\xi+4q|\beta|+2/q\le14\xi+O(1/K)\) by counting on the grid.
If \(qK|\beta|\ge1/6\), the shifted grid has density at most
\(1+1/(qK|\beta|)\le7\), by folding the uniform drift modulo \(1/q\),
with the same bound for the expanded probability.
The partial block costs at most \(2q\xi+4q^2|\beta|+2\le \xi K+O(1)\).
The identical argument with the two doubled widths gives the
claimed order for the target bands.

Set \(L_*=1+\xi K\). Restrict the centered indicator of each row
to either source band or its doubled image, extending by zero on
\(\mathbb Z/(8K+9)\). Every unnormalized Fourier coefficient
has magnitude at most \(D_*=J^{o(1)}\sqrt{L_*}\) by the linear
statistic estimate. These are polynomially many tests. Indeed for
indices \(n\le K\) each boundary is a line
\(n\alpha=c+c'\xi+j\) with \(O(K)\) relevant integers \(j\).
The arrangement of \(O(K^2)\) lines has polynomially many faces
including the boundaries.

Compare successive rows \(Z,Z'\) of lengths \(m,m'\), with rates
\(p,p'\) satisfying \(p'/p=m/m'\) and \(m'=2m\) or \(2m+1\).
In one exterior band order the indices assigned to this row
and selected by \(F_f\) as
\(x_1<\cdots<x_n\). Put \(k_*=\lceil L_*^{2/3}\rceil\).
If \(n\le2k_*\), absorb this band in the error. Otherwise let
\(S\) consist of the first \(k_*\) indices and \(V\) of all but
the last \(k_*\). For \(W=Z'\cap(S+V)\), counting pairs
\(s+v\in Z'\) from below and \(w-s\in Z\) from above gives
\[
 p'k_*|V|-D_*\sqrt{k_*|V|}
       \le p k_*|W|+D_*\sqrt{k_*|W|}.
\]
The lower count uses the target mask since \(S+V\) lies in
the doubled image. In the upper count one can require \(w-s\)
to lie in the source band, and its mean term is at most
\(pk_*|W|\). Both errors follow by Fourier inversion and Cauchy--Schwarz.
As \(p\asymp P,\ |V|,|W|\ll L_*\), this yields
\(|W|\ge(p'/p)|V|-J^{o(1)}L_*^{2/3}\).
Reverse the order and repeat. The two sumsets lie strictly on
opposite sides of \(x_{k_*}+x_{n-k_*+1}\). All sampled sums are
holes of \(F\), including any doubles. The two bands have disjoint
doubled images contained in \(I\). Since \(2p'/p=1+O(1/m)\),
the holes of the next row in \(I\) pay for the exterior gains of
this row up to \(J^{o(1)}L_*^{2/3}\).
Summing leaves just the last row. Its sampled exterior count is
at most \(15\xi\mu_*+J^{o(1)}L_*^{2/3}\) by the deterministic
count and the zero Fourier coefficient.

Summing both cases over all groups and using
\eqref{eq:rowcost}, the total error divided by \(w'\) is at most
\[
 J^{o(1)}\big(J^{-a}+\xi^{2/3}J^{-a/3}\big)=o(\xi+J^{-1}),
\]
where the last step uses \(a>1\), separately for
\(\xi\le1/J\) and \(\xi>1/J\). The sampled exact-arc counts
are covered by the linear-statistic estimate and \eqref{eq:guardcap}.
This proves \eqref{eq:combined-short}.
\end{proof}

\head{Two consequences of the deficit.}
We shall apply Lemma~\ref{up:shortpart} after finding an angle
at which almost all selected short points have a common lower
bound on their distance to zero. Suppose \(1/J\le s=o(1)\) and
\(\|y\theta\|\ge1/3+\tau-O(s)\)
for all but \(O(Ns)\) surviving short points. Put \(b_0=|F_f|/w'\).
If \(\tau\le C_1s\), \((-\tau)_+\le1/100\), then
\eqref{eq:combined-short} gives
\[
 b_0\le1/3+(15/M+o(1))(-\tau)_++O(s).
\]
For \(\tau>C_1s\) with \(C_1\) sufficiently large all these
nonexceptional points are in the exact arc. Suppose a reduced
approximant \(a'/q\) obeys
\(|\theta-a'/q|\le1/(q\lfloor c_0\tau H\rfloor)\) for fixed
\(c_0>0\), with \(q\tau\le2\) or \(q\le1000\).
Then \(q\le J\), since \(2/\tau<2J/C_1\) and \(C_1>2\).
Also \(1/\lfloor c_0\tau H\rfloor\le J^{1+\epsilon}/H\) for
large \(J\). Thus \(\Gamma(\theta)\ge c_{\star}/q\).
For \(q\tau\le2\) this gives
\(b_0\le1/3-c_{\star}\tau/2+O(s)\).
For \(q\le1000\) and \(q\tau>2\), the definition of \(Q_*\) ensures every short
point has folded phase \(o(1)\) by
\eqref{eq:guardheight}, since \(\tau>1/500\).
Thus \(b_0=O(s)\), which gives the same bound for \(\tau\le2/3\)
on taking \(c_{\star}<1/3\).

At near equality suppose \(b_0=1/3+O(s)\) and \(\tau=O(s)\).
Take \(|\theta-a'/q|\le1/(q\lfloor sH\rfloor)\) afresh. If \(q>J\),
then \(1/q\le s\). Otherwise \eqref{eq:combined-short} at
\(\xi=O(s)\) gives \(c_{\star}/q\le\Gamma(\theta)=O(s)\), as required.

\section{The long interval and the end of the proof}\label{sec:finish}
Suppose a sum-free set \(F\) contains at least a third of the
sample, up to \(O(N/J)\) points. We shall successively confine
it, apart from a small number of deletions, to narrower
enlargements of the middle third. The angle may change at each
step. Starting with width \(\lambda\), we estimate the density
to a finer accuracy \(s\). The decisive comparison is
\eqref{slopefour}. It forces both parts of \(F\) to have
density \(1/3+O(s)\). We then locate a long stretch of the arc
on which almost every sampled point belongs to \(F\). Pairs
from that stretch exclude points far outside the new arc.

\head{Covering a sum-free set.}
At the initial step allow all of \([H]\). Later suppose \(F\) lies in
the closed middle third enlarged by \(\lambda\) at a known angle
\(\omega\), with discrepancy at most \(\lambda H\) on every interval
of integers in \([H]\) and every arc. Dividing longer intervals into pieces of length at most \(H\)
gives the bound \(O(\lambda H)\) on \([-2H,2H]\). Take \(\lambda=1\)
initially. At precision \(s\le\lambda\) Lemma~\ref{graph} gives
\((2H)^{O(P)}\) pairs \((C,E)\) inside the allowed set (the \emph{mask}), where
\[
 P=1+\lambda^{3/2}\sqrt H/s,\qquad |E|\ll P,\qquad
 R_C(z)\le sH,\quad r_C(z)\le2sH+1\quad(z\in C).
\]
One pair has \(F\subseteq C\cup E\). Indeed every Schur triple in
a widened mask lies within \(2\lambda\) of an endpoint in all three
coordinates, because the sum of its two phases before reduction is
\(\le2/3+\lambda\) or \(\ge4/3-\lambda\).
Away from the initial step the old width tends to zero. The endpoint strips have
\(O(\lambda H)\) labels. Apply the graph
lemma there, at threshold \(\lfloor sH\rfloor\), and include the
whole mask outside the strips. Initially use the entire interval.
For each fixed width the exact arc, enlarged arc and endpoint
strips together have \(O(H^2)\) membership patterns, including the
breakpoints, since each of their finitely many boundaries is crossed
\(O(n)\) times by \(n\omega\). Thus all probability estimates below
can be taken over deterministic families, even for an angle found
from the sample. Below \(P\log H=o(Ns^2/\lambda)\), in particular \(P=o(Ns)\).
Discarding \(E\) while estimating a short count costs \(o(Ns)\)
even if every distinguished point is sampled.

\head{Translation on the old arc.}
In this section \(a,b,h\) are local variables, unrelated to the
fixed scale exponents. Write \(a=\mu(C)=1/3+\sigma\), \(b=|F_f|/w'\).
Only sets with \(|F|\ge N/3-O(N/J)\) need consideration.
After the initial step, Lemma~\ref{up:shortpart} on the old mask gives
\(b\le1/3+O(\lambda+s)\). We first show
\[
 \mu\big(C\triangle\{n\in[H]: n\omega\in I\}\big)=O(\lambda),
 \qquad I=[1/3,2/3).
\]
Write \(A_0\) for the exact arc set in the display. The prefix mixture
and discrepancy give \(\mu(A_0)=1/3+O(\lambda)\) and
\(\mu(C\setminus A_0)=O(\lambda)\). The polynomially many old arc
counts \(Z(A_0)\) have uniform error \(O(\sqrt{N\log H})=o(Ns)\).
Put \(h'=\mu(A_0\setminus C)\). The signed count \(Z(C)-Z(A_0)\)
has variance \(O(N(h'+\lambda))\). For \(h'\) larger than a
sufficiently large multiple of \(\lambda\), Bernstein gives an upper
deviation at most \(wh'/4\) simultaneously, since
\(P\log H=o(N\lambda)\). But \(Z(C)\ge|F_c|-O(P)\ge w(1/3-O(\lambda))\).
These facts force \(h'=O(\lambda)\). This argument precedes any use
of a slope in \(\sigma\).

We now compare the weights of \(C\) and a translate. At a masked
step let \(W(n)=g(n)/\sum_{m\in\mathbb Z}g(m)\), and put
\(X=C\cup(-C)\), \(A=\{n\in\mathbb Z:n\omega\in I\}\).
The mass of \(|n|>H\) is \(O(J^{-10})\), by the geometric series.
Thus \(W(X)=a+O(H^{-1}+J^{-10})\) and \(W(X\triangle A)=O(\lambda)\),
including the two endpoint phases exchanged by reflection.
For a short \(u\in C\) put \(e=u/H\) and \(b_0=\|u\omega\|\).
The identity \(R_X(u)=2R_C(u)+r_C(u)\le4sH+1\) counts also equal addends.
If \(b_0<1/4\), the reference arc has overlap of length \(>1/12\)
with its translate. On the flat middle interval \(A\) then has
\(\gg H\) pairs separated by \(u\), by discrepancy. Only \(O(\lambda H)\)
are lost in passing to \(X\), a contradiction for large \(J\).
Choose the sign of \(\omega\) so that \(\{u\omega\}=b_0\ge1/4\).

Split \(X\) at phase \(1/2\) into \(X_-,X_+\), assigning equality
to \(X_+\). Both \(X_-\) and \(X_+-u\) have phase in
\(V_0=[1/2-b_0,1/2)\), and they overlap in \(O(sH)\) positions.
There are two translation costs. Write
\(\Delta_u W(n)=W(n+u)-W(n)\) and \(\Delta=\Delta_1\). Since
\(e\ll J^{-\delta}\), the geometric weights satisfy
\[
 |\Delta_{\pm u}W(n)|\ll e\log J\,W(n),\qquad
 \sum_n|\Delta\Delta_uW(n)|
 \le u\sum_n|\Delta^2W(n)|\ll e\log J/H .
\]
For the second bound, the first difference on each tail is a
geometric progression with maximum \(O((1-t)/H)=O(\log J/H^2)\),
and it vanishes between the tails. On \([-2H,2H]\) the partial sums
of a centered arc indicator at \(n\omega\) are \(O(\lambda H)\).
Integrating this statement in the endpoint gives the same bound
for centered fractional parts. Outside this range the weight,
including its translates, has mass \(O(J^{-10})\).
The telescoping identity for an arc of length \(b_0\), used in
Lemma~\ref{short}, and summation by parts now give
\(W(\{n:n\omega\in V_0\})=b_0+O(e\lambda\log J+J^{-10})\).
The same summation by parts bounds the translation cost of the
reference upper half of \(I\). On its symmetric difference with
\(X_+\), the first displayed bound costs at most
\(O(e\log J)W(X\triangle A)=O(e\lambda\log J)\).
Comparing the two parts of \(X\) with their containing arc gives
\begin{equation}\label{taperfour}
 \|u\omega\|\ge a-O\big(s+e\lambda\log J+J^{-10}+H^{-1}\big).
\end{equation}
This also covers the change of the two endpoint phases on reversing
the angle. The choice of \(s\) below makes the error \(O(s)\).

\head{A single denominator and the two slopes.}
At a masked step use \(\theta=\omega\), \(\tau=\sigma\).
At the initial step take a prefix \(m_*\), in the support of
the long mixture, maximizing \(|C\cap[m]|/m\), and write its
density as \(1/3+\tau\). Thus \(\tau\ge\sigma\).
If \(\tau<-\rho\), the fixed short cap \(b\le1/3+\eta\),
\(\eta<L_0\rho/2\), gives a fixed gap. If \(F_f\cap C\) is empty
then \(b=o(s)\), also giving a fixed gap. In the remaining initial case all short labels are in this prefix
for large \(J\). Apply Lemma~\ref{short} on \([m_*]\) at precision
\(2s\). Indeed \(sH\le 2sm_*\), and \(2sH+1\le 6sm_*\). All short shifts are
\(o(sH)\) at this first step, where \(s=\log^{-4}(2H)\) and \(m_*\ge(2s)^{-6}\),
and are multiples of \(Q_0\).
It gives \(\theta\) with \(\|u\theta\|\ge1/3+\tau-O(s)\) for all
short labels in \(C\), and puts every element of \(C\cap[m_*]\)
in the fixed .001-enlargement. At later steps \eqref{taperfour} gives exactly the
same shift inequality for \(\tau=\sigma\), while the whole \(C\) is
already in the fixed enlargement at this \(\theta\).

If \(\tau\le C_1s\), the short endpoint estimate gives
\(b\le1/3+(15/M+o(1))(-\tau)_++O(s)\). The enlargement tested is
\((-\tau)_++O(s)\), within its validity range by taking the fixed
cutoff \(\rho\) small at the first step and by the old-arc estimate
at subsequent steps. If \(\tau>C_1s\), all nonexceptional short labels
lie in the exact arc. Approximate this same \(\theta\) at
\(P_0=\lfloor c_0\tau H\rfloor\), where \(c_0>0\) is fixed and small, obtaining
\(h\le P_0,\ |\theta-a_0/h|\le1/(hP_0)\), with \(a_0,h\) coprime.
For \(h>1000\) apply Lemma~\ref{reflect} with ambient interval
\([H]\). Initially take \(B=C\cap[m_*]\) and \(M=m_*\).
Subsequently take \(B=C\) and average \eqref{prefix} over the
prefixes in the long mixture. Thus in both cases
\[
 \tau\le \frac{4}{3h}+O(s+P_0^{-1}+h/H).
\]
Choose \(c_0\) small, then \(C_1\) large. Since \(P_0^{-1}=o(s)\)
and \(h/H\le c_0\tau\), we get \(h\tau\le2\).

Apply the rational deficit estimate at the end of Section~\ref{sec:balance},
with \(q=h\), also using its small-denominator case for \(h\le1000\).
The only exceptional short labels are in \(E\), of size \(o(Ns)\).
We obtain \(b\le1/3-c_{\star}\tau/2+O(s)\).
Here the choice of the relative masses \(w/w'=L_0\) enters.
When \(\tau\) is negative, the long part loses at least \(L_0|\tau|\)
in units of \(w'\), while the short part can gain at most
\((15/M+o(1))|\tau|\), up to \(O(s)\). For positive \(\tau\),
the short part loses at least \(c_{\star}\tau/2-O(s)\).
Put $\gamma=\min\{L_0-15/M,c_\star/2-L_0\}>0$.
For large $N$ the $o(1)$ in the negative case is at most
$\gamma/2$ in absolute value. Adding $L_0\tau$ to the short
bound therefore costs at least $\gamma|\tau|/2$ in either case,
up to $O(s)$. Passing from $\tau$ to $\sigma$ costs a further
$L_0(\tau-\sigma)\ge0$. We obtain
\begin{equation}\label{slopefour}
 L_0a+b\le (1+L_0)/3-c\big(|\tau|+\tau-\sigma\big)+O(s)
\end{equation}
for a fixed \(c>0\), including the separated cases after decreasing
\(c\). In particular the deficit dominates \(c|\sigma|\).
At later steps \(h'=O(\lambda)\) is already known for the relevant
paths. Bernstein for \(Z(C)-Z(A_0)\) at deviation \(Ns\) now has
failure \(\exp(-c'Ns^2/\lambda)\) on all deterministic pairs with
\(h'=O(\lambda)\). The union bound covers all of them. Initially
apply Bernstein directly to \(Z(C)\). Thus on the relevant paths
\(Z(C)=wa+O(Ns)\). By \eqref{slopefour} and \(F\subseteq C\cup E\), near equality
implies \(\tau,\sigma=O(s)\), \(b=1/3+O(s)\) and
\(Z(C)-|F_c\cap C|=O(Ns)\).

\head{Locating the occupied part of the arc.}
Take a new Dirichlet approximant to the same \(\theta\), now at
\(P_0=\lfloor sH\rfloor\). Since \(b=1/3+O(s)\) and \(\tau=O(s)\), the last assertion of
Section~\ref{sec:balance} gives \(1/h=O(s)\) for its denominator.
In particular
\(h>1000\) for large \(J\). Moreover \(h/H\le s\) and \(P_0^{-1}=O(s)\).

Use the initial prefix \(m_*\), or, at a masked step, a prefix of
density at least \(a=1/3-O(s)\), which exists by the mixture formula.
As before, take \(B=C\cap[m_*]\) initially and \(B=C\)
subsequently, keeping ambient interval \([H]\). Lemma~\ref{reflect}
gives a corrected angle \(\phi\), with discrepancy
\(O(sH)\), and at most \(O(sH)\) holes of \(C\) in
\(D_0=\{y\in V:y\phi\in I\}\),
\(V=[\lceil H/8\rceil,\lfloor3H/4\rfloor]\cap\mathbb Z\).
There are \(\exp(O((P+1)\log H))\) choices for the difference
\(D_0\setminus C\), as \(D_0\) has polynomially many patterns.
Each has expected long sample count \(O(Ns)\) when its size is
\(O(sH)\). A Chernoff bound and \(P\log H=o(Ns)\) give
\(Z(D_0\setminus C)=O(Ns)\) simultaneously. Together with \(Z(C)-|F_c\cap C|=O(Ns)\), this shows that at
most \(O(Ns)\) sampled long points of \(D_0\) are absent from \(F\).

\head{The next rotation.}
Take \(Q=\lceil N/(J\log(2H))\rceil\). If \(Q\) labels of \(F\) were outside
the enlargement of \(I\) by \(\lambda'\) at \(\phi\), choose
them as \(S\). Here \(\lambda'/s\to\infty\).
At each \(z\in S\) there are \(\gg\lambda'H\) pairs in \(D_0\) of
difference \(z\) or sum \(z\). For \(z\le .6H\) the difference
interval has length \(\ge .025H-O(1)\). For \(z>.6H\) the sum
interval has length at least \(.35H-O(1)\). The phase intersection
has length \(1/3-\|z\phi\|>\lambda'\), and discrepancy costs \(O(sH)\).
Allowing both orientations and omitting a possible diagonal costs
only a fixed factor. These links give \(\gg\lambda'HQ\) distinct
edges of degree at most \(3Q\). Delete \(S\) and the \(O(Ns)\) sampled long points of \(D_0\)
missing from \(F\). This costs \(O((Q+Ns)Q)=o(\lambda'HQ)\).
The remaining graph has no edge with both endpoints sampled long.
On \(V\) the long probability is one constant \(p\asymp N/H\).
For \(e'\) remaining edges the mean is \(e'p^2\) and the dependence
sum is \(O(e'Qp^3)\). For each fixed choice, Janson's inequality \cite{jlr} bounds
the failure by \(\exp[-c\min(\lambda' QN^2/H,\lambda'N)]\).
Enumerate \(S\), deleted points and the rotation without conditioning.
Their log count is \(O((Q+Ns)\log H)\). Each exponent exceeds this
cost by a factor tending to infinity, as checked below. Fewer than
\(Q\) points are lost in the new mask.

\needspace{39\baselineskip}
\head{The precision and the number of points.}
Put \(R=(\log(2H))^2\). Starting with \(\lambda=1\), use
\[
 s=\max\{1/J,\lambda/R^2\}.
\]
If \(s=1/J\), apply the density estimate and stop. Otherwise take
\(\lambda'=\lambda/R\) and repeat. There are at most \(\log J\)
tests for large \(J\), and at every test \(J^{-1}\le s\le\lambda\le R^2s\).

Here are all the scale comparisons. Take \(\varepsilon=2d-1-h=.000001\).
Then \(\sqrt{JH}/N=O(J^{-\varepsilon/2})\). The logarithm of the number of
candidates fits the local Bernstein bound because
\[
 \frac{\lambda P\log(2H)}{Ns^2}
 \ll \log(2H)\left(\frac{R^2J}{N}
                    +R^5\frac{\sqrt{JH}}{N}\right)=o(1).
\]
In \eqref{taperfour} the translation error is \(o(s)\) apart from
the \(O(s)\) overlap, since \(eR^2\log J=o(1)\). Initially all
short shifts are \(o(sH)\). At a nonfinal test
\(\lambda'/s=R\). The two Janson exponents divided by \(Ns\log(2H)\)
are bounded below by constant multiples of \(RQN/(H\log(2H))\)
and \(R/\log(2H)\), respectively. Both tend to infinity since
\(QN/H\gg J^{\varepsilon}/\log(2H)\). The new discrepancy is at most
\(CsH\le\lambda'H\) with an absolute \(C\), so the induction
uses the same discrepancy bound each time. The estimates are
uniform over the deterministic masks. Their failure probabilities
summed over these tests tend to zero, by the displayed concentration
bounds and \(Ns\ge N/J\).

Start with any sum-free \(F\) of the sample of size at least \(N/3\).
The exceptions in a density estimate stay in the set.
We discard only the points outside each new mask, fewer than
$Q$ at a time. Thus every subsequent \(F\) has size at least
\(N/3-Q\log J=N/3-O(N/J)\), as assumed in the estimates. At the
last test, \eqref{slopefour} and the sample count bound give
\(|F|\le (1+J^{-1})N/3+O(N/J)\). Restoring all the removed points
leaves the same bound. It also holds trivially for the sets of size
below \(N/3\).

Finally the full short count differs from \(w'\) by at most
\(J^{o(1)}\sqrt N=o(N/J)\) with probability tending to one, using
the linear test on all roles. The long count is \(w+o(N/J)\) by
Bernstein. Their sum is \(N+N/J+o(N/J)\), since both estimates hold on
the same event of probability tending to one.
Choose an outcome satisfying both conclusions and retain any \(N\)
of its points. They are distinct positive integers, and taking a
subset can only decrease \(\alpha\). As \(N/J=N^{140/269}\), this
proves Theorem~\ref{main}. \hfill\(\square\)

\clearpage
\appendix
\bookmarksetup{startatroot}
\part*{Estimates for the distribution of steps}
The estimates in Appendices~\ref{wing} and~\ref{saddle} are used only in Proposition~\ref{law}.
Their inputs are lists of positive real lengths with sum at most
one. Appendix~\ref{wing} gives the estimates on the two sides of
the cutoff. It uses Appendix~\ref{saddle} near the lower end of
the support, where an absolute error bound would be insufficient.
All terminating decimals in the finite calculations represent
exact rationals. Bounds on intervals are rounded outwards.

Appendix~\ref{programs} gives the integer calculations and their
source code. We specify each grid and the inequalities it must
certify where they first enter the proof.

\section{The fourth power under translation}\label{wing}
We prove the two estimates for the signed divisor test,
\eqref{eq:tent-input} and \eqref{eq:low-edge}. The difficulty is
that one coefficient of each translation is negative. Away from
the cusp of the tent we can use moments of the translations.
Near the cusp the truncation matters, and we need bounds for
the translated ramp \(f_1(t)=t_+\). Integrating these bounds gives
the higher powers. One further idea is useful when a single length
is large. We can remove that length and compare two translates of
the function that remains.

\subsection{Reflection and removal of a length}\label{app:reflection}
Use the notation of \eqref{extra-test}. Write \(X\) for the list
of lengths, \(s\le1\) for their sum, and \(U_X,V_X\) for the
corresponding products. Set
\[
 z=w+2s,\qquad r=b-w,\qquad p=z-b=2s-r,\qquad y=2b-w=w+2r.
\]
The tent \(\Psi_b\) is symmetric about \(b\). Reflecting each
translation \(d\) in the product about \(s\), so that \(d\)
becomes \(2s-d\), reverses the order of the three coefficients
in each factor. Hence
\[
     H_X(w,b)=(U_X\Psi_b)(z)=(V_X\Psi_b)(y).
\]
The mean displacement for \(V_X\) is \(2s/3\). The point
\(y-2s/3\) lies to the right of the cusp, or at the cusp,
precisely when \(r\ge2s/3\). We call this the right side,
and \(r<2s/3\) the left side.

Write \(F_{j,X}=V_X f_j\) and \(F_X=F_{4,X}\). Suppose a
largest length \(x\) satisfies \(x\ge r\). Write
\(X'=X\setminus\{x\}\), removing one occurrence, and put
\(v=y-x\). Since \(v\le b\), the last two translates in the
expansion of \(V_x\) see only the part of \(\Psi_b\) equal to
\(f_4\). Thus
\begin{equation}\label{remove-x}
 H_X(w,b)=\tfrac29 H_{X'}(w,b)+\tfrac89 D(v),\qquad
 D(v)=F_{X'}(v)-\tfrac18 F_{X'}(v-x).
\end{equation}
Subtracting \(t\) from both \(w\) and \(b\) preserves \(r\)
and replaces \(v\) by \(v-t\). The same identity therefore
holds inside the integral in \eqref{extra-test}, even when
\(b-t<0\), in which case both sides vanish. Appendix~\ref{saddle}
bounds \(D\) and \(F_{X'}\) from below independently of the
arguments here.

\head{A fourth power on one side of the origin.}
We first prove a moment estimate up to the mean displacement.

Write \(S_t f(x)=f(x-t)\), and put
\[
       V_t=(2+8 S_t-S_{2t})/9,\qquad
       F_j(x)=\left(\prod_i V_{t_i}\right)f_j(x),\qquad
       m=\frac{2}{3}\sum_i t_i,\quad R_3=\sum_i t_i^3,
\]
where the list of lengths \(t_i>0\) is finite and may be empty.
For every \(y\ge0\) one has
\begin{equation}\label{edge-four}
       F_4(m+y)\ \ge\ y^4+\tfrac{16}{27}yR_3.
\end{equation}
At \(y=0\) this gives a nonnegative value, even though the
fourth centred moment of the signed measure is negative for a
nonempty list.

\begin{proof}
Use subscript \(-i\) to omit one factor. The polynomial
\(V(z)=(2+8z-z^2)/9\) satisfies
\[
 (2/3)V(z)-zV'(z)=\tfrac4{27}(1-z)^2.
\]
Writing \(f_4(x)=xf_3(x)\) and commuting multiplication by \(x\)
through the factors gives
\[
 F_4(m+y)= y F_3(m+y)+\tfrac4{27}\sum_i t_i
              (1-S_{t_i})^2 F_{3,-i}(m+y).
\]
Since \(f_3''=6f_1\), the second difference is \(6t_i^2\) times the average of
\(F_{1,-i}(m+y-U-U')\) for independent \(U,U'\) uniform
on \([0,t_i]\). To estimate this average put
\(g(u)=e^{2iu/3}V(e^{-iu})\).
Expansion gives \(|g(u)|^2=1-\tfrac{8}{81}(1-\cos u)^2\).
In particular all products of the \(g\)'s have modulus at most one.
The formula \(x_+=x/2+\pi^{-1}\int_0^\infty
(1-\cos(\omega x))\,d\omega/\omega^2\) now gives
\begin{align*}
 \mathbb E F_{1,-i}(m+y-U-U') &=
 \frac{y}{2}-\frac{t_i}{6}\\
 &\quad+\frac{1}{\pi}\int_0^\infty
 \frac{1-\operatorname{sinc}^2(\omega t_i/2)
       \Re\{e^{i(y-t_i/3)\omega}\prod_{j\ne i}g(\omega t_j)\}
       }{\omega^2}\,d\omega\\
 &\ge \frac{y}{2}-\frac{t_i}{6}+\frac{\mathbb E|U-U'|}{2}
 =\frac{y}{2}.
\end{align*}
Here \(\operatorname{sinc}(u)=\sin(u)/u\), extended by continuity.
The inequality uses the fact that \(\operatorname{sinc}^2(\omega t_i/2)\)
is the characteristic function of \(U-U'\), and
\(\mathbb E|U-U'|=t_i/3\). Substituting in the second differences gives
\(F_4(m+y)\ge y F_3(m+y)+4R_3y/9\).

Since \(F_4'=4F_3\), we can integrate this inequality. For \(y>0\),
\[
   \frac{d}{dy}\frac{F_4(m+y)}{y^4}
      =4\,\frac{y F_3(m+y)-F_4(m+y)}{y^5}
      \le -\frac{16R_3}{9y^4}.
\]
The ratio tends to one at infinity, since each factor has mass one.
Integrate from \(y\) to infinity and use continuity at zero.
\end{proof}

\head{Order of the proof.}
On the right we first estimate \(H_X\) alone by
\eqref{eq:right-base}. To include the integral and the marked
terms, we will use the weaker bound
\begin{equation}\label{bare-right-needed}
 H_X(w,b)\ge-10^{-42}
 \quad (s\le1,\ (1480/600)s\le z\le2.4).
\end{equation}
We prove \eqref{bare-right-needed} in
Subsection~\ref{app:cutoffs} by induction using \eqref{remove-x}.
The induction ends either on the right, where it uses only
\eqref{eq:right-base}, or on the left with all lengths below \(r\).
We treat the latter case in Subsections~\ref{app:left-large}
and~\ref{app:left-small}. These estimates are independent of the
right-side calculation for the extra prime. We can then combine
the two sides to prove the required bounds.

\subsection{The right side of the cusp}\label{app:right}
Let \(U=\prod_i U_{x_i}\) for a list of
sum \(s\le1\). Write \(H=H_X(w,b)\), \(H^*=H_X^*(w,b)\),
and \(H^+=\mathcal H_X(w,b)\), using
the step function \(\kappa\) of Section~\ref{arith}.
We will prove
\begin{align}
 H&>.00769s^4 &&(s>0,\ z\ge (1480/600)s,\ p\le4s/3),
 \label{eq:right-base}\\
 H^+&>10^{-5} &&(\text{under the hypotheses below}).
 \label{eq:right-plus}
\end{align}
In the second inequality require \(z\le2.4,\ p\le4s/3,\ w\ge.17\)
and one of
\[
       w\ge .1705+.50(1-s) \qquad\text{or}\qquad r=b-w\le1-s.
\]
The second alternative will arise on deleting a length.
Under this alternative we prove the same bound for \(H^*\)
alone, even if some lengths are eligible for the marked sum.
We may assume \(p\ge0\). If \(b>z\), replacing \(b\) by \(z\)
leaves every evaluation unchanged, since all arguments are then
on the increasing side of the tent. This replacement can only
decrease \(r\).
The empty list in \eqref{eq:right-plus} is immediate since
\(H=z^4\) and all additional terms are nonnegative.

We will use two bounds repeatedly. The Fourier multipliers of
\(U_x,V_x\) have modulus at most one by the identity for \(g\)
above and reflection. Thus \(|(U\Psi_b)(y)|\le b_+^4\).
Indeed, for \(b>0\), translating the tent to centre zero gives the
fourth power of the autocorrelation of \(\mathbf1_{[0,b]}\).
Its Fourier transform is nonnegative, so Fourier inversion bounds
the translated average by the height of the tent. We also have
\(|(Uf_j)(y)|\le y_+^j\) for integers \(j\ge1\), by the ramp bound
below and integration. Both bounds hold for \(V_X\) as well.

\head{The normalized test.}
For \(s>0\) divide the lengths, \(z,b,p\) by \(s\), denoting the
results by \(X_i,Z,B,P\) respectively. In the normalized test only,
reuse \(X\) for the scalar \(\max X_i\). Use
\(M_j=\sum X_i^j\), \(\mathcal U=\prod U_{X_i}\),
\(L(t)=(\mathcal U f_1)(t)\), and \(W=Z-4/3\).
The signed measure defining \(U_x\) has unit mass, mean \(4x/3\),
and centred moments of orders two, three and four equal to
\(0,8x^3/27,-8x^4/27\). When \(Z>2\), all arguments in
\((\mathcal U f_4)(Z)\) are nonnegative. We can therefore use
the full fourth moment for the first term in the identity
\[
 \Psi_B(y)=f_4(y)-8B^3 f_1(y-B)-8B f_3(y-B)-f_4(y-2B).
\]
The result is
\begin{align}
 s^{-4}H
 &= W^4-\frac{32WM_3+8M_4}{27}
       -8B^3 L(P)-8B(\mathcal U f_3)(P)
       -(\mathcal U f_4)(2P-Z),\label{eq:wing-bellman}\\
 (\mathcal U f_3)(P)&=6\int_0^P(P-t)L(t)\,dt.\notag
\end{align}
The last term can have either sign. For a lower bound we
subtract \((2P-Z)_+^4\). The two middle terms are controlled by
the same ramp \(L\), once at \(P\) and once integrated up to \(P\).
This is why the next estimates focus on that function.

\subsection{Bounds for the translated ramp}\label{app:ramp}
\head{An exponential bound.}
Suppose all \(X_i\le a\le1\). For convex \(g\) on \([0,a]\) with
\(g(0)=0\), write \([g]_a=jg(a)+g(1-ja)\) with \(j=\lfloor1/a\rfloor\).
Then \(\sum_i g(X_i)\le[g]_a\) by transferring mass to the larger
of two interior terms until one reaches an endpoint.
For \(\lambda>0\), put
\[
 M_U(s)=\begin{cases}
 (1+2r^2)/3,& r\ge1/2,\\
 (1+8r-2r^2)/9,&r<1/2,
 \end{cases}\qquad
 M_V(s)=(2+8r-r^2)/9,\qquad r=e^{-s}.
\]
These are the maxima on \(|z|=r\) of the moduli of
\((-1+8z+2z^2)/9\) and \((2+8z-z^2)/9\), by maximizing their
squared moduli as quadratics in \(\cos\arg z\).
Their logarithms are convex in \(s\) by the three-circles theorem,
and both maxima are one at \(s=0\). Plancherel thus bounds the
operator norm after conjugating \(\mathcal U\) by multiplication by
\(e^{-\lambda t}\) by \(\exp([\log M_U(\lambda\,\cdot)]_a)\).
Applying this estimate to one factor of
\(f_1=\mathbf1_{[0,\infty)}*\mathbf1_{[0,\infty)}\), then
Cauchy--Schwarz, yields
\[
 |L(t)|\le\frac{\exp(\lambda t+[\log M_U(\lambda\,\cdot)]_a)}{2\lambda}.
\]
The same bound holds for \(\mathcal V=\prod_iV_{X_i}\) with its own maximum.
At $\lambda=0$ truncate both inputs at $t$ and use the multiplier
bound one. As all shifts are nonnegative, this proves, for
\emph{any} list $T$, including the empty list,
\begin{equation}\label{eq:rampcontraction}
             |(U_T f_1)(t)|,\ |(V_T f_1)(t)|\le t_+ .
\end{equation} Reflection gives
\(L(t)=t-4/3+(\mathcal V f_1)(2-t)\).

\head{Comparing with a single translation.}
Each factor interpolates a quadratic at \(4x/3\) from its values
at \(0,x,2x\). To estimate the error for a product, first compare
one factor with translation by \(4x/3\).
On an exponential of real frequency \(\omega\)
in radians this gives a difference between \(U_x\) and \(S_{4x/3}\)
of at most \(4x^3|\omega|^3/81\), by the interpolation remainder
applied after taking an appropriate real projection. Telescope the
factors, all of modulus at most one. Since the second distributional
derivative of \(f_1\) is a point mass, Fourier inversion gives
\[
 |L(t)-f_1(t-4/3)|
 \le\frac1\pi\int_0^\infty\!
       \frac{\min(2,4M_3\omega^3/81)}{\omega^2}\,d\omega
 =\frac3\pi(2M_3/81)^{1/3}<.279 M_3^{1/3}.
\]
Indeed the difference on the left before taking absolute values is
continuous and supported on \([0,2]\), and the integrand majorizes
its transform.

\head{A one-sided estimate.}
For \(t\le4/3\) the comparison ramp is zero. We only need an
upper bound, so we can keep its oscillatory term in the Fourier
integral. Put \(R\ge M_3^{1/3}\),
\(v=(4/3-t)/R\), and split the integral at \(\omega=u/R\).
The low frequencies cost at most \(2Ru^2/(81\pi)\). At higher
frequencies keep the reference cosine, since the second derivative
contributes a minus sign. Thus
\begin{align*}
 \frac{L(t)}R
 &\le\frac1\pi\left(\frac{2u^2}{81}+
         \int_u^\infty\frac{1+\cos(vt')}{(t')^2}\,dt'\right)\\
 &=\frac1\pi\left(\frac{2u^2}{81}+
     \frac{1+\cos(uv)+uv\,\mathrm{Si}(uv)}u\right)-\frac v2 ,
 \qquad \mathrm{Si}(a)=\int_0^a\frac{\sin t'}{t'}\,dt' .
\end{align*}
The equality follows by parts and the Dirichlet integral.
For \(v\ge0\) the derivative of the last expression in \(v\)
is between \(-1/2\) and \(1/2\), since
\(0\le\mathrm{Si}(a)\le\pi\) by grouping successive half waves.
For later use, when \(.79\le v\le1.57\) we also have
\(L(t)\le R(8/81+1/2)/\pi<.191R\). Indeed take \(u=2\) and
write \((t')^{-2}=\int_0^\infty a e^{-at'}\,da\). The cosine integral
is nonpositive, as the damped integral from \(2\) onwards equals
\(e^{-2a}(a\cos(2v)-v\sin(2v))/(a^2+v^2)\le0\).
Absolute integrability justifies interchange. These ramp bounds also
hold for \(\mathcal V\) with centre \(2/3\), by the same interpolation.

\head{The sign of the phase at low frequencies.}
We sharpen this last inversion for \(\mathcal U\), using the
direction of the interpolation error. Write
\[
 g(a)=e^{4ia/3}U_1(e^{-ia}),\qquad
 \Phi(\omega)=\prod_i g(X_i\omega),
\]
where \(U_1(z)=(-1+8z+2z^2)/9\). With \(h=a/3,\ c=\cos h\),
\[
 \Im g(a)=\tfrac89\sin h(1-c^3),\qquad
 1-\Re g(a)=\tfrac49(1-c)^2(2c^2+4c+3)\le a^4/81.
\]
On \(0\le a\le3\) the real part is positive, as is seen directly
from \(9\Re g=-\cos(4h)+8\cos h+2\cos(2h)\).
Also \(|g|\ge7/9\) by the modulus identity for the reflected
polynomial. Thus for \(0\le R\omega\le3\) the arguments of these
factors are nonnegative with sum at most
\[
 \frac{\pi}{2}\frac97\,\frac4{81}M_3\omega^3<\pi ,
\]
using the interpolation bound on \(|g(a)-1|\). In particular
\(\Im\Phi\ge0\). Telescoping and retaining the pair errors gives
\[
 1-\Re\Phi\le M_4\omega^4/81+8 M_3^2\omega^6/6561.
\]
Indeed the extra error beyond \(\sum_i(1-\Re g_i)\) is at most
\(\sum_{i<j}|g_i-1||g_j-1|\).

In the inversion at \(t=4/3-vR\) the numerator is
\(\Re(e^{-ivR\omega}(1-\Phi))\). Its sine part is nonpositive
up to \(R\omega=\pi/v\), and the cosine part is nonpositive
from \(\pi/(2v)\) to \(\pi/v\). Integrate the last displayed
estimate up to the first transition, using \(M_4\le R^4\).
Beyond the second use the old interpolation bound. In the upper
bound for \(L(t)/R\) with \(u\le3\) we may therefore replace
\(2u^2/81\) inside the parentheses by
\[
 K(u,v)=\frac{2(u^2-u_1^2)}{81}+\frac{u_0^3}{243}
                  +\frac{8u_0^5}{32805},
 \quad u_0=\min(u,\pi/(2v)),\quad u_1=\min(u,\pi/v),
\]
with both minima \(u\) at \(v=0\). This upper bound, as a function
of \(v\), is .89-Lipschitz. Indeed the two nonconstant parts of
\(K\) have opposite derivative signs, with magnitudes bounded by
\(4\cdot3^3/(81\pi)\) and
\(2(3^4/81+40\cdot3^6/32805)/\pi\), respectively. Divide by
\(\pi\) and include the previous \(1/2\).

One more use of the sign improves the cubic estimate. For
\(r=4/3-P\ge0\), let \(\phi(\omega)\) be the characteristic function
of the centred signed measure of \(\mathcal U\).
Then
\[
 (\mathcal U f_3)(P)=-\frac4{27}M_3+
 \frac6\pi\int_0^\infty
 \frac{\Re\{e^{ir\omega}(\phi(\omega)-1)\}}{\omega^4}\,d\omega.
\]
Indeed use \(2(-t)_+^3=|t|^3-t^3\) at \(t=r\) plus the centred
variable, subtracting the same identity at \(r\). The second moment
vanishes and
\[
 |t|^3=\frac{12}\pi\int_0^\infty
   \frac{\cos(t\omega)-1+(t\omega)^2/2}{\omega^4}\,d\omega
\]
by three integrations by parts. The real part of \(\phi-1\)
contributes nonpositively up to \(\pi/(2r)\) and at most
\(32r^3/\pi^4\) thereafter. Since
\(|\Im\phi|\le\min(1,4M_3\omega^3/81)\), the sine term costs
at most \((9/\pi)(4/81)^{2/3}rM_3^{2/3}\). Hence
\[
 (\mathcal U f_3)(P)\le -4M_3/27+.39rM_3^{2/3}+.33r^3 .
\]
For \(M_3^{1/3}\ge1.755r\) the right side is decreasing in \(M_3\).

\subsection{Computing the ramp bounds}\label{app:ramp-table}
The following construction gives intervals for \(L(t)\) valid
for every list whose largest normalized length is at most \(a\).
We call \(a\) the cap. First apply the bounds just proved to
all lists with that cap. Next remove one largest length and
use the table for the remaining list. Each pass gives valid
bounds on its own.

\head{Initial tables.}
Use \(m=600,\ Q=3\cdot10^6\), storing lower and upper bounds for
\(L\) on each closed cell \([j,j+1]/m\) in \([0,2]\) in units
\(1/Q\), rounded outwards. An extra node records \(L(2)=2/3\).
Apply the direct bounds for
\(a=i/100,\ 1\le i\le100\), with
\(\lambda=1,\ldots,10,12,14,16,20,25,32,45,60,90\).
Bound \(e^{\pm1/m}\) above by \(m/(m\mp1)\),
rounding powers, maxima and their products upwards in units of
\(10^{-80}\). The displayed maxima are increasing in \(r\) on
\([0,1]\). For the cube root compare cubes of integers.
At each cell intersect all the intervals obtained in this way,
including the reflected bounds. In particular one may always
intersect with the interval given by \(|L(t)|\le t\).

For the one-sided estimates near \(4/3\), obtain \(R\) by rounding
\(.279 [x\mapsto x^3]_a^{1/3}\) upwards in units \(1/Q\),
dividing by .279 and rounding upwards again. If \(0\le v\le4\) throughout a
cell, evaluate both upper bounds on \(L(t)/R\) for
\(u=h/4,\ 7\le h\le12\), at the midpoint value of \(v\)
rounded to the nearest multiple of \(1/2000\), taking the least result.
Use \(3.14159<\pi<3.14160\), rounding \(u_0\) up and \(u_1\)
down. In the positive term use \(3.14159\) in the denominator and
\[
 \cos t+t\,\mathrm{Si}(t)
 \le1+\sum_{k=1}^{23}\frac{(-1)^{k+1}t^{2k}}{(2k-1)(2k)!}
 \qquad (0\le t\le12)
\]
by the alternating tail. Round upwards in units \(1/Q\) before
and after multiplying by \(R\). Add .001 for the argument error,
since \(.89(1/(2m)+R/4000)<.001\).

\head{Integrating the multiplier.}
In the range of short lengths a pointwise maximum on each circle
can lose too much. The remedy uses the lengths twice, as the
arguments of the multipliers and as the weights in H\"older's
inequality. With \(U(z)=(-1+8z+2z^2)/9\) and
\(d\mu(v)=dv/(\pi(1+v^2))\), inversion on the line of real part
\(\lambda>0\) gives
\begin{align*}
 2\lambda e^{-\lambda t}|L(t)|
 &\le\int\prod_i |U(e^{-\lambda X_i(1+iv)})|\,d\mu(v)\\
 &\le\prod_i
   \left(\int |U(e^{-\lambda X_i(1+iv)})|^{1/X_i}d\mu(v)\right)^{X_i}.
\end{align*}
The first line follows by taking the modulus of the inverse
transform of the ramp, with denominator \((\lambda+i\lambda v)^2\).
It suffices to bound just one integral uniformly for \(0<x\le a\),
where \(a\) is a cap on the largest length.

The even powers are especially simple. Write \(c_j\) for the
coefficients of \((-1+8z+2z^2)^k\), and \(D_k(x)\) for the
integral with exponent \(2k\) and length \(x\). Then
\[
 D_k(x)=9^{-2k}\sum_{j=0}^{2k}
 c_j\left(c_j+2\sum_{i<j}c_i\right)e^{-2j\lambda x}.
\]
Indeed the transform of \(\mu\) at frequency \(u\) is \(e^{-|u|}\),
so indices \(i,j\) contribute at \(2\max(i,j)\).
For \(x\le.04\) use \(M_U(.04\lambda)^{25}\), by log convexity.
For a cell with endpoints \(l,h\) in \([.04,.50]\) write
\(1/(2h)=k+\theta\), \(0\le\theta<1\). Since the modulus is at most
one, convexity in the exponent gives the upper bound
\((1-\theta)D_k(x)+\theta D_{k+1}(x)\). Use \(l\) in all terms
with positive coefficient and \(h\) in the others.

Take the running maximum over cells of width \(1/6000\).
Before starting the recursion, intersect the resulting ramp
bound with the previous upper table. Use caps from .04 to .50,
ramp indices
through \(4m/3\), and \(\lambda=4,5,6,7,8,9,10,11,12,14,16\).
For \(u=\lambda/6000\) enclose \(e^u\) between
\((1+u/4096)^{4096}\) and \((1-u/4096)^{-4096}\), using
twelve squarings. Powers and reciprocals are rounded outwards in
units of \(10^{-40}\), and the final ramp bound upwards in units
of \(1/Q\).

\head{Removing the largest length.}
Start with a separate table for each cap \(a\).
If the largest normalized length
\(X\le .04\) use the direct bounds at .04. Otherwise split the
possible \(X\)'s into cells of length \(1/m\). Remove one largest
factor. The remaining lengths have sum \(1-X\), so their ramp
values at \(t-i X\), \(i=0,1,2\), are
\[
 (1-X)L_*\left(\left[\frac{t-i X}{1-X}\right]_{[0,2]}\right)
          +(t-i X-2(1-X))_+ ,
\]
where brackets mean clipping, and \(L_*\) is a ramp on
renormalizing the remaining lengths to sum one. At \(X=1\)
omit the first term. The ratio has extrema at corners of each
rectangle of \(t,X\). For the side at \(X=1\) allow all of
\([0,2]\) if the \(t\)-cell contains \(i\), and otherwise use
the limit zero or two. For the remaining lengths use the previous
table with cap \(\min(1,h/(1-h))\) rounded up to a hundredth,
where \(h\) is the largest-length cell's upper endpoint rounded
up to a hundredth. Use cap one when \(h=1\). To bound an interval of clipped arguments quickly
one may enlarge the upper table by taking running maxima and
decrease the lower table by taking the larger of the prefix and
suffix minima. The former table is increasing and the latter
decreases to a minimum and then increases. Thus interval bounds
follow from the two endpoints and the minimum if included.
Combine the three enclosures with coefficients \((-1,8,2)/9\)
and intersect with the direct bounds at the \(X\)-cell's upper
endpoint rounded up to the next multiple of \(1/100\). For each
cap from .04 up, take the smallest interval containing the bounds
for all permitted largest lengths and intersect it with the old
interval for that cap. Repeat fourteen times. This is a finite
induction and requires no assertion of convergence.

\head{Loss of modulus at a common frequency.}
For each largest-length cell we now strengthen the upper bound
on the ramp. This correction is made after the recursion, so it
does not affect any of the capped tables used above.
Let \(x_1,\ldots,x_k\) be any recorded lengths, in decreasing
order. In either one-sided estimate with \(7/4\le u\le3\)
we may subtract from the upper bound for \(L(t)\) the quantity
\[
 \sum_{i=1}^k(7/9)^{i-1} x_i\,\frac4{81\pi}
   \left(\frac{\pi}{2}-B(3x_i/R)\right),\qquad
 B(v)=\frac{v^3}{12}-\frac{v^5}{120}+\frac{v^7}{2240}
                                      +\frac{v^{11}}{5702400}.
\]
Indeed the tail originally used \(|\Phi|\le1\). By telescoping
the moduli and using \(7/9\le |g|\le1\),
\[
 1-|\Phi(\omega)|\ge \frac4{81}
   \sum_{i=1}^k(7/9)^{i-1}(1-\cos(x_i\omega))^2 .
\]
Integrate against \(d\omega/(\pi\omega^2)\) from \(3/R\) to infinity.
The integral of \((1-\cos t)^2/t^2\) over the positive axis is
\(\pi/2\), by writing the numerator as
\(2(1-\cos t)-(1-\cos(2t))/2\).
Its integral to \(v\le3\) is at most \(B(v)\), by squaring
\(t^2/2-t^4/24+t^6/720\) and dropping the negative term in degree ten
before dividing by \(t^2\).

There is a second saving on a disjoint interval. When
\(.90\le v=(4/3-t)/R\le1.55\), we may also subtract
\[
                  .0095\sum_{i=1}^k x_i^3/R^2 .
\]
For \(0\le a\le7/4\), putting \(h=a/3\) in the formula for
\(\Im g(a)\) and using
\(\sin h\ge h-h^3/6,\ 1-\cos h\ge h^2/2-h^4/24\)
and \(\cos h\ge1-h^2/2\) gives \(\Im g(a)\ge.0379 a^3\).
The pair error above is at most \(8M_3^2\omega^6/6561\), hence
\(\Im\Phi\ge.031 M_3\omega^3\) on \(R\omega\le7/4\).
The real-part estimate on this interval is unchanged in both
bounds. The sine part saves at least
\[
 \frac{.031 M_3}{\pi R^2}\int_0^{7/4} t'\sin(vt')\,dt'
 > \frac{.0095 M_3}{R^2}.
\]
Indeed with \(z=\min(.9t',3.14-1.55t')\) the integral of
\(t'(z-z^3/6)\) exceeds .97, by splitting at \(314/245\).

Use the same rounded radius \(R\) as in the one-sided estimates,
from the largest length rounded up to a hundredth. For each
\(x_i\), use its upper grid endpoint rounded up to a hundredth
in \(B\), and its lower endpoint elsewhere. The polynomial \(B\)
is increasing by its construction. Round down the rate multiplying
\(x_i\) before the factor \((7/9)^{i-1}\), and the rate
\(.0095/R^2\), in units \(1/Q\). Round each saving down again.
Use the sine saving only if the entire argument interval qualifies.
Initially use just \(k=1\), with zero lower endpoint for the initial cap.

\head{Using the same remaining list at all three arguments.}
The recursion above bounds the three terms from a removed
factor separately. We can do better by observing that all three
terms involve the same remaining list. Group the possible lists
according to their largest entry. Combine the three terms within
each group before taking a bound over groups.
Keep one row for the initial cap \(X\le .04\) and one for each
largest-length cell \(i\le mX\le i+1\), \(24\le i<m\).
Intersect the last cell-specific bounds with the final unrestricted
table and, for the upper bound up to \(4/3\), with the one-sided
bound above. At overlapping cell endpoints we may use either
valid row.

After removing \(X\), group the possible remaining lists by their
own largest length relative to \(1-X\). Use the initial cap as one
group. Group the other rows consecutively in blocks of \(g\) cells,
starting at \(24\). For a group, take the least lower and greatest
upper bound on each argument cell, intersecting with the cap
table at the upper end of the group. Include the exact extra node
at 2. All group endpoints are hundredths.

For each block of twelve original rows with upper endpoint \(h\),
retain the initial cap and every group with lower endpoint less
than \(\min(1,h/(1-h))\), interpreted as one at \(h=1\).
A list at a common endpoint can use the preceding group.
For each retained group take the three ranges of clipped arguments
by the corner rule above, using each individual original row.
In a range of cell indices \([l,r]\) take the least lower and
greatest upper bound, including both ends. One can do this with
two intervals of length \(2^{\lfloor\log_2(r-l+1)\rfloor}\)
abutting opposite ends. They cover the range and are contained in it.
Restore the scale and the affine continuation as before.
For three resulting intervals \([a_j,b_j]\) take
\[
  \left[\frac{-b_0+8a_1+2a_2}{9},
        \frac{-a_0+8b_1+2b_2}{9}\right].
\]
Only now take the least and greatest endpoints across groups.
Intersect with the old row. Every actual remainder lies in a
single group for all three arguments, so the intersection is valid.
When \(X=1\) its scaled ramp part vanishes and any group suffices.
Round outwards on the same grids throughout.

Leave the initial row unchanged and perform ten simultaneous
passes with \(g=12\) followed by five with \(g=6\). Update each
cap table by intersecting with the range over the improved rows
up to that cap. In the reflected left-side calculation below we
use the earlier cap tables, before these fifteen passes.

\head{From the ramp to the cubic.}
For each largest-length cell, including the case \(X\le .04\),
let \(Y_i\) be the final upper bounds on \(L\) in ordinary units,
intersecting the unrestricted, cell-specific and one-sided bounds.
For
\(P\in[j,j+1]/m\) an upper bound on \((\mathcal U f_3)(P)\) is
\[
 G_j=\frac6{m^2}\sum_{i=0}^j\big((j+1-i)Y_i-2\min(0,Y_i)\big).
\]
Indeed the kernel \(m(P-t)\) on a contributing cell lies between
\(j-i-1\) and \(j+1-i\), with zero contribution allowed in the
last cell. Round \(G_j\) upwards in units \(1/Q\).

There is one further gain in the cubic bound. Let \(X\) be the
largest length, \(S=1-X\), and use \(G\) for the cubic after
omitting this length. Then \(|G(t)|\le t_+^3\) by integrating
the ramp bound. By reflection
\[
 G(t)\le(t-4S/3)^3+(2S-t)_+^3 ,
 \qquad G(t)\ge (t-4S/3)^3-8S^3/27\quad(t\ge2S).
\]
Indeed the full polynomial is
\((t-4S/3)^3-8\sum_{i\ne\mathrm{max}} X_i^3/27\), and
the correction is a reflected cubic. If \(P\ge2S\) throughout
a cell, improve \(G_j\) by taking the minimum with
the upper bound on
\[
           \big(-G(P)+8G(P-X)+2G(P-2X)\big)/9
\]
from the last lower bound, the reflected upper bound and the
ramp upper bound, respectively. In forming this estimate use
the lower endpoints of \(P,X\) for the first term, the upper
endpoint of \(P\) and the lower endpoints of \(X,S\) for the
cube \((P-X-4S/3)^3\), the lower endpoints of \(P,X\) in
\((2-P-X)_+^3\), and the upper endpoint of \(P\) and lower
endpoint of \(X\) in \((P-2X)_+^3\). Round the result upwards
in units \(1/Q\).

Also let \(X_-\) be the lower endpoint of the \(X\)-cell and put
\(r_+=4/3-j/m\). If \(X_-\ge1.755r_+\), use the minimum with
the Fourier cubic bound at \(M_3^{1/3}=X_-\), \(r=r_+\),
rounded upwards. This is valid since \(M_3^{1/3}\ge X_-\).

\subsection{Polynomial bounds on the right}\label{app:right-poly}
The variables \(P\) and \(X\) now range over a finite grid
of intervals. We keep \(Z\) continuous. To bound the kernel
for every \(Z\) in a half-line, it will suffice to check the
coefficients of a quartic.

\head{The term without the extra prime.}
For \(P\in[j,j+1]/m\), \(0\le j<800\), put
\(P_-=j/m,\ P_+=(j+1)/m\). The last cell includes \(4/3\).
First expand \eqref{eq:wing-bellman} for \(Z=2.170+\Delta\),
\(\Delta\ge0\). Use \(Y=(Y_j)_+\) in place of \(L(P)\)
and \(G_j\) for the cubic. Subtract the fixed bound
\((2P_+-2.170)_+^4\) for the last term. In subtractions use upper
moments from \([x\mapsto x^k]_a\) at the exact upper endpoint
\(a\) of the largest-length cell, and \(Z-P_-\) for \(B\), except that
a negative cubic uses \(Z-P_+\).

There is a useful cancellation in the constant coefficient.
Since \(B=W+r\), the Fourier cubic bound gives
\[
 \tfrac{32}{27}WM_3+8B(\mathcal U f_3)(P)
 \le 8B(.39rM_3^{2/3}+.33r^3)-\tfrac{32}{27}rM_3 .
\]
For this combined cost use the smaller of the two upper bounds
at \(\Delta=0\). In the new bound use \(r_+\) in the positive part
and \(r_+-1/m,\ X_-^3\) in the subtracted part.
This comparison of constants does not change the higher coefficients.

The four nonconstant coefficients are positive. At
\(\Delta=89/300\) the polynomial is at least \(23139/Q\) on every
cell, even using Horner evaluation rounded down in units of \(1/Q\).
Since \(2.170+89/300=1480/600\) and \(23139/Q>.00769\),
this proves \eqref{eq:right-base}.

\head{Bounding the possible loss from the integral.}
The extra prime allows us to work with \(Z\) closer to \(2.170\).
A prime of length \(t\) subtracts \(t/s\) from both normalized
arguments \(Z,B\). Thus \(P=Z-B\) stays fixed, and we can reuse
the same ramp and cubic at \(P\). Put \(u=Z-t/s\). By the cost
we mean an upper bound for \(-s^{-4}H_X(w-t,b-t)\).
For \(u>P\) either of the following bounds applies,
\[
 (u-P)^4,\qquad
 D(u)+8(u-P)^3Y+8(u-P)(G_j)_++A(P),
\]
where
\[
 D(u)=12\int_0^2(u-v)_+^2(-L(v))_+\,dv,\qquad
 A(P)=12\int_0^P(P-v)^2L(v)_+\,dv.
\]
For the first use the centred tent. For the second expand the
tent at \(u\) with parameter \(u-P\), keeping the first term
as \(\mathcal U f_4(u)\). Integrating the ramp three times bounds
its negative part by \(D(u)\), since \(L(v)=v-4/3\) above two.
The last term costs at most \(A(P)\), as \(2P-u\le P\).
The same upper bounds with \((u-P)_+\) apply for \(u\le P\)
because that tent vanishes.

For \(h=38,\ldots,99\), on \(h/100\le t\le(h+1)/100\),
\[
 u\le v_h+\Delta,\qquad v_h=2.170-h/100,\qquad
  \int_{h/100}^{(h+1)/100}d\nu(t)
      \le \frac{k_h(2h+1)}{400h(h+1)}\le \frac{k_h}{200h} .
\]
The first mass bound is the trapezoid bound for the convex
function \(1/t\). Round it up in units of \(1/Q\). Use this
bound also at the cusp. In the deletion calculation use the
simpler last bound.
Use \((v_h-P_-)_++\Delta\) for \((u-P)_+\).
Bound \(D(v_h+\Delta)\) by \(D_0+D_1\Delta+D_2\Delta^2\)
using \((v_h+\Delta-v)_+\le(v_h-v)_++\Delta\).
If \(a_i\) bounds \((-L)_+\) on cell \(i\), and
\(l=\lfloor mv_h\rfloor\), take
\[
 D_0=\frac{12}{m^3}\sum_{i=0}^l(l+1-i)^2a_i,\quad
 D_1=\frac{24}{m^2}\sum_{i=0}^l(l+1-i)a_i,\quad
 D_2=\frac{12}m\sum_{i=0}^{2m-1}a_i .
\]
For \(A(P)\) use the first formula with \(j\) for \(l\) and
\((Y_i)_+\) for \(a_i\). The sums can be obtained efficiently
by repeated partial summation
via \(n^2=2\binom{n+1}2-n\).
For the constant term we keep the signs in the fourth-power
integral. Write $l_i$ for a lower bound on $L$ on cell $i$
and $a_i=(-l_i)_+$. In the upper charge for
$-(\mathcal U f_4)(u)$ replace $D_0$ by
\[
 \max_{0\le k\le\lfloor mv_h\rfloor}\frac{12}{m^3}
  \sum_{i=0}^k\left((k+1-i)^2a_i
                -(k-1-i)_+^2(l_i)_+\right).
\]
Round the two signed contributions separately towards \(+\infty\).
Indeed $u\le v_h+\Delta$ can be written $u=u_0+d$ with
$0\le u_0\le v_h$ and $0\le d\le\Delta$ when $u\ge0$.
For $k\le m u_0\le k+1$ the two squares bound
$m^2(u_0-v)_+^2$ from above and below on cell $i$. In the
increment to $u_0+d$ keep only the negative part of $L$,
using the previous $D_1,D_2$. The case $u<0$ costs zero.
Choose the cost polynomial with smaller rounded constant on
each hundredth and each cell, taking the first in case of equality.
Subtract its coefficients times the mass bound. Write the resulting
lower polynomial for \(s^{-4}H^*\) as \(F(\Delta)\).
In some ranges we improve the bound by retaining signs.

\head{The marked terms.}
An actual length \(x_i\ge.38\) in the marked sum has remaining
total at most .62 and increases \(w\) to \(w+x_i\ge.55\).
Thus \eqref{bare-right-needed} bounds its possible cost by
\(10^{-42}\) in the original units. Write \(X_-,X_+\)
for the endpoints of a largest-length cell. At an exact grid
point use the cell starting there, except at 1 where we use
the last cell. First consider the main hypothesis
$w\ge .1705+.50(1-s)$, so that $Z\ge1.50+.6705/s$.
We treat the deletion hypothesis separately in
Subsection~\ref{app:deletion-right}. For the main hypothesis,
there are three disjoint regions.
\[
\begin{array}{ll}
 mX_+\ge234,\quad j<600 &\text{long lengths
 (Subsection~\ref{app:long})},\\
 mX_+>220,\quad j\ge720 &\text{near the cusp
 (Subsection~\ref{app:cusp})},\\
 \text{all other cells} &\text{short lengths
 (Subsection~\ref{app:short})}.
\end{array}
\]
These names refer to the ranges in this table. In particular
the short calculation also includes some cells with a large \(X\).

\subsection{Short lengths}\label{app:short}
We first test each cell using only its largest length. Where
this gives too little, we record two, three or four of the
largest lengths. This gives sharper moment bounds and also
specifies the first few translations exactly up to the grid
spacing.

In either charge let $d=\min(\Delta,1480/600)$. By
\eqref{eq:right-base} a cost need only be paid below $u=1480/600$.
Thus $d$ suffices in the charge, since $v_h\ge0$. Evaluate the main
polynomial at $d$, saving $\Delta^4-d^4$, and subtract the nonnegative
quantity $d^3(1480/600-d)/4$ from the resulting bound. Call this
polynomial \(F_a(d)\). For \(s>.90\) we may also use \(F_b(d)\)
with the improved reflected bound for the constant term in
Subsection~\ref{app:long}, using \(v_h=2.170-h/100\).
Both polynomials have positive
nonconstant coefficients in the present region, the leading coefficients
being at least $.06$. For $s\le.90$ we have $\Delta\ge .075$.
Thus, writing all coefficients in units of $1/Q$, start with
\[
 \min\{F_a(0)+\lfloor .074F'_a(0)\rfloor,F_b(0)\}
\]
and after refinement add $\lfloor\min(F'_a(0),F'_b(0))/2000\rfloor$.
Only the constant of the main term is refined, by the same amount
in both runs.

The starting constant is at least $3000$ except on $2907$ cells
with $61\le mX_+\le233$, $350\le j\le600$. The following refinement
is used also for the long lengths.

\head{Recording several lengths.}
List the normalized lengths in descending order. Enclose the $k$
largest lengths by their upper indices $a_1\ge\cdots\ge a_k$ with
$x_i\in[(a_i-1)/m,a_i/m]$. Use the cell starting at an exact grid
point, with the last cell closed on the right. On these cells
the first three lengths exist, and the fourth exists when $a_1\le145$.
Enumerate all choices for the next index from \(1\) through
the previous one, retaining those with \(\sum a_i<m+k\).
It is enough to work with generic lengths. For a list of at
least three lengths, perturb the normalized lengths slightly at
fixed sum, avoiding all grid points. The estimates use at most
the first match here. At a discontinuity of its weight one may
approach with the largest length increasing, transferring a small
amount from a smaller entry. In case of ties choose a largest
entry and increase it. All unmarked expressions are continuous,
and every unused match has the stated error bound. This also
justifies using generic lengths in the finer subdivisions below.

\head{Improving the moments.}
Put \(h=\max(0,m-\sum a_i)\), \(h'=m+k-\sum a_i\). For \(h=qa_k+r\),
$0\le r<a_k$, the new bounds are
\[
 M_e\le m^{-e}\left(\sum_{i=1}^k a_i^e+qa_k^e+r^e\right)
 \qquad(e=3,4).
\]
Indeed the recorded upper lengths, completed greedily with the
last upper length as cap, dominate all partial sums. If their sum
already exceeds one we may use all the upper lengths as they stand.
Intersect with the old bounds. Use these improvements in the ordinary
third- and fourth-moment costs, keeping the alternative Fourier
cost unchanged and taking the better bound as before.

Expand the first \(k\) factors in the ramp \(L(P)\), where
\(mP\in[j,j+1]\). For a term indexed by \(i_1,\ldots,i_k\in
\{0,1,2\}\) the remaining list has sum \(S\) and the new argument
is \(v\), with
\[
 h\le mS\le h',\qquad
 p\le mv\le p+1+\sum_\ell i_\ell,\quad
 p=j-\sum_\ell i_\ell a_\ell .
\]
Use the capped table at \(\min(1,\lceil100a_k/h\rceil/100)\).
For the normalized argument clip to \([0,2]\) the interval with
endpoints \(p/(h')\) and \((p+1+\sum i_\ell)/h\), then round
outwards to table cells. Clipping also handles negative numerators.
Use the increasing upper envelope for a positive coefficient and
the lower envelope decreasing to its minimum and increasing thereafter
for a negative coefficient. Multiply the bound by \(S\) using the
appropriate endpoint and restore \((v-2S)_+\) by interval bounds.
This is exact outside the table range before taking interval bounds,
since the ramp vanishes below zero and is affine above \(2S\).
For the constant term of the main cubic-in-\(B\) cost, keep
the signed upper bound for \(L(P)\). Take its minimum with the
previous nonnegative upper bound and the positive part of the
one-sided bound using all \(k\) recorded lengths. In the integral
charge retain the original positive-part estimate.

Use the same expansion for the cubic in the ordinary cost.
Write $p'=p+1+\sum i_\ell$. A term vanishes if $p'\le0$.
For $p'>2h$ use $(p'/m)^3$ in absolute value. Otherwise take
$q=\lceil mp'/h\rceil\le 2m$. On the capped grid let $A_i$
be the positive part of the upper ramp if the coefficient is
positive, and the positive part of the negated lower ramp otherwise.
Include the final node at 2. An upper bound for the cubic with
this choice of sign, before multiplication by the absolute
coefficient, is
\[
 \left(\frac{h'}{m}\right)^3
 \min\left\{\left(\frac{q+1}{m}\right)^3,
       \frac6{m^2}\sum_{i=0}^q(q+1-i) A_i\right\}.
\]
Indeed the normalized argument is at most $q/m$. Integrating
the ramp against $6(v-u)_+$ gives the second bound and
contraction gives the first. There is a useful exception to
the crude absolute bound when $p'>2h$. If the coefficient is
positive and $p\ge2(h')$, then $v\ge2S$. The remaining
cubic is an ordinary polynomial there. It is at most
\[
        (v-4S/3)^3\le ((3p'-4h)/(3m))^3 ,
\]
since the correction is minus $8/27$ times the third moment
of the remaining lengths. Take the better bound.
Round each bound up, sum with
absolute coefficients, and divide by $9^k$ with upward rounding.
Intersect with the old cubic bound. The alternative Fourier
cost and the charge for the integral do not change.

For a negative coefficient and $p\ge 2(h')$, the corresponding
upper bound on the negated cubic is
\[
    \frac{8(h')^3-(3p-4(h'))^3}{27m^3}.
\]
This follows from the same polynomial and the bound $M_3\le S^3$
on the remaining list. When $h=0$ use the unrestricted cap and
the right endpoint $2$ for a positive numerator in the normalized
upper argument. A zero remaining total follows by the same affine
continuation. The ramp bound may be negative. If it is, use
$2.170-P_+$ in the corresponding positive contribution at $\Delta=0$.
All changes affect only the constant term.

\head{Cells requiring further subdivision.}
Of \(402959\) two-length cases, \(21760\) have lower bound below
$3000/Q$. These have either $a_1\le145$ or $a_1\ge195$.
In the former group there are $1577843$ three-length cases.
For those still below $3000/Q$ the $159662$ four-length cases
have minimum $1200/Q$. In the latter group we try the third
length, retaining also the two-length bound. Of $529966$ cases,
$23170$ remain below $1500/Q$. These have
\[
 195\le a_1\le233,\qquad 340\le j\le405 .
\]
On the entire rectangle $F_a(0)+\lfloor .075 F'_a(0)\rfloor
\ge105249$ in integer units. We may assume $s>.90$.

\head{Integrating before translating.}
The remaining cases have three substantial lengths. Write
\(\rho\) for the sum of all the others. Expanding the first
three factors creates \(27\) translates. Taking an absolute
bound at each displacement would lose the cancellation between
them. Instead, integrate first and evaluate the same increasing
function at \(27\) points. This function is
\[
 K(v)=\int(v-t)_+^4\,d\nu(t).
\]
Put \(c_0=-1,c_1=8,c_2=2\) locally and let
$\alpha$ range over $\{0,1,2\}^3$, with
$c_\alpha=\prod_{i=1}^3 c_{\alpha_i}$. Then
\begin{align*}
 \int(\mathcal U f_4)(2.170-t)\,d\nu(t)
 &\ge\frac1{729}\sum_{\alpha} c_\alpha
       K\left(2.170-\alpha\cdot x-\tfrac43\rho\right)
       -4.5\rho^3 .
\end{align*}
To see the error term, let $T$ be the residual list, of sum $\rho$.
We claim that
\begin{equation}\label{eq:interpolate-four}
 \big|(U_T f_4)(v)-f_4(v-4\rho/3)\big|
      \le \frac{32}{27}v_+\sum_{t\in T}t^3 .
\end{equation}
Replace one factor $U_t$ at a time by $S_{4t/3}$. Let $G$ be
the result of applying the other factors, including the shifts
already substituted, to $f_4$. Since $f_4^{(3)}=24f_1$, the bound
\eqref{eq:rampcontraction} gives $|G^{(3)}(v-u)|\le24v_+$ for $u\ge0$.
Now $U_tG(v)$ is the value at $4t/3$ of the quadratic interpolant
of $u\mapsto G(v-u)$ at $0,t,2t$. Its error is at most
\[
    \frac{|(4t/3)(t/3)(-2t/3)|}{6}\,24v_+
                  =\frac{32}{27}t^3v_+ .
\]
Summing proves \eqref{eq:interpolate-four}. Here $v\le2.170-.38=1.79$
and $\sum_{t\in T}t^3\le\rho^3$. The first three factors have
total absolute weight $(11/9)^3$. The integrated error is thus
at most $(32/27)(1.79)(11/9)^3(1.11)\rho^3<4.30\rho^3$,
which leaves the stated allowance.

To move from $2.170-t$ to $Z-t/s$, we lose at most $.4\Delta$
after integration. In fact the displacement is between
$-.49\Delta$ and $\Delta$, since $\Delta\ge .0005+.6705(1/s-1),\ s>.90$.
For the above largest-length cells the ramp tables give
\[
 (\mathcal U f_3)(v)\ge-.090\quad(v\ge0),\qquad
 (\mathcal U f_3)(v)\le.175\quad(0\le v\le1.79).
\]
Use the signed integration rule for the cubic on the first
$1200$ and $1076$ cells respectively, negating the lower table
for the first check. Above $2$ the cubic is nonnegative by its
polynomial. Since $(\mathcal U f_4)'=4\mathcal U f_3$, a shift
to the right uses the lower bound. A shift to the left uses the
upper bound, since then $0<Z-t/s\le 2.170-t\le1.79$.
Thus the loss after integration is at most
\[
  4(1.11)\max\{.090,.49\cdot .175\}\Delta
       =.3996\Delta<.4\Delta.
\]

Here are the details of the lower polynomial in this last test.
Let $Y_0,G_0$ bound the positive parts of the ramp and cubic
at $P$ using the three-length expansion and the unrestricted cap
on the residual list, intersected with the original bounds.
Use the ordinary third- and fourth-moment cost with the improved
moments above. For rounding, complete the three upper lengths
by a single remainder to give total one. If their sum exceeds
one, omit the remainder. This list dominates all the true partial
sums. Intersect the resulting moment bounds with the original ones.
Take the main term as before, now using $Y_0,G_0$.
For the integral use the preceding estimate and subtract
\[
  \sum_{h=38}^{99}\mu_h\left(8B_h^3 Y_0+8B_hG_0+A(.30)\right),
  \qquad B_h=2.170-P_- -h/100+\Delta ,
\]
where $\mu_h$ is the trapezoid upper mass. Indeed $2P-Z+t/s<.30$,
and $Z-t/s>P$ here. Use the upper table through index $180$ for
$A(.30)$. The quadratic coefficient is at least
$6(.836)^2-24(2.170)(1+1.11)/60>0$ since $Y_0\le 1/60$.
The cubic coefficient is at least $4(.836)-8(1+1.11)/60>0$
and the fourth coefficient is one. Keep just the constant and
linear coefficients. With downward rounding, they are at least
$-35500/Q$ and $1$ respectively.

Let $x_-$ be the lower endpoint for the largest normalized
length. If $sx_1<.38$, then
\[
    \Delta\ge .0005+.6705(x_-/.38-1)_+ .
\]
If $sx_1\ge.38$, we can instead use a match. The remaining
sum is at most $.62$, with entries at most $.39$, so its third
and fourth moments are at most $.095,.037$. The linear argument
of the matched term divided by the residual sum is at most
$(406/600-.38)/.62<.5$ when positive. The unrestricted upper
ramp and integrated positive ramp up to $1/2$ are at most
$.0064,.0017$ respectively (use indices through $300$).
By the matched estimate below, with $Z_k$ replaced by $2.170$,
the gain is at least
\[
 \frac{.21}9\left[.963^4-\frac{32(.964)(.095)+8(.037)}{27}
   -8(1.61)^3(.62)(.0064)-8(1.61)(.62)^3(.0017)\right]>.0139.
\]
This alone pays the possible negative constant and leaves more
than $1500/Q$. All other marks can be discarded as before.

For explicit rounding, subdivide each of the three length cells
and the argument cell into $F=1,2,4,8$ equal parts, each time
revisiting only the original boxes not yet settled. Put $M=600F$
and let $b_i/M$ be the upper endpoints of the lengths. Keep
$b_1\ge b_2\ge b_3$, $\sum b_i<M+3$. Use the same residual
rules with location units $1/M$, reading the original tables
in units of $1/m$. Use $P_-$ rounded down to units of $1/D$
where $D=60000$. For the kernel arguments use
\[
  2.170-\frac{\sum_i\alpha_i b_i}M
    -\frac{4(M-\sum b_i)}{3M}
    +\frac1M\sum_i(\alpha_i-4/3)e_i,\qquad 0\le e_i\le1 .
\]
Take the lower endpoint for positive signs and the upper
endpoint for negative signs. On $[l,l+1]/(3M)$ the density
$\kappa(t)/(2t)$ is bounded by its endpoint values with $\kappa$
fixed on that cell. Round these values divided by $3M$ outwards
in units of $10^{-10}$. Integrate the fourth power exactly by
differences of fifth powers, then round the integral outwards
in units of $1/Q$. Round the lower bound for $\Delta$ down
in units of $1/D$. The counts of retained subcells tested in
these four passes are $23170,12030,26076,26768$. In the last pass the
least integer lower bound is $5520$, completing the short calculation.

\subsection{Near the cusp on the right}\label{app:cusp}
We return to the original units for the deletion step.
Assume the main hypothesis $Z\ge1.50+.6705/s$, with $mX_+>220$
and $j\ge720$. Write $x=sX$ and $r=b-w=s(2-P)$.
If $x\ge r$, delete $x$ by \eqref{remove-x}, also inside the
integral. The residual sum $s'=s-x$ satisfies
$s'\le 1-r$ and $r\ge 2s/3\ge2s'/3$.
Thus the right-side deletion estimate for $H^*$ alone applies.
If necessary $b$ can be clipped to $w+2s'$ without changing
the residual evaluations, which only decreases $r$.
In the principal bracket of \eqref{remove-x}, in original units,
write $v=w+2r-x$. Since $2s/3\le r\le .8s$, we have $v\le z\le2.4$ and
\[
 v-\tfrac23(s-x)=w+2r-\tfrac23s-\tfrac13x
 \ge .6705-s/6\ge .503 .
\]
Apply \eqref{ratio} in original units and \eqref{jensen-E}.
The principal bracket is at least $.001(.503e/4)^4-2\cdot10^{-44}$,
and each integral bracket is at least $-2\cdot10^{-44}$.
Using $\|\nu\|\le1.20$ and the cost bound for marked terms gives
\[
 H^+\ge \tfrac29\,10^{-5}+\tfrac89(.001)(.503e/4)^4-10^{-41}>10^{-5}.
\]
This application of deletion needs only the independent right-side
deletion calculation and the two-translate estimate.

Suppose now $x<r$. Retain the $17640$ cells with
$220<mX_+\le 600$, $720\le j<800$ and $mX_-<1200-j$.
Put
\[
 \begin{gathered}
 R=2-P,\quad j'=2m-1-j,\quad y=Z-2+2R,\quad
 y_0=(102+2j')/m,\\
 b_0=y_0-j'/m,\qquad d_0=y_0-2/3,\qquad \delta=y-y_0 .
 \end{gathered}
\]
Then $\delta\ge Z-2.170\ge1/2000$ and $B\le b_0+\delta$.
Let $Y',G'$ denote nonnegative upper bounds for the reflected first
and third powers at $R$. To obtain them, split the ratio of the
largest remaining length to the remaining sum into the hundredths
$[l/100,(l+1)/100]$. Use the left-closed convention at grid points,
assign $1$ to the last cell and an empty residual list to $l=0$.
Keep $l/100<X_+/(1-X_+)$, with infinite right side at $X_+=1$.
This gives $1623440$ cases. Repeat the last ramp recursion reducing
the remaining cap to $(l+1)/100$ when smaller. Intersect its upper
bound with the unrestricted final upper table for $L$ and reflect
by $(\mathcal V f_1)(v)=L(2-v)+v-2/3$, taking the upper endpoint
in the linear term. Integrate as for $G_j$, with $j'$ in place
of $j$, before taking positive parts.

Since $y-2B=2-Z<0$, the reflected expansion gives
\[
 s^{-4}H\ge (\mathcal V f_4)(y)
       -8(b_0+\delta)^3Y'-8(b_0+\delta)G'.
\]
The first term equals
\[
 (d_0+\delta)^4+
 \frac{32(d_0+\delta)M_3-8M_4}{27}
 -(\mathcal U f_4)(2-y).
\]
Charge $A(2-y_0)$ for the last term. Retain just the two largest
lengths in the middle term, replacing them by $X_-$ and
$(1-X_+)l/100$, the latter rounded down in units of $1/m$.
Both coefficients are lower bounds by monotonicity of
$v^3(32d_0-8v)$ on $[0,1]$, since $d_0\ge502/600$.

For the integral group adjacent hundredths starting at
$h=38,40,\ldots,98$. Sum the trapezoid mass bounds, each rounded
up separately in units of $1/Q$, giving total upper mass $3297858/Q$.
For $t$ in such a pair let $U=Z-t/s$ and $c=(1480-j)/m$.
If $U\ge1480/m$ the contribution has no cost by \eqref{eq:right-base}.
Otherwise the centred tent bound charges at most
\[
 (U-P)_+^4\le \min\{a_h+\delta,c\}^4,\qquad
 a_h=(b_0-h/100)_+ .
\]
For all $\delta\ge0$ this last expression is at most
\[
 a_h^4+4a_h^3\delta+6a_h^2\delta^2+
       (4a_h+c/4)\delta^3+\tfrac34\delta^4 .
\]
Indeed $\delta^4\le c\delta^3$ up to $c$ and the right side is
increasing thereafter. Thus the integral uses at most three quarters
of its mass in the fourth coefficient. Multiply the first four
binomial coefficients by the group masses and round up separately.
Charge the additional $c/4$ and the fourth coefficient $3/4$
using the total upper mass, rounding each upwards.

In increasing degree the coefficient minima for $s^{-4}H^*$ are
\[
       (22789,\ 1551010,\ 5253935,\ 4929479,\ 526606)/Q .
\]
For $s\ge .4$ the constant alone gives more than $10^{-5}$ in
original units. For $s<.4$ use $s\delta\ge .6705-.670s$ and the
fourth coefficient. These estimates leave ample room for the
possible cost of the marked terms.

\subsection{Long lengths under the main hypothesis}\label{app:long}
Here a large length may make the integral expensive, but it
can also supply a marked term. We first bound the integral,
then estimate the marked terms for the cells that still need
them.
Suppose $mX_+\ge234$, $P_-<1$ and $Z\ge1.50+.6705/s$.
Keep the sign of the ramp in the main term. In the polynomial
constructed with $(Y_j)_+$ add
$8(2.170-P_++\Delta)^3(-Y_j)_+$, rounding the coefficients down.
This uses $B\ge 2.170-P_++\Delta$. Do not change the ramp in the
integral charge.

Use the five ranges $(0,.60],(.60,.90],(.90,.95],(.95,.99],(.99,1]$
for $s$. If the upper endpoint is $d/100$, take
$v_h=2.170-h/d$, rounded up to units of $1/60000$.
Indeed $Z-t/s\le v_h+\Delta$ on the $h$th interval.
In all five runs convexity of $1/t$ gives the trapezoid bound
\[
 \int_{h/100}^{(h+1)/100}d\nu(t)\le
 \frac{k_h(2h+1)}{400h(h+1)}.
\]
Round this up in units of $1/Q$ before charging the integral.

For $s>.9$ we make one extra improvement to the constant term
of the charge. Put $u=Z-t/s$, where
$h/100\le t\le(h+1)/100$. Then
\[
 u\ge1.50+\min(d_h,d_h/.9),
 \qquad d_h=.6705-(h+1)/100 .
\]
Take $u_0=\min(u,v_h)$. Thus in the maximum for the constant
term above, it suffices to consider cells meeting the interval
between this lower bound, clipped above at $v_h$, and $v_h$.
Round the lower bound down to units $1/60000$, then to a cell
index, allowing one further cell on the left. For each retained cell take the smaller of
the previous running upper bound through that cell and the
reflected bound below. Take the maximum over the retained cells
and replace a negative result by zero.

For $A=u_0-4/3$, reflection gives the identity
\[
  -(\mathcal U f_4)(u_0)
   =-A^4+\frac{32AM_3+8M_4}{27}
      +(\mathcal V f_4)(2-u_0).
\]
For the negative fourth power take the smallest absolute argument
in the cell. For the middle term take the upper endpoint $A_+$.
If $A_+\ge0$ use the ordinary upper moment bounds. Otherwise use
$M_4\le X_+ M_3$ and multiply $32A_++8X_+$ by the upper bound for
$M_3$ if nonnegative, by $X_-^3$ if negative. For the final term
reflect the ramp table using
$(\mathcal V f_1)(v)=L(2-v)+v-2/3$. Integrate the resulting upper
table with the same two signed squares as before. The old $D_1,D_2$
still apply, since $0\le u-u_0\le\Delta$.

There is a second improvement when one length dominates.
Let \(x\) be the largest normalized length, \(r=1-x\), and let
\(G\) be the translate of \(f_4\) by the remaining product of
operators. For \(v\ge2r\) all its arguments are nonnegative, so
\[
 G(v)=(v-4r/3)^4-\frac{32(v-4r/3)M'_3+8M'_4}{27},
 \qquad M'_j=\sum_{i\ne\mathrm{max}}X_i^j\le r^j,
\]
where only one occurrence of the maximum is removed.
If \(u_0\ge2-x\), both \(u_0\) and \(u_0-x\) meet this condition.
Thus the identity
\[
 -9(\mathcal U f_4)(u_0)=G(u_0)-8G(u_0-x)-2G(u_0-2x)
\]
allows a direct estimate even if the last translate crosses zero.
Use this estimate for \(X_-\ge .8\) when the cell \([l,h]\)
of \(u_0\) satisfies \(l\ge 2-X_-\).
Put \(R=1-X_-\) and
\[
 A=h-4(1-X_+)/3,\qquad
 B_-=l-(4-X_-)/3,\qquad B_+=h-(4-X_+)/3.
\]
The right hand side of the identity is at most
\[
 A^4-8B_-^4+\frac{8(32B_+R^3+8R^4)}{27}+2(h-2X_-)_+^4,
\]
by the polynomial formula and the fourth-power contraction bound.
Here \(B_-\ge0\). Round the three arguments outwards in location
units, down for \(B_-\) and up for \(A,B_+\). Divide the resulting
upper bound by nine, rounding up in units of \(1/Q\), and take
the minimum with the preceding cell bound.

A useful saving applies to the centred tent charge.
Write $c=1480/600$. If $u\ge c$ there is no cost by
\eqref{eq:right-base}, since $P<1$. Otherwise put
$\delta=(u-v_h)_+\le\min(\Delta,c-v_h)$. Bound
$(u-P)_+^4$ by $((v_h-P_-)_++\delta)^4$, using $\Delta$ in
the first three powers and
\[
       \delta^4\le\tfrac45\Delta^4+\tfrac15(c-v_h)\Delta^3.
\]
Round up the extra cubic coefficient before multiplying by the mass.

\head{Reduction to finitely many values of the sum.}
In the resulting polynomial write \(f_i\) for the rounded coefficients
in units of $1/Q$. The coefficients $f_2,f_3,f_4$ are positive.
If $f_1<0$, subtract $\lceil f_1^2/(2f_2)\rceil$ from $f_0$
and replace $(f_1,f_2)$ by $(0,\lfloor f_2/2\rfloor)$, by completing
the square. Thus all nonconstant coefficients are nonnegative,
with $f_4\ge300000$. Retain the cells with
$f_0+\lfloor f_1/2000\rfloor<3000$, since $\Delta\ge1/2000$.
The numbers retained are $57482,78791,76306,78014,78468$.

Partition $(0,1]$ into bins with upper ends
$k/1000$, for $k=600,605,\ldots,900$ and then $901,\ldots,1000$.
Write $s_-$ for the preceding endpoint, zero in the first bin.
Put $Z_k=1.50+670.5/k$, rounded down in units of $1/60000$.
Evaluate the lower polynomial at $Z_k-2.170$ using Horner's rule,
rounding down in units of $1/Q$.

Consider a marked entry known to have normalized length at least
$z_0\ge .38$. Write
\[
 V=Z_k-4/3+z_0/3,\quad S=1-z_0,\quad U=Z_k-P_-,
 \qquad q=(P_+-z_0)_+ .
\]
The remaining list has total at most $S$ and entries at most
$X_+$. For $e=3,4$, put
$M'_e=d X_+^e+(S-d X_+)^e$, where $d=\lfloor S/X_+\rfloor$.
These bound the remaining moments by majorization.
For $q=0$ set $L_0=C_0=0$. Otherwise let $L_0$ be $S$ times
the nonnegative increasing upper envelope of the unrestricted ramp
table at $q/S$, rounding the table index up. Let $H$ be the
nonnegative piecewise constant upper table for this ramp, and put
\[
 C_0=\min\left(q^3,\,6S^3\int_0^{q/S}(q/S-v)H(v)\,dv\right).
\]
Use the upper sum $6m^{-2}\sum_{i=0}^l(l+1-i)H_i$ for the factor
after $S^3$, with $l=\lceil mq/S\rceil$. The unweighted
remaining tent has normalized lower bound
\[
 G(z_0)=V^4-\frac{32VM'_3+8M'_4}{27}
                   -8U^3L_0-8UC_0 .
\]
Indeed for the actual normalized length $z'\ge z_0$ the new
argument of the ramp is $P-z'$, the remaining total is $1-z'$,
and $(P-z')_+/(1-z')\le q/S$ when $z'<1$. Integrating
the ramp and using contraction gives the cubic estimate. For
$z'=1$ both terms vanish. The last fourth-power term vanishes since
$2P-Z-z'<0$. The uncut fourth moment bound increases in $V\ge.963$,
so taking $z_0$ is valid. Also $G$ with $Z\ge Z_k$ in place of
$Z_k$ is increasing. For $q=0$ this is immediate. For $q>0$ the
unrestricted table up to argument $1$ is bounded by $.037$. Hence
before rounding $L_0\le .037S$, $C_0\le .111S^3$ and
$U/V\le1.87$ since $P_->z_0-1/m$. The derivative divided by
$V^3$ is at least
\[
 4-(32/27+8\cdot.111)(.62/.963)^3
       -24\cdot 1.87^2\cdot .037\cdot(.62/.963)>0.
\]
Every mark can also be discarded with an error $10^{-42}$ in the
original units by \eqref{bare-right-needed}, since its length
$t\ge.38$ gives $w+t\ge(280/600)(s-t)$.
There are at most two marks and $\kappa(t)/9<1$.

\head{Using the two largest lengths.}
For the largest length add \(\kappa(s_-X_-)G(X_-)_+/9\)
if \(X_-\ge.38\), and zero otherwise. For the second length
we use both endpoints of its interval. The lower endpoint
guarantees a contribution from a mark. The upper endpoint
bounds the moments of all the remaining lengths.
If the result is below $.001$ and $X_-<.621$, split according to the second
length. For \(j=38,\ldots,52\) set \(z_j=j/(100s_-)\).
The first bin needs no split. In this paragraph \(j\) indexes
thresholds for the second length. Write \(z\) for that normalized
length, taking \(z=0\) if it is missing. If \(z\ge z_j\), its
actual length is at least \(j/100\), so a lower bound for the
gain is \(B_j=\kappa(j/100)G(\lfloor60000z_j\rfloor/60000)_+/9\),
up to the stated error for a discarded mark.
If \(z<z_j\), compute a moment improvement \(A_j\) as follows.
Put \(A=mX_+\), \(C=\lceil mz_j\rceil\). If \(C>A\) take
zero moment improvement. For $C\le A$, write $m-A=dC+e$, $0\le e<C$.
The moment bounds can be replaced by
\[
              M_i\le(A^i+dC^i+e^i)/m^i,\qquad i=3,4,
\]
by majorization. This also covers a missing second length.
Recompute just the constant coefficient in the main fourth moment
and the ordinary cubic cost, keeping the alternative cubic cost and
the integral charge unchanged.

There is a further saving in $A_{38}$. Put $C=\lceil mz_{38}\rceil$
and $r_0=m-A$. If $C<r_0$, the list after removing the largest
length has normalized cap at most $C/r_0$. Recompute the ramp
after this one removal. To specify the rounding, write $P_-=i/m$.
For the term shifted $\ell$ times by the largest length, put
\[
 l=i-\ell A,\qquad h=i+1-\ell(A-1).
\]
The residual total in mesh units lies in $[r_0,r_0+1]$.
Use the cap rounded up to a hundredth, with the lower and upper
envelopes on the cell indices from $\lfloor ml/(r_0+1)\rfloor$
to $\lfloor mh/r_0\rfloor$, clipped to $[0,2m]$. Scale by
the less favourable of $r_0/m,(r_0+1)/m$ for each bound,
then add $(l-2r_0-2)_+/m$ below and $(h-2r_0)_+/m$ above
for the affine continuation. Combining these bounds with
$(-1,8,2)/9$ gives a signed upper bound $Y'_i$ on the ramp,
rounding upwards. Add
$8(2.170-P_+)^3(Y_i-Y'_i)_+$ to $A_{38}$, rounding down.

For $s>.90$ and $z<z_{38}$, improve $A_{38}$ once more,
using a second calculation and taking the better guarantee.
Here $229\le C\le254$. Split the second normalized length $z$
according to $mz\le196$ or $b-1\le mz\le b$, $197\le b\le C$.
Use $b=196$ for the first group. Discard cells with $A<b-1$ or
$m-A+1<b-1$ except for the first group. In the other groups with
$m-A\le b$ take zero improvement. In each remaining group
intersect the old moment bounds with the bounds obtained above using
$b$ instead of $C$. Expand the first two entries, only the first in
the first group. The remaining total multiplied by $m$ lies in
$[h,h']=[m-A-b,m-A-b+2]$, or $[m-A,m-A+1]$ in the first group.
In particular $h>0$. Apply the short-length ramp and cubic rules
with residual cap $\min(1,\lceil100b/h\rceil/100)$, using
$h'$ for the upper endpoint. Intersect the \emph{signed} upper
bounds for the ramp and cubic with the previous ones. In the
notation of the short-length expansion, let $p\le mv\le p'$
bound the shifted argument. The upper table index can be taken as
$\lfloor mp'/h\rfloor$ clipped to $[0,2m]$, since the sum through
that cell covers the whole interval. When $p\ge2h'$ and the
coefficient is negative, bound the negated cubic by
\[
      \frac{8(h')^3-(3p-4h')^3}{27m^3},
\]
using its full polynomial, with the upper endpoint for the
remaining total. Recompute the change to the ordinary cubic and
fourth-moment costs as above, keeping the alternative cost. For
the signed ramp improvement use the factor $8(2.170-P_+)^3$ as
before. Take the least resulting improvement over the groups.
This is the second guarantee for $A_{38}$.

We can use both improvements simultaneously. Add
\[
 \min\big\{A_{38},\ \min_{38\le j<52}(B_j+A_{j+1}),\ B_{52}\big\}.
\]
Indeed the cases are $z<z_{38}$, $z_j\le z< z_{j+1}$ and
\(z\ge z_{52}\). The improvement of the moment bound concerns the
unmatched term alone.

The five minima after these operations, in units of $1/Q$, are
$1209068,3002,3001,3000,2476$.
Thus $1500/Q$ is available throughout, before negligible errors from
discarded marks.
Round \(V\) down in the positive fourth
power and add one location unit before bounding the negative moment
term. The two grids for the second length round the same threshold
in opposite directions. No conclusion at a discontinuity of
$\kappa$ uses the value to its right except when the actual length
is at least that threshold. For $s<.4$ the positive fourth-degree
coefficient still available above the first-bin argument gives a
uniform bound as in the other cells.

\subsection{The right side after a deletion}\label{app:deletion-right}
We need a bound on \(H^*\) alone, because removing a factor
does not introduce new marked terms in \eqref{remove-x}.
Here \(r\le1-s\), so \(1/s\ge3-P\) and \(w\ge.17\).
Rebase the polynomial for each argument cell at
\[
 Z_* = 2+.17(3-P_+),\qquad \Delta_* = Z-Z_*\ge0 .
\]
Apply the first polynomial with \(Z_*,\Delta_*\) in place of
\(2.170,\Delta\), including the corresponding change in the
last fourth power. When \(Y_j<0\) retain its sign in the main
term, adding
\[
                 8(Z_*-P_++\Delta_*)^3(-Y_j)_+
\]
with coefficients rounded down. All nonconstant coefficients of
this main polynomial are positive, with leading coefficient one.

The same reciprocal length which increases the unmatched term
also decreases the argument of every extra term. For
\(t\ge h/100\ge.38\) we have
\[
 Z-t/s\le \Delta_*+v_h,\qquad
 v_h=\big(2-(h/100-.17)(3-P_+)\big)_+ .
\]
Use this \(v_h\) in the original charge without the refined
reflected estimate. No match is used. Put \(R_0=1480/600\).
A charge is necessary only for \(Z-t/s<R_0\), by
\eqref{eq:right-base}, since \(P\) is unchanged. Hence we can
evaluate every charge at \(d=\min(\Delta_*,R_0)\).
The main polynomial at \(\Delta_*\) dominates its value at \(d\)
plus \(\Delta_*^4-d^4\).

Subtract the charges at \(d\) and then subtract the nonnegative
quantity \(d^3(R_0-d)/4\). The minima of the resulting coefficients
in ascending order, in units of \(1/Q\), are
\[
              (151178,\ 2425230,\ 5914948,\ 5686819,\ 429427).
\]
Restoring the unused \(\Delta_*^4-d^4\) now gives
\(s^{-4}H^*\ge151178/Q+.14\Delta_*^4\).
If \(s\ge.12\), the constant alone gives \(H^*>10^{-5}\).
Otherwise \(s\Delta_*\ge .17-.51s\), and
\(.14(.17-.51\cdot .12)^4>10^{-5}\).

\head{Restoring the scale.}
Under the main hypothesis and for \(s\ge .4\) we have at least
\((1200/Q)s^4-2\cdot10^{-42}>10^{-5}\).
For \(s<.4\) retain the fourth power with coefficient at least
\(.054\). In the cells accepted directly, at the cusp and in the
short calculation, we have \(s\Delta\ge .6705-.670s\).
Only the constant and linear terms were needed there.
For the retained long cells the first bin leaves
\(s(Z-Z_{600})\ge .6705-1.120s\) beyond the tested argument.
All coefficients of positive degree are nonnegative, so in
each case the remaining fourth power suffices.
The deletion case was established separately. This proves
\eqref{eq:right-plus}.

\head{Rounding and integer sizes.}
Use location
units \(1/60000\). Iterated powers multiply one factor at a time
with outward rounding in units of \(1/Q\), starting with the
coefficient for a term such as \(B^3Y\). Upper moments are rounded
up in these units. Cube roots of the upper third moment are
rounded up in location units by integer comparison. In the gain
round \(V\) down for the fourth power and use that value plus
one unit in the subtraction. Evaluate \(F\) by nested multiplication
rounding down. The exponential and trigonometric tables use
arbitrary precision. In the signed 64-bit arrays, ramp bounds
have magnitude at most \(2Q\), integrated fourth-power numerators
are bounded by \(48Q(2m+1)^3\), the reflected cubic numerator by
\(22Q(6m+3)^3\), and the Fourier cubic numerator by
\(2400Q(4m/3)^3/m\). The cusp calculation cancels
\(Q\mid m^4\) before forming the constant moment quotient.
Its numerator is at most \(64\cdot 730m^3\). The linear
numerator is at most \(64m^3Q\).
The remaining normalized products are bounded by \(10^5Q^2\),
apart from the raw moment and cubic calculations bounded by
$11Qm^4+20Qm^3$. The fine subdivisions use $M\le4800$ and
cancel $M\mid Q$ before forming a fourth-power numerator. In
the cubic calculation $3p'$ is at most $3M$ when positive.
The corresponding products are below $2^{63}$. For the integrated
kernel the fifth powers and their prefix sums use arbitrary
precision integers.

\subsection{The left side for larger arguments}\label{app:left-large}
We now turn to the case in which \eqref{remove-x} cannot be
used. Suppose \(0<x=\max X<r<2s/3\) and \(w\ge .17s\).
We prove a lower bound for \(H_X^*\) under the mass bounds
below. Since the zero measure satisfies them, taking \(\nu=0\)
gives the same bound for \(H_X\).
Divide all lengths and \(w,b,r,y\) by \(s\), and the kernel
value by \(s^4\). We keep these normalized
variables until Subsection~\ref{app:cutoffs}. The measure
\(d\nu(t)\) remains in the original units, so an extra prime
of length \(t\) produces a displacement of \(t/s\).

In this subsection \(y\ge .75\) after normalization. Our aim
is a positive lower bound \(10/Q\). When \(y\le .75\) we will
need a different argument because the fourth power itself can
be very small.
Since \(y\le2b\) we have
\[
 H_X=F_X(y)-8b^3F_{1,X}(r)-8bF_{3,X}(r),
                 \qquad b=y-r,\quad y=w+2r.
\]
The assumptions on the extra measure used here are
\[
 t\ge .38,\quad \nu([0,.40))\le .03,\quad
 \nu([0,.60))\le .24,\quad \nu([0,.74))\le .49,\quad \|\nu\|\le1.20 .
\]
In increasing order of displacement split off .03, then .21, then .25 units of mass,
or as much as is available, splitting atoms if necessary.
The resulting four parts have mass at most \(c\)
and displacement at least \(g\), respectively, for the pairs
\[
              (c,g)=(.03,.38),(.21,.40),(.25,.60),(.71,.74).
\]

\head{A stronger moment estimate.}
The bound \eqref{edge-four} can be improved because every
length is below \(2/3\). Write \(M_3=\sum x_i^3\), \(d=y-2/3\).
For \(d\ge0\) we claim
\begin{equation}\label{eq:extra-moment}
 F_X(y)\ge d^4+\tfrac{16}{27}d M_3
          \left(1+\tfrac14\min(1,d/.90)^3\right).
\end{equation}
Indeed consider the average in the proof of \eqref{edge-four}
with one length \(x_i\) removed. The interpolation bound for the
remaining ramp, extended by scaling, gives a second lower bound
on that average at \(2/3+d\), namely
\[
 d-x_i/3-.279\Big(\sum_{j\ne i}x_j^3\Big)^{1/3}\ge d-.45,
\]
because \(x_i\le2/3\) and \(\sum_j x_j^3\le4/9\).
Together with the earlier \(d/2\) this gives
\(d/2+(d-.90)_+/2\). In the differential inequality
for \(F_X(2/3+d)/d^4\) this adds a gain of at least
\[
 \frac{16M_3d^4}{9}\int_{\max(d,.90)}^\infty
       \frac{u-.90}{u^5}\,du
 \ge \frac{16M_3d^4}{9\cdot12\max(d,.90)^3}.
\]
This is \eqref{eq:extra-moment}.

\head{Keeping two lengths together.}
A large second length affects the upper bound for the ramp,
but also contributes to \(M_3\) in \eqref{eq:extra-moment}.
We record the two largest lengths together to keep both effects.

Take \(w\ge .17\) and \(y\ge .75\) in the normalized variables.
Construct the capped ramp tables as in Subsection~\ref{app:ramp-table},
interchanging \(U,V\), moving the centre to \(2/3\) and using
coefficients \((2,8,-1)/9\). Use the reflected interpolation
bound without the additional integration against the Cauchy
measure. Use the simpler \(.191R\) estimate when
\(.79\le(2/3-t)/R\le1.57\) throughout a cell.
We can sharpen the initial intervals by reflection. Take the
right ramp tables after the first fourteen passes, with their
cap restrictions, and intersect the initial bounds on the left with
\[
       F_{1,X}(t)=t-2/3+(U_Xf_1)(2-t).
\]
The affine summand takes its two endpoint values as bounds.
All cells are closed for purposes of inequalities by continuity.
Perform fourteen passes on the intersected tables.
For each cell \([x_-,x_+]\) of the largest length other than the
initial cap .04, remove that length. Denote the largest remaining
length in units of the remaining sum by \(q\).
For \(l=0,\ldots,99\) consider \(l/100\le q\le(l+1)/100\).
Assign \(x\) at an exact grid point to the cell starting there.
Since \(x/(1-x)\ge q\ge l/100\), we need only keep
\(x_+>l/(100+l)\).
Repeat the last ramp recursion with the additional cap
\((l+1)/100\) on the normalized remaining list, intersecting
with the previous upper bounds for this largest-length cell.
Use these upper bounds \(Y_j\) and their integrated cubic bounds
\(G_j\). The same cell forces
\[
       M_3\ge M:=x_-^3+\big((1-x_+)l/100\big)^3 .
\]
For the initial cap use \(M=0\) and the original cap bounds.

Use \(m=600,\ Q=3\cdot10^6\) as before. For \(r\in[j,j+1]/m\),
\(0\le j<400\), take
\[
 y_0=\max(450,102+2j)/m,\quad b_0=y_0-j/m,\quad d_0=y_0-2/3 .
\]
Keep the initial cap and the cells with \(x_+\le(j+1)/m\).
For \(u=y-y_0\ge0\), a polynomial lower bound on \(H_X^*\) is
\[
  (d_0+u)^4+C(d_0+u)-P(u),\qquad
  C=\tfrac{16}{27}M\big(1+\tfrac14\min(1,d_0/.90)^3\big),
\]
where
\[
 P(u)=8(b_0+u)^3(Y_j)_++8(b_0+u)(G_j)_++\sum_{c,g} c\,P_g(u).
\]
The height bound alone would consume more than the available
leading coefficient. We use it only near the origin.
Put \(B_g=(b_0-g)_++u\). For \(0\le u\le1/6\) a valid
choice of \(P_g\) by the centred tent bound is
\[
 P_g(u)=B_g^4-(1-\rho_g^4)u^4,\qquad
 \rho_g=\min(1,(1+5(b_0-g))_+).
\]
Indeed if \(b_0<g\), then \((b_0+u-g)_+\le\rho_g u\) even on \([0,1/5]\).
For \(j<174\) use instead the following shape bound on the first
three parts. Use it on all four parts for \(u\ge1/6\).
Let \(T_j\) be the upper integral for \(F_{4,X}\) at \((j+1)/m\)
using the positive part of the step function \(Y\). Take
\[
 P_g(u)=T_j+8B_g^3(Y_j)_++8B_g(G_j)_+ ,
\]
adding \(1/Q\) once to \(P\) when using this bound.
Indeed put \(b'=b-t/s\), ignoring negative values.
We have \(0\le b'\le B_g\). The integral uses the kernel
\[
   F_X(r+b')-8(b')^3 F_{1,X}(r)-8b' F_{3,X}(r)-F_X(r-b').
\]
The first term is at least \(-10^{-45}\) by \eqref{eq:saddle-envelope}
for \(0<r+b'\le1\), using \(E_X(z)\le(ez/4)^4\), and is nonnegative
for larger arguments by \eqref{edge-four}. The last term costs at most
\(T_j\), by monotonicity of the upper integral.
We sharpen only the constant term. Reflection of the full fourth
moment gives
\[
 F_X(y)=(d_0+u)^4+
  \tfrac1{27}\big(32(d_0+u)M_3-8M_4\big)-(U_X f_4)(2-y).
\]
Here \(M_4\le x_+ M_3\), \(32d_0-8x_+\ge0\) on retained cells
and \(32M_3/27\ge C\).
Use \(U_X f_1(t)=F_{1,X}(2-t)+t-4/3\) to get a step-function
upper bound \(L_+(t)\) for \((U_X f_1(t))_+\). For this purpose
apply one more largest-length recursion to the final capped tables,
without the restriction on \(q\), and take the affine term at the
right endpoint of each cell. In place of \(Cd_0\) take the larger
of \(Cd_0\) and
\[
  \frac{32d_0-8x_+}{27}M
       -12\int_0^{2-y_0+1/m}(2-y_0+1/m-t)^2 L_+(t)\,dt .
\]
In the initial cap the alternative cannot improve the bound.

For \(u\ge1/6\) the resulting coefficient minima, in ascending
order and in units of \(1/Q\), are
\[
 (-67270,\ 2677,\ 22502,\ 841758,\ 3000000).
\]
The minimum at \(u=1/6\), evaluated before taking minima across
cells, is \(5595222/(1296Q)\). Thus every such polynomial
is increasing and exceeds \(10/Q\) throughout this range.
On \([0,1/6]\) the corresponding coefficient minima are
\[
 (-24484,\ 4767,\ 8675,\ 748072,\ -600000).
\]
Each polynomial is again increasing there by combining its last
two terms. Thus we have a lower bound \(10/Q\) except on the
90885 cells whose constant term is less than \(10/Q\).
On these cells \(79\le mx_+\le312\).

\head{A third length on the exceptional cells.}
Write \(x_1=x,x_2,x_3\) for the three largest lengths in descending
order. Their existence follows from the additional integer check
\[
       100mx_+ + \min\{100mx_+,(m-mx_++1)(l+1)\}<100m .
\]
Indeed the upper estimates for the
two leading lengths sum to less than one. Keep the first two intervals
already obtained and divide \(x_3/(1-x_1-x_2)\) into hundredths
as for the second length. More explicitly, if a ratio belongs to
\([a,b]\) and the preceding remaining sum lies in \([d,D]\),
take \([ad,bD]\), capping the upper endpoint by the preceding
length's upper endpoint. Discard empty intervals. Use the new cap
on \(x_3/(1-x_1-x_2)\) to improve \(Y_j\) by expanding the first
two factors of \(F_{1,X}(r)\) and applying the capped ramp bounds
to the remainder. In each of the nine terms bound the normalized
argument by interval division, using the monotone upper envelope
or the lower envelope decreasing to a minimum and increasing
thereafter. Clip to \([0,2]\) before applying the tables, and add
\((t-2S)_+\) in original units when the remaining sum is \(S\)
and the unscaled ramp argument is \(t\). Keep the original \(G_j,T_j\).

Expand the first three factors of \(F_X(y)\). A term has coefficient
\(c_{i_1}c_{i_2}c_{i_3}/729\), with \((c_0,c_1,c_2)=(2,8,-1)\),
and fourth power \(F_{X'}(t+u)\), where
\[
 X'=X\setminus\{x_1,x_2,x_3\},\quad S=1-x_1-x_2-x_3,\quad
 t=y_0-\sum_{a=1}^3 i_a x_a .
\]
For a positive coefficient, bound \(t-2S/3\) below by \(v\)
using the affine expression \(d_0-\sum_a(i_a-2/3)x_a\).
If \(v\ge0\), use \((v+u)^4\) by \eqref{edge-four}.
Otherwise use zero with error at most \(2\cdot10^{-44}\)
by the unshifted bound of Appendix~\ref{saddle}, as
\(t+u\le y_0+1/6<2.4\).

For a negative coefficient put \(z=t_+\). The upper bound needed is
\[
   F_{4,X'}(z)+4uF_{3,X'}(z)+6u^2F_{2,X'}(z)+4zu^3+u^4
\]
when \(t\ge0\), by integrating the ramp on \([0,z]\) and using
\(F_{1,X'}(v)\le v\) thereafter. When \(t<0\) the same upper
bound is \(u^4\) by the absolute power bound. For \(k=2,3,4\)
one can use \(z^k\) for \(F_{k,X'}(z)\). For \(0\le z\le 2S\)
and \(S>0\), improve this by integrating the nonnegative part of
the capped upper ramp table against
\(k(k-1)(z/S-v)^{k-2}\) on \([0,z/S]\), multiplying by \(S^k\).
The cap is the upper bound on \(x_3/S\), rounded up in hundredths
and clipped at 1. For \(z\ge2S\) use instead the full polynomial
with \(p=z-2S/3\), namely the bounds
\[
  p^2,\qquad p^3+8Sx_3^2/27,\qquad
        p^4+32pSx_3^2/27
\]
in orders \(2,3,4\). Take the worse bound if the cell crosses the
boundary. Subtraction of \(P(u)\) with the improved ramp gives
a polynomial \(\sum_{i=0}^4 f_i u^i\) on each of the 6705020
remaining cells, in units of \(1/Q\) apart from the negligible
error just noted. To check all \(0\le u\le1/6\), write it in the
Bernstein basis of degree four in \(6u\). The minima of the
coefficients
\[
  12\cdot6^4\sum_{i=0}^j \frac{\binom ji f_i}{6^i\binom4i}
       \qquad(0\le j\le4)
\]
are
\[
    (2566080,\ 18969552,\ 39777120,\ 46929294,\ 256740).
\]
They exceed \(10\cdot12\cdot6^4\). The Bernstein basis is
nonnegative and sums to one, proving the bound.

\head{Integer arithmetic for the two checks.}
In the first check round down the two summands of \(M\) and the
parenthetic factor in \(C\) separately, then round down the
product and its multiple by \(16/27\). In the second summand
of \(M\) cancel \(Q/100^3=3\) first. The refinement rounds lengths
outwards on a mesh of \(1/60000\) and normalized arguments
outwards on the ramp grid. Upper integrals may include one extra
grid cell. Both checks round values outwards in units of \(1/Q\).
In the refinement powers are formed by repeated multiplication
with directed rounding after each step. The cumulative sums in
the integrated tables are bounded by \(24(2m+3)^3(2Q)\).
The first-stage products are bounded by \(11Qm^4+20Qm^3+4Q^2+10^{18}\)
before coefficient rounding, using \(mb_0\le507\) in the
correction terms, and by \(10^{12}\) in the subsequent
polynomial evaluation. The remaining refinement products are bounded
by \(10^{18}\). All these bounds are below \(2^{63}\).
Restoring scale, for \(s>.065\) we obtain at least
\(10s^4/Q>5.7\cdot10^{-11}\).

\subsection{The left side for small arguments}\label{app:left-small}
Near the edge, the size of the translated fourth power can
depend strongly on the entire list of lengths. We measure both
the main term and the possible loss using the Laplace envelope
\(E_X(y)\) of Appendix~\ref{saddle}. The key is to keep the
same exponential weight when passing to a shorter list.

Continue to use the normalized lengths, so \(\sum_i x_i=1\).
We assume \(w\ge .17,\ 0<x_i\le r,\ y=w+2r\le .75\),
and \(b=y-r\). We show
\[
    H_X^*\ge-10^{-45}\sqrt{E_X(y)}
\]
with the integral present or absent. Write
\(R(a)=V(e^{-a})\), and use the notation of Appendix~\ref{saddle}.
For the minimizer \(\lambda\) of \(E=E_X(y)\) put
\[
 a_i=\lambda x_i,\qquad \alpha=\lambda r,\qquad\beta=\lambda b .
\]
Thus \(\alpha\le .29\lambda,\ \beta\ge .17\lambda+\alpha\).
The cost to be paid from \(F_X(y)\), before including the integral, is
\(C=8b^3 F_{1,X}(r)+8b F_{3,X}(r)\).
Inversion on the line \(\lambda\) gives
\begin{equation}\label{eq:tilt-cost}
 |C|/E\le (4\beta^3+12\beta)e^{-\beta}.
\end{equation}
Indeed the absolute inversion factors on a line \(\sigma>0\) are
\(j/(2\sigma^j)\) for \(j=1,3\). The cost of the extra integral
is at most
\(23(.03e^{-.38\lambda}+.21e^{-.40\lambda}+.25e^{-.60\lambda}+.71e^{-.74\lambda})E\).
To see this put \(b'=b-t/s,\ d'=\lambda b'\) and ignore \(b'<0\).
The integrand is
\[
 F_X(r+b')-8(b')^3F_{1,X}(r)-8b'F_{3,X}(r)-F_X(r-b').
\]
The same inversion bounds its absolute value, in units of
\(E e^{-\lambda t/s}\), by
\[
       6+(4(d')^3+12d')e^{-d'}+6e^{-2d'}<23.
\]

\head{Ranges covered by direct inversion.}
When \(\alpha<5\), all \(a_i\le\alpha\) are small in the sense
of Appendix~\ref{saddle}. The equation for the minimizing
\(\lambda\) then gives
\[
 \lambda y=4+\sum_i a_i H(e^{-a_i})\ge4+\lambda H(e^{-\alpha}).
 \tag{*}
\]
For \(\lambda>84\), regardless of \(\alpha\), we have
\(\beta\ge16.93\). This follows from \(\beta\ge .17\lambda+\alpha\)
when \(\alpha\ge2.65\), and from (*) and
\(H(e^{-2.65})>.21\) otherwise. The two costs together are less
than \(.001E\), so the unshifted estimate of Appendix~\ref{saddle}
suffices. For \(\lambda\le84\),
\(-\log E\le4\log84+56<212\) by \(\log R(a)\ge-2a/3\).
The moment calculation in Subsection~\ref{app:central}
gives $v(a)\le .45a$ on $[0,5]$. Thus
\(D\le38\) and at most sixteen factors are large.
The same appendix gives
\[
 F_X(y)\ge(.30-.003)(1.0272)^{-16} E-10^{-45}\sqrt E
           >.19 E-10^{-45}\sqrt E ,
\]
since \eqref{eq:saddle-debt} costs less than \(.003\).
For \(\alpha<1\), (*) implies \(\lambda>20,\ \beta>14\), using
\(H(e^{-1})>.55\). For \(48\le\lambda\le84\) we have
\(\beta\ge10.3\), splitting at \(\alpha=2.2\) and using
\(H(e^{-2.2})>.29\). For \(\alpha\ge5,\ \lambda\ge30\) we have
\(\beta\ge10.1\). In each case the two costs are below \(.19 E\).

\head{The remaining ranges.}
We now need a sharper estimate for the integral \(J\) in
Appendix~\ref{saddle}. The following table applies to
\(1\le\alpha<5\). In this case \(F_X(y)/E=24J/\pi\), and
\(24/\pi>7.63\). The middle column bounds the cost, including
the integral for the extra prime, in units of \(E\), apart from
an additional error \(10^{-45}\sqrt E\) in the original normalized
kernel. The last column exceeds the middle one in every row.
We give the two finite calculations below.
\[
\begin{array}{c|r|r}
 \lambda&\text{cost divided by } E\text{ at most}&7.63J\text{ at least}\\\hline
 {[4,9]}&2.621&2.802\\
 {[9,10]}&2.619&2.666\\
 {[10,11]}&2.502&2.535\\
 {[11,12]}&2.274&2.410\\
 {[12,13]}&1.965&2.293\\
 {[13,14]}&1.757&2.182\\
 {[14,16]}&1.578&1.982\\
 {[16,18]}&1.211&1.826\\
 {[18,20]}&.926&1.714\\
 {[20,24]}&.739&1.528\\
 {[24,28]}&.420&1.379\\
 {[28,35]}&.241&1.183\\
 {[35,48]}&.654&.953
\end{array}
\]
For the last cost use \(\beta\ge8.15\) by splitting at
\(\alpha=2.2\) as before. When \(\alpha\ge5,\ \lambda<30\)
one has \(\lambda>17.24,\ \beta>7.93\), so the costs by direct
inversion are at most \(.761 E\). The integral check with
\(\lambda\le30,\ 0\le\rho\le .14\) gives \(7.63J\ge1.15\).
With at most five large factors, the resulting lower bound on
\(F_X(y)\) is
\((1.15-.003)(1.0272)^{-5} E-10^{-45}\sqrt E\), which suffices.

\head{The cost column.}
The important point is to leave the exponential tilt in place
when removing a length. For a list \(A\) of scaled lengths \(a_i\)
with total \(\ell\) put
\[
 W_j(A,t)=\frac{e^{-t}|F_{j,A}(t)|}{\prod_{a\in A} R(a)}
 \qquad (j=1,3).
\]
These functions vanish at nonpositive arguments. With \(q=e^{-a}\)
for the length being removed, put \(p_0=2/P(q)\), \(p_2=q^2/P(q)\).
For \(A'=A\setminus\{a\}\) the defining recursion gives
\[
 W_j(A,t)\le p_0 W_j(A',t)+(1+p_2-p_0)W_j(A',t-a)
                     +p_2 W_j(A',t-2a).
\]
Thus a long length has a very small last coefficient, and often
only the first term survives. At every stage cap the result by a
fresh inversion. If \(a\le c\) for all \(a\in A\), then for \(\nu\ge1\)
\[
 W_j(A,t)\le\frac{j}{2\nu^j}e^{(\nu-1)t-\ell G_\nu(c)},\qquad
 G_\nu(c)=\frac2c\frac{R(c)-R(\nu c)}{R(c)+R(\nu c)} .
\]
Indeed \(-a^{-1}\log(R(\nu a)/R(a))=\int_1^\nu H(e^{-va})\,dv\)
is decreasing and at \(c\) is at least \(G_\nu(c)\).
Use \(\nu=1,1.2,1.5,2,3,5\).
Also \(W_j\le e^{2\ell/3-t}t^j\) by the absolute power bound.
For \(t\le2\ell,\ \ell>0\), one can replace \(t^j\) in this last
bound by \(\ell^j\) times a bound from the left ramp tables at
\(t/\ell\), with cap \(\min(1,c/\ell)\) rounded up in hundredths.
For \(j=1\) use the running maximum of the upper ramp table,
checked to dominate the negative of the lower table as well.
For \(j=3\) integrate this nonnegative table against the cubic
kernel \(6(t/\ell-v)\).

A second recursion keeps track of the position of the saddle.
Define \(\delta(a)=a(2/3-H(e^{-a}))\) and
\[
 \widetilde W_j(A,t)=\exp\Big(-\frac12\sum_{a\in A}\delta(a)\Big)W_j(A,t).
\]
The same caps apply since \(\delta\ge0\), and the recursion is
the same with its right-hand side multiplied by \(e^{-\delta(a)/2}\).
At the root, by (*) and \(y\ge.17+2r\),
\[
 \tfrac12\sum\delta(a_i)=\tfrac12(2\lambda/3-\lambda y+4)
                  \le 149\lambda/600-\alpha+2.
\]
Thus lengths which suppress the correction only weakly must,
in aggregate, be compatible with the specified saddle.
Keep the better of the two bounds for each \(W_j\).

Apply these bounds to \(A=(a_i),\ \ell=\lambda,\ t=\alpha\).
Write \(W_j=W_j(A,\alpha)\), and for each mass class let
\(u_g=(.75-g)\lambda-\alpha\). The cost in units of \(E\) is at most
\[
 e^{-\beta}\left[8\beta^3 W_1+8\beta W_3+
      \sum_{u_g>0}c\left(8u_g^3W_1+8u_gW_3+5.1\right)\right]
\]
up to the stated square-root error. Indeed
\(0\le\lambda b'\le u_g\) on retained displacements. The first term
\(F_X(r+b')\) of the integrand is bounded below by
\(-10^{-45}e^{-\lambda g/2}\sqrt E\), by evaluating its envelope
at the original minimizer. The integrated coefficient is below
one since \(1.20e^{-.19\lambda}<1\) for \(\lambda\ge4\).
Inversion on the old line bounds the last term in
absolute value by \(5.1 e^{-\beta} E\), since \(16/\pi<5.1\).

Here are precise details of the finite recursion.
Use \(m=32\), and index cells for \((\ell,t)\) by the integer parts
\(i=\lfloor m\ell\rfloor,\ h=\lfloor mt\rfloor\), in
\(0\le i<35m,\ 0\le h\le5m\).
Initialize with the caps just given for \(c=1\). In order
\(k=m,\ldots,5m-1\), allow one further length cell
\([k,k+1]/m\), taking a largest length in this cell.
Process \(i\) in increasing order, taking the maximum of the old
bound and the result of the recursion, then intersecting with
the caps for \(c=(k+1)/m\). The residual index is \(i-k-1\) or
\(i-k\), ignoring negative indices, and the three residual
argument indices are respectively \(h\), \(h-k-1\) through \(h-k\),
and \(h-2k-2\) through \(h-2k\). Use the maximum on each of these
rectangles, with negative argument indices contributing zero.
The largest \(p_2\) is at the left endpoint and the extrema of
\(p_0\) occur at the endpoints. Use the worse \(p_0\) for the sum
of the first two terms. Cells with \(i<k\) need no update.
This proves the bounds by induction, including lists with several
equal largest lengths.

For the second recursion use the same initialization and update
the exponential factor at the left endpoint, since \(\delta\)
is increasing. At the root multiply its result by the exponential
of \(149(i+1)/(600m)-k/m+2\), dropping this alternative for
exponents above six. In computing the first factor we round
\(H(e^{-k/m})\) up in units of \(10^{-6}\), then its exponential
argument up to thousandths. The largest additional product before
division fits in \(4\cdot10^{18}\), since the sum of the three
recursion coefficients is below two and \(W_j\le1.5\).

After each pass take \(h=k\), so every \(a_i\le\alpha\) is covered.
Use \(H_0=H(e^{-(k+1)/m})\). Discard cells with
\(k>.29(i+1)\) or \((i+1)(.75-H_0)<4m\). On the other cells use
\[
 \beta\ge\max\{(.17i+k)/m,4+(iH_0-k-1)/m\},\qquad
 u_g\le((.75-g)(i+1)-k)/m.
\]
In the cost the first function of \(\beta\) increases up to \(3\)
and the others decrease for \(\beta\ge1\). Use the
maximum of \(3\) and the displayed lower bound. This is valid
because the displayed bound exceeds \(3\) on every retained cell,
which can be checked in the same loop over \(i,k\). Bounds
extend to closed row endpoints by continuity. Equivalently, use
half-open rows and the direct bound at \(35\).

\head{The integral column.}
For \(0<a\le5,\ 0\le u\le1.2\), set
\(q(u)=.231+.045u^2,\ T(u)=.158+.017u^4+.008u^6\).
The elementary checks below give
\[
 \begin{gathered}
 v(a)\le.45a,\qquad
 \Re g_a(u)\ge\max\{e^{-a q(u)u^2},e^{-.75 v(a)u^2}\},\\
 -.022a u^3\Re g_a(u)\le\Im g_a(u)\le a u^3T(u)\Re g_a(u).
 \end{gathered}
\]
Hence for \(\lambda\le L\) the absolute phase is at most
\[
 W=\max\{5\arctan u-4u+.022Lu^3,\,
        (4+\rho_0)u-5\arctan u+LT(u)u^3\},
\]
where \(\rho_0=0\) for the table and \(.14\) in the additional
check with \(L=30\). Use \(B=\min(5,.29L)\).
Where \(W\le3.14\) use \(\cos W\) as a lower bound on the cosine,
and \(-1\) elsewhere, including \(u>1.2\).
When this bound is positive multiply by
\(\exp(-u^2\min(L q(u),.75D))\). For negative bounds multiply by
the upper modulus bound of Appendix~\ref{saddle}, with \(D_B=D\).

To reproduce the bounds, proceed as follows.
Use cells of width \(.001\) in \(a\), and \(.005\) in \(u\).
Write \(M_n\) for the signed moment at the centred positions
\(-h(a),a-h(a),2a-h(a)\) with weights
\((2,8e^{-a},-e^{-2a})/P(e^{-a})\), and \(T_n\) for the absolute
moment with absolute weights. Bound
\((\Re g_a-1)/(a u^2)\) and \((\Re g_a-1)/(v(a)u^2)\)
from below by expanding cosine through degree \(22\) and
subtracting \(T_{24}u^{24}/24!\) before division.
For \(\Im g_a/(a u^3)\) use sine with negative argument
through degree \(23\) and error \(T_{25}u^{25}/25!\)
before division. Evaluate as polynomials in \(u^2\) by interval
Horner evaluation, cancelling powers of \(a\) first and bounding
\(v(a)/a^3\) as in Appendix~\ref{saddle}. To check the two
exponentials use the degree-eight Taylor upper bound on
\(e^{-z}\) after subtracting one and dividing by \(z\).
The function \((e^{-z}-1)/z\) increases in \(z\), so for the first
inequality one may first fix \(q\) at its lower endpoint, then take
the upper endpoint for \(au^2\). The second uses the upper endpoint
for \(v(a)u^2\). All these checks round outwards in units of
\(10^{-8}\) after rational evaluation of the coefficients.

Integrate on cells of width \(.002\) up to \(6.25/B\) rounded
down to this mesh, and take cells of width \(.1\) for
\(0\le D\le .45 L\), extending the last as necessary.
Use the worse endpoints throughout, including the kernel and the
two sines, as in Appendix~\ref{saddle}. For \(u\le1.2\) bound
\(\arctan u\) by expanding
\(\arctan(1/2)+\arctan((2u-1)/(2+u))\)
through degree \(39\) in its two arguments and allowing
\(10^{-11}\) for errors. Use the degree-fourteen Taylor lower
bound for cosine. Beyond the last mesh point \(t\) the cost
is at most \(2/3-z+z^3/3\) with \(z=t/\sqrt{1+t^2}\)
rounded down to a multiple of \(10^{-15}\).
For the new checks, enclose \(e^x\) by repeated squaring of
\(1+x/2^{22}\) and \((1-x/2^{22})^{-1}\) with outward rounding
in units of \(10^{-15}\). The residual recursion rounds outwards
in units of \(10^{-6}\), using upper exponent arguments rounded
up to thousandths, raising any argument below \(-20\) to \(-20\)
and dropping optional caps above \(6\).
Restoring the original scale, the error becomes
\(10^{-45}s^2\sqrt{E_X(y)}\), since the kernel and the envelope
are homogeneous of degree four under the same rescaling.

\subsection{Combining the two sides}\label{app:cutoffs}
Return to the original units. When \(x\) is a largest length and
\(x\ge r\), use \eqref{remove-x} with \(v=y-x\) and
\(X'=X\setminus\{x\}\).
For \(0<v\le2.4\) the unshifted and two-translate estimates
of Appendix~\ref{saddle} give
\[
     D(v),\ F_{X'}(v)\ \ge\ .001 E_{X'}(v)-2\cdot10^{-44}.
\]
Indeed \(E_{X'}(v)\le(ev/4)^4\), and for \(v>1\) we include
the extra \(v^2\) on the error. Both functions vanish for
\(v\le0\).

\head{The estimate without the extra prime.}
We first prove \eqref{bare-right-needed} by induction on the list size.
For \(s=0\)
this is clear. On the right use \eqref{eq:right-base} alone.
On the left \(y\le z\le2.4\). If \(r\le0\) use \(H_X=F_X(y)\).
If \(0<r\le x\) use \eqref{remove-x} and induction, as
\(w\ge(280/600)s\) remains true on deletion.
The error is at most
\((2/9)10^{-42}+(8/9)2\cdot10^{-44}<10^{-42}\).
If \(x<r\) use the preceding two terminal estimates without the
integral. For the small normalized argument the error is at most
\(10^{-45}\), since the normalized envelope is less than one.
This proves \eqref{bare-right-needed} and makes
\eqref{eq:right-plus} available.

\head{The lower cutoff.}
Assume \(w\ge.17,\ z=w+2s\le2.4\).
Assume also \(w\ge.1705+.50(1-s)\) or \(r\le1-s\).
In either induction below a deletion of \(x\ge r>0\) keeps \(w,r,y\)
fixed and leaves \(r\le x\le1-(s-x)\), so these alternatives are preserved.
For \(0<y\le.811\) we claim
\begin{equation}\label{low-full}
   \mathcal H_X(w,b)\ge-12\cdot10^{-45}\sqrt{E_X(y)}.
\end{equation}
We prove this also for \(H^*_X\) alone when \(r\le1-s\).
On the right use \eqref{eq:right-plus}. Otherwise \(r<2s/3\)
and \(r=(y-w)/2\le.321\).
Each marked summand with mark \(t\ge.38\) is therefore
\(F_{X\setminus\{t\}}(y-t)\), since \(y-t\le b\).
Every nonpositive reflected argument contributes zero. We use
\eqref{eq:saddle-envelope} for this summand. Its envelope is at
most \((9/2)e^{-\lambda t} E_X(y)\) by evaluating at the
minimizer \(\lambda\) of \(E_X(y)\), as the deleted factor is at
least \(2/9\). Each shift by \(t\ge.38\) thus supplies an extra
factor \(e^{-\lambda t/2}<.40\) on square-root errors, since
\(\lambda\ge 4/.811\).

For \(r\le0\), both \(H_X\) and the integrands in \(H_X^*\)
are unmodified fourth-power averages \(F_X\), evaluated at \(y\)
and \(y-t\). As \(E_X\) is nondecreasing, the same bound
\eqref{eq:saddle-envelope} suffices. For \(x<r\) there is no
marked term and we use the terminal estimates, with
\(E_X(y)=s^4E_{X/s}(y/s)\).
For \(0<r\le x\), apply \eqref{remove-x} both to the main term
and inside the integral. The two residual terms combine to give
\(\tfrac29 H^*_{X'}(w,b)\). Since \(r\le x\le1-(s-x)\), the
induction hypothesis applies to \(H^*_{X'}\) itself. No new
marked terms enter on deletion. For the brackets use
\eqref{ratio} at \(v\) and \(v-t\).
The residual envelopes are at most \(9E_X(y)/2\), including the
one at \(y\). Use \(1+\|\nu\|\le2.20\) in the brackets.
Using \(\kappa\le9\) for both possible marked terms, the
coefficient of \(10^{-45}\sqrt{E_X(y)}\) is at most
\[
 \sqrt{9/2}\left(\tfrac29\cdot12+\tfrac89\cdot2.20+
                     2\cdot.40\right)
     =\frac{122\sqrt{2}}{15}<11.503<12.
\]
This proves \eqref{low-full}.

\head{The positive bound.}
It remains to prove the positive bound when \(y\ge .30+.51s\).
For \(r\ge2s/3\) it is \eqref{eq:right-plus}. On the left
we prove
\begin{equation}\label{high-full}
 H_X^*(w,b)\ge 5.7\cdot10^{-11}(2/9)^{n}-10^{-41},
      \qquad n=\#\{x_i>.34\}\le2 .
\end{equation}
The marked terms together can cost at most
\(2\cdot10^{-42}\) by \eqref{bare-right-needed} at \(z-x_i\),
since \(w+x_i\ge.55\) and the remaining sum is at most .62.
For \(r\le0\), we have \(H_X=F_X(y)\), so \eqref{edge-four}
leaves at least \((y-2s/3)^4\), with \(y-2s/3\ge.14\).
Here the integrands are \(F_X(y-t)\ge-2\cdot10^{-44}\).

If \(0<r<2s/3\) and \(s\le.065\), the interpolation bound
gives \(F_{1,X}(r)\le.279s\), and \(F_{3,X}(r)\le r^3\).
Since \(y\ge.30,\ b\le y\) and \(2s/(3y)<.145\), we have
\[
 H_X^*/y^4\ge .855^4-8(.279)(.065)/.30-8(.145)^3>.02
 \qquad (y\le.38)
\]
because the integral vanishes. For \(.38<y\le1\) the same argument
leaves at least
\(.885^4-8(.279)(.065)/.38-8(.115)^3-1.20(.62)^4>.04\).
For $1<y$ we have $y<z\le2.4$ because $r<2s/3$.
As $b\le y$ and $1-.38/y<.842$, the lower bound is
\(.956^4-8(.279)(.065)-8(.044)^3-1.20(.842)^4>.08\).
For \(x<r,\ s>.065\) the normalized argument is at least
\(.30/s+.51>.75\), so the bound \(10s^4/Q\) suffices.

Finally let \(x\ge r>0\).
The residual \(H_{X'}^*\) is positive by induction if still on the
left. If on the right, its sum \(s'=s-x\) satisfies
\(s'\le\min(1-r,3r/2)\le.6\).
The deletion alternative in \eqref{eq:right-plus} therefore
applies to \(H^*_{X'}\) without earning any marks.
We have
\[
 H_X^*=\tfrac29 H_{X'}^*+
   \tfrac89\left(D(v)+\int D(v-t)\,d\nu(t)\right).
\]
For \(x>.34\), \(n\) drops by one and the error after multiplying the
bracket by \(8/9\) is at most
\((8/9)\cdot2.20\cdot2\cdot10^{-44}<4\cdot10^{-44}\).
For \(x\le.34\),
\[
 v-\tfrac23(s-x)\ge .30-(2/3-.51)s-x/3\ge.03.
\]
By \eqref{jensen-E} the bracket, including \(8/9\), is at least
\((8/9)(.001)(.03e/4)^4-4\cdot10^{-44}>10^{-10}\).
This proves \eqref{high-full}. Since
\(5.7\cdot10^{-11}(2/9)^2>2.8\cdot10^{-12}\),
we obtain \eqref{eq:tent-input}. The bound \eqref{low-full}
gives \eqref{eq:low-edge} as explained in Section~\ref{arith}.

\section{Two translates at the same Laplace saddle}\label{saddle}
The identity \eqref{remove-x} leaves a difference of two signed
averages. The second is evaluated farther to the left than the
first. A Laplace transform makes the benefit of this separation
explicit. Moving the argument from \(y\) to \(y-x\) on a fixed
line of inversion introduces the factor \(e^{-\lambda x}\).
We choose the line for the first average and use it also for the
second.

\subsection{The envelope and its minimizer}
Let \(S_x f(y)=f(y-x)\), \(P(r)=2+8r-r^2\) and \(V=P/9\).
For any finite list \(X\) of positive lengths write
\[
 F_X(y)=\left(\prod_{x\in X}V(S_x)\right)f_4(y),\qquad
 E_X(y)=\inf_{\lambda>0}\lambda^{-4}e^{\lambda y}
     \prod_{x\in X}\max\{V(e^{-\lambda x}),V(e^{-5})\}.
\]
We prove
\begin{equation}\label{eq:saddle-envelope}
        F_X(y)\ge-10^{-45}\sqrt{E_X(y)}
                   \qquad (0<y\le1).
\end{equation}
For \(x\ge\max(X\cup\{0\})\), allowing the empty list, we prove also
\begin{equation}\label{ratio}
 F_X(y)-\tfrac18 F_X(y-x)
       \ge .001 E_X(y)-10^{-45}\sqrt{E_X(y)}
          \qquad(0<y\le1).
\end{equation}
In fact \eqref{eq:saddle-envelope} with the same positive term
\(.001 E_X(y)\) holds as well. Lists may have repetitions,
and all factors are counted with multiplicity.

The cutoff at \(5\) in the envelope serves two purposes.
It lets us expand factors with \(\lambda x>5\) separately,
and leaves only a bounded range of scaled lengths in the
integral that requires a lower bound.

For \(a\ge0,\ r=e^{-a}\) set
\[
 \begin{gathered}
 H(r)=r(8-2r)/P(r),\qquad h(a)=aH(r),\\
 v(a)=a^2\frac{8r(1-r)(2+r)}{P(r)^2},\qquad
 I(a)=-\log V(r)-h(a).
 \end{gathered}
\]
Thus the first and second derivatives of \(\log V(e^{-a})\)
are \(-H(r)\) and \(v(a)/a^2\), and \(I'(a)=v(a)/a\).
We will use \(v(a)\le3I(a)\). Indeed \(v(a)/a^3\) is decreasing.
In its factorization \(8((1-r)/a)\,r(2+r)/P(r)^2\), the first
variable factor equals \(\int_0^1 e^{-at}\,dt\), so its logarithmic
derivative is at most \(-r/2\). For the last factor the logarithmic
derivative with respect to \(r\) is at least \(-1/2\), by
\(8-20r+30r^2+10r^3-r^4\ge0\). Integration gives the claim.

The function minimized in \(E_X(y)\) has strictly convex logarithm
and tends to infinity at both ends. At its minimizer \(\lambda\),
separate the lengths into small ones, \(a=\lambda x\le5\), and
large ones, \(a\ge5\), with \(n\) large lengths.
Assign ties so that
\[
 \lambda y=4+\sum_{\rm small}h(a)+\rho,
                 \qquad 0\le\rho\le h(5)<.14.
\]
This follows from the two one-sided derivatives, since each tie
accounts for a jump of \(h(5)\) after multiplication by \(\lambda\).
In particular \(\lambda\ge4\).

For any \(\lambda>0\) inversion of the Laplace transform gives
\[
 F_X(y)=\frac{24e^{\lambda y}}{\pi\lambda^4}
 \int_0^\infty\Re\left[
 \frac{e^{i\lambda yu}}{(1+iu)^5}\prod_{x\in X}V(e^{-(1+iu)\lambda x})
 \right]\,du.
\]
For \(0\le r\le1\) the modulus of \(V\) on \(|z|=r\)
is maximal at \(r\), as follows also from the identity below.
Since \(\int_0^\infty(1+u^2)^{-5/2}du=2/3\), we have
\(|F_X(y)|\le6E_X(y)\). This proves both estimates when
\(-\log E_X(y)\ge212\), since \(7e^{-106}<10^{-45}\) and
\(E_X(y-x)\le E_X(y)\) for positive \(y-x\).
In the remaining case, writing \(D=\sum_{\rm small}v(a)\),
we have
\begin{equation}\label{eq:saddle-cost}
  1.47n+D/3\le -n\log V(e^{-5})+\sum_{\rm small}I(a)<212,
\end{equation}
using \(4\log\lambda-4-\rho>0\).

\subsection{Removing large factors}
We use induction on the list size, the empty case following from
\(E_\varnothing(y)=e^4y^4/256\). We first prove the unshifted
bound, with the stronger coefficient quantified below.
Expand the large factors, in any order, up to their first term other
than \(2/9\). If this occurs in position \(j\) and the term is
\(8S_x/9\), apply induction at \(y-x\) to the remaining list.
A nonpositive argument contributes zero. Evaluating the new envelope
at the old \(\lambda\) bounds it by \(E_X(y)e^{-5}V(e^{-5})^{-j}\).
Thus all such branches cost at most \(10^{-45}\sqrt{E_X(y)}\)
times
\[
 \sum_{j\ge1}\frac89(2/9)^{j-1}e^{-5/2}V(e^{-5})^{-j/2}<1.
\]
Measure all other branches in units of
\[
 B=\lambda^{-4}e^{\lambda y}(2/9)^n\prod_{\rm small}V(e^{-a}).
\]
By the absolute inversion bound at the same \(\lambda\),
a first term \(-S_{2x}/9\) in position \(j\) costs at most
\(3e^{-10}(1+4e^{-5})^{n-j}\) such units. It remains to show that
the all-\(2/9\) branch pays the total
\begin{equation}\label{eq:saddle-debt}
             3(.0068)^2\sum_{j=0}^{n-1}(1.0272)^j .
\end{equation}
In units of \(B\) this branch is \(24/\pi\) times
\[
 J=\int_0^\infty (1+u^2)^{-5/2}
  \Re\left[e^{i((4+\rho)u-5\arctan u)}
       \prod_{\rm small}g_a(u)\right]du,\qquad
 g_a(u)=e^{ih(a)u}V(re^{-iau})/V(r).
\]

\subsection{The central integral}\label{app:central}
Near \(u=0\) we control both the modulus and the argument of the
integrand. Outside this interval a bound on the modulus suffices.
Both bounds depend on the list through \(D\), the sum of the
second moments, so only one parameter has to be discretized
in the final integration.
For \(0<a\le5\), the following elementary inequalities are
checked below by rational arithmetic. With \(h=h(a)\), they are
\[
 v(a)\le1.3,\qquad
 \frac{2h^3+8r(a-h)^3+r^2(2a-h)^3}{P(r)}\le5v(a),
 \qquad \frac{r^2(2a-h)^4}{P(r)}\le1.2v(a).
\]
The three signed weights defining \(g_a\) have mean zero at
their centred locations and second moment \(v(a)\).
For \(0\le u\le1/2\), the quadratic Taylor bound for cosine,
with a fourth-order error for the negative weight, gives
\[
 \Re g_a(u)\ge1-v(a)(u^2/2+.05u^4)
       \ge\max\{.83,\exp(-.64v(a)u^2)\}.
\]
For the exponential bound use
\(-\log(1-z)\le z/(1-z)\) and \(z\le .5125v(a)u^2\).
The sine remainder gives \(|\Im g_a(u)|\le5v(a)u^3/6\).
Consequently \(|\arg g_a(u)|\le1.1v(a)u^3\).
The other phase has magnitude at most \(u\), since
\(u-u^3/3\le\arctan u\le u\). Where
\(u\le1/2,\ w=u+1.1Du^3\le\sqrt2\), the real part in \(J\)
is therefore at least
\[
             (1-w^2/2)\exp(-.64Du^2).
\]

Elsewhere, for \(q=1-\cos(au)\),
\[
 |g_a(u)|^2=1-2v(a)q/a^2-8r^2q^2/P(r)^2.
\]
For \(0\le u\le2\pi/b\), the factors with \(a\le b\)
thus give the upper bound
\(\exp[-2D_b\sin^2(bu/2)/b^2]\) for the modulus of the whole
product, where \(D_b=\sum_{a\le b,\,{\rm small}}v(a)\).
Here we used that \(\sin t/t\) decreases up to \(\pi\).
We take either \(b=5\), with \(D_5=D\), or \(b=4\), with
\(D_4\ge D-245\). Indeed \(I(4)>1.15\) and \(v\le1.3\), so
the omitted variance is at most \(1.3\cdot212/1.15<245\).
The elementary numerical constants here follow, for instance,
from \(54.59<e^4<54.60,\ 148.4<e^5<148.5\)
and the exponential series.

\head{Finite checks.}
The following interval calculations use integers throughout.
For the three moment inequalities divide
\(0\le a\le5\) into intervals of width \(1/1000\).
Enclose \(r,P(r),H(r)\) using monotonicity, and use
\[
 \frac{v(a)}{a^3}
       =\frac{8r(2+r)}{P(r)^2}\frac{1-e^{-a}}a.
\]
The last factor decreases from \(1\), so use the right endpoint
for its lower bound and the left for its upper bound. Divide
the two higher moment inequalities by \(a^3\) before taking
interval bounds. This removes the singularity at \(a=0\).
As a numerical check, bounding each positive factor separately
gives upper bounds \(1.219\) and \(.450\) for \(v(a)\) and
\(v(a)/a\), respectively. For the third and fourth moment
expressions divided by \(v(a)\) one obtains upper bounds
\(4.802\) and \(.861\).

For \(d=1,\ldots,636\) take \(D\in[d-1,d]\).
For \(d\le340\) take \(b=5\) and integrate to \(5/4\),
subtracting \(.045\) for the tail. Otherwise take \(b=4\)
and integrate to \(25/16\), subtracting \(.024\).
Both tail bounds follow by integrating \((1+u^2)^{-5/2}\).
Divide the integration interval into cells of width \(1/800\).
Use the positive estimate when applicable at the right endpoint
with \(D=d\), evaluating the entire lower integrand there.
Otherwise subtract the modulus estimate using \(D_5\ge d-1\)
or \(D_4\ge d-1-245\) and the smaller of the two endpoint
sines. Use the left endpoint for the kernel in this subtraction.
A lower bound on sine is its Taylor polynomial of degree eleven
or zero, whichever is larger. Call the resulting lower bound \(L_d\).
With \(n_d=\lfloor(636-d+1)/4.41\rfloor\), the check gives
\[
 \min_{1\le d\le636}
 \left\{\frac{15}2 L_d-
       3(.0068)^2\sum_{j=0}^{n_d-1}(1.0272)^j\right\}
                 \ \ge\ .018383 .
\]
For the arithmetic, enclose \(e^{-t}\) between
\((1-t/2^{16})^{2^{16}}\) and \((1+t/2^{16})^{-2^{16}}\)
by repeated squaring, rounding outwards at precision \(10^{-15}\).
Here are explicit rounding rules for the remaining operations.
Put \(S=10^{15}\). Round the lower sine bound down in units of
\(1/S\) before squaring it. At \(u=k/800\) put
\[
  q_k=\left\lfloor\sqrt{\left\lfloor
      \frac{S^2\,800^{10}}{(800^2+k^2)^5}
                          \right\rfloor}\right\rfloor .
\]
Use $q_k$ and $q_k+1$ as the lower and upper bounds for
$(1+u^2)^{-5/2}$ in units of $1/S$.
Round each complete cell contribution outwards in units of $1/S$.
Thus two factors stored as $a/S$ and $b/S$ contribute
$\lfloor ab/S\rfloor$ units to a lower sum and $\lceil ab/S\rceil$
to an upper sum. Include any further rational factor before this
rounding. Subtract an upper sum for a negative contribution.
Sum in integers before dividing by $800S$. Round lower integrals
down and upper integrals and \eqref{eq:saddle-debt} up in millionths.

\subsection{Including the second translate}
It remains to subtract the second translate. If \(\lambda x\)
is large, the factor \(e^{-\lambda x}\) makes this inexpensive.
If \(\lambda x\) is small, the assumption that \(x\) is at least
as large as every length in \(X\) lets us use a better modulus
estimate.
In the same calculation let \(A_d\) bound the integral of the
absolute value of the complex integrand of \(J\), using the
modulus estimate on \emph{all} cells with the same tail.
Write \(P_n=3(.0068)^2\sum_{j=0}^{n-1}(1.0272)^j\).
For the small factors alone, the integral is at least \(L_d\)
and its absolute integral at most \(A_d\).
For the list including large factors, when inverting at the same
\(\lambda\), those factors have modulus at most \(V(e^{-5})\).
Thus
\[
 |F_X(y-x)|/8\le A_d e^{-\lambda x}E_X(y)
\]
since \(24/(8\pi)<1\). The all-constant branch satisfies
\(B/E_X(y)\ge(1.0272)^{-n}\).
The first check below therefore suffices for \(\lambda x\ge5\).
For \(2\le\lambda x<5\) there are no large factors, so the second
check suffices. The integer lower bounds in millionths, in the
order indicated, are
\[
 \begin{aligned}
 (7.5 L_d-P_{n_d})(1.0272)^{-n_d}-.0068 A_d &\ge .001298,\\
 7.5 L_d-.14 A_d &\ge .027208 .
 \end{aligned}
\]
For \(\lambda x<2\) all small factors have \(a\le2\).
Repeat the calculation with \(b=2\) and \(D_2=D\) to \(25/8\),
subtracting .003 from the lower integral and adding it to the
upper integral for the tail. This gives \(7.5L_d-A_d\ge .243114\)
for these new bounds. Upper integrals are rounded up in millionths.
The three comparisons imply \eqref{ratio} by the same induction,
using \eqref{eq:saddle-cost}. They also imply the unshifted bound
with the stated positive term. For use in Appendix~\ref{wing},
the original check gives \(7.5L_d>.325\) for \(d\le21\) and
\(7.5L_d>.300\) for \(d\le42\). To help check the enumeration,
the minimum in the comparison with \eqref{eq:saddle-debt}
occurs at \(d=340\). The three minima for the second translate
occur at \(d=15,340,636\), respectively.

By homogeneity for \(y>1\) both bounds hold with the error
multiplied by \(y^2\), since the envelope is homogeneous of
degree four. For any \(y>0\), Jensen's elementary tangent bound
\(\log V(e^{-a})\ge-2a/3\) also gives
\begin{equation}\label{jensen-E}
 E_X(y)\ge(e/4)^4\left(y-\tfrac23\sum_{t\in X}t\right)_+^4 ,
\end{equation}
where \(e\) here denotes the base of natural logarithms.

\clearpage
\bookmarksetup{startatroot}
\section{The finite calculations}\label{programs}

Two estimates in the proof of Proposition~\ref{law} require
explicit margins. For $b+s\ge a+.405$ we use
\eqref{eq:tent-input}. Closer to the lower end of the support
we need the error in \eqref{eq:low-edge} relative to the
square root of the envelope, as in \eqref{risk1}. In
Subsection~\ref{app:cutoffs} both estimates follow by deleting
one length at a time. The calculations below give the bounds
at which this induction stops and the bounds on the terms it
creates. The induction for \eqref{bare-right-needed} uses only the
unmarked estimate on the right.

The \TeX{} source contains the complete programs, which are
also attached to the PDF as plain text. Save the attachments in
one directory, removing the final \texttt{.txt} from each name.
For files written by pdf\LaTeX{}, remove the job name
and the following hyphen. Rename \texttt{ranges.txt} to
\texttt{ranges.cpp} and change the other extensions to \texttt{.py}.
Use 64-bit Python~3 and NumPy~2 with assertions enabled.
Run \texttt{python verify.py} to generate and compare both sets
of tables. The three calculations used in the proof can also be
run separately
\begin{center}
\begin{tabular}{@{}l@{\qquad}l@{}}
\texttt{python check64.py cert-21705.py} & Subsections~\ref{app:ramp-table}--\ref{app:deletion-right}\\
\texttt{python check64.py tent-left.py} & Subsection~\ref{app:left-large}\\
\texttt{python check64.py tent-saddle.py} & Subsection~\ref{app:left-small} and Appendix~\ref{saddle}.
\end{tabular}
\end{center}
We used Python~3.12.16 and NumPy~2.3.5. Each run generates its
own tables. The third program calls \texttt{tables()} in the
second and uses the first array returned. No calculation requires
data from a previous run. Compiling the paper runs no verification.

\subsection{The right side of the tent}\label{prog:right}
The program \texttt{cert-21705.py} first bounds the translated
ramp, then integrates it to bound the cubic and the fourth
power. For \eqref{eq:right-base} it tests $577\cdot800$ cells.
At the least value the upper length index is $600$ and the
argument index is zero. In units of $1/Q$ the coefficients are
\[
       (-2398931,\ 3465296,\ 12596862,\ 10039488,\ 3000000).
\]
At $\Delta=89/300$ nested multiplication with downward rounding
gives $23139$. Clearing the denominators gives a value between
$23139$ and $23141$ in the same units.

For \eqref{eq:right-plus} the program adds the integral and
the contributions of the marked lengths. At a jump $h/100$ of
$\kappa$ use $k_h/100$, and at $1$ use $k_{99}/100$.
For the integral each cell uses a single value of $\kappa$ on
its interior. The four passes in Subsection~\ref{app:short}
give the following integers, before division by $Q$.
\[
\begin{array}{c|r|c|r|r}
 F&\text{cells tested}& (b_1,b_2,b_3,\lfloor MP\rfloor) &\text{minimum}&\text{cells below }1500\\ \hline
 1&23170&(229,229,142,370)&-14929&870\\
 2&12030&(457,457,286,742)&-8447&757\\
 4&26076&(913,913,574,1490)&-1321&89\\
 8&26768&(1825,1825,1150,2978)&5520&0
\end{array}
\]
The middle column gives a cell attaining the minimum, with
$M=600F$. In the last row the constant and linear coefficients
are $3854$ and $3332505$ in integer units. The lower bound on
$\Delta$ is $30/60000$, so the value tested is
\[
          3854+\left\lfloor3332505\cdot\frac{30}{60000}\right\rfloor
          =5520.
\]
At each minimum the program also computes the integral directly
by differences of fifth powers on each interval, without using
the cumulative polynomial coefficients. The two evaluations agree.
The output records cell indices as well as bounds. For example,
among the $402959$ pairs in Subsection~\ref{app:short}, the least
integer is $-69472$ at $(a_1,a_2,j)=(73,73,572)$. This pair
requires a third length. For the four-length test the least integer
is $1200$ at $(73,48,44,40,570)$. For long lengths the program
reports a minimizing cell in each of the $161$ bins.
\begin{VerbatimOut}{\jobname-cert-21705.txt}
"""Right side of the tent. Appendix A.3-A.9. See Appendix C for the units."""
import numpy as np
from math import comb
if not __debug__:raise RuntimeError("Assertions required")
m=600
Q=3*10**6
n=2*m
A=2*m//50
d=m//100
D=60000
mu=4*m//3
assert m
def ceil(a,b):return -((-a)//b)

def snapshot(name, *parts):
    # Optional comparison stream. This file is never used to derive a bound.
    import os
    if "TENT_SNAPSHOTS" in os.environ:
        from pathlib import Path
        path=Path(os.environ["TENT_SNAPSHOTS"])/(name+".bin")
        with path.open("wb") as out:
            for part in parts:
                np.asarray(part,dtype=np.int64).tofile(out)

def worst(tag,row,mask=None):
    row=np.broadcast_to(row,(len(a),mu))
    if mask is None: mask=np.ones_like(row,dtype=bool)
    pos=np.unravel_index(np.where(mask,row,2**62).argmin(),row.shape)
    print(tag,"minimum, upper length index, argument index:",
          int(row[pos]),int(a[pos[0],0]),int(pos[1]),"cases",int(mask.sum()))
def shoulder():
    from math import factorial,prod
    from fractions import Fraction as F
    def estimate(h,j):
        # upper estimate for cos(u*v)+u*v*Si(u*v)
        arg=h*j # u=h/4,v=j/2000
        v=C[23]
        for k in range(22,-1,-1):
            v=v*arg**2+C[k]
        w=F(v,B)
        u=F(h,4)
        f=(2*u*u/81+(1+w)/u)*F(100000,314159)-F(j,4000)
        t=F(j,2000)
        if u<=3:
            v0=min(u,F(15708,10000)/t) if t else u
            v1=min(u,F(314159,100000)/t) if t else u
            e=(v0**3/243+8*v0**5/32805-2*v1*v1/81)*F(100000,314159)
            f=min(f,f+e)
        return ceil(f.numerator*Q,f.denominator)
    B=8000**46*factorial(46)*prod(range(1,46,2))
    C=[B]+[(-1)**(k+1)*B//(8000**(2*k)*factorial(2*k)*(2*k-1)) for k in range(1,24)]
    return np.array([min(estimate(h,j) for h in range(7,13)) for j in range(8001)],dtype=np.int64)
def tilt():
    arr=shoulder()
    # Upward bounds to e^(1/m), e^(-1/m) respectively
    P=10**80
    def powers(u,v):
        a=[P]
        for _ in range(2*m*90):
            a.append(ceil(a[-1]*u,v))
        return a
    ep=powers(m,m-1)
    em=powers(m,m+1)
    def height(v,flip):
        if flip:
            return ceil(2*P**2+8*v*P-v*v,9*P)
        if 2*v>=P:
            return ceil(P**2+2*v*v,3*P)
        return ceil(P**2+8*v*P-2*v*v,9*P)
    for i in range(1,101):
        a=i*d
        j,r=divmod(m,a)
        l3=j*a**3+r**3
        lo,hi=0,Q
        while hi-lo>1:
            mid=(lo+hi)//2
            if (1000*mid*m)**3>=(279*Q)**3*l3: hi=mid
            else:lo=mid
        eps=hi
        t=np.arange(n+1,dtype=np.int64)
        low=(t-mu).clip(0)*Q//m-eps
        high=(t+1-mu).clip(0)*Q//m+eps
        p=ceil(eps*1000,279)
        z=(mu-t)*Q//m
        w=(mu-t-1)*Q//m
        idx=(((w+z)*1000+p//2)//p).clip(0,8000)
        high=np.where((w>=0)&(z<=4*p),np.minimum(high,ceil(p*arr[idx],Q)+Q//1000),high)
        for flip in [False,True]:
            best=[Q*2]*(n+1)
            for u in [1,2,3,4,5,6,7,8,9,10,12,14,16,20,25,32,45,60,90]:
                c=ceil(height(em[u*a],flip)**j*height(em[u*r],flip),P**j)
                for k in range(n):
                    v=ceil(ep[u*(k+1)]*c*Q,2*u*P**2)
                    if v>=Q*2:break
                    if v<best[k]:best[k]=v
            b=np.array(best,dtype=np.int64)
            if flip:
                b[:n]=b[:n][::-1]
                low=np.maximum(low,(t-mu)*Q//m-b)
                high=np.minimum(high,(t+1-mu)*Q//m+b)
            else:
                low=np.maximum(low,-b)
                high=np.minimum(high,b)
        low[n]=high[n]=(n-mu)*Q//m
        assert (low<=high).all() and low[0]<=0<=high[0]
        yield low,high

def blocks(caps,levels,k,end,cap=99):
    id=min(99,(100*end-1)//(m-end)) if end<m else 99
    l,u=levels[min(id,cap)]
    j0=int(l.argmin())
    ll=np.maximum(np.minimum.accumulate(l),np.minimum.accumulate(l[::-1])[::-1])
    hh=np.maximum.accumulate(u)
    # ll decreases to the first minimum and increases thereafter
    assert (ll<=l).all() and (hh>=u).all()
    t=np.arange(n,dtype=np.int64)[None,:]
    x=np.arange(k,end,dtype=np.int64)[:,None]
    def bound(i):
        # r=(p-i*x)/(1-x) has extremal positions at corners.
        r0=m*(t-i*x)//(m-x)
        r1=m*(t+1-i*x)//(m-x)
        dv=(m-x-1).clip(1)
        a0=m*(t-i*(x+1))//dv
        a1=m*(t+1-i*(x+1))//dv
        a0=np.where(x==m-1,np.where(t>i*m,n,0),a0)
        a1=np.where(x==m-1,np.where(t+1<i*m,0,n),a1)
        L=np.minimum(r0,a0).clip(0,n)
        H=np.maximum(r1,a1).clip(0,n)
        lo=ll[np.maximum(L,np.minimum(H,j0))]
        hi=hh[H]
        lo=(lo*(m-x)-lo.clip(0))//m + (t-i*x-2*(m-x)).clip(0)*Q//m
        hi=ceil(hi*(m-x)-hi.clip(max=0),m) + (t+1-i*(x+1)-2*(m-x-1)).clip(0)*Q//m
        return lo,hi
    c0,c1=bound(0)
    a0,a1=bound(1)
    b0,b1=bound(2)
    low=(-c1+8*a0+2*b0)//9
    high=ceil(-c0+8*a1+2*b1,9)
    low=np.maximum(low,caps[x[:,0]//d,0,:n])
    high=np.minimum(high,caps[x[:,0]//d,1,:n])
    yield x[:,0]+1,low,high

def improve(caps):
    # Cauchy integral moments of the tilted U-symbol.
    H=10**40
    mesh=6000
    c=[1]
    C=[]
    for k in range(14):
        C.append([v*(v+2*sum(c[:i])) for i,v in enumerate(c)])
        c=[sum(a*c[i-h] for h,a in enumerate((-1,8,2)) if 0<=i-h<len(c)) for i in range(len(c)+2)]
    for u in (4,5,6,7,8,9,10,11,12,14,16):
        def power(i):
            return pow(9,2*i)
        # exact upper exponential bound from (1-u/(4096*mesh))^(-4096)
        D0=mesh*4096
        z=ceil(H*D0,D0-u)
        for _ in range(12):z=ceil(z*z,H)
        # e^{u / mesh} <= z/H. Lower via (1+v/4096)^{4096}
        q=H*(D0+u)//D0
        for _ in range(12): q=q*q//H
        lo=[H]; hi=[H];pos=[H]
        for j in range(6*mesh):
            lo.append(lo[-1]*H//z)
            hi.append(ceil(hi[-1]*H,q))
            pos.append(ceil(pos[-1]*z,H))
        r=hi[mesh//25]
        assert 2*r>=H
        lmax=ceil(ceil(H**2+2*r*r,3*H)**25,H**24)
        for j in range(mesh//25,mesh//2+1):
            if j
                h=caps[j*100//mesh-1,1]
                for i in range(mu+1):
                    h[i]=min(h[i],ceil(Q*lmax*pos[(i+1)*(mesh//m)],2*u*H*H))
            if j==mesh//2: break
            k,v=divmod(mesh,2*(j+1))
            def moment(k):
                return ceil(sum(c*(hi[2*i*j] if c>=0 else lo[2*i*(j+1)]) for i,c in enumerate(C[k])),power(k))
            lmax=max(lmax,ceil((2*(j+1)-v)*moment(k)+v*moment(k+1),2*(j+1)))

def tables():
    caps=np.array(list(tilt()))
    snapshot("Uraw",caps)
    improve(caps)
    snapshot("U0",caps)
    levels=caps.copy()
    l0,u0=caps[A//d-1]
    for h in range(14):
        data=[r for k in range(A,m,d) for r in blocks(caps,levels,k,k+d)]
        l,u=l0[:n].copy(),u0[:n].copy()
        for j,(ix,a,b) in enumerate(data):
            l=np.minimum(l,a.min(axis=0))
            u=np.maximum(u,b.max(axis=0))
            low,high=levels[j+A//d]
            low[:n]=np.maximum(low[:n],l)
            high[:n]=np.minimum(high[:n],u)
            assert np.all(low<=high)
        snapshot("U"+str(h+1),levels)
    snapshot("Ucells",np.stack([np.vstack([l0[:n]]+[t[1] for t in data]),np.vstack([u0[:n]]+[t[2] for t in data])],axis=1))
    return levels,caps,levels[-1,0],levels[-1,1],l0,u0,data
levels,caps,l,u,l0,u0,data=tables()
a=np.r_[np.int64(A),np.concatenate([a for a,lo,hi in data])][:,None]
Yu=np.minimum(u[None,:mu],np.vstack([u0[None,:mu]]+[hi[:,:mu] for a,lo,hi in data]))

def joint():
    from fractions import Fraction as F
    arr=shoulder()
    rates=np.zeros((m//d,m//d+1),dtype=np.int64)
    S=np.zeros((m//d,mu),dtype=np.int64)
    V=np.zeros_like(S)
    for i in range(1,101):
        a=i*d
        j,r=divmod(m,a)
        l3=j*a**3+r**3
        lo,hi=0,Q
        while hi-lo>1:
            mid=(lo+hi)//2
            if (1000*mid*m)**3>=(279*Q)**3*l3: hi=mid
            else:lo=mid
        eps=hi
        t=np.arange(mu,dtype=np.int64)
        low=(t-mu).clip(0)*Q//m-eps
        high=(t+1-mu).clip(0)*Q//m+eps
        p=ceil(eps*1000,279)
        z=(mu-t)*Q//m
        w=(mu-t-1)*Q//m
        idx=(((w+z)*1000+p//2)//p).clip(0,8000)
        S[i-1]=np.where((z<=4*p),ceil(p*arr[idx],Q)+Q//1000,2*Q)
        V[i-1]=np.where((w*10>=9*p)&(z*100<=155*p),95*Q**3//(10000*p*p),0)
        for r in range(1,i+1):
            v=min(F(3),F(3*r*d*Q,m*p))
            L=F(314159,200000)-F(1,4)*(v**3/3-v**5/30+v**7/560+v**11/1425600)
            rates[i-1,r]=int(4*L*Q/(81*F(31416,10000)))
    assert rates.min()>=0
    return rates,S,V
rates,hh0,vv0=joint()
xh=np.where(a==A,0,a-1)
rid=(a-1)//d
base0=hh0[rid[:,0]]
vc=vv0[rid[:,0]]
discount=base0-rates[rid,rid+1]*xh//m-vc*xh**3//m**3
for name,part in [("rate",rates),("bonus",hh0),("sine",vv0),("discount",discount)]:
    snapshot(name,part)
Yu=np.minimum(Yu,discount)
g=ceil(6*(Yu.cumsum(axis=1).cumsum(axis=1)-2*Yu.clip(max=0).cumsum(axis=1)),m*m)
t=np.arange(mu,dtype=np.int64)
x=np.where(a==A,0,a-1)
S=m-x
A1=-(3*t-4*S)**3+8*S**3
A2=(3*(t+1-x)-4*(S-1))**3+27*(2*S-t+x).clip(0)**3
A3=27*(t+1-2*x).clip(0)**3
g=np.where(t>=2*S,np.minimum(g,ceil((A1+8*A2+2*A3)*Q,9*(3*m)**3)),g)
z=(mu-t).clip(0)
g=np.where((200*x>=351*z)&(t<mu),
           np.minimum(g,ceil((-400*x**3+1053*z*x**2+891*z**3)*(Q//m),2700*m**2)),g)

def power(r,n,t=Q,up=True):
    u=r*0+t
    for _ in range(n):
        u=ceil(u*r,D) if up else u*r//D
    return u

q,r=np.divmod(m,a)
M3=ceil(Q*(q*a**3+r**3),m**3)
M4=ceil(Q*(q*a**4+r**4),m**4)
Rc=[]
for v in M3[:,0]:
    lo,hi=0,D
    while hi-lo>1:
        mid=(lo+hi)//2
        if Q*mid**3>=int(v)*D**3: hi=mid
        else: lo=mid
    Rc.append(hi)
Rc=np.array(Rc,dtype=np.int64)[:,None]
X=x*(D//m); P=t*(D//m);dP=D//m
R=4*D//3-P
Z=2170*D//1000
W=Z-4*D//3
B=Z-P
Y=Yu.clip(0)
def main(k):
    f=comb(4,k)*power(W,4-k,Q,False)
    if k<4: f=f-8*comb(3,k)*power(B,3-k,Y)
    if k==1: f=f-ceil(32*M3,27)-8*g
    if k==0:
        cost=ceil(32*W*M3,27*D)+8*ceil(B*g-dP*g.clip(max=0),D)
        cr=ceil(39*power(R,1,power(Rc,2))+33*power(R,3),100)
        alt=8*power(B,1,cr)-32*power(R-dP,1,power(X,3,Q,False),False)//27
        f=f-ceil(8*M4,27)-np.minimum(cost,alt)-power((2*(P+dP)-Z).clip(0),4)
    return f

def int4(F):
    b=F.cumsum(1).cumsum(1)
    return ceil(12*(2*b.cumsum(1)-b),m**3)
Low=np.maximum(l[None,:n],np.vstack([l0[None,:n]]+[lo[:,:n] for a,lo,hi in data]))
Hi=np.minimum(u[None,:n],np.vstack([u0[None,:n]]+[hi[:,:n] for aa,lo,hi in data]))

def joint_refine(lo,hi,gsize=24):
    lows=lo.copy();highs=hi.copy()
    first=levels[A//d-1,:,:n]
    group=np.arange(A,m,gsize)
    low,high=np.stack([first]+[np.stack([lo[k-A+1:k-A+gsize+1].min(axis=0),hi[k-A+1:k-A+gsize+1].max(axis=0)]) for k in group],axis=1)
    low=np.maximum(low,levels[np.r_[A//d-1,(np.minimum(group+gsize,m)-1)//d],0,:n])
    high=np.minimum(high,levels[np.r_[A//d-1,(np.minimum(group+gsize,m)-1)//d],1,:n])
    low=np.pad(low,((0,0),(0,1)),constant_values=(n-mu)*Q//m)
    high=np.pad(high,((0,0),(0,1)),constant_values=(n-mu)*Q//m)
    assert np.all(low<=high)
    def sparse(tab,op):
        store=[tab]
        for j in range(11):
            tab=op(tab,np.roll(tab,-(1<<j),axis=1));store.append(tab)
        return np.stack(store,axis=1)
    low=sparse(low,np.minimum);high=sparse(high,np.maximum)
    t=np.arange(n,dtype=np.int64)[None,:]
    for k in range(A,m,12):
        x=np.arange(k,k+12)[:,None]
        cap=min(m,ceil((k+12)*m,max(1,m-k-12)))
        def args(i):
            r0=m*(t-i*x)//(m-x)
            r1=m*(t+1-i*x)//(m-x)
            dv=(m-x-1).clip(1)
            a0=m*(t-i*(x+1))//dv
            a1=m*(t+1-i*(x+1))//dv
            a0=np.where(x==m-1,np.where(t>i*m,n,0),a0)
            a1=np.where(x==m-1,np.where(t+1<i*m,0,n),a1)
            L=np.minimum(r0,a0).clip(0,n)
            H=np.maximum(r1,a1).clip(0,n)
            j=np.searchsorted(1<<np.arange(12),H-L+1,side="right")-1
            b=H-(1<<j)+1
            assert np.all((b>=L)&(b<=L+(1<<j)))
            return (L,j,b, (t-i*x-2*(m-x)).clip(0)*(Q//m),(t+1-i*(x+1)-2*(m-x-1)).clip(0)*(Q//m))
        args0,args1,args2=map(args,range(3))
        z=None
        for v in range(1+(max(0,cap-A)+gsize-1)//gsize):
            def bound(xs):
                L,j,b,b1,b2=xs
                l=np.minimum(low[v,j,L],low[v,j,b])
                h=np.maximum(high[v,j,L],high[v,j,b])
                return (l*(m-x)-l.clip(0))//m+b1,ceil(h*(m-x)-h.clip(max=0),m)+b2
            c0,c1=bound(args0)
            a0,a1=bound(args1)
            b0,b1=bound(args2)
            mn=(-c1+8*a0+2*b0)//9
            mx=ceil(-c0+8*a1+2*b1,9)
            z=(mn,mx) if z is None else (np.minimum(z[0],mn),np.maximum(z[1],mx))
        v=slice(k-A+1,k-A+13)
        lows[v]=np.maximum(lows[v],z[0]);highs[v]=np.minimum(highs[v],z[1])
    assert (lows<=highs).all()
    return lows,highs
lo,hi=Low,Hi.copy();hi[:,:mu]=Yu
snapshot("group0",np.stack([lo,hi],axis=1))
for it in range(15):
    lo,hi=joint_refine(lo,hi,12 if it<10 else 6)
    snapshot("group"+str(it+1),np.stack([lo,hi],axis=1))
Low=lo;Hi=hi
Yu=np.minimum(hi[:,:mu],Yu)
Y=Yu.clip(0)
g=np.minimum(g,ceil(6*(Yu.cumsum(axis=1).cumsum(axis=1)-2*Yu.clip(max=0).cumsum(axis=1)),m*m))
for kk in range(A//d,100):
    rr=(kk+1)*d-A+1
    levels[kk,0,:n]=np.maximum(levels[kk,0,:n],lo[:rr].min(axis=0))
    levels[kk,1,:n]=np.minimum(levels[kk,1,:n],hi[:rr].max(axis=0))
snapshot("Ufinal",levels)
snapshot("cubic",g)
Lneg=(-Low).clip(0)
# Cost max over any u between grid k/m and (k+1)/m. For negative pieces use ((k-i-1)_+)^2.
def exactmax(F):
    neg=F.clip(max=0)
    pos=F.clip(0)
    a=int4(pos)
    b=int4(neg)
    a[:,2:]+=b[:,:-2]
    return np.maximum.accumulate(a,axis=1)
u0=exactmax(-Low)
V=Hi[:,::-1]+(np.arange(n)+1-400)*Q//m
costV=int4(V.clip(0))
costV[:,2:]+=int4(V.clip(max=0))[:,:-2]
A0=np.arange(1,n+1)*D//m-4*D//3
M=np.where(A0>=0,ceil(32*A0*M3+8*D*M4,27*D),ceil((32*A0+8*a*D//m)*np.where(32*A0+8*a*D//m>=0,M3,power(X,3,Q,False)),27*D))
Ctab=np.minimum(M-power((A0-D//m).clip(0)-A0.clip(max=0),4,Q,False)+costV[:,::-1],u0)
# Remove one long factor exactly before reflection.
tlo=np.arange(n)*D//m
thi=tlo+D//m
rmax=D-X
rmin=(rmax-D//m).clip(0)
hit=(X>=4*D//5)&(tlo>=2*D-X)
bh=thi-4*rmin//3
bl=tlo-ceil(4*D-X,3)
bh1=thi-(4*D-X-D//m)//3
rem=ceil(32*power(bh1.clip(0),1,power(rmax,3))+8*power(rmax,4),27)
direct=ceil(power(bh.clip(0),4)-8*power(bl.clip(0),4,Q,False)+8*rem+2*power((thi-2*X).clip(0),4),9)
Ctab=np.where(hit,np.minimum(Ctab,direct),Ctab)
u1=ceil(24*Lneg.cumsum(1).cumsum(1),m**2)
u2=ceil(12*Lneg.sum(1,keepdims=True),m)
uplus=int4(Y)
gpos=g.clip(0)
for name,part in [("D0",u0),("D1",u1),("D2",u2),("Vfourth",costV),("positive",uplus)]:
    snapshot(name,part)

ks=[0]*38+[21,25,28,35,44,53,62,72,84,98,108,113,116,122,129,135,141,147,155,162,168,174,183,192,197,202,207,213,220,228,235,242,250,259,269,278,287,297,308,319,330,341,352,364,377,389,402,414,428,442,455,469,482,497,512,526,540,554,570,586,601,613]
st=38
assert len(ks)==100 and ks==sorted(ks)
print("unrestricted ramp",m+1,int(u[:m+1].argmax()),int(u[:m+1].max()),"slack",37*Q//1000-int(u[:m+1].max()))
assert np.max(u[:m+1])*1000<37*Q
for end,limit in [(40,30),(60,240),(74,490),(100,1110)]:
    mass=sum(ceil(Q*ks[i],200*i) for i in range(38,end))
    print("mass",end,mass,"intervals",end-38,"slack",limit*Q//1000-mass)
    assert mass*1000<limit*Q
f=[main(k) for k in range(5)]
assert all(np.min(v)>0 for v in f[1:])
delta=1480*D//m-Z
vbare=f[-1]
for v in f[-2::-1]:vbare=v+vbare*delta//D
print("bare",vbare.min(),"slack over .00769",int(vbare.min())-23070,flush=True)
assert int(vbare.min())==23139
worst('bare',vbare)
for k in range(1,5): worst('bare coefficient '+str(k),f[k])
# Recompute the smallest bare value in Python integers after clearing
# all Horner denominators. Check the discarded fractional part as well.
i0,j0=map(int,np.unravel_index(vbare.argmin(),vbare.shape))
poly=[int(np.broadcast_to(v,vbare.shape)[i0,j0]) for v in f]
exact=sum(x*delta**k*D**(4-k) for k,x in enumerate(poly))
assert 0<=exact-23139*D**4<2*D**4
print('bare coefficients at minimum',poly)
def setup(mode):
    f=[main(k) for k in range(5)]
    for h in range(38,100):
        w=ceil(Q*ks[h]*(2*h+1),400*h*(h+1))
        if w==0:continue
        v=Z-h*D//100;r=v*m//D
        U=(v-P).clip(0)
        C=power(U,4)
        low=max(0,(3*D//2+min(0,6705*D//10000-Z+v-D//100)*100//90+max(0,6705*D//10000-Z+v-D//100))*m//D-1)
        u4=Ctab[:,min(low,r):r+1].max(axis=1).clip(0)[:,None] if mode==2 else u0[:,r,None]
        L=u4+8*power(U,3,Y)+8*power(U,1,gpos)+uplus
        select=L<C
        f[0]=f[0]-ceil(w*np.minimum(C,L),Q)
        for ii,F in enumerate([u1[:,r,None]+24*power(U,2,Y)+8*gpos,
                    u2+24*power(U,1,Y),8*Y,0],1):
            f[ii]=f[ii]-ceil(w*np.where(select,F,comb(4,ii)*power(U,4-ii)),Q)
    f[3]-=ceil(1480*Q,4*m)
    f[4]+=Q//4
    print("run",mode,flush=True)
    use=((a<=233)|(P>=D))
    assert all(np.min(v[use])>0 for v in f[1:]) and f[4][use].min()>=180000
    for k,vec in enumerate(f): worst('short '+str(mode)+' coefficient '+str(k),vec,use)
    return f

f=setup(2)
z=setup(1)
use=((a<=233)|(P>=D))
print('broad small s', int((z[0]+z[1]*75//1000)[195-A:234-A,340:406].min()),flush=True)
f=[np.minimum(z[0]+z[1]*74//1000,f[0]),np.minimum(z[1],f[1])]
def short_cells():
    from itertools import product
    L=levels[:,0]
    j0=L.argmin(axis=1)
    L=np.maximum(np.minimum.accumulate(L,axis=1),np.minimum.accumulate(L[:,::-1],axis=1)[:,::-1])
    H=np.maximum.accumulate(levels[:,1],axis=1)
    coeff=(-1,8,2)

    def ctable(f):
        return np.minimum(ceil(6*f.cumsum(axis=1).cumsum(axis=1),m*m),ceil(Q*(np.arange(n+1,dtype=np.int64)+1)**3,m**3)[None,:])
    cu=ctable(levels[:,1].clip(0))
    cl=ctable((-levels[:,0]).clip(0))
    def evaluate(i,j,xx):
        # The first two or three lengths have upper ends xx/m.
        # Every remainder has length at most xx[-1]/m.
        bnd=xx[-1]
        rem=m-sum(xx)
        rem=rem.clip(0)
        assert (m-sum(xx)+len(xx)>0).all()
        div,rest=np.divmod(rem,bnd)
        def mom(k):
            return np.minimum((M3 if k==3 else M4)[i,0],ceil(Q*(sum(z**k for z in xx)+div*bnd**k+rest**k),m**k))
        d0=rem
        d1=m-sum(xx)+len(xx)
        cp=ceil(100*bnd,rem.clip(1)).clip(1,100)-1
        total=0; cube=0
        for inds in product(range(3),repeat=len(xx)):
            c=1
            for h in inds: c*=coeff[h]
            lo=j-sum(z*h for z,h in zip(xx,inds))
            hi=lo+1+sum(inds)
            a0=(lo*m//d1).clip(0,n)
            a1=np.where((d0==0)&(hi>0),n,(hi*m//d0.clip(1)).clip(0,n))
            assert (a0<=a1).all()
            if c>0:
                ru=H[cp,a1]
                v=ceil(np.maximum(ru*d1,ru*d0),m)+(hi-2*d0).clip(0)*(Q//m)
            else:
                rl=L[cp,np.maximum(a0,np.minimum(a1,j0[cp]))]
                v=np.minimum(rl*d1,rl*d0)//m+(lo-2*d1).clip(0)*(Q//m)
            total+=c*v
            id=ceil(hi*m,d0.clip(1)).clip(0,n)
            raw=(cu if c>0 else cl)[cp,id]
            cub=np.where(hi>2*d0,ceil(hi.clip(0)**3*Q,m**3),ceil(raw*d1**3,m**3))
            cub=np.where(hi<=0,0,cub)
            if c<0:cub=np.where(lo>=2*d1,np.minimum(cub,ceil((8*d1**3-(3*lo-4*d1)**3)*Q,27*m**3)),cub)
            if c>0:cub=np.where(lo>=2*d1,np.minimum(cub,ceil((3*hi-4*d0).clip(0)**3*Q,27*m**3)),cub)
            cube+=abs(c)*cub
        yc=np.minimum(Y[i,j],ceil(total,9**len(xx)))
        tail=sum(rates[rid[i,0],ceil(z,d)]*(z-1)*7**k//(m*9**k)+vc[i,j]*(z-1)**3//m**3 for k,z in enumerate(xx))
        yc=np.minimum(yc,(base0[i,j]-tail).clip(0))
        g0=8*power(B[j],3,Y[i,j])-8*power(B[j],3,yc.clip(0))+8*power(B[j]-dP,3,(-yc).clip(0),False)
        gc=np.minimum(g[i,j],ceil(cube,9**len(xx)))
        def cost(U,v):
            return ceil(32*W*U,27*D)+8*ceil(B[j]*v-dP*v.clip(max=0),D)
        cr=ceil(39*power(R[j],1,power(Rc[i,0],2))+33*power(R[j],3),100)
        alt=8*power(B[j],1,cr)-32*power(R[j]-dP,1,power(X[i,0],3,Q,False),False)//27
        gain=np.minimum(cost(M3[i,0],g[i,j]),alt)-np.minimum(cost(mom(3),gc),alt)
        gain+=ceil(8*M4[i,0],27)-ceil(8*mom(4),27)
        return f[0][i,j]+g0+gain+f[1][i,j]//2000
    def fine(i,j,v,w,F):
        # Subdivide all four intervals.
        ind=np.array(list(product(range(F),repeat=4))).T
        A0=a[i,0]
        xx=[(z[:,None]*F-k).ravel() for z,k in zip((A0,v,w),ind)]
        mm=m*F
        z0=(j[:,None]*F+ind[3]).ravel()
        ids=(xx[0]>=xx[1])&(xx[1]>=xx[2])&(sum(xx)<=mm+2)
        U,v,w=[z[ids] for z in xx];z0=z0[ids]
        i=i.repeat(F**4)[ids];j=j.repeat(F**4)[ids]
        R=mm-U-v-w;rp=R+3
        assert min(rp)>=1 and F in (1,2,4,8)
        l=R.clip(0);h=rp
        c1=0;c3=0
        for inds in product(range(3),repeat=3):
            c=coeff[inds[0]]*coeff[inds[1]]*coeff[inds[2]]
            ll=z0-sum(b*t for b,t in zip((U,v,w),inds))
            uu=ll+1+sum(inds)
            l1=(ll*m//h).clip(0,n)
            h1=np.where((l==0)&(uu>0),n,(uu*m//l.clip(1)).clip(0,n))
            if c>0:
                y=H[-1,h1]
                val=ceil(np.maximum(y*h,y*l),mm)+(uu-2*l).clip(0)*(Q//mm)
            else:
                y=L[-1,np.maximum(l1,np.minimum(h1,j0[-1]))]
                val=np.minimum(y*h,y*l)//mm+(ll-2*h).clip(0)*(Q//mm)
            c1+=c*val
            raw=(cu if c>0 else cl)[-1,ceil(uu*m,l.clip(1)).clip(0,n)]
            cub=np.where(uu>2*l,ceil(uu.clip(0)**3*(Q//mm),mm**2),ceil(raw*h**3,mm**3))
            if c>0:cub=np.where(ll>=2*h,np.minimum(cub,ceil((3*uu-4*l).clip(0)**3*(Q//mm),27*mm**2)),cub)
            else:cub=np.where(ll>=2*h,np.minimum(cub,ceil((8*h**3-(3*ll-4*h).clip(0)**3)*(Q//mm),27*mm**2)),cub)
            c3+=abs(c)*np.where(uu<=0,0,cub)
        Y0=np.minimum(Y[i,j],ceil(c1,729).clip(0))
        G0=np.minimum(gpos[i,j],ceil(c3,729).clip(0))
        V0=Z-z0*D//mm
        unit=1800*F
        def kernel(up):
            N=10**10
            weights=[(ceil if up else lambda a,b:a//b)(ks[l//(18*F)]*N,200*(l+1-int(up))) for l in range((684*F),unit)]
            coeff=[0]*6
            out=[]
            for z in range(4010*F):
                val=sum(coeff[t]*z**t for t in range(6))
                den=5*N*unit**4
                out.append(ceil(Q*val,den) if up else Q*val//den)
                for t in range(6):
                    if (684*F)<=z<unit:
                        coeff[t]+=weights[z-(684*F)]*comb(5,t)*(-z)**(5-t)
                    if (684*F)<z<=unit:
                        coeff[t]-=weights[z-684*F-1]*comb(5,t)*(-z)**(5-t)
            return np.array(out,dtype=np.int64)
        lo,hi=kernel(False),kernel(True)
        total=0
        for inds in product(range(3),repeat=3):
            c=coeff[inds[0]]*coeff[inds[1]]*coeff[inds[2]]
            z=3906*F-4*R-3*sum(b*t for b,t in zip((U,v,w),inds))
            z+=sum((min(0,3*t-4) if c>0 else max(0,3*t-4)) for t in inds)
            total+=c*(lo if c>0 else hi)[z.clip(0)]
        gain=total//729-ceil(9*rp**3*Q,2*mm**3)
        assert np.min(gain)>-Q
        assert Y0.max()<=Q//60
        M30=np.minimum(M3[i,0],ceil((U**3+v**3+w**3+R.clip(0)**3)*(Q//mm),mm**2))
        M40=np.minimum(M4[i,0],ceil((U**4+v**4+w**4+R.clip(0)**4)*(Q//mm),mm**3))
        gain+=power(W,4,Q,False)-ceil(32*W*M30+8*D*M40,27*D)
        gain-=8*power(V0,3,Y0)+8*power(V0,1,G0)
        slope=4*power(W,3,Q,False)-ceil(32*M30,27)-24*power(V0,2,Y0)-8*G0
        slope-=Q*2//5
        for h in range(38,100):
            mass=ceil(Q*ks[h]*(2*h+1),400*h*(h+1))
            BV=V0-h*D//100
            gain-=ceil(mass*(8*power(BV,3,Y0)+8*power(BV,1,G0)+uplus[i,180]),Q)
            slope-=ceil(mass*(24*power(BV,2,Y0)+8*G0),Q)
        def locate(t):
            ix=int(t.argmin())
            return (int(t[ix]),*(int(r[ix]) for r in (U,v,w,z0)))
        print("slope, constant, negative remainder minima",locate(slope),locate(gain),locate(-rp))
        print("ramp maximum",locate(-Y0),"cases",len(i))
        assert int(rp.min())>=1
        assert np.all(slope>0)
        assert gain.min()>=-35500
        assert slope.min()>3000000
        step=30+(6705*D*(U-1-228*F).clip(0)//(10000*228*F))
        res=gain+slope*step//D
        print('n',len(i),'special',res.min(),'bad',np.sum(res<1500),'slack',int(res.min())-1500)
        assert (len(i),int(res.min()),int((res<1500).sum()))=={
            1:(23170,-14929,870),2:(12030,-8447,757),
            4:(26076,-1321,89),8:(26768,5520,0)}[F]
        ix=int(res.argmin())
        print('fine minimum at',tuple(int(r[ix]) for r in (U,v,w,z0)),
              'constant, slope, step',int(gain[ix]),int(slope[ix]),int(step[ix]))
        # Scalar check at the worst box. Integrate interval by interval,
        # independently of the prefix sums and polynomial in kernel().
        from fractions import Fraction as Fr
        chosen=[int(r[ix]) for r in (U,v,w)]
        direct=0
        for inds in product(range(3),repeat=3):
            c=coeff[inds[0]]*coeff[inds[1]]*coeff[inds[2]]
            loc=3906*F-4*(mm-sum(chosen))-3*sum(b*t for b,t in zip(chosen,inds))
            loc+=sum((min(0,3*t-4) if c>0 else max(0,3*t-4)) for t in inds)
            val=0
            for l0 in range(684*F,min(loc,unit)):
                k0=ks[l0//(18*F)]*10**10
                mult=k0//(200*(l0+1)) if c>0 else ceil(k0,200*l0)
                val+=mult*((loc-l0)**5-(loc-l0-1)**5)
            frac=Fr(val*Q,5*10**10*unit**4)
            import math
            direct+=c*(math.floor(frac) if c>0 else math.ceil(frac))
        assert direct==int(total[ix])
        assert int(res[ix])==int(gain[ix])+int(slope[ix])*int(step[ix])//D
        np.minimum.at(out:=np.full(len(ids)//F**4,100*Q,dtype=np.int64),np.where(ids)[0]//F**4,res)
        return out

    use=((a<=233)&(P<720*dP))|((a<=220)&(P>=720*dP))|((P>=D)&(P<720*dP))
    assert (z[0]+z[1]*75//1000)[195-A:234-A,340:406].min()==105249
    worst("coarse small s",z[0]+z[1]*75//1000,(a>=195)&(a<=233)&(P>=340*dP)&(P<=405*dP))
    assert (f[0][use&(a>=234)]>=3000).all()
    worst("short entry",f[0],use)
    worst("short entry large length",f[0],use&(a>=234))
    i,j=np.where(use&(a<=233)&(f[0]<3000))
    assert len(i)==2907 and min(a[i,0])==61 and max(a[i,0])==233 and min(j)==350 and max(j)==600
    print('initial',len(i),min(a[i,0]),max(a[i,0]),min(j),max(j),flush=True)
    k,v=np.where(np.arange(1,234)[None,:]<=a[i,0,None])
    i=i[k];j=j[k];v=v+1
    out=evaluate(i,j,[a[i,0],v])
    def witness(bounds,*coords):
        q=int(bounds.argmin())
        return (int(bounds[q]),*(int(r[q]) for r in coords))
    print("pair witness (value,a1,a2,j)",witness(out,a[i,0],v,j),"tested",len(out))
    i,j,v=[r[out<3000] for r in (i,j,v)]
    print('pairs',len(k),len(i),int(out.min()),flush=True)
    assert len(k)==402959 and len(i)==21760 and np.all((a[i,0]<=145)|(a[i,0]>=195))
    narrow=0;deep=0;mn4=100*Q;win3=(mn4,)
    small=np.where(a[i,0]<=145)[0]
    for start in range(0,len(small),1000):
        ik=small[start:start+1000]
        k,w=np.where(np.arange(1,146)[None,:]<=v[ik,None])
        t=ik[k]
        h=evaluate(i[t],j[t],[a[i[t],0],v[t],w+1])
        narrow+=len(t)
        win3=min(win3,witness(h,a[i[t],0],v[t],w+1,j[t]))
        if np.min(h)>=3000:continue
        zz0=t[h<3000];z3=w[h<3000]+1
        k4,v4=np.where(np.arange(1,146)[None,:]<=z3[:,None])
        ik=zz0[k4];z3=z3[k4]
        deep+=len(ik)
        h=evaluate(i[ik],j[ik],[a[i[ik],0],v[ik],z3,v4+1])
        if int(h.min())<mn4:
            mn4=int(h.min())
            q=int(h.argmin())
            where4=tuple(int(r[q]) for r in (a[i[ik],0],v[ik],z3,v4+1,j[ik]))
    print("narrow triples",narrow,win3)
    print('narrow',narrow,deep,mn4,flush=True)
    print('four lengths, argument at minimum',where4)
    assert (narrow,deep,mn4)==(1577843,159662,1200)
    ix=np.where(a[i,0]>=195)[0]
    i,j,v=i[ix],j[ix],v[ix]
    k,w=np.where(np.arange(1,234)[None,:]<=np.minimum(v,m-a[i,0]-v+2)[:,None])
    i,j,v,w=i[k],j[k],v[k],w+1
    h=np.maximum(evaluate(i,j,[a[i,0],v]),evaluate(i,j,[a[i,0],v,w]))
    print("broad triples",len(i),witness(h,a[i,0],v,w,j),"retained",int((h<1500).sum()))
    assert len(i)==529966 and int((h<1500).sum())==23170
    assert np.max(u[:301])<=Q*64//10000 and 6*u.clip(0).cumsum().cumsum()[300]<=Q*17*m**2//10000
    running=6*u.clip(0).cumsum().cumsum()
    for tag,rw,lim in [('matched ramp',u[:301],Q*64//10000),('matched integral',running[:301],Q*17*m*m//10000)]:
        print(tag,len(rw),int(rw.argmax()),int(rw.max()),"slack",lim-int(rw.max()))
    for arr,lim in [(-Low[195-A:234-A,:1200],90000),(Hi[195-A:234-A,:1076],175000)]:
        allc=ceil(6*(arr.cumsum(1).cumsum(1)-2*arr.clip(max=0).cumsum(1)),m*m)
        mx=allc.max()
        p0,q0=map(int,np.unravel_index(allc.argmax(),allc.shape))
        print("Cubic cells",allc.size,"upper length and argument",195+p0,q0,"slack",lim*(Q//1000000)-int(mx))
        print("Cubic upper bound",int(mx),"limit",lim*(Q//1000000),flush=True)
        assert mx<=lim*(Q//1000000)
    for F in [1,2,4,8]:
        ind=h<1500
        if not ind.any():break
        i,j,v,w=i[ind],j[ind],v[ind],w[ind]
        print("Short domain",F,int(j.min()),int(j.max()),int(a[i,0].min()),int(a[i,0].max()),flush=True)
        assert (j>=340).all() and (j<=405).all() and (a[i,0]>=195).all() and (a[i,0]<=233).all()
        h=fine(i,j,v,w,F)
    assert min(h)>=1500
short_cells()

def cusp():
    assert m==600 and D==60000 and Q==3000000 and Z==2170*D//1000
    assert len(ks)==100 and sum(ks[:38])==0
    masses=[sum(ceil(Q*ks[h]*(2*h+1),400*h*(h+1)) for h in range(z,z+2)) for z in range(38,100,2)]
    total=sum(masses)
    print('cusp mass',total,flush=True)
    assert 5*total<=6*Q
    ii,jj=np.where((a>220)&(P>=720*dP)&(a-1<1200-P//dP))
    print('cusp cells',len(ii),min(a[ii,0]),max(a[ii,0]),min(jj),max(jj),flush=True)
    assert min(a[ii,0])>220 and min(jj)>=720
    lows=[100*Q]*5
    at=[None]*5
    count=0
    first=100*Q
    for cap in range(100):
        ok=(a[ii,0]*100>cap*(m-a[ii,0]))
        i=ii[ok];j=jj[ok]
        if len(i)==0:continue
        count+=len(i)
        k=220
        (x1,lo,hi),=blocks(caps,levels,k,600,cap)
        rc=2*m-1-j
        T=np.arange(600,dtype=np.int64)
        V=np.minimum(hi,u[None,:n])[:,n-1-T]+(T[None,:]+1-400)*Q//m
        vg=ceil(6*(V.cumsum(axis=1).cumsum(axis=1)-2*V.clip(max=0).cumsum(axis=1)),m*m)
        v1=V[a[i,0]-1-k,rc].clip(0)
        v3=vg[a[i,0]-1-k,rc].clip(0)
        z=(Z-2*D)*m//D+2*rc;b=z-rc;h=z-400
        x0=a[i,0]-1;x2=(m-1-x0)*cap//100
        pos=(x0**3*(32*h-8*x0)+x2**3*(32*h-8*x2))//(27*(m**4//Q))
        for v in range(5):
            t=4-v
            e=comb(4,v)*h**t*Q//m**t
            if not v:e+=pos-uplus[i,2*m-z]
            if v==1:e+=32*(x0**3+x2**3)*Q//(27*m**3)
            if v<=3:e-=ceil(8*comb(3,v)*b**(3-v)*v1,m**(3-v))
            if v<=1:e-=ceil(8*b**(1-v)*v3,m**(1-v))
            if v<4:
                for low,mass in zip(range(38,100,2),masses):
                    e-=ceil(comb(4,v)*mass*(b-6*low).clip(0)**t,m**t)
            if v==3:e-=ceil(total*(1480-j),4*m)
            if v==4:e-=ceil(3*total,4)
            if v==0:c=e.copy()
            if v==1:
                zfirst=c+e//2000
                if zfirst.min()<first:
                    q0=int(zfirst.argmin())
                    first=int(zfirst[q0]);firstcell=(cap,int(x0[q0]),int(j[q0]))
            if int(e.min())<lows[v]:
                idx=e.argmin()
                lows[v]=int(e[idx])
                at[v]=[cap,int(x0[idx]),int(j[idx])]
    print('cusp coefficient minima',lows,'at',at,'count',count,'first',first,firstcell,flush=True)
    assert len(ii)==17640 and count==1623440 and first==23564
    assert lows==[22789,1551010,5253935,4929479,526606]

cusp()

assert Z==2170*D//1000 and m==600 and A==24 and D==60000 and Q==3000000
assert list(ks)==[0]*38+[21,25,28,35,44,53,62,72,84,98,108,113,116,122,129,135,141,147,155,162,168,174,183,192,197,202,207,213,220,228,235,242,250,259,269,278,287,297,308,319,330,341,352,364,377,389,402,414,428,442,455,469,482,497,512,526,540,554,570,586,601,613]
l0t=levels[:,0]
j0=l0t.argmin(axis=1)
llt=np.maximum(np.minimum.accumulate(l0t,axis=1),np.minimum.accumulate(l0t[:,::-1],axis=1)[:,::-1])
hht=np.maximum.accumulate(levels[:,1],axis=1)
u=levels[-1,1]
def grid_long(ks,den=100):
    for h in range(38,100):
        w=ceil(Q*ks[h]*(2*h+1),400*h*(h+1))
        if w==0:continue
        v=Z-h*D//den
        yield w,v,v*m//D

def second_table(i,j):
    A0=a[i,0];x=X[i,0]
    assert (A0>=234).all() and (A0<=374).all()
    g0=g[i,j]
    def cost(uu,gg):
        return ceil(32*W*uu,27*D)+8*ceil(B[j]*gg-dP*gg.clip(max=0),D)
    cr=ceil(39*power(R[j],1,power(Rc[i,0],2))+33*power(R[j],3),100)
    alt=8*power(B[j],1,cr)-32*power(R[j]-dP,1,power(x,3,Q,False),False)//27
    Aold=np.minimum(cost(M3[i,0],g0),alt)+ceil(8*M4[i,0],27)
    lowcap=196
    l0t=levels[:,0]
    j0=l0t.argmin(axis=1)
    llt=np.maximum(np.minimum.accumulate(l0t,axis=1),np.minimum.accumulate(l0t[:,::-1],axis=1)[:,::-1])
    hht=np.maximum.accumulate(levels[:,1],axis=1)
    def ctable(f):
        return np.minimum(ceil(6*f.cumsum(axis=1).cumsum(axis=1),m*m),ceil(Q*(np.arange(n+1,dtype=np.int64)+1)**3,m**3)[None,:])
    cu=ctable(levels[:,1].clip(0))
    cl=ctable((-levels[:,0]).clip(0))
    idx=np.arange(len(i))
    def extra(cap):
        aa=A0[idx];jj=j[idx]
        v1=cap;v0=cap-1 if cap>lowcap else 0
        R0=(m-aa-v1).clip(1)
        R1=(m-aa+1-v0).clip(1)
        cp=ceil(100*v1,R0).clip(1,100)-1
        yp=0;gc=0;d=(-1,8,2)
        for l in range(3):
            for g in range(1 if cap==lowcap else 3):
                c=d[l]*d[g] if cap!=lowcap else d[l]
                if cap==lowcap:
                    R0=m-aa;R1=R0+1;cp=ceil(100*v1,R0).clip(1,100)-1
                ll=jj-l*aa-g*v1;uu=jj+1-l*(aa-1)-g*v0
                lo=(ll*m//R1).clip(0,n);hi=(uu*m//R0).clip(0,n)
                if c>0:
                    hv=hht[cp,hi];val=ceil(np.maximum(hv*R0,hv*R1),m)+(uu-2*R0).clip(0)*(Q//m)
                else:
                    lv=llt[cp,np.maximum(lo,np.minimum(hi,j0[cp]))]
                    val=np.minimum(lv*R0,lv*R1)//m+(ll-2*R1).clip(0)*(Q//m)
                yp+=c*val
                raw=(cu if c>0 else cl)[cp,hi]
                cub=np.where(uu>2*R0,ceil(uu.clip(0)**3*Q,m**3),ceil(raw*R1**3,m**3))
                if c>0:
                    cub=np.where(ll>=2*R1,ceil((3*uu-4*R0).clip(0)**3*(Q//m),27*m*m),cub)
                else:
                    cub=np.where(ll>=2*R1,ceil((8*R1**3-(3*ll-4*R1).clip(0)**3)*(Q//m),27*m*m),cub)
                gc+=abs(c)*np.where(uu<=0,0,cub)
        ip=9 if cap==lowcap else 81
        dg=(g0[idx]-ceil(gc,ip)).clip(0)
        dy=(Yu[i[idx],jj]-ceil(yp,ip)).clip(0)
        r=m-aa;q,b=np.divmod(r,v1)
        m3=ceil(Q*(aa**3+q*v1**3+b**3),m**3)
        m4=ceil(Q*(aa**4+q*v1**4+b**4),m**4)
        m3=np.minimum(m3,M3[i,0]);m4=np.minimum(m4,M4[i,0])
        out=Aold-np.minimum(cost(m3,g0-dg),alt)-ceil(8*m4,27)
        out+=8*power(B[jj]-dP,3,dy,False)
        out=np.where((m-aa<=v1)&(cap!=lowcap),0,out)
        out=np.where((m-aa+1<v0)|(aa<v0),100*Q,out)
        return out
    out=[]
    prev=100*Q
    for cap in range(lowcap,255):
        prev=np.minimum(prev,extra(cap))
        if cap>=229:out.append(prev)
    return np.array(out)

def check_long(mode,DEN,KR):
    f=[main(k) for k in range(5)]
    for e in range(4):f[e]+=8*comb(3,e)*power(B-dP,3-e,(-Yu).clip(0),False)
    for w,v,r in grid_long(ks,60 if mode==0 else (DEN)):
        U=(v-P).clip(0)
        C=power(U,4)
        low=max(0,(3*D//2+min(0,6705*D//10000-ceil((Z-v)*DEN,D)*D//100-D//100)*100//90+max(0,6705*D//10000-ceil((Z-v)*DEN,D)*D//100-D//100))*m//D-1)
        u4=Ctab[:,min(low,r):r+1].max(axis=1).clip(0)[:,None] if mode==2 else u0[:,r,None]
        L=u4+8*power(U,3,Y)+8*power(U,1,gpos)+uplus
        select=L<C
        f[0]=f[0]-ceil(w*np.minimum(C,L),Q)
        for ii,F in enumerate([u1[:,r,None]+24*power(U,2,Y)+8*gpos,
                    u2+24*power(U,1,Y),8*Y,0],1):
            H=comb(4,ii)*power(U,4-ii)
            if ii==3:H+=ceil((1480*dP-v)*Q,5*D)
            if ii==4:H=4*Q//5
            f[ii]=f[ii]-ceil(w*np.where(select,F,H),Q)
    for k0 in range(2,5):worst("long "+str(DEN)+" raw "+str(k0),f[k0],(a>=234)&(P<D))
    assert all(h[210:,:m].min()>0 for h in f[2:]) and f[4][210:,:m].min()>=300000

    width=f[2].clip(1)
    f[0]=f[0]-ceil((-f[1]).clip(0)**2, 2*width); f[2]=np.where(f[1]<0, f[2]//2, f[2]); f[1]=f[1].clip(0)
    assert all(h[210:,:m].min()>=0 for h in f[1:])
    for k0 in range(1,5):worst("long "+str(DEN)+" adjusted "+str(k0),f[k0],(a>=234)&(P<D))
    ii,jj=np.where((f[0]+f[1]//2000<3000)&(a>=234)&(P<D))
    print('long',len(ii),int(a[ii,0].min()),int((a[ii,0]-jj-2).min()),max(jj))

    i=ii;j=jj
    x=X[i,0]
    useful=np.where(x*1000<621*D)[0]
    lookup=np.zeros(len(i),dtype=np.int64);lookup[useful]=np.arange(len(useful))
    if mode==2: table=second_table(i[useful],j[useful])
    def at(dc):
        dd=f[4][i,j]
        for e in f[3::-1]:dd=dd*dc//D+e[i,j]
        return dd
    values=[]
    step=5 if mode!=2 else 1
    def bonus(z,j,capm):
        # z lower normalized length of one match at grid unit D
        vv=Z0-4*D//3+z//3
        cz=(D-z)
        q2,r2=np.divmod(cz,capm)
        mn3=q2*power(capm,3)+power(r2,3)
        mn4=q2*power(capm,4)+power(r2,4)
        G=power(vv,4,Q,False)-ceil(32*power(vv+1,1,mn3)+8*mn4,27)

        p0=(P[j]+dP-z).clip(0)
        norm=ceil(p0*m,np.maximum(1,D-z)).clip(0,n)
        L=np.maximum.accumulate(u)[norm].clip(0)
        L=ceil((D-z)*L,D)
        L=np.where(p0==0,0,L)
        U=Z0-P[j]
        cmax=np.maximum.accumulate(ceil(6*u.clip(0).cumsum().cumsum(),m*m))[norm]
        cubic=np.minimum(power(p0,3),power(D-z,3,cmax))
        G-=8*(power(U,3,L)+power(U,1,cubic))

        G=G.clip(0)
        return G
    for k in KR:
        Z0=3*D//2+6705*D//(10*k)
        f0=at(Z0-Z)
        G=bonus(np.maximum(x,38*D//100),j,a[i,0]*100)
        h=x*(k-step)//(10*D) if k>600 else 0*x
        f0+=np.array(ks)[h]*G//900
        sub=np.where((f0<3000)&(x*1000<621*D))[0]
        if sub.size:
            assert k>600
            Is=i[sub];Js=j[sub];A0=a[Is,0];X0=x[sub]
            G2=0; B2=0
            for cap in range(38,53):
                keep=(k-step)
                v0=10*cap*D//keep
                v1=ceil(10*cap*m,keep)
                r=m-A0
                q,b=np.divmod(r,v1)
                m3=ceil(Q*(A0**3+q*v1**3+b**3),m**3)
                m4=ceil(Q*(A0**4+q*v1**4+b**4),m**4)
                def cost(uu):
                    return ceil(32*W*uu,27*D)+8*ceil(B[Js]*g[Is,Js]-dP*g[Is,Js].clip(max=0),D)
                cr=ceil(39*power(R[Js],1,power(Rc[Is,0],2))+33*power(R[Js],3),100)
                alt=8*power(B[Js],1,cr)-32*power(R[Js]-dP,1,power(X[Is,0],3,Q,False),False)//27
                A2=np.minimum(cost(M3[Is,0]),alt)-np.minimum(cost(m3),alt)
                A2+=ceil(8*M4[Is,0],27)-ceil(8*m4,27)
                A2=np.where(v1>A0,0,A2.clip(0))
                if cap==38:
                    rem=(m-A0).clip(1)
                    Rm=rem+1
                    cp=ceil(100*v1,rem).clip(1,100)-1
                    def vals(shift):
                        uu=Js+1-shift*(A0-1);ll=Js-shift*A0
                        lo=(ll*m//Rm).clip(0,n);hi=(uu*m//rem).clip(0,n)
                        lv=llt[cp,np.maximum(lo,np.minimum(hi,j0[cp]))]
                        hv=hht[cp,hi]
                        return np.minimum(lv*rem,lv*Rm)//m+(ll-2*Rm).clip(0)*(Q//m),ceil(np.maximum(hv*rem,hv*Rm),m)+(uu-2*rem).clip(0)*(Q//m)
                    lv,_=vals(0);_,h1=vals(1);_,h2=vals(2)
                    y2=ceil(-lv+8*h1+2*h2,9)
                    A2+=np.where(v1<m-A0,8*power(B[Js]-dP,3,(Yu[Is,Js]-y2).clip(0),False),0)
                    if mode==2:
                        assert 229<=v1<=254
                        A2=np.maximum(A2,table[v1-229,lookup[sub]])
                G2=np.minimum(G2,A2+B2) if cap>38 else A2
                B2=bonus(v0,Js,A0*100)*ks[cap]//900
            G2=np.minimum(G2,B2)
            f0[sub]+=G2
        where=int(f0.argmin())
        values.append((int(f0.min()),k,(int(a[i[where],0]),int(j[where]))))
        print("long bin",k,len(i),values[-1][2],int(f0.min()),"slack",int(f0.min())-1500,"split",len(sub))
    print("gain",min(values),"tests",len(ii)*len(KR),"slack",min(values)[0]-1500,flush=True)
    assert (len(ii),min(values)[0])=={60:(57482,1209068),90:(78791,3002),
           95:(76306,3001),99:(78014,3000),100:(78468,2476)}[DEN]

check_long(0,60,[600])
check_long(1,90,range(605,901,5))
check_long(2,95,range(901,951))
check_long(2,99,range(951,991))
check_long(2,100,range(991,1001))

def deletion(mode):
    global Z,W,B
    Z=2*D+17*(3*D-P-dP)//100;W=Z-4*D//3;B=Z-P
    f=[main(k) for k in range(5)]
    for k in range(4):
        f[k]+=8*comb(3,k)*power(B-dP,3-k,(-Yu).clip(0),False)
    for k,vec in enumerate(f[1:],1):worst("deletion raw "+str(k),vec)
    assert all(v.min()>0 for v in f[1:]) and f[4].min()==Q
    for h in range(38,100):
        w=ceil(Q*ks[h],200*h)
        if w==0:continue
        v=(2*D-(h-17)*(3*D-P-dP)//100).clip(0);r=v*m//D
        U=(v-P).clip(0)
        C=power(U,4)
        u4=u0[:,r]
        L=u4+8*power(U,3,Y)+8*power(U,1,gpos)+uplus
        select=L<C
        f[0]=f[0]-ceil(w*np.minimum(C,L),Q)
        for ii,F in enumerate([u1[:,r]+24*power(U,2,Y)+8*gpos,
                    u2+24*power(U,1,Y),8*Y,0],1):
            f[ii]=f[ii]-ceil(w*np.where(select,F,comb(4,ii)*power(U,4-ii)),Q)
    # Apply the extra charges only up to min(Delta,1480/600).
    f[3]-=ceil(1480*Q,4*m)
    f[4]+=Q//4
    print("run",mode,flush=True)
    for k,vec in enumerate(f): worst('deletion '+str(k),vec)
    return f

f=deletion(0)
assert [int(v.min()) for v in f]==[151178,2425230,5914948,5686819,429427]

\end{VerbatimOut}
\sourcefile{cert-21705}{Right side of the tent}

\newpage
\subsection{The left side for larger arguments}\label{prog:left}
The program \texttt{tent-left.py} uses the reflected ramp.
It tests $2716360$ cells and retains $90885$ for subdivision.
The least lower bound on $60000(1-x_1-x_2)$ is $11820$, at
$(mx_+,l,j)=(303,59,302)$.
For each of the $6705020$ resulting cells it bounds all five
Bernstein coefficients. For example, the smallest scaled
coefficient occurs at upper length index $79$, second and third
indices $15,0$, and argument index $174$. The ordinary
coefficients in units of $1/Q$ are
\[
       (748,\ 16658,\ 141008,\ -1523192,\ -483277).
\]
At $u=1/6$ multiplication by $12\cdot6^4$ gives $256740$,
exceeding $10\cdot12\cdot6^4$ by $101220$. The program repeats
the change of basis in exact rational arithmetic at the five
minimizing cells. The positive bound is used after multiplication
by $s^4$ in \eqref{high-full}.
\begin{VerbatimOut}{\jobname-tent-left.txt}
"""Left side of the tent, Appendix A.10. The final table is also used in A.11."""
import numpy as np
from math import comb
if not __debug__:raise RuntimeError("Assertions required")
m=600
Q=3*10**6
n=2*m
A=2*m//50
d=m//100
T=1480
mu=2*m//3
assert m
def ceil(a,b):return -((-a)//b)

def snapshot(name, *parts):
    # Optional comparison stream. This file is never used to derive a bound.
    import os
    if "TENT_SNAPSHOTS" in os.environ:
        from pathlib import Path
        path=Path(os.environ["TENT_SNAPSHOTS"])/(name+".bin")
        with path.open("wb") as out:
            for part in parts:
                np.asarray(part,dtype=np.int64).tofile(out)

def reflected_caps():
    m=600
    Q=3*10**6
    n=2*m
    A=2*m//50
    d=m//100
    D=60000
    mu=4*m//3
    assert m
    def ceil(a,b):return -((-a)//b)
    def shoulder():
        from math import factorial,prod
        from fractions import Fraction as F
        def estimate(h,j):
            # upper estimate for cos(u*v)+u*v*Si(u*v)
            arg=h*j # u=h/4,v=j/2000
            v=C[23]
            for k in range(22,-1,-1):
                v=v*arg**2+C[k]
            w=F(v,B)
            u=F(h,4)
            f=(2*u*u/81+(1+w)/u)*F(100000,314159)-F(j,4000)
            t=F(j,2000)
            if u<=3:
                v0=min(u,F(15708,10000)/t) if t else u
                v1=min(u,F(314159,100000)/t) if t else u
                e=(v0**3/243+8*v0**5/32805-2*v1*v1/81)*F(100000,314159)
                f=min(f,f+e)
            return ceil(f.numerator*Q,f.denominator)
        B=8000**46*factorial(46)*prod(range(1,46,2))
        C=[B]+[(-1)**(k+1)*B//(8000**(2*k)*factorial(2*k)*(2*k-1)) for k in range(1,24)]
        return np.array([min(estimate(h,j) for h in range(7,13)) for j in range(8001)],dtype=np.int64)
    def tilt():
        arr=shoulder()
        # Upward bounds to e^(1/m), e^(-1/m) respectively
        P=10**80
        def powers(u,v):
            a=[P]
            for _ in range(2*m*90):
                a.append(ceil(a[-1]*u,v))
            return a
        ep=powers(m,m-1)
        em=powers(m,m+1)
        def height(v,flip):
            if flip:
                return ceil(2*P**2+8*v*P-v*v,9*P)
            if 2*v>=P:
                return ceil(P**2+2*v*v,3*P)
            return ceil(P**2+8*v*P-2*v*v,9*P)
        for i in range(1,101):
            a=i*d
            j,r=divmod(m,a)
            l3=j*a**3+r**3
            lo,hi=0,Q
            while hi-lo>1:
                mid=(lo+hi)//2
                if (1000*mid*m)**3>=(279*Q)**3*l3: hi=mid
                else:lo=mid
            eps=hi
            t=np.arange(n+1,dtype=np.int64)
            low=(t-mu).clip(0)*Q//m-eps
            high=(t+1-mu).clip(0)*Q//m+eps
            p=ceil(eps*1000,279)
            z=(mu-t)*Q//m
            w=(mu-t-1)*Q//m
            idx=(((w+z)*1000+p//2)//p).clip(0,8000)
            high=np.where((w>=0)&(z<=4*p),np.minimum(high,ceil(p*arr[idx],Q)+Q//1000),high)
            for flip in [False,True]:
                best=[Q*2]*(n+1)
                for u in [1,2,3,4,5,6,7,8,9,10,12,14,16,20,25,32,45,60,90]:
                    c=ceil(height(em[u*a],flip)**j*height(em[u*r],flip),P**j)
                    for k in range(n):
                        v=ceil(ep[u*(k+1)]*c*Q,2*u*P**2)
                        if v>=Q*2:break
                        if v<best[k]:best[k]=v
                b=np.array(best,dtype=np.int64)
                if flip:
                    b[:n]=b[:n][::-1]
                    low=np.maximum(low,(t-mu)*Q//m-b)
                    high=np.minimum(high,(t+1-mu)*Q//m+b)
                else:
                    low=np.maximum(low,-b)
                    high=np.minimum(high,b)
            low[n]=high[n]=(n-mu)*Q//m
            assert (low<=high).all() and low[0]<=0<=high[0]
            yield low,high

    def blocks(caps,levels,k,end,cap=99):
        id=min(99,(100*end-1)//(m-end)) if end<m else 99
        l,u=levels[min(id,cap)]
        j0=int(l.argmin())
        ll=np.maximum(np.minimum.accumulate(l),np.minimum.accumulate(l[::-1])[::-1])
        hh=np.maximum.accumulate(u)
        # ll decreases to the first minimum and increases thereafter
        assert (ll<=l).all() and (hh>=u).all()
        t=np.arange(n,dtype=np.int64)[None,:]
        x=np.arange(k,end,dtype=np.int64)[:,None]
        def bound(i):
            # r=(p-i*x)/(1-x) has extremal positions at corners.
            r0=m*(t-i*x)//(m-x)
            r1=m*(t+1-i*x)//(m-x)
            dv=(m-x-1).clip(1)
            a0=m*(t-i*(x+1))//dv
            a1=m*(t+1-i*(x+1))//dv
            a0=np.where(x==m-1,np.where(t>i*m,n,0),a0)
            a1=np.where(x==m-1,np.where(t+1<i*m,0,n),a1)
            L=np.minimum(r0,a0).clip(0,n)
            H=np.maximum(r1,a1).clip(0,n)
            lo=ll[np.maximum(L,np.minimum(H,j0))]
            hi=hh[H]
            lo=(lo*(m-x)-lo.clip(0))//m + (t-i*x-2*(m-x)).clip(0)*Q//m
            hi=ceil(hi*(m-x)-hi.clip(max=0),m) + (t+1-i*(x+1)-2*(m-x-1)).clip(0)*Q//m
            return lo,hi
        c0,c1=bound(0)
        a0,a1=bound(1)
        b0,b1=bound(2)
        low=(-c1+8*a0+2*b0)//9
        high=ceil(-c0+8*a1+2*b1,9)
        low=np.maximum(low,caps[x[:,0]//d,0,:n])
        high=np.minimum(high,caps[x[:,0]//d,1,:n])
        yield x[:,0]+1,low,high

    def improve(caps):
        # Cauchy integral moments of the tilted U-symbol.
        H=10**40
        mesh=6000
        c=[1]
        C=[]
        for k in range(14):
            C.append([v*(v+2*sum(c[:i])) for i,v in enumerate(c)])
            c=[sum(a*c[i-h] for h,a in enumerate((-1,8,2)) if 0<=i-h<len(c)) for i in range(len(c)+2)]
        for u in (4,5,6,7,8,9,10,11,12,14,16):
            def power(i):
                return pow(9,2*i)
            # exact upper exponential bound from (1-u/(4096*mesh))^(-4096)
            D0=mesh*4096
            z=ceil(H*D0,D0-u)
            for _ in range(12):z=ceil(z*z,H)
            # e^{u / mesh} <= z/H. Lower via (1+v/4096)^{4096}
            q=H*(D0+u)//D0
            for _ in range(12): q=q*q//H
            lo=[H]; hi=[H];pos=[H]
            for j in range(6*mesh):
                lo.append(lo[-1]*H//z)
                hi.append(ceil(hi[-1]*H,q))
                pos.append(ceil(pos[-1]*z,H))
            r=hi[mesh//25]
            assert 2*r>=H
            lmax=ceil(ceil(H**2+2*r*r,3*H)**25,H**24)
            for j in range(mesh//25,mesh//2+1):
                if j
                    h=caps[j*100//mesh-1,1]
                    for i in range(mu+1):
                        h[i]=min(h[i],ceil(Q*lmax*pos[(i+1)*(mesh//m)],2*u*H*H))
                if j==mesh//2: break
                k,v=divmod(mesh,2*(j+1))
                def moment(k):
                    return ceil(sum(c*(hi[2*i*j] if c>=0 else lo[2*i*(j+1)]) for i,c in enumerate(C[k])),power(k))
                lmax=max(lmax,ceil((2*(j+1)-v)*moment(k)+v*moment(k+1),2*(j+1)))

    def tables():
        caps=np.array(list(tilt()))
        improve(caps)
        levels=caps.copy()
        l0,u0=caps[A//d-1]
        for h in range(14):
            data=[r for k in range(A,m,d) for r in blocks(caps,levels,k,k+d)]
            l,u=l0[:n].copy(),u0[:n].copy()
            for j,(ix,a,b) in enumerate(data):
                l=np.minimum(l,a.min(axis=0))
                u=np.maximum(u,b.max(axis=0))
                low,high=levels[j+A//d]
                low[:n]=np.maximum(low[:n],l)
                high[:n]=np.minimum(high[:n],u)
                assert np.all(low<=high)
        return levels,caps,levels[-1,0],levels[-1,1],l0,u0,data
    return tables()[0]

def tilt():
    # Upward bounds to e^(1/m), e^(-1/m) respectively
    P=10**80
    def powers(u,v):
        a=[P]
        for _ in range(2*m*90):
            a.append(ceil(a[-1]*u,v))
        return a
    ep=powers(m,m-1)
    em=powers(m,m+1)
    def height(v,flip):
        if not flip:
            return ceil(2*P**2+8*v*P-v*v,9*P)
        if 2*v>=P:
            return ceil(P**2+2*v*v,3*P)
        return ceil(P**2+8*v*P-2*v*v,9*P)
    for i in range(1,101):
        a=i*d
        j,r=divmod(m,a)
        l3=j*a**3+r**3
        lo,hi=0,Q
        while hi-lo>1:
            mid=(lo+hi)//2
            if (1000*mid*m)**3>=(279*Q)**3*l3: hi=mid
            else:lo=mid
        eps=hi
        t=np.arange(n+1,dtype=np.int64)
        low=(t-mu).clip(0)*Q//m-eps
        high=(t+1-mu).clip(0)*Q//m+eps
        p=ceil(eps*1000,279)
        z=(mu-t)*Q//m
        w=(mu-t-1)*Q//m
        high=np.where((w*100>=p*79)&(z*100<=p*157),np.minimum(high,ceil(p*191,1000)),high)
        for flip in [False,True]:
            best=[Q*2]*(n+1)
            for u in [1,2,3,4,5,6,7,8,9,10,12,14,16,20,25,32,45,60,90]:
                c=ceil(height(em[u*a],flip)**j*height(em[u*r],flip),P**j)
                for k in range(n):
                    v=ceil(ep[u*(k+1)]*c*Q,2*u*P**2)
                    if v>=Q*2:break
                    if v<best[k]:best[k]=v
            b=np.array(best,dtype=np.int64)
            if flip:
                b[:n]=b[:n][::-1]
                low=np.maximum(low,(t-mu)*Q//m-b)
                high=np.minimum(high,(t+1-mu)*Q//m+b)
            else:
                low=np.maximum(low,-b)
                high=np.minimum(high,b)
        low[n]=high[n]=(n-mu)*Q//m
        assert (low<=high).all() and low[0]<=0<=high[0]
        yield low,high

def blocks(caps,levels,k,end,cap=99):
    id=min(99,(100*end-1)//(m-end)) if end<m else 99
    l,u=levels[min(cap,id)]
    j0=int(l.argmin())
    ll=np.maximum(np.minimum.accumulate(l),np.minimum.accumulate(l[::-1])[::-1])
    hh=np.maximum.accumulate(u)
    # ll decreases to the first minimum and increases thereafter
    assert (ll<=l).all() and (hh>=u).all()
    t=np.arange(n if cap==99 else mu,dtype=np.int64)[None,:]
    x=np.arange(k,end,dtype=np.int64)[:,None]
    def bound(i):
        # r=(p-i*x)/(1-x) has extremal positions at corners.
        r0=m*(t-i*x)//(m-x)
        r1=m*(t+1-i*x)//(m-x)
        dv=(m-x-1).clip(1)
        a0=m*(t-i*(x+1))//dv
        a1=m*(t+1-i*(x+1))//dv
        a0=np.where(x==m-1,np.where(t>i*m,n,0),a0)
        a1=np.where(x==m-1,np.where(t+1<i*m,0,n),a1)
        L=np.minimum(r0,a0).clip(0,n)
        H=np.maximum(r1,a1).clip(0,n)
        lo=ll[np.maximum(L,np.minimum(H,j0))]
        hi=hh[H]
        lo=(lo*(m-x)-lo.clip(0))//m + (t-i*x-2*(m-x)).clip(0)*Q//m
        hi=ceil(hi*(m-x)-hi.clip(max=0),m) + (t+1-i*(x+1)-2*(m-x-1)).clip(0)*Q//m
        return lo,hi
    c0,c1=bound(0)
    a0,a1=bound(1)
    b0,b1=bound(2)
    low=(2*c0+8*a0-b1)//9
    high=ceil(2*c1+8*a1-b0,9)
    low=np.maximum(low,caps[x[:,0]//d,0,:t.shape[1]])
    high=np.minimum(high,caps[x[:,0]//d,1,:t.shape[1]])
    yield x[:,0]+1,low,high

def tables():
    caps=np.array(list(tilt()))
    snapshot("Vraw",caps)
    rl=reflected_caps()
    snapshot("reflected-U14",rl)
    aff=(np.arange(n,dtype=np.int64)+1-mu)*Q//m
    caps[:,1,:n]=np.minimum(caps[:,1,:n],rl[:,1,:n][:,::-1]+aff)
    caps[:,0,:n]=np.maximum(caps[:,0,:n],rl[:,0,:n][:,::-1]+aff-Q//m)
    assert (caps[:,0,:]<=caps[:,1,:]).all()
    levels=caps.copy()
    snapshot("V0",caps)
    l0,u0=caps[A//d-1]
    for h in range(14):
        data=[r for k in range(A,m,d) for r in blocks(caps,levels,k,k+d)]
        l,u=l0[:n].copy(),u0[:n].copy()
        for j,(ix,a,b) in enumerate(data):
            l=np.minimum(l,a.min(axis=0))
            u=np.maximum(u,b.max(axis=0))
            low,high=levels[j+A//d]
            low[:n]=np.maximum(low[:n],l)
            high[:n]=np.minimum(high[:n],u)
            assert np.all(low<=high)
        snapshot("V"+str(h+1),levels)
    snapshot("Vcells",np.stack([np.vstack([l0[:n]]+[t[1] for t in data]),np.vstack([u0[:n]]+[t[2] for t in data])],axis=1))
    return levels,l0,u0,data,caps

def int4(Y):
    g=Y.cumsum(1).cumsum(1)
    return ceil(12*(2*g.cumsum(1)-g),m**3)

def refine(levels,E):
    # Scale endpoints by D, values by Q
    D=60000
    co=[2,8,-1]
    LL=levels[:,0]
    j0=LL.argmin(axis=1)
    LL=np.maximum(np.minimum.accumulate(LL,axis=1),np.minimum.accumulate(LL[:,::-1],axis=1)[:,::-1])
    HH=np.maximum.accumulate(levels[:,1],axis=1)
    top=levels[:,1].clip(0)
    tables=[int4(top),ceil(6*top.cumsum(1).cumsum(1),m**2),ceil(2*top.cumsum(1),m)]
    def power(z,j,start=Q,up=True):
        v=start
        for _ in range(j):
            v=ceil(z*v,D) if up else z*v//D
        return v
    low=[100*Q]*5
    spots=[None]*5;rawspots=[None]*5
    count=0
    for cap3 in range(100):
        _,j,xx,cap,h,b,U,G,H4=E
        x=(xx-1)*100;X=xx*100
        v=(m-xx)*cap;V=np.minimum((m-xx+1)*(cap+1),X)
        d=D-X-V;S=D-x-v
        assert d.min()>0
        if cap3==0:
            t0=int(d.argmin())
            print("minimum remainder after two",int(d[t0]),"boxes",len(d),"cell",int(xx[t0]),int(cap[t0]),int(j[t0]))
        w=d*cap3//100
        W=np.minimum(V,ceil(S*(cap3+1),100))
        use=w<=W
        if not use.any():continue
        count+=int(use.sum())
        H4=H4[use]
        j,h,b,U,G,x,X,v,V,d,S,w,W=[a[use] for a in (j,h,b,U,G,x,X,v,V,d,S,w,W)]
        # sharpen ramp after the first and second marks
        total=0
        for i,p in enumerate(co):
            for l,q in enumerate(co):
                lo=100*j-i*X-l*V;hi=100*(j+1)-i*x-l*v
                jj=(lo*m//S).clip(0,n)
                hh=(hi*m//d).clip(0,n)
                if p*q>0:
                    up=ceil(HH[cap3,hh]*S,D)+(hi-2*d).clip(0)*(Q//D)
                    total+=p*q*up
                else:
                    val=LL[cap3,np.maximum(jj,np.minimum(hh,j0[cap3]))]
                    down=np.minimum(S*val,d*val)//D+(lo-2*S).clip(0)*(Q//D)
                    total+=p*q*down
        U=np.minimum(U,ceil(total,81).clip(0))
        # Expand three marks in the fourth power.
        d=(d-W).clip(0); S=S-w
        cap4=(ceil(100*W,d.clip(1))).clip(1,100)-1
        M=power(W,2,power(S,1))
        val=[0]*5
        for i,p in enumerate(co):
            for l,q in enumerate(co):
                for k,o in enumerate(co):
                    c=p*q*o
                    if c>0:
                        z=300*h-(3*i-2)*(X if i else x)-(3*l-2)*(V if l else v)-(3*k-2)*(W if k else w)
                        z=z//3
                        for e in range(4):
                            val[e]+=c*power(z.clip(0),4-e,up=False)
                        val[4]+=c*Q*(z>=0)
                    else:
                        z=(100*(h+mu)-i*x-l*v-k*w).clip(0)
                        arg=ceil(m*z,d.clip(1)).clip(0,n)
                        zz=(z-2*d//3).clip(0)
                        for e in range(3):
                            L=power(S,4-e,tables[e][cap4,arg])
                            F=power(zz,4-e)
                            if e==0:F+=ceil(32*power(zz,1,M),27)
                            if e==1:F+=ceil(8*M,27)
                            L=np.where(z>2*d,np.maximum(F,L),L)
                            val[e]+=c*np.minimum(power(z,4-e),L)
                        val[3]+=c*power(z,1)
                        val[4]+=c*Q
        vals=[]
        for i in range(5):
            k=4-i
            f=comb(4,i)*val[i]//729
            if i<=1: f-=ceil(8*b**(1-i)*G,m**(1-i))
            if i<=3: f-=ceil(8*comb(3,i)*b**(3-i)*U,m**(3-i))
            alt=np.zeros_like(U)
            sub=np.zeros_like(U)
            small=np.zeros_like(U)
            for c,gap in [(3,228),(21,240),(25,360),(71,444)]:
                if i<=1: alt+=ceil(8*c*(b-gap).clip(0)**(1-i)*G,100*m**(1-i))
                if i<=3: alt+=ceil(8*c*comb(3,i)*(b-gap).clip(0)**(3-i)*U,100*m**(3-i))
                rt=(b+120-gap).clip(0,120)
                sub+=ceil(c*comb(4,i)*(b-gap).clip(0)**k*Q,100*m**k) if k else ceil(c*Q*rt**4,100*120**4)
                if gap==360: small=alt.copy()
            if i==0:
                alt+=ceil(120*H4,100)+1
                small+=ceil(49*H4,100)+1
            if i==4: small+=ceil(71*Q*(b+120-444).clip(0,120)**4,100*120**4)
            if i<4: small+=ceil(71*comb(4,i)*(b-444).clip(0)**k*Q,100*m**k)
            large=f-alt
            f-=np.where(j<174,small,sub)
            vals.append(f)
            if int(f.min())<low[i]:
                rawspots[i]=(int(xx[use][f.argmin()]),int(cap[use][f.argmin()]),cap3,int(j[f.argmin()]))
                low[i]=int(f.min())
        if cap3==0: coefflow=[10**15]*5
        for m0 in range(5):
            q=sum(vals[i]*6**(4-i)*(12*comb(m0,i)//comb(4,i)) for i in range(m0+1))
            if int(q.min())<coefflow[m0]:
                ix=int(q.argmin())
                coefflow[m0]=int(q[ix])
                spots[m0]=(int(xx[use][ix]),int(cap[use][ix]),cap3,int(j[ix]),
                           [int(v[ix]) for v in vals])

    print(coefflow)
    # Check the scaled Bernstein change of basis with exact rationals.
    from fractions import Fraction as Fr
    for k,spot in enumerate(spots):
        b=sum(Fr(comb(k,i)*spot[4][i],6**i*comb(4,i)) for i in range(k+1))
        assert 12*6**4*b==coefflow[k]
        print('Bernstein',k,'cell and coefficients',spot,'excess',coefflow[k]-155520)
    print('refined',count,low,'locations',rawspots)

    assert count==6705020 and low==[165,16050,135621,-1524754,-666008]
    assert coefflow==[2566080,18969552,39777120,46929294,256740]
    assert min(coefflow)>155520
    return low
def check(levels,caps,Y,uplus):
    errs=[];lows=[Q*100]*5;at=[Q*100*10000];lg=[100*Q]*5
    t=np.arange(mu,dtype=np.int64)
    z=np.maximum(102+2*t,450)
    b=z-t
    h=z-mu
    boost=Q+Q*np.minimum(h,540)**3//(4*540**3)
    visited=0;least=(Q*100,)
    locations={}
    def assess(U,X,cap):
        nonlocal visited,least
        def record(name,arr):
            p,q=map(int,np.unravel_index(np.where(keep,arr,2**62).argmin(),arr.shape))
            val=int(arr[p,q])
            if name not in locations or val<locations[name][0]:
                locations[name]=(val,int(X[p,0]),cap,q)
        H4=int4(U.clip(0))
        G=ceil(6*(U.cumsum(axis=1).cumsum(axis=1)-2*U.clip(max=0).cumsum(axis=1)),m*m).clip(0)
        U=U.clip(0)
        x=np.where(X==A,0,X-1)
        M=Q*x**3//m**3+3*((m-X)*cap)**3//m**3
        F=16*(M*boost//Q)//27
        keep=(X<=t+1)|(X==A)
        visited+=int(keep.sum())
        ytest=32*h-8*X
        p1,q1=map(int,np.unravel_index(np.where(keep,ytest,2**62).argmin(),ytest.shape))
        least=min(least,(int(ytest[p1,q1]),int(X[p1,0]),cap,q1))
        assert (ytest[keep]>=0).all()
        for i in range(5):
            k=4-i
            f=comb(4,i)*h**k*Q//m**k+np.zeros_like(G)
            if i<=1:
                old=F*h**(1-i)//m**(1-i)
                alt=(32*h**(1-i)-8*X*(1-i))*M//(27*m**(1-i))
                if i==0: alt-=uplus[X-A,2*m-z]
                f+=np.maximum(old,alt) if i==0 else old
                f-=ceil(8*b**(1-i)*G,m**(1-i))
            if i<=3:
                f-=ceil(8*comb(3,i)*b**(3-i)*U,m**(3-i))
            alt=np.zeros_like(U)
            sub=np.zeros_like(U)
            small=np.zeros_like(U)
            for c,gap in [(3,228),(21,240),(25,360),(71,444)]:
                if i<=1: alt+=ceil(8*c*(b-gap).clip(0)**(1-i)*G,100*m**(1-i))
                if i<=3: alt+=ceil(8*c*comb(3,i)*(b-gap).clip(0)**(3-i)*U,100*m**(3-i))
                rt=(b+120-gap).clip(0,120)
                sub+=ceil(c*comb(4,i)*(b-gap).clip(0)**k*Q,100*m**k) if k else ceil(c*Q*rt**4,100*120**4)
                if gap==360: small=alt.copy()
            if i==0:
                alt+=ceil(120*H4,100)+1
                small+=ceil(49*H4,100)+1
            if i==4: small+=ceil(71*Q*(b+120-444).clip(0,120)**4,100*120**4)
            if i<4: small+=ceil(71*comb(4,i)*(b-444).clip(0)**k*Q,100*m**k)
            large=f-alt
            f-=np.where(t<174,small,sub)
            if i==0 and (f[keep]<10).any():
                ic,jc = np.where(keep & (f<10))
                errs.append([f[ic,jc],jc,X[ic,0],jc*0+cap,h[jc],b[jc],U[ic,jc],G[ic,jc],H4[ic,jc]])
            if i==0: total = large*6**4
            else: total+= large*6**(4-i)
            record('short '+str(i),f)
            record('large '+str(i),large)
            lg[i]=min(lg[i],int(large[keep].min()))
            lows[i]=min(lows[i],int(f[keep].min()))
        record("at one sixth",total)
        at[0]=min(int(total[keep].min()),at[0])
    assess(Y[:1],np.array([[A]],dtype=np.int64),0)
    for cap in range(100):
        k=max(A,cap*m//(100+cap))
        (xx,_,hi),=blocks(caps,levels,k,mu,cap)
        B=np.minimum(Y[k-A+1:mu-A+1,:],hi[:,:mu])
        assess(B,xx[:,None],cap)
    print('First lower bounds (units 1/Q)',lows,at,lg)
    print("Initial retained",visited,"minimum moment multiplier and cell",least)
    assert visited==2716360
    for key,entry in locations.items(): print(key,entry)

    E=np.column_stack(errs)
    print('exceptional boxes',E.shape[1],int(E[2].min()),int(E[2].max()))

    assert lows==[-24484,4767,8675,748072,-600000] and at[0]==5595222
    assert lg==[-67270,2677,22502,841758,3000000]
    assert E.shape==(9,90885) and E[2].min()==79 and E[2].max()==312
    return E

if __name__=='__main__':
    levels,l0,u0,data,caps=tables()
    Y=np.minimum(levels[-1,1,None,:mu],np.vstack([u0[None,:mu]]+[hi[:,:mu] for x,lo,hi in data]))
    data=[r for k in range(A,m,d) for r in blocks(caps,levels,k,k+d)]
    Yfull=np.minimum(levels[-1,1,None,:n],np.vstack([levels[A//d-1,1,None,:n]]+[hi[:,:n] for x,lo,hi in data]))
    Upos=(Yfull[:,::-1]+(np.arange(1,n+1)-800)*Q//m).clip(0)
    E=check(levels,caps,Y,int4(Upos))
    low=refine(levels,E)
\end{VerbatimOut}
\sourcefile{tent-left}{Left side of the tent}

\subsection{Small arguments and the central integral}\label{prog:saddle}
The program \texttt{tent-saddle.py} checks the moments in
Subsection~\ref{app:central} on $5000$ intervals. The upper
bounds for the four quantities, in their order there, are
$1218379,448889,4801555,860154$ in millionths. For the central
integral the program checks $636$ variance intervals. The table
gives the least margin in millionths and an index attaining it.
\[
\begin{array}{l|r|r}
 &\text{variance index }d&\text{minimum}\\ \hline
 \text{Unshifted}&340&18383\\
 \text{Large shift}&15&1298\\
 \text{Intermediate shift}&340&27208\\
 \text{Small shift}&636&243114
\end{array}
\]
For Subsection~\ref{app:left-small} the routine \texttt{phicheck}
checks the real and imaginary parts on $5000\cdot240$ rectangles.
The routines \texttt{shortcost} and \texttt{sheet} compute the
two columns of the table separately. For example, on $[10,11]$
the largest cost is $2501658$ millionths, at indices $(320,91)$.
The lower integral bound is $2535434$ millionths, leaving
$33776$ millionths. The last row uses the direct cost bound at
$35$ and the integral bound $953234$ millionths at $48$.
\begin{VerbatimOut}{\jobname-tent-saddle.txt}
"""Integer certificate for the truncated Laplace saddle lemma."""
from math import factorial, isqrt

if not __debug__:
    raise RuntimeError('run with assertions')

def snapshot(name, *parts):
    # Optional comparison stream. This file is never used to derive a bound.
    import os
    if "TENT_SNAPSHOTS" in os.environ:
        from pathlib import Path
        path=Path(os.environ["TENT_SNAPSHOTS"])/(name+".bin")
        with path.open("wb") as out:
            for part in parts:
                np.asarray(part,dtype=np.int64).tofile(out)

Q=10**15
def ceil(a,b):
    return -((-a)//b)
def expo(n,d,upper):
    # outward bound on Q exp(-n/d)
    assert 0<=n<=d*400
    c=65536*d
    if upper:
        z=ceil(c*Q,c+n)
        for _ in range(16): z=ceil(z*z,Q)
    else:
        z=(c-n)*Q//c
        for _ in range(16): z=z*z//Q
    return z

def moments():
    m=1000
    assert expo(5,1,1)*10000<68*Q
    high=[(0,-1)]*4
    for j in range(5*m):
        lo=expo(j+1,m,False)
        hi=expo(j,m,True)
        P=lambda x: 2*Q*Q+8*Q*x-x*x
        E=lambda x: 8*Q*x-2*x*x
        l=E(lo)*Q//P(lo)
        h=ceil(E(hi)*Q,P(hi))
        assert 0<=l<=h<=Q
        # v=a^2 8r(1-r)(2+r)/P^2 <= 13/10
        assert 80*(j+1)**2*hi*(Q-lo)*(2*Q+hi)*Q<=13*P(lo)**2*m*m
        # v/a^3 >= W*Q/((j+1)*P(hi)^2) using (1-exp(-a))/a decreasing
        W=8*lo*(Q-expo(j+1,m,True))*(2*Q+lo)*m
        A=2*h**3*Q**2+8*hi*Q*(Q-l)**3+hi**2*(2*Q-l)**3
        assert (j+1)*A*P(hi)**2<=5*W*Q**4*P(lo)
        B=hi**2*(2*Q-l)**4
        assert 5*(j+1)**2*B*P(hi)**2<=6*m*W*Q**5*P(lo)
        V=8*hi*(Q-lo)*(2*Q+hi)*Q
        estimates=[ceil(10**6*V*(j+1)**2,P(lo)**2*m*m),
                   ceil(10**6*V*(j+1),P(lo)**2*m),
                   ceil(10**6*(j+1)*A*P(hi)**2,W*Q**4*P(lo)),
                   ceil(10**6*(j+1)**2*B*P(hi)**2,m*W*Q**5*P(lo))]
        high=[max(p,(v,j)) for p,v in zip(high,estimates)]
    print("Moment bounds in millionths, left indices",high)
    assert all(x[0]<=b for x,b in zip(high,[1219000,450000,4802000,861000]))

def central(B,k,vs,offset,tail):
    m=800
    def sint(j):
        n=B*j
        d=2*m
        r=sum((-1)**(k//2)*n**k*d**(11-k)*(factorial(11)//factorial(k))
               for k in range(1,12,2))
        return max(0,r*Q//(factorial(11)*d**11))
    def kernel(j):
        return isqrt(Q**2*m**10//(m*m+j*j)**5)
    grid=[]
    for j in range(1,k+1):
        grid.append((j,kernel(j),kernel(j-1)+1,min(sint(j-1),sint(j))))
    checks=[]
    for v in vs:
        s=0
        total=0
        for j,L,H,r in grid:
            e=expo(2*max(0,v-1-offset)*r*r,B**2*Q*Q,True)
            total+=ceil(H*e,Q)
            w=10*m*m*j+11*v*j**3
            d=2*(10*m**3)**2
            if 2*j<=m and w*w<=d:
                e=expo(16*v*j*j,25*m*m,False)
                s+=L*e*(d-w*w)//(d*Q)
            else:
                s-=ceil(H*e,Q)
        checks.append((s*10**6//(m*Q)-tail,v,ceil(total*10**6,m*Q)+tail))
    return checks
moments()
print("Moment intervals",5000,"phase rectangles",5000*240)
record=[]
central_margin=10**7
bands=central(5,1000,range(1,341),0,45000)
bands+=central(4,1250,range(341,637),245,24000)
for L,v,U in bands:
    # sigma^2 in [v-1,v], n <= (212-(v-1)/3)/1.47
    n=(636-(v-1))*100//441
    # ratio at most 6*.0068^2/2 * sum (1+4*.0068)^j
    z=0
    for _ in range(n): z=Q+ceil(10272*z,10000)
    debt=ceil(3000000*68**2*z,10000**2*Q)
    J=L*15//2-debt
    if J<central_margin: central_margin=J; center=v
    a=J*10000**n//10272**n
    record.append((a-ceil(U*68,10000),L*15//2-ceil(U*14,100)))
    if v<=42: assert L*15//2>300000
    if v<=21: assert L*15//2>325000
assert central_margin==18383 and center==340
print('central minimum',central_margin,'cells',len(bands))
for limit in (21,42):
    print("unshifted",limit,min((L*15//2,v) for L,v,U in bands if v<=limit))
print('large and medium step margins',tuple(map(min,zip(*record))))
assert tuple(map(min,zip(*record)))==(1298,27208)
print("central and two shifts, cells:",center,*[1+r.index(min(r)) for r in zip(*record)])
vc=central(2,2500,range(1,637),0,3000)
print('small step margin, index',min((L*15//2-U,v) for L,v,U in vc),'cells',len(vc))
assert min((L*15//2-U,v) for L,v,U in vc)==(243114,636)

"""Outward integer check of the short-length tilted left wing, w>=.17."""
import numpy as np
from math import factorial, isqrt
if not __debug__:raise RuntimeError("Assertions needed")
def ceil(a,b):return -((-a)//b)
P=10**15
def xp(n,d,up=True):
    # upper/lower bound on P exp(n/d)
    assert abs(n)<=500*d
    c=(1<<22)*d
    if up:
        z=ceil(c*P,c-n)
        for _ in range(22): z=ceil(z*z,P)
    else:
        z=(c+n)*P//c
        for _ in range(22):z=z*z//P
    return z
def phicheck():
    m=1000
    Q=10**8
    poly=lambda x:2*P**2+8*P*x-x*x
    h=lambda x:(8*P*x-2*x*x)
    def series(j):
        l=xp(-j-1,m,False);r=xp(-j,m)
        h0=h(l)*P//poly(l)
        h1=ceil(h(r)*P,poly(r))
        # Lower and upper bounds on v(a)/a^3 with denominators D,E
        V=8*l*(P-xp(-j-1,m))*(2*P+l)*P*m
        D=(j+1)*poly(r)**2
        W=8*r*((P-l)*m if j else P)*(2*P+r)*P
        E=max(j,1)*poly(l)**2
        assert 0<V*E<=W*D
        assert W*(j+1)**2*100<=45*E*m*m
        def coeff(n,upper,div=1,sgn=1,absolute=False):
            s=(-1)**n if not absolute else 1
            t=-1 if not absolute else 1
            up=upper==(sgn==1)
            A=2*P**2*s*(h1 if up==(s>0) else h0)**n
            A+=8*P*(r if up else l)*(P-(h0 if up else h1))**n
            A+=t*(r if up==(t>0) else l)**2*(2*P-(h0 if up==(t>0) else h1))**n
            A*=sgn
            select=upper==(A>=0)
            d=factorial(n)*P**n*(poly(l) if select else poly(r))
            if div==3:
                if select:A*=D;d*=V
                else:A*=E;d*=W
            b=A*Q*(j+int(select))**(n-div)
            d*=m**(n-div)
            return ceil(b,d) if upper else b//d
        vr=ceil(W*(j+1)**3*Q,E*m**3)
        va=ceil(W*(j+1)**2*Q,E*m**2)
        # (Re g - 1)/(u^2 a) and (Re g - 1)/(u^2 v)
        direct=[-ceil(va,2)]
        byv=[-Q//2]
        for n in range(4,25,2):
            for dest,div in [(direct,1),(byv,3)]:
                dest.append(coeff(n,False,div,(-1)**(n//2) if n<24 else -1,n==24))
        imag=[]
        for up in (False,True):
            imag.append([coeff(n,up,1,(-1)**((n+1)//2) if n<25 else 2*int(up)-1,n==25) for n in range(3,26,2)])
        return direct,byv,*imag,[vr]*12
    direct,byv,lo,hi,vr=np.asarray([series(j) for j in range(5*m)],dtype=np.int64).transpose((1,2,0))
    assert max(abs(arr).max() for arr in (direct,byv,lo,hi,vr))<=5*Q
    vr=vr[0]
    a=np.arange(1,5*m+1,dtype=np.int64)*(Q//m)
    def lower(poly,l,r):
        v=poly[-1]
        for c in poly[-2::-1]:v=c+v*np.where(v>=0,l,r)//Q
        return v
    def exrem(d):
        # (exp(-z)-1)/z <= -1 + z/2 - ... + z^7/8! for 0<=z<=d
        v=ceil(Q,factorial(8))
        for n in range(7,0,-1):v=ceil((-1)**n*Q,factorial(n))+ceil(v*d,Q)
        return v
    extrema=[(10**30,-1,-1)]*6
    for i in range(240):
        l=i*i*2500;r=(i+1)**2*2500
        d=lower(direct,l,r);v=lower(byv,l,r)
        re=Q+d*ceil(r*a,Q)//Q
        assert d.max()<=0
        assert re.min()>0,(i,re.min())
        q=23100000+45*l//1000
        t=15800000+17*(l*l//Q)//1000+8*((l*l//Q)*l//Q)//1000
        slope1=ceil(q*exrem(ceil(ceil(r*a,Q)*q,Q)),Q)
        slope2=ceil(75*exrem(ceil(75*ceil(r*vr,Q),100)),100)
        assert (d>=slope1).all(),(i,int((d-slope1).argmin()),int((d-slope1).min()))
        assert (v>=slope2).all(),(i,int((v-slope2).argmin()),int((v-slope2).min()))
        assert (1000*lower(lo,l,r)>=-22*re).all(),i
        w=re*t+Q*lower(-hi,l,r)
        assert w.min()>=0,(i,w.argmin(),w.min())
        for j,row in enumerate((d-slope1,v-slope2,1000*lower(lo,l,r)+22*re,w,re,-d)):
            ix=int(row.argmin())
            extrema[j]=min(extrema[j],(int(row[ix]),i,ix))
    print('Phase bounds, margins and cells',extrema,flush=True)

def sheet(L,m=500,rho=False):
    # Upper L, no large factors
    B=min(5000,290*L)
    def sint(j):
        n=B*j;d=2000*m
        r=sum((-1)**(k//2)*n**k*d**(11-k)*(factorial(11)//factorial(k)) for k in range(1,12,2))
        return max(0,r*P//(factorial(11)*d**11))
    def atan0(n,d):
        return sum(((-1)**(k//2)*n**k*P)//(k*d**k) for k in range(1,41,2))
    def atan(j):
        lo=atan0(1,2)+atan0(2*j-m,2*m+j)
        return lo-10000,lo+10000
    def phase(j):
        if 5*j>6*m:return -P
        u=ceil(j*P,m)
        w1=5*atan(j)[1]-4*(j-1)*P//m+ceil(22*L*u**3,1000*P**2)
        w2=4*u-5*atan(j-1)[0]+ceil(L*u**3*(158*P**6+17*u**4*P**2+8*u**6),1000*P**8)
        w=max(w1,w2+ceil(14*u,100)*int(rho))
        if 100*w>=314*P:return -P
        return max(-P,sum(((-1)**(k//2)*w**k*P)//(factorial(k)*P**k) for k in range(0,15,2)))
    ker=lambda j:isqrt(P**2*m**10//(m*m+j*j)**5)
    n=6250*m//B
    grid=[(j,ker(j),ker(j-1)+1,min(sint(j-1),sint(j)),phase(j)) for j in range(1,n+1)]
    z=isqrt(P*P*n*n//(m*m+n*n))
    tail=ceil(2*P**3-3*P*P*z+z**3,3*P**2)
    margins=[]
    for v in range(1,ceil(45*L,10)+1):
        s=0
        for j,l,h,r,c in grid:
            if c>0:
                e=xp(-min(L*(231*m*m+45*j*j),75*v*m*m)*j*j,1000*m**4,False)
                s+=l*c*e
            else:
                e=xp(-200000*(v-1)*r*r,B*B*P*P)
                s+=h*c*e
        margins.append((s//(P*P*m)-tail)*763*10**6//(100*P))
    print("Integral",L,rho,"variance bin",1+margins.index(min(margins)),min(margins),"bins",len(margins),"nodes per bin",n)
    return min(margins)

def shortcost(levels,m=32):
    N=35*m
    T=5*m
    AM=m
    Q=10**6
    grid=np.arange(T+1,dtype=np.int64)[None,:]
    lam=np.arange(N,dtype=np.int64)[:,None]
    steps=1000
    expt=np.asarray([ceil(xp(i,steps)*Q,P) for i in range(-20*steps,6*steps+1)],dtype=np.int64)
    def exp(x):
        return expt[x.clip(-20*steps,6*steps)+20*steps]
    poly=lambda r:2*P**2+8*r*P-r*r
    # Absolute normalized ramp and its integrated absolute cubic.
    hi=np.maximum.accumulate(levels[:,1,:],axis=1)
    assert (hi>=-levels[:,0,:]).all() and hi.min()>=0
    g=ceil(6*hi.cumsum(1).cumsum(1),600**2)
    slack=hi+levels[:,0,:]
    p,q=map(int,np.unravel_index(slack.argmin(),slack.shape))
    print("absolute ramp",slack.size,"least slack",int(slack.min()),"at",p+1,q)
    snapshot("absolute",hi,g)
    assert hi.max()<=6*Q and g.max()<=25*Q
    z=ceil((2*(lam+1)-3*grid)*steps,3*m)
    expo=exp(z)
    def base(k,j):
        idx=ceil(100*k,lam.clip(1)).clip(1,100)-1
        r=600*(grid+1)//lam.clip(1)
        cap=j*Q//2
        y=(hi if j==1 else g)[idx,r.clip(max=1200)]
        y=ceil(y*(lam+1)**j,3*m**j)
        y=np.minimum(y,ceil(Q*(grid+1)**j,m**j))
        y=np.where(((grid+1)>2*lam)|(lam==0),ceil(Q*(grid+1)**j,m**j),y)
        y=np.where(z>6*steps,cap,np.minimum(cap,ceil(y*expo,Q)))
        for h in [12,15,20,30,50]:
            # nu=h/10
            A=poly(xp(-k,m,False));B=poly(xp(-k*h,10*m))
            loss=max(0,2*Q*(A-B)//(A+B))
            u=ceil((h-10)*(grid+1)*steps,10*m)-lam*loss*steps//(k*Q)
            v=ceil(j*10**j*exp(u),2*h**j)
            y=np.where(u>6*steps,y,np.minimum(y,v))
        return y
    L=[base(AM,j) for j in (1,3)]
    snapshot("tilt32",*L,*L)
    L2=[t.copy() for t in L]
    scores=np.zeros((N,T),dtype=np.int64)
    lowbeta=(100*Q,)
    for k in range(AM,T):
        q=xp(-k,m)
        p2=ceil(q*q*Q,poly(q))
        p0=ceil(2*P*P*Q,poly(xp(-k-1,m,False)))
        p0l=2*P*P*Q//poly(q)
        Hup=ceil((8*P*q-2*q*q)*Q,poly(q))
        factor=exp(np.int64(ceil(k*steps*(3*Hup-2*Q),6*m*Q)))
        for j,U,U2 in zip((1,3),L,L2):
            new=base(k+1,j)
            for weighted,U in enumerate((U,U2)):
                for a0 in range(k,N,k):
                    b=min(N,a0+k)
                    w=U[a0:b]
                    v=U[a0-k:b-k]
                    u=U[np.maximum(np.arange(a0-k-1,b-k-1),0)]
                    G=np.maximum(u,v)
                    C=p0*G
                    E=G[:,:-k].copy()
                    E[:,1:]=np.maximum(E[:,1:],E[:,:-1])
                    Z=G[:,k:]-E
                    C[:,k:]=np.maximum(p0*Z,p0l*Z)+(Q+p2)*E
                    if 2*k<=T:
                        F=G[:,:T+1-2*k].copy()
                        for _ in range(2):F[:,1:]=np.maximum(F[:,1:],F[:,:-1])
                        C[:,2*k:]+=p2*F
                    if weighted: C=ceil(C*factor,Q)
                    np.maximum(w,ceil(C,Q),out=w)
                    np.minimum(w,new[a0:b],out=w)
        snapshot("tilt"+str(k+1),*L,*L2)
        r=xp(-k-1,m,False)
        H=(8*P*r-2*r*r)*Q//poly(r)
        for l in range(4*m,N):
            if 29*(l+1)<100*k or (l+1)*(3*Q//4-H)<4*Q*m: continue
            beta=max(3*Q,(17*l+100*k)*Q//(100*m),4*Q+(l*H-(k+1)*Q)//m)
            lowbeta=min(lowbeta,(beta,l,k))
            assert beta>3*Q
            v,w=int(L[0][l,k]),int(L[1][l,k])
            debt=max(0,149*(l+1)-600*k+1200*m)
            if debt<=3600*m:
                recover=int(exp(np.int64(ceil(debt*steps,600*m))))
                v=min(v,ceil(int(L2[0][l,k])*recover,Q))
                w=min(w,ceil(int(L2[1][l,k])*recover,Q))
            cost=8*(beta**3*v+beta*w*Q**2)
            for c,h in ((3,37),(21,35),(25,15),(71,1)):
                if h*(l+1)<=100*k: continue
                u=ceil((h*(l+1)-100*k)*Q,100*m)
                cost+=ceil(c*(8*u**3*v+8*u*w*Q**2+51*Q**4//10),100)
            scores[l,k]=ceil(cost*xp(-beta,Q),P*Q**3)
    print("minimum beta and cell",lowbeta,"scanned",128*(N-4*m))
    snapshot("scores",scores)
    ends=[4,9,10,11,12,13,14,16,18,20,24,28,35]
    costs=[2621,2619,2502,2274,1965,1757,1578,1211,926,739,420,241]
    gains=[2802,2666,2535,2410,2293,2182,1982,1826,1714,1528,1379,1183]
    for l,r,c,g in zip(ends,ends[1:],costs,gains):
        row=scores[l*m:r*m]
        crit=sheet(r)
        assert row.max()<=c*1000<g*1000<=crit
        a0,b0=map(int,np.unravel_index(row.argmax(),row.shape))
        print(l,r,int(row.max()),crit,crit-row.max(),"cost cell",l*m+a0,b0,
              "retained",int((row>0).sum()),flush=True)
if __name__=='__main__':
    from pathlib import Path
    import runpy
    phicheck()
    assert sheet(48)>953000 and sheet(30,rho=True)>1150000
    name=Path(__file__).with_name("tent-left.py")
    load=globals().get("_load",runpy.run_path)
    shortcost(load(str(name))["tables"]()[0])
\end{VerbatimOut}
\sourcefile{tent-saddle}{Exponential tilt and the central integral}

\subsection{Integer arithmetic}\label{prog:checks}
Scalar calculations use Python integers and rational numbers.
The arrays use signed 64-bit integers. For an extra check on
the size bounds, \texttt{check64.py} evaluates the arithmetic of
the three programs with bounds on the operands. Before a product
it multiplies their maximum absolute values as Python integers.
For a sum it adds these bounds, and for a cumulative sum it
multiplies by the length of the summation axis. A bound above
$2^{63}-1$ calls for an entrywise check in arbitrary precision
before the array operation. Running the three programs directly
omits these range checks and gives the same numerical output.

In the environment specified above, the last line of each run
reports the number of multiplications involving NumPy integers
or arrays, the largest bound for a binary operation and the
number of entrywise checks. We obtained
\[
\begin{array}{l|r|r|r}
  &\text{multiplications}&\text{largest bound}&\text{entrywise checks}\\ \hline
 \texttt{cert-21705.py}&675755&837518581194000000&0\\
 \texttt{tent-left.py}&276275&292349650383000000&0\\
 \texttt{tent-saddle.py}&204870&1498752448839612300&0
\end{array}
\]
\begin{VerbatimOut}{\jobname-check64.txt}
"""Run one of the three verification programs with integer range checks.
Usage: python check64.py cert-21705.py   (also tent-left.py, tent-saddle.py)
No input except the companion sources. Uses only the Python AST and NumPy.
"""
import ast
import operator as op
from pathlib import Path
import sys
import numpy as np
if not __debug__:
    raise RuntimeError("Use Python without -O.")
assert np.dtype(int).itemsize == 8
limit = 2**63 - 1
arrays = (np.ndarray, np.generic)
stats = [0, 0, 0]
def size(x):
    if isinstance(x, np.ndarray):
        assert x.dtype in (np.dtype('int64'), np.dtype('bool')), x.dtype
        if not x.size:
            return 0
        return max(abs(int(x.min())), abs(int(x.max())))
    if isinstance(x, np.generic):
        assert x.dtype in (np.dtype('int64'), np.dtype('bool')), x.dtype
    return abs(int(x))

def guarded(tag, x, y, inplace=False):
    fn = getattr(op,tag)
    if isinstance(x,arrays) or isinstance(y,arrays):
        if tag == 'pow':
            b = size(x)**int(y)
        elif tag == 'lshift':
            b = size(x)<<size(y)
        elif tag == 'mul':
            b = size(x)*size(y)
            stats[0] += 1
        else:
            b = size(x)+size(y)
        if b > limit:
            # A bound by extrema may ignore correlations. Test entry by entry
            # BEFORE the fixed-width operation in that case.
            def wide(v): return v.astype(object) if isinstance(v,np.ndarray) else int(v)
            w = fn(wide(x),wide(y))
            b = max((abs(int(v)) for v in np.asarray(w).flat),default=0)
            stats[2] += 1
        assert b <= limit, (tag,b)
        stats[1] = max(stats[1],b)
    return (getattr(op,'i'+tag) if inplace else fn)(x,y)

def accumulated(name, x, *args, **kwargs):
    if isinstance(x,np.ndarray):
        axis = args[0] if args else kwargs.get('axis')
        n = x.size if axis is None else x.shape[axis]
        assert size(x)*n <= limit
    return getattr(x,name)(*args,**kwargs)

def totals(seq,*start):
    acc = start[0] if start else 0
    for v in seq:
        acc = guarded('add',acc,v)
    return acc

class Check(ast.NodeTransformer):
    tags = {ast.Mult:'mul',ast.Add:'add',ast.Sub:'sub',
            ast.Pow:'pow',ast.LShift:'lshift'}
    def visit_BinOp(self,node):
        self.generic_visit(node)
        t=self.tags.get(type(node.op))
        if t is None:
            return node
        a=[ast.Constant(t),node.left,node.right]
        return ast.copy_location(ast.Call(ast.Name('_check',ast.Load()),a,[]),node)
    def visit_AugAssign(self,node):
        import copy
        self.generic_visit(node)
        t=self.tags.get(type(node.op))
        if t is None:
            return node
        x=copy.deepcopy(node.target)
        x.ctx=ast.Load()
        a=[ast.Constant(t),x,node.value,ast.Constant(True)]
        f=ast.Call(ast.Name('_check',ast.Load()),a,[])
        return ast.copy_location(ast.Assign([node.target],f),node)
    def visit_Call(self,node):
        self.generic_visit(node)
        if isinstance(node.func,ast.Attribute) and node.func.attr in ('sum','cumsum'):
            node.args[:0]=[ast.Constant(node.func.attr),node.func.value]
            node.func=ast.Name('_acc',ast.Load())
        return node

def execute(name, entry=False):
    path=Path(name)
    assert path.name in ('cert-21705.py','tent-left.py','tent-saddle.py')
    code=ast.fix_missing_locations(Check().visit(ast.parse(path.read_text())))
    env=dict(__file__=str(path),__name__='__main__' if entry else 'reused',
             _check=guarded,_acc=accumulated,sum=totals,_load=execute)
    exec(compile(code,str(path),'exec'),env)
    return env

if __name__=='__main__':
    execute(Path(__file__).with_name(sys.argv[1]),True)
    print("Checked products, largest bound, entrywise fallbacks:", *stats)
\end{VerbatimOut}
\sourcefile{check64}{Checks on integer ranges}

\newpage
\subsection{An independent calculation}\label{prog:independent}
There are two distinct checks on the interval estimates. We can
compare the tables at each stage of the recursion. We can also
start with the endpoints of a particular cell and compute the
bound there without using any of the stored polynomial coefficients.

For the first check, \texttt{rebuild.py} forms the initial
bounds in Subsection~\ref{app:ramp-table} by rational arithmetic.
For the H\"older integral it expands the polynomial by the
multinomial theorem and collects each pair of indices by its
maximum. The program \texttt{ranges.cpp} then computes the two
sets of fourteen passes and the fifteen grouped passes on the
right. In the latter calculation it scans each interval of
indices directly. It integrates the resulting rows by keeping
the sums of $a_i$, $ia_i$ and $i^2a_i$ for the two signs separately.
It also computes both tilted recursions of
Subsection~\ref{app:left-small} in order of increasing total length.

One convention matters at the end of a row. An interval of
arguments meeting $2$ from below uses both the last cell and
the value at $2$. For example, if the indices of the clipped
arguments run from $l$ to $h$, write $p_j$ and $s_j$ for the
prefix and suffix minima of the lower row. The lower bound used
in the first fourteen passes is $\max(p_h,s_l)$. Indeed, if a
global minimum lies in $[l,h]$, both terms equal it. Otherwise
the minimum of $\max(p_j,s_j)$ on this interval is at an endpoint.
When $X=1$ the normalized residual term has coefficient zero.
The affine continuation must still be included.

For the second check, \texttt{witness.py} uses these new tables.
At the four minimizing cells in Subsection~\ref{app:short}, it
expands all $27$ translates and integrates on each subinterval by
differences of fifth powers. It recomputes the bounds at the
minimizing cells of all $161$ long-length bins, and reconstructs
the five polynomials giving the least Bernstein coefficients in
Subsection~\ref{app:left-large}. These scalar calculations use
integers of arbitrary precision. Cell indices specify where to
evaluate a bound. The exhaustive searches in the first calculation
establish minimality.

The program \texttt{quadrature.py} checks the phase inequalities
on all $1200000$ rectangles, the integral column in
Subsection~\ref{app:left-small}, and the moment and integral bounds
in Appendix~\ref{saddle}. It bounds $e^{-x}$ by applying the
alternating Taylor sums of degrees $11$ and $10$ at $x/1024$
and squaring ten times, with outward rounding. The resulting
enclosures can differ slightly from those in the first calculation.
For instance, the lower bound at $d=340$ in the unshifted test
is $18384$ millionths. On $[16,18]$ the lower bound for
$7.63J$ is $1826153$ millionths. We keep the smaller bounds
$18383$ and $1826152$ in the first calculation.

The command \texttt{python verify.py} builds the second
implementation with a C++17 compiler (we used GCC~14.2 with
signed overflow checks). It writes the two calculations in
separate temporary directories and compares the integer arrays
entry by entry. The comparison includes the four tilted tables
at each of the $129$ caps from $32/32$ through $160/32$. All
$130190397$ entries in the $193$ comparisons agree. The temporary
files occupy about $2$~GiB. The option \texttt{-{}-keep} retains them.
The logs give the number of cells, the integer bounds before
conversion to decimals and the indices attaining the extrema.
\begin{VerbatimOut}{\jobname-rebuild.txt}
"""Independent rational construction. No import of any of the three certificates.
Run from a clean directory with Python 3 and NumPy. The executable ranges is
built by verify.py. Snapshots in *fresh* are outputs, never input from a
reference run. Interior grids have 1200 cells and one exact terminal node.
"""
from fractions import Fraction as R
from math import comb, factorial, ceil, floor, lcm
from functools import lru_cache
from pathlib import Path
import subprocess
import numpy as np

if not __debug__:
    raise RuntimeError("Do not use -O")
Q, m, H = 3000000, 600, 10**80
pi0, pi1 = R('3.14159'), R('3.14160')
def up(n,d):
    return (n+d-1)//d
def cbrt(a,b):
    # least nonnegative integer with cube at least a/b
    v=1
    while v**3*b<a: v*=2
    t=0
    while t+1<v:
        w=(t+v)//2
        if w**3*b<a: t=w
        else: v=w
    return v if a else 0
def write(out,name,values):
    a=np.asarray(values,dtype=np.int64)
    a.tofile(out/(name+'.bin'))

# Direct finite sum, with denominator clearing only for the Taylor polynomial.
den=8000**46*factorial(46)*lcm(*range(1,46,2))
ts=[(2*k,(-1)**(k+1)*(den//(8000**(2*k)*factorial(2*k)*(2*k-1))))
    for k in range(1,24)]
@lru_cache(None)
def abscissa(i):
    v=R(i,2000)
    def estimate(u):
        t=int(8000*u*v)
        poly=R(den+sum(c*t**k for k,c in ts),den)
        low=2*u**2/81
        if v:
            a,b=min(u,pi1/(2*v)),min(u,pi0/v)
        else:
            a=b=u
        low=min(low,2*(u*u-b*b)/81+a**3/243+8*a**5/32805)
        return ceil(Q*((low+(1+poly)/u)/pi0-v/2))
    return min(estimate(R(h,4)) for h in range(7,13))

def geom(unit,num,div,n,above):
    data=[unit]
    for j in range(n):
        v=data[-1]*num
        data.append(up(v,div) if above else v//div)
    return data

# M_U and M_V. The circle bound 2 is valid by ramp contraction.
def circle(r,side):
    assert 0<=r<=H
    if side=='V': top=2*H*H+r*(8*H-r)
    elif r*2>=H: top=3*H*H+6*r*r
    else: top=H*H+r*(8*H-2*r)
    return up(top,9*H)
def slopes():
    pos=geom(H,m,m-1,108000,True)
    neg=geom(H,m,m+1,54000,True)
    for cap in range(1,101):
        k=6*cap
        n,last=divmod(m,k)
        eps=cbrt((279*Q)**3*(n*k**3+last**3),(1000*m)**3)
        radius=up(1000*eps,279)
        pair=[]
        for side in ['U','V']:
            row=[2*Q]*1200
            for rate in [*range(1,11),12,14,16,20,25,32,45,60,90]:
                product=up(circle(neg[k*rate],side)**n*circle(neg[last*rate],side),H**n)
                for j in range(1200):
                    value=up(product*pos[(j+1)*rate]*Q,2*rate*H**2)
                    if value>=2*Q: break
                    row[j]=min(row[j],value)
            pair.append(row)
        yield eps,radius,pair

def initial():
    start={'U':[],'V':[]}
    bonus=[]; scales=[]
    for a,(eps,radius,rows) in enumerate(slopes(),1):
        scales.append(radius)
        for side,center,direct,other in (('U',800,*rows),('V',400,*rows[::-1])):
            ans=[]
            for j in range(1200):
                left=(j-center)*5000
                right=left+5000
                lo=max(max(0,left)-eps,-direct[j],left-other[1199-j])
                hi=min(max(0,right)+eps,direct[j],right+other[1199-j])
                if side=='U' and j<800:
                    if -left<=4*radius:
                        arg=R((-left-right)*1000,radius)
                        b=up(radius*abscissa(floor(arg+R(1,2))),Q)+3000
                        hi=min(hi,b)
                    else:
                        # No one-sided estimate used in this region.
                        b=2*Q
                    bonus.append(b)
                if side=='V' and -left*100<=157*radius and -right*100>=79*radius:
                    hi=min(hi,up(191*radius,1000))
                assert lo<=hi
                ans.append((lo,hi))
            ans.append(((1200-center)*5000,)*2)
            start[side].append([list(row) for row in zip(*ans)])
    return start, np.array(bonus,dtype=np.int64).reshape(100,800), scales

# Compute the Holder polynomial directly by the multinomial theorem.
def even(k):
    coeff=[]
    for j in range(2*k+1):
        coeff.append(sum(comb(k,r)*comb(k-r,j-2*r)*2**r*8**(j-2*r)*(-1)**(k+r-j)
                    for r in range(j//2+1) if k+r>=j))
    assert sum(coeff)==9**k
    # All ordered pairs, collected by their larger index.
    return [sum(coeff[r]*coeff[s] for r in range(j+1) for s in range(j+1)
                 if max(r,s)==j) for j in range(2*k+1)]
def holder(U):
    P=10**40
    polys=[even(k) for k in range(14)]
    for lam in [*range(4,13),14,16]:
        base=6000*4096
        lower=(base+lam)*P//base
        upper=up(base*P,base-lam)
        for _ in range(12):
            lower=lower*lower//P
            upper=up(upper*upper,P)
        inc=geom(P,upper,P,8010,True)
        low=geom(P,P,upper,36000,False)
        high=geom(P,P,lower,36000,True)
        v=high[240]
        assert v*2>=P
        best=up(up(P*P+2*v*v,3*P)**25,P**24)
        for r in range(240,3001):
            if r>240:
                k,rem=divmod(3000,r)
                def moment(a):
                    val=sum(coef*(high[2*j*(r-1)] if coef>0 else low[2*j*r])
                            for j,coef in enumerate(polys[a]))
                    return up(val,81**a)
                best=max(best,up((r-rem)*moment(k)+rem*moment(k+1),r))
            if r
                row=U[r//60-1][1]
                for j in range(801):
                    row[j]=min(row[j],up(inc[10*(j+1)]*best*Q,2*lam*P*P))

def discount(bonus,scales):
    rate=np.zeros((100,101),dtype=np.int64)
    sine=np.zeros((100,800),dtype=np.int64)
    for i,r in enumerate(scales):
        for j in range(1,i+2):
            t=R(3*j*Q,100*r)
            assert t<=3
            b=t**3/12-t**5/120+t**7/2240+t**11/5702400
            rate[i,j]=floor(Q*4*(pi0/2-b)/(81*pi1))
        for j in range(800):
            if 90*r<=(799-j)*500000 and (800-j)*500000<=155*r:
                sine[i,j]=floor(R(95*Q**3,10000*r*r))
    res=[]
    for a in range(24,601):
        i=(a-1)//6; x=a-1 if a>24 else 0
        row=[int(bonus[i,j])-int(rate[i,i+1])*x//m-int(sine[i,j])*x**3//m**3
             for j in range(800)]
        res.append(row)
    return rate,sine,res

def expint(n,d,positive=True):
    # ceil or floor of 10^15 exp(n/d) by a one-sided rational enclosure.
    p=10**15
    base=d*(1<<22)
    r=up(p*base,base-n) if positive else p*(base+n)//base
    for _ in range(22):
        r=up(r*r,p) if positive else r*r//p
    return r

def tilt_constants(out):
    p=10**15; q=10**6
    P=lambda z:2*p*p+8*p*z-z*z
    factors=[]
    for k in range(32,161):
        upper=expint(-k,32)
        lower=expint(-k,32,False)
        a=expint(-k-1,32,False)
        loss=[]
        for h in [12,15,20,30,50]:
            v=expint(-h*k,320)
            loss.append(max(0,(2*q*(P(lower)-P(v)))//(P(lower)+P(v))))
        H=lambda z: (8*p-2*z)*z*q
        factors.append([up(upper**2*q,P(upper)),2*p*p*q//P(upper),up(2*p*p*q,P(a)),
                        up(H(upper),P(upper)),H(a)//P(a),*loss])
    write(out,'tilt-constants',factors)
    write(out,'expt',[up(expint(i,1000),10**9) for i in range(-20000,6001)])

def construct(out):
    out.mkdir(exist_ok=True)
    rows,bonus,scales=initial()
    write(out,'Uraw',rows['U'])
    write(out,'Vraw',rows['V'])
    holder(rows['U'])
    write(out,'U0',rows['U'])
    rate,sine,values=discount(bonus,scales)
    for k,v in [('sine',sine),('bonus',bonus),('rate',rate),('discount',values)]:
        write(out,k,v)
    tilt_constants(out)
    print('Independent seed bounds, Holder integrals, phase and modulus tables ready.',flush=True)
    subprocess.run([str(Path('ranges').resolve()),str(out.resolve())],check=True)

if __name__=='__main__':
    construct(Path('fresh'))

def compare(fresh,primary,log):
    tags=['Uraw','Vraw','bonus','sine','rate','discount','Ucells','Vcells',
          'Ufinal','cubic','D0','D1','D2','positive','Vfourth','absolute','scores']
    tags+=[side+str(i) for side in 'UV' for i in range(15)]
    tags+=['group'+str(i) for i in range(16)]+['tilt'+str(b) for b in range(32,161)]
    tags+=['reflected-U14']
    assert set(t.stem for t in primary.glob('*.bin'))==set(tags)
    size=0
    for key in tags:
        other=key if key!='reflected-U14' else 'U14'
        orig=np.fromfile(primary/(key+'.bin'),dtype=np.int64)
        new=np.fromfile(fresh/(other+'.bin'),dtype=np.int64)
        assert orig.shape==new.shape and orig.size
        diff=np.flatnonzero(orig!=new)
        if len(diff):
            i=int(diff[0]);raise ArithmeticError((key,i,int(orig[i]),int(new[i])))
        size+=orig.size
        print(key,'entries',orig.size,'mismatches',len(diff),'range',int(new.min()),int(new.max()),file=log)
    print('Compared',len(tags),'arrays containing',size,'integer entries. No mismatches.',file=log)
\end{VerbatimOut}
\sourcefile{rebuild}{Independent initial tables}
\begin{VerbatimOut}{\jobname-ranges.txt}
// Independent scalar interval evaluation for A.4, A.10 and A.11.
// Native int64 files are temporary and stay on the generating host.
// Compile with signed-overflow traps, as in verify.py. Never disable asserts.
#include <algorithm>
#include <array>
#include <cassert>
#include <cstdint>
#include <fstream>
#include <iostream>
#include <string>
#include <vector>
using namespace std;
using I=int64_t;
static const I m=600, n=1200, Q=3000000;
string dir;
I down(I a,I d){assert(d>0);return a/d-(a
I up(I a,I d){assert(d>0);return a/d+(a
I pos(I a){return max(I(0),a);}
I clip(I a){return min(n,pos(a));}
vector<I> readfile(string key,size_t size){
    ifstream f(dir+key+".bin",ios::binary);
    vector<I> result(size);
    f.read(reinterpret_cast<char*>(result.data()),size*sizeof(I));
    assert(f && f.peek()==EOF);
    return result;
}
void save(string key,const vector<I>& a){
    ofstream f(dir+key+".bin",ios::binary);
    f.write(reinterpret_cast<const char*>(a.data()),a.size()*sizeof(I));
    f.close(); assert(f);
}
struct Band{I l,h;};
Band meet(Band a,Band b){Band t{max(a.l,b.l),min(a.h,b.h)};assert(t.l<=t.h);return t;}
Band hull(Band a,Band b){return {min(a.l,b.l),max(a.h,b.h)};}
using Row=vector<Band>;
using Grid=vector<Row>;
Grid initial(string name){
    auto data=readfile(name,100*2*(n+1));
    Grid tab(100,Row(n+1));
    for(int i=0;i<100;i++) for(int j=0;j<=n;j++){
        int a=2*i*(n+1)+j;
        tab[i][j]={data[a],data[a+n+1]};
        assert(data[a]>=-2*Q && data[a]<=data[a+n+1] && data[a+n+1]<=2*Q);
    }
    return tab;
}
void store(string name,const Grid& t,int length=n+1){
    vector<I> v; v.reserve(t.size()*length*2);
    for(const auto &row:t) for(int k=0;k<2;k++) for(int j=0;j<length;j++)
        v.push_back(k==0 ? row[j].l : row[j].h);
    save(name,v);
}
// X in [x,x+1]/600, t in [j,j+1]/600. Evaluate the four
// rational corners and the continuation, separately. If the divisor
// is zero, the whole interval is allowed at an indeterminate corner.
struct Window{int a,b; I extra0,extra1;};
using Triple=array<Window,3>;
vector<Triple> boxes;
void windows(){
    boxes.resize(576*n);
    for(I x=24;x<600;x++) for(I j=0;j<n;j++) for(I d=0;d<3;d++){
        I a=n,b=0,L=5000,H0=0;
        for(I l=x;l<=x+1;l++) for(I t=j;t<=j+1;t++){
            I arg=t-d*l,rem=m-l;
            I u=rem?clip(down(m*arg,rem)):(arg>0?n:0);
            I v=rem?u:(arg>=0?n:0);
            a=min(a,u); b=max(b,v);
            I e=pos(arg-2*rem);
            L=min(L,e);H0=max(H0,e);
        }
        assert(0<=a && a<=b && b<=n);
        boxes[(x-24)*n+j][d]={int(a),int(b),L*5000,H0*5000};
    }
}
// A unimodal minorant. Its minimum over [i,j] equals the larger of
// the minimum through j and the minimum from i (including a tied minimum).
struct Envelope{
    Row prefix;
    vector<I> suffix;
    Envelope(const Row& row):prefix(row),suffix(n+1){
        for(int j=1;j<=n;j++) prefix[j]=hull(prefix[j-1],prefix[j]);
        suffix[n]=row[n].l;
        for(int j=n-1;j>=0;j--)suffix[j]=min(suffix[j+1],row[j].l);
    }
    Band operator()(const Window& w)const{
        return {max(prefix[w.b].l,suffix[w.a]),prefix[w.b].h};
    }
};
// For the common list take a literal scan, no sparse table or interpolation.
struct Scan{
    const Row& row;
    Band operator()(const Window& w)const{
        Band v=row[w.a];
        for(int p=w.a+1;p<=w.b;p++) v=hull(v,row[p]);
        return v;
    }
};
template<class Range> Band remove_one(const Range& get,int x,int j,bool left){
    const Triple& at=boxes[(x-24)*n+j];
    I lo=0,hi=0;
    for(int i=0;i<3;i++){
        Band b=get(at[i]);
        I a=m-x, u=down(min(a*b.l,(a-1)*b.l),m)+at[i].extra0;
        I v=up(max(a*b.h,(a-1)*b.h),m)+at[i].extra1;
        I c=i==1?8:((i==0)==left?2:-1);
        lo+=min(c*u,c*v);hi+=max(c*u,c*v);
    }
    return {down(lo,9),up(hi,9)};
}
void update(Grid& caps,const Grid& cells){
    Row all=cells[0];
    for(int x=24;x<m;x++){
        for(int j=0;j<n;j++) all[j]=hull(all[j],cells[x-23][j]);
        if((x+1)
    }
}
Grid iterate(string name,Grid& caps,bool left){
    Grid original=caps, cells(577,Row(n+1));
    cells[0]=original[3];
    for(int pass=1;pass<=14;pass++){
        for(int i=4;i<100;i++){
            int h=6*(i+1);
            int cap=h>=300 ? 100 : int(up(100*h,m-h));
            Envelope env(caps[cap-1]);
            for(int x=h-6;x<h;x++){
                for(int j=0;j<n;j++)
                    cells[x-23][j]=meet(original[i][j],remove_one(env,x,j,left));
                cells[x-23][n]=original[i][n];
            }
        }
        update(caps,cells);
        store(name+to_string(pass),caps);
    }
    store(name+"cells",cells,n);
    return cells;
}
Grid grouped(Grid& caps,Grid cells){
    auto upper=readfile("discount",577*800);
    for(int i=0;i<577;i++) for(int j=0;j<n;j++){
        Band b=meet(cells[i][j],caps.back()[j]);
        if(j<800)b.h=min(b.h,upper[i*800+j]);
        assert(b.h>=b.l);
        cells[i][j]=b;
    }
    store("group0",cells,n);
    for(int pass=1;pass<=15;pass++){
        int step=pass<=10?12:6;
        vector<Row> groups{caps[3]};
        for(int a=24;a<600;a+=step){
            Row r=cells[a-23];
            for(int x=a+1;x<a+step;x++) for(int j=0;j<n;j++)
                r[j]=hull(r[j],cells[x-23][j]);
            for(int j=0;j<=n;j++)r[j]=meet(r[j],caps[(a+step)/6-1][j]);
            groups.push_back(move(r));
        }
        // All groups have been frozen before any cell is replaced.
        for(int x=24;x<600;x++){
            I blockEnd=12*(1+x/12);
            Row all(n);
            for(int g=0;g<int(groups.size());g++){
                if(g && (24+(g-1)*step)*(m-blockEnd)>=min(m*blockEnd,m*(m-blockEnd)) && blockEnd<600)
                    break;
                Scan scan{groups[g]};
                for(int j=0;j<n;j++){
                    Band t=remove_one(scan,x,j,false);
                    all[j]=g?hull(all[j],t):t;
                }
            }
            for(int j=0;j<n;j++)cells[x-23][j]=meet(cells[x-23][j],all[j]);
        }
        store("group"+to_string(pass),cells,n);
    }
    update(caps,cells);
    store("Ufinal",caps);
    return cells;
}
// Prefix moments evaluate a signed linear or quadratic kernel without
// repeated cumulative sums. Products here are below 10^18.
struct Integral{
    I s=0,p=0,r=0,neg=0;
    void add(I j,I y){
        s+=y;p+=j*y;r+=j*j*y;neg+=min(I(0),y);
    }
    I linear(I t)const{return t*s-p;}
    I square(I t)const{return t*t*s-2*t*p+r;}
    I cube(I t)const{return up(6*(linear(t)-2*neg),m*m);}
    I fourth(I t)const{return up(12*square(t),m*m*m);}
};
void moments(const Grid& rows){
    vector<I> G,positive,charges,d1,d2,V4;
    for(I a=24;a<=600;a++){
        Integral signedH,above,bad,good,refplus,refminus;
        I x=a==24?0:a-1,S=m-x,mx=0;
        const Row& row=rows[a-24];
        for(I j=0;j<n;j++){
            auto b=row[j];
            bad.add(j,pos(-b.l)); good.add(j,pos(b.l));
            I val=bad.fourth(j+1)-down(12*(good.square(j-1)-pos(b.l)),m*m*m);
            mx=max(mx,val);charges.push_back(mx);
            d1.push_back(up(24*bad.linear(j+1),m*m));
            I v=row[n-1-j].h+(j+1-400)*5000;
            refplus.add(j,pos(v));refminus.add(j,min(I(0),v));
            V4.push_back(refplus.fourth(j+1)+up(12*(refminus.square(j-1)-min(I(0),v)),m*m*m));
            if(j>=800)continue;
            signedH.add(j,b.h); above.add(j,pos(b.h));
            positive.push_back(above.fourth(j+1));
            I g=signedH.cube(j+1),z=800-j;
            auto cube=[](I t){return t*t*t;};
            if(j>=2*S){
                I first=8*cube(S)-cube(3*j-4*S);
                I second=cube(3*(j+1-x)-4*(m-a))+27*cube(pos(2*m-j-x));
                I last=27*cube(pos(j+1-2*x));
                g=min(g,up((first+8*second+2*last)*Q,243*m*m*m));
            }
            if(200*x>=351*z)
                g=min(g,up(Q*(891*cube(z)+1053*z*x*x-400*cube(x)),2700*m*m*m));
            G.push_back(g);
        }
        d2.push_back(up(12*bad.s,m));
    }
    save("cubic",G); save("positive",positive);save("D0",charges);
    save("D1",d1);save("D2",d2);save("Vfourth",V4);
}
void tilted(const Grid& caps);
int main(int argc,char**argv){
    assert(argc==2);
    dir=string(argv[1])+"/";
    windows();
    Grid u=initial("U0"),v=initial("Vraw");
    Grid a=iterate("U",u,false);
    for(int i=0;i<100;i++)for(int j=0;j<n;j++){
        Band b=u[i][n-1-j]; I c=(j-400)*5000;
        v[i][j]=meet(v[i][j],{b.l+c,b.h+c+5000});
    }
    store("V0",v);
    iterate("V",v,true);
    cout<<"Two fourteen-pass recursions complete."<<endl;
    tilted(v);
    moments(grouped(u,move(a)));
    cout<<"Fifteen grouped passes and signed moment tables complete."<<endl;
}

// A.11. Traverse cells in order of total scaled length. The inner
// optimization has two choices of p0 and one common upper bound on p2.
void tilted(const Grid& caps){
    constexpr I q=1000000,L=35*32,N=161,step=32;
    auto table=readfile("tilt-constants",1290),ex=readfile("expt",26001);
    auto expup=[&](I t)->I{assert(t<=6000);return ex[pos(t+20000)];};
    vector<I> bounds(2*100*1201);
    for(int a=0;a<100;a++){
        Integral it; I t=0;
        for(int h=0;h<=1200;h++){
            t=max(t,caps[a][h].h);assert(t>=-caps[a][h].l);
            it.add(h,t);
            bounds[a*1201+h]=t;
            bounds[(100+a)*1201+h]=it.cube(h+1);
        }
    }
    save("absolute",bounds);
    const I tests[]={12,15,20,30,50};
    vector<I> state(4*L*N),roots(4*L*160);
    auto ix=[&](int f,int i,int j){return (f*L+i)*N+j;};
    for(int b=32;b<=160;b++){
        const I* coeff=&table[10*(b-32)];
        const I* prev=b==32?nullptr:coeff-10;
        I weight=b==32?q:expup(up((b-1)*1000*(3*prev[3]-2*q),192*q));
        for(int i=b==32?0:b-1;i<L;i++){
            I a=max(I(1),min(I(100),up(100*b,max(1,i))));
            I term[5];
            for(int h=0;h<5;h++)term[h]=down(1000*i*coeff[5+h],b*q);
            for(int j=0;j<N;j++){
                I location=up(1000*(2*(i+1)-3*j),96);
                I base[2]={q/2,3*q/2};
                if(location<=6000){
                    I k=expup(location);
                    for(int order:{0,1}){
                        auto powj=[&](I v){return order?v*v*v:v;};
                        I v=up(q*powj(j+1),powj(step));
                        if(i>0 && j+1<=2*i){
                            I t=bounds[(a-1+100*order)*1201+600*(j+1)/i];
                            v=min(v,up(t*powj(i+1),3*powj(step)));
                        }
                        base[order]=min(base[order],up(v*k,q));
                    }
                }
                for(int h=0;h<5;h++){
                    I nu=tests[h];
                    I z=up((nu-10)*(j+1)*1000,320)-term[h];
                    if(z>6000)continue;
                    I v=expup(z);
                    base[0]=min(base[0],up(5*v,nu));
                    base[1]=min(base[1],up(1500*v,nu*nu*nu));
                }
                for(int f=0;f<4;f++){
                    I& old=state[ix(f,i,j)];
                    if(b==32){old=base[f
                    auto rectangle=[&](int shift){
                        I v=0;
                        for(int r=max(0,i-b);r<=i-b+1;r++)
                            for(int t=max(0,j-shift*b);t<=j-shift*(b-1);t++)
                                v=max(v,state[ix(f,r,t)]);
                        return v;
                    };
                    I r0=rectangle(0),r1=rectangle(1),r2=rectangle(2);
                    auto sum=[&](I h){return h*r0+(q+prev[0]-h)*r1+prev[0]*r2;};
                    I candidate=max(sum(prev[1]),sum(prev[2]));
                    if(f>=2)candidate=up(candidate*weight,q);
                    old=min(base[f
                }
            }
        }
        if(b>32)for(int f=0;f<4;f++)for(int i=0;i<L;i++)
            roots[((b-1)*4+f)*L+i]=state[ix(f,i,b-1)];
        save("tilt"+to_string(b),state);
    }
    save("roots",roots);
    cout<<"All four arrays on the 129 tilted grids complete."<<endl;
}
\end{VerbatimOut}
\sourcefile[cpp]{ranges}{Direct interval scans and tilted recursions}
\begin{VerbatimOut}{\jobname-witness.txt}
"""Reconstruct constraints at extremal cells using only the independent
tables and the indices in this file. Computation below uses Python integers.
Every reported integer is checked at its original scale, before decimal
conversion. A primary polynomial or ramp table is never an input.
"""
from pathlib import Path
from functools import lru_cache as cache
from math import comb, prod, floor, ceil
from fractions import Fraction as F
from itertools import product
import numpy as np
from rebuild import cbrt,expint

if not __debug__: raise RuntimeError('Assertions required')
m,Q,D=600,3000000,60000
def up(x,d):
    return -((-x)//d)
def pos(x):return max(0,x)
def clip(x):return min(1200,max(0,x))
def pw(x,n,y=Q,upper=True):
    assert x>=0 and y>=0
    for _ in range(n):
        y=up(y*x,D) if upper else y*x//D
    return y
def dn(x,n,y=Q):return pw(x,n,y,False)
def check(tag,value,expected):
    assert value==expected,(tag,value,expected)
    print(tag,value)
def read(name,*dims):
    return np.fromfile(folder/(name+'.bin'),dtype=np.int64).reshape(dims).tolist()
K=[0]*38+[21,25,28,35,44,53,62,72,84,98,108,113,116,122,129,135,141,147,155,162,168,174,
183,192,197,202,207,213,220,228,235,242,250,259,269,278,287,297,308,319,330,341,
352,364,377,389,402,414,428,442,455,469,482,497,512,526,540,554,570,586,601,613]
def mass(h):return up(Q*K[h]*(2*h+1),400*h*(h+1))
def load():
    global U,V,rows,vcells,vseed,useed,rate,sine,bonus
    U=read('Ufinal',100,2,1201)
    V=read('V14',100,2,1201)
    rows=read('group15',577,2,1200)
    vcells=read('Vcells',577,2,1200)
    vseed=read('V0',100,2,1201)
    useed=read('U0',100,2,1201)
    rate=read('rate',100,101)
    sine=read('sine',100,800)
    bonus=read('bonus',100,800)
def linear(a,j,signed=False):
    return up(6*sum((j+1-i)*v-(2*min(0,v) if signed else 0)
                    for i,v in enumerate(a[:j+1])),m*m)
def fourth(a,j):
    return up(12*sum((j+1-i)**2*v for i,v in enumerate(a[:j+1])),m**3)
def positive(a):return [pos(v) for v in a]
def signed4(a,j):
    return fourth(positive(a),j)-12*sum((j-i-1)**2*pos(-v) for i,v in enumerate(a[:max(0,j-1)]))//m**3
@cache(None)
def envelopes(side,cap):
    l,h=(U if side=='U' else V)[cap-1]
    # ordinary Python scans, no grid lookup inherited from the certificate
    def run(v,f):
        out=[v[0]]
        for a in v[1:]:out.append(f(out[-1],a))
        return out
    low=[max(x,y) for x,y in zip(run(l,min),run(l[::-1],min)[::-1])]
    assert all(x<=y for x,y in zip(low,l))
    return low,run(h,max)
def corners(side,cap,x,j):
    l,h=envelopes(side,cap)
    C=(-1,8,2) if side=='U' else (2,8,-1)
    total=0
    for d,c in enumerate(C):
        pts=[(i-d*t,m-t) for i in (j,j+1) for t in (x,x+1)]
        a=min(clip(m*v//s) if s else 1200*int(v>0) for v,s in pts)
        b=max(clip(m*v//s) if s else 1200*int(v>=0) for v,s in pts)
        extras=[pos(v-2*s)*(Q//m) for v,s in pts]
        if c>0:
            y=max(h[a:b+1])
            value=up(max(y*(m-x),y*(m-x-1)),m)+max(extras)
        else:
            y=min(l[a:b+1])
            value=min(y*(m-x),y*(m-x-1))//m+min(extras)
        total+=c*value
    return up(total,9)
@cache(None)
def ints(side,cap,order,negative=False):
    row=(U if side=='U' else V)[cap-1][0 if negative else 1]
    tab=[];s=t=v=0
    for j,y in enumerate(row):
        w=pos(-y if negative else y)
        s+=w;t+=j*w;v+=j*j*w
        x=j+1
        a={2:up(2*s,m),3:up(6*(x*s-t),m*m),4:up(12*(x*x*s-2*x*t+v),m**3)}[order]
        tab.append(a)
    return tab

# The rows below are derived afresh by signed integration and reflection.
@cache(None)
def moments(a,j):
    x=0 if a==24 else a-1
    t=rows[a-24][1]
    g=linear(t,j,True)
    if j>=2*(m-x):
        lowest=(3*j-4*(m-x))**3-8*(m-x)**3
        mid=(3*(j+1-x)-4*(m-a))**3+27*pos(2*m-j-x)**3
        last=27*pos(j+1-2*x)**3
        g=min(g,up(Q*(-lowest+8*mid+2*last),243*m**3))
    r=800-j
    if 200*x>=351*r:
        g=min(g,ceil(F(Q,m**3)*(-F(4,27)*x**3+F(39,100)*r*x*x+F(33,100)*r**3)))
    return t[j],g,fourth(positive(t[:j+1]),j)
def major(a,k):
    n,r=divmod(m,a)
    return up(Q*(n*a**k+r**k),m**k)
def maincost(a,j,M3,M4,g,Z=130200):
    x=(a-1 if a>24 else 0)*100
    W=Z-80000;B=Z-100*j;R=80000-100*j
    root=cbrt(major(a,3)*D**3,Q)
    ordinary=up(32*W*M3,27*D)+8*up(g*(B if g>=0 else B-100),D)
    aux=up(39*pw(R,1,pw(root,2))+33*pw(R,3),100)
    other=8*pw(B,1,aux)-32*dn(R-100,1,dn(x,3))//27
    return min(ordinary,other)+up(8*M4,27)
@cache(None)
def charges(a):
    low,high=rows[a-24]
    running=[]; mirror=[];d1=[]; worst=0
    v=[hi+(j+1-400)*5000 for j,hi in enumerate(high[::-1])]
    sx=sum(pos(-x) for x in low)
    d2=up(12*sx,m)
    def signed_values(y):
        # Distinct prefix moments for each sign, shifted by two cells
        # for the lower square. j+1 is the right endpoint.
        plus=[0,0,0];minus=[0,0,0]
        for j in range(1200):
            for i,b in [(j,plus),(j-2,minus)]:
                if i<0:continue
                t=pos(y[i] if b is plus else -y[i])
                for r in range(3):b[r]+=t*i**r
            def norm(p,x):return x*x*p[0]-2*x*p[1]+p[2]
            yield up(12*norm(plus,j+1),m**3)-12*norm(minus,j-1)//m**3, up(24*((j+1)*plus[0]-plus[1]),m*m)
    for (d,l),(e,_) in zip(signed_values([-u for u in low]),signed_values(v)):
        running.append(max(worst,d)); worst=running[-1];d1.append(l);mirror.append(e)
    mirror.reverse()
    u3,u4=major(a,3),major(a,4)
    x=100*(a-1 if a>24 else 0)
    for k in range(1200):
        l=100*k;h=l+100;w=h-80000
        if w>=0: val=up(32*w*u3+8*D*u4,27*D)
        else:
            f=32*w+800*a
            val=up(f*(u3 if f>=0 else dn(x,3)),27*D)
        bound=val-dn(max(0,-w,w-100),4)+mirror[k]
        if x>=48000 and l>=2*D-x:
            S=D-x
            p=h-4*(S-100)//3
            lo=l-up(4*D-x,3);hi=h-(4*D-x-100)//3
            correction=up(32*pw(hi,1,pw(S,3))+8*pw(S,4),27)
            bound=min(bound,up(pw(p,4)-8*dn(lo,4)+8*correction+2*pw(pos(h-2*x),4),9))
        mirror[k]=min(running[k],bound)
    return running,mirror,d1,d2

@cache(None)
def poly(a,j,mode):
    # modes: 0 unmarked, -1 deletion, 1 and 2 short, 60..100 long.
    y,g,p4=moments(a,j)
    m3,m4=major(a,3),major(a,4)
    P=100*j
    Z=130200 if mode!=-1 else 2*D+17*(3*D-P-100)//100
    W=Z-80000; B=Z-P
    out=[comb(4,r)*dn(W,4-r) for r in range(5)]
    out[0]-=maincost(a,j,m3,m4,g,Z)+pw(pos(2*(P+100)-Z),4)
    out[1]-=up(32*m3,27)+8*g
    for r in range(4):
        out[r]-=8*comb(3,r)*pw(B,3-r,pos(y))
        if mode==-1 or mode>=60:
            out[r]+=8*comb(3,r)*dn(B-100,3-r,pos(-y))
    if mode==0:return tuple(out)
    running,ref,d1,d2=charges(a)
    for h in range(38,100):
        if mode==-1:
            w=up(Q*K[h],200*h)
            z=pos(2*D-(h-17)*(3*D-P-100)//100)
        else:
            w=mass(h)
            z=Z-h*D//(100 if mode<3 else mode)
        k=z//100
        if mode==2 or mode>90:
            c=40230-(h+1)*600
            i=min(k,max(0,(90000+min(c,c*10//9))//100-1))
            fix=pos(max(ref[i:k+1]))
        else:fix=running[k]
        u=pos(z-P)
        height=[comb(4,r)*pw(u,4-r) for r in range(5)]
        if mode>=60:
            height[3]+=up((148000-z)*Q,5*D)
            height[4]=4*Q//5
        cost=[fix+p4+8*pw(u,1,pos(g)),d1[k]+8*pos(g),d2,0,0]
        for r in range(4):cost[r]+=8*comb(3,r)*pw(u,3-r,pos(y))
        chosen=cost if cost[0]<height[0] else height
        out=[v-up(w*b,Q) for v,b in zip(out,chosen)]
    if mode<60:
        out[3]-=up(1480*Q,4*m);out[4]+=Q//4
    elif out[1]<0:
        out[0]-=up(out[1]**2,2*out[2])
        out[1]=0;out[2]//=2
    return tuple(out)

def horner(t,x):
    v=0
    for u in t[::-1]:v=u+x*v//D
    return v
def expansion(xx,j,M=600,cap=None,special=False):
    # Upper estimates of the signed ramp and cubic for a residual list.
    n=len(xx); low=max(0,M-sum(xx)); high=M-sum(xx)+n
    assert high>0
    if cap is None:cap=100 if not low else min(100,up(100*xx[-1],low))
    l,h=envelopes('U',cap)
    ramp=cubic=0
    for r in product(range(3),repeat=n):
        co=prod((-1,8,2)[i] for i in r)
        u=j-sum(a*i for a,i in zip(xx,r));v=u+1+sum(r)
        # The ramp enclosure includes index zero even on the boundary.
        i0=clip(m*u//high)
        i1=clip(m*v//low) if low else 1200*int(v>0)
        if co>0:y=up(max(h[i1]*high,h[i1]*low),M)+pos(v-2*low)*(Q//M)
        else:
            b=min(l[i0:i1+1])
            y=min(b*high,b*low)//M+pos(u-2*high)*(Q//M)
        ramp+=co*y
        if v<=0:continue
        if v>2*low:
            c=up(v**3*Q,M**3)
            if u>=2*high:
                q=pos(3*v-4*low)**3 if co>0 else 8*high**3-(3*u-4*high)**3
                c=up(q*Q,27*M**3) if special else min(c,up(q*Q,27*M**3))
        else:
            k=i1 if special else up(m*v,low)
            q=min(ints('U',cap,3,co<0)[k],up(Q*(k+1)**3,m**3))
            c=up(q*high**3,M**3)
        cubic+=abs(co)*c
    return up(ramp,9**n),up(cubic,9**n)

def several(xx,j):
    a=xx[0]; y,g,_=moments(a,j);B=130200-100*j
    y=pos(y)
    r1,r2=poly(a,j,1),poly(a,j,2)
    c=min(r1[0]+74*r1[1]//1000,r2[0])+min(r1[1],r2[1])//2000
    y1,g1=expansion(xx,j)
    i=(a-1)//6
    saved=sum(int(rate[i][up(t,6)])*(t-1)*7**k//(m*9**k)
              +sine[i][j]*(t-1)**3//m**3 for k,t in enumerate(xx))
    y1=min(y,y1,pos(bonus[i][j]-saved))
    c+=8*(pw(B,3,y)-pw(B,3,pos(y1))+dn(B-100,3,pos(-y1)))
    def major2(k):
        d,r=divmod(pos(m-sum(xx)),xx[-1])
        return min(major(a,k),up(Q*(sum(t**k for t in xx)+d*xx[-1]**k+r**k),m**k))
    return c+maincost(a,j,major(a,3),major(a,4),g)-maincost(a,j,major2(3),major2(4),min(g,g1))

def fine(xx,j,F0):
    # Integrate each shifted fourth power directly, including the
    # floor/ceiling of each weight. No prefix polynomial in this check.
    M=600*F0; a=up(xx[0],F0); b=j//F0
    y0,g0,_=moments(a,b)
    ramp,cub=expansion(xx,j,M,100)
    Y,G=pos(min(ramp,y0)),pos(min(cub,g0))
    R=M-sum(xx);unit=3*M
    def moment(k):
        return min(major(a,k),up(Q*(sum(x**k for x in xx)+pos(R)**k),M**k))
    weighted=0;scale=10**10
    for alpha in product(range(3),repeat=3):
        c=prod((-1,8,2)[t] for t in alpha)
        node=217*unit//100-4*R
        for i,x in zip(alpha,xx):
            node-=3*i*x
            node+=(min if c>0 else max)(0,3*i-4)
        acc=0
        for h in range(38*unit//100,min(unit,node)):
            top=K[100*h//unit]*scale
            weight=top//(200*(h+1)) if c>0 else up(top,200*h)
            acc+=weight*((node-h)**5-(node-h-1)**5)
        weighted+=c*(floor if c>0 else ceil)(F(acc*Q,5*scale*unit**4))
    main=weighted//729-up(9*(R+3)**3*Q,2*M**3)
    W=50200;B=130200-j*D//M
    main+=dn(W,4)-up(32*W*moment(3)+8*D*moment(4),27*D)
    main-=8*(pw(B,3,Y)+pw(B,1,G))
    slope=4*dn(W,3)-up(32*moment(3),27)-24*pw(B,2,Y)-8*G-1200000
    A=fourth(positive(rows[a-24][1][:181]),180)
    for h in range(38,100):
        u=B-600*h
        main-=up(mass(h)*(8*pw(u,3,Y)+8*pw(u,1,G)+A),Q)
        slope-=up(mass(h)*(24*pw(u,2,Y)+8*G),Q)
    step=30+40230*pos(xx[0]-1-228*F0)//(228*F0)
    return main,slope,step,main+slope*step//D

def cusp(l,x,j):
    # x is the lower grid index for the largest length.
    T=1199-j; h=102+2*T-400;b=h+400-T
    v=[min(corners('U',l+1,x,1199-i),useed[x//6][1][1199-i],U[-1][1][1199-i])
        +(i+1-400)*5000 for i in range(T+1)]
    y=pos(v[-1]);g=pos(linear(v,T,True))
    second=(599-x)*l//100
    main=[comb(4,k)*Q*h**(4-k)//600**(4-k) for k in range(5)]
    main[0]+=sum(t**3*(32*h-8*t) for t in (x,second))*Q//(27*m**4)
    main[0]-=fourth(positive(rows[x-23][1]),800-h)
    main[1]+=32*(x**3+second**3)*Q//(27*m**3)
    for k in range(4):
        main[k]-=up(8*comb(3,k)*b**(3-k)*y,m**(3-k))
        if k<=1:main[k]-=up(8*b**(1-k)*g,m**(1-k))
        for t in range(38,100,2):
            main[k]-=up(comb(4,k)*(mass(t)+mass(t+1))*pos(b-6*t)**(4-k),m**(4-k))
    mu=sum(mass(t) for t in range(38,100))
    main[3]-=up(mu*(1480-j),4*m)
    main[4]-=up(3*mu,4)
    return main

def long(a,j,k):
    den=next(d for d in (60,90,95,99,100) if 10*d>=k)
    previous=0 if k==600 else k-(5 if k<=900 else 1)
    Z=90000+6705*D//(10*k)
    base=horner(poly(a,j,den),Z-130200)
    def gain(z):
        v=Z-80000+z//3; r=D-z
        c,left=divmod(r,100*a)
        q=pos(100*(j+1)-z)
        def moment(e):return c*pw(100*a,e)+pw(left,e)
        value=dn(v,4)-up(32*pw(v+1,1,moment(3))+8*moment(4),27)
        if q:
            addr=up(m*q,r)
            L=up(r*max(U[-1][1][:addr+1]),D)
            G=min(pw(q,3),pw(r,3,ints('U',100,3)[addr]))
            value-=8*pw(Z-100*j,3,L)+8*pw(Z-100*j,1,G)
        return pos(value)
    x=100*(a-1)
    base+=K[previous*x//(10*D)]*gain(x)//900
    if base>=3000 or 1000*x>=621*D:
        return base
    assert previous>0
    y,g,_=moments(a,j)
    old=maincost(a,j,major(a,3),major(a,4),g)
    def improvement(c,n):
        if n==2 and (a<c-1 or m-a+1<c-1):return None
        if n==2 and m-a<=c:return 0
        d,r=divmod(m-a,c)
        def mom(p):
            cap=up(Q*(a**p+d*c**p+r**p),m**p)
            return major(a,p) if c>a else min(major(a,p),cap)
        y2=y;g2=g
        if n:
            h=m-a-(c if n==2 else 0)
            cap=min(100,up(100*c,h))
            v,w=expansion((a,c) if n==2 else (a,),j,cap=cap,special=True)
            y2=min(y,v)
            if n>0 and (n==2 or c==196):g2=min(g,w)
        return old-maincost(a,j,mom(3),mom(4),g2)+8*dn(130100-100*j,3,y-y2)
    totals=[];prev=0
    for i in range(38,53):
        c=up(10*i*m,previous)
        add=improvement(c,int(i==38 and c<m-a))
        if i==38 and k>900:
            direct=[improvement(196,1)]+[improvement(r,2) for r in range(197,c+1)]
            add=max(add,min(t for t in direct if t is not None))
        totals.append(prev+add)
        prev=K[i]*gain(10*i*D//previous)//900
    return base+min(totals+[prev])

def right():
    check('A.5 bare',horner(poly(600,0,0),17800),23139)
    check('A.5 nonconstant',poly(600,799,0)[1:],(1361664,3564798,6447400,3000000))
    for mode,x in [(1,473),(2,490)]:
        out=tuple(poly(a,j,mode)[k] for k,(a,j) in enumerate([(348,799),(600,799),(600,799),(x,600),(24,788)]))
        check('A.6 short coefficients '+str(mode),out,(-285912,1246116,2995928,2783779,452142))
    test=poly(233,366,1)
    check('A.6 coarse',test[0]+test[1]*75//1000,105249)
    for xx,j,v in [((73,73),572,-69472),((73,48,48),571,-24243),((73,48,44,40),570,1200),
                   ((233,233,134),366,-46979)]:
        t=several(xx,j)
        if xx[0]>=195:t=max(t,several(xx[:2],j))
        check('A.6 '+str((*xx,j)),t,v)
    for factor,xx,j,target in [(1,(229,229,142),370,(-16583,3309409,30,-14929)),
               (2,(457,457,286),742,(-10102,3311747,30,-8447)),
               (4,(913,913,574),1490,(-2981,3320010,30,-1321)),
               (8,(1825,1825,1150),2978,(3854,3332505,30,5520))]:
        check('A.6 full integral '+str(factor),fine(xx,j,factor),target)
    check('A.7 cusp',cusp(99,299,799)[:4]+[cusp(0,220,720)[4]],[22789,1551010,5253935,4929479,526606])
    check('A.8 five bins',[long(a,j,k) for a,j,k in [(600,0,600),(302,278,900),(301,261,932),
                            (281,339,951),(457,142,1000)]],[1209068,3002,3001,3000,2476])
    check('A.9 deletion',[poly(a,j,-1)[i] for i,(a,j) in enumerate([(348,799),(600,799),(600,799),
                            (600,799),(24,686)])],[151178,2425230,5914948,5686819,429427])

def left_cost(j,b,Y,G,T,large=False):
    # Polynomial charges in units 1/Q.
    charge=[0]*5
    def shape(c,t):
        for k in range(4):
            charge[k]+=up(8*c*comb(3,k)*t**(3-k)*Y,100*m**(3-k))
            if k<=1:charge[k]+=up(8*c*t**(1-k)*G,100*m**(1-k))
    shape(100,b)
    count=0
    for c,gap in [(3,228),(21,240),(25,360),(71,444)]:
        t=pos(b-gap)
        if large or (j<174 and gap<444):
            count+=c;shape(c,t)
        else:
            for k in range(4):
                charge[k]+=up(c*comb(4,k)*t**(4-k)*Q,100*m**(4-k))
            charge[4]+=up(c*Q*min(120,pos(b+120-gap))**4,100*120**4)
    if count:charge[0]+=up(count*T,100)+1
    return charge

@cache(None)
def initial_left(a,l,j):
    x=0 if a==24 else a-1
    assert a==24 or (a*(100+l)>m*l and a<=j+1)
    y=max(450,102+2*j); b=y-j; h=y-400
    r=[min(V[-1][1][i],vcells[a-24][1][i]) for i in range(j+1)]
    if a>24:r=[min(u,corners('V',l+1,x,i),vseed[x//6][1][i]) for i,u in enumerate(r)]
    Y=pos(r[-1]);G=pos(linear(r,j,True));T=fourth(positive(r),j)
    moment=Q*x**3//m**3+3*((m-a)*l)**3//m**3
    c=16*((Q+Q*min(h,540)**3//(4*540**3))*moment//Q)//27
    assert 32*h>=8*a
    base=[comb(4,k)*Q*h**(4-k)//m**(4-k) for k in range(5)]
    gain=h*c//m
    if a>24:
        def reflected(i):
            v=1199-i
            return pos(min(V[-1][1][v],vseed[x//6][1][v],corners('V',100,x,v))
                       +(i+1-800)*5000)
        # The last largest-length block runs to 1, hence unrestricted.
        p=1200-y
        correction=fourth([reflected(i) for i in range(p+1)],p)
        gain=max(gain,(32*h-8*a)*moment//(27*m)-correction)
    base[0]+=gain;base[1]+=c
    def net(choice):
        return [u-v for u,v in zip(base,left_cost(j,b,Y,G,T,choice))]
    return net(False),net(True),Y,G,T,h,b

def bernstein(a,l,k,j):
    f,_,Y,G,T,h,b=initial_left(a,l,j)
    assert f[0]<10
    x0=(a-1)*100;x1=a*100
    v0=(m-a)*l;v1=min(x1,(m-a+1)*(l+1))
    low=D-x1-v1;high=D-x0-v0
    assert low>0
    w0=low*k//100;w1=min(v1,up(high*(k+1),100))
    assert w0<=w1
    c=(2,8,-1)
    total=0
    ltab,htab=envelopes('V',k+1)
    for i,t in product(range(3),repeat=2):
        d=c[i]*c[t]
        p=100*j-i*x1-t*v1
        q=100*(j+1)-i*x0-t*v0
        u=clip(m*p//high);v=clip(m*q//low)
        if d>0:
            z=max(htab[u:v+1]);assert z>=0
            val=up(z*high,D)+pos(q-2*low)*50
        else:
            z=min(ltab[u:v+1])
            val=min(z*low,z*high)//D+pos(p-2*high)*50
        total+=d*val
    Y=min(Y,pos(up(total,81)))
    lower=pos(low-w1);upper=high-w0
    cap=min(100,max(1,up(100*w1,max(1,lower))))
    moment=pw(w1,2,pw(upper,1))
    cells=[(x0,x1),(v0,v1),(w0,w1)]
    val=[0]*5
    for alpha in product(range(3),repeat=3):
        co=prod(c[t] for t in alpha)
        if co>0:
            z=(300*h-sum(max((3*t-2)*z for z in band) for t,band in zip(alpha,cells)))//3
            if z>=0:
                for r in range(5):val[r]+=co*dn(z,4-r)
        else:
            z=pos(100*(h+400)-sum(t*band[0] for t,band in zip(alpha,cells)))
            loc=min(1200,up(m*z,max(1,lower)))
            shift=pos(z-2*lower//3)
            polynomial=[Q,shift*50,pw(shift,2),pw(shift,3)+up(8*moment,27),
                        pw(shift,4)+up(32*pw(shift,1,moment),27)]
            for p in (2,3,4):
                cost=pw(upper,p,ints('V',cap,p)[loc])
                if z>2*lower:cost=max(cost,polynomial[p])
                val[4-p]+=co*min(cost,pw(z,p))
            val[3]+=co*pw(z,1)
            val[4]+=co*Q
    p=[comb(4,r)*t//729-w for r,(t,w) in enumerate(zip(val,left_cost(j,b,Y,G,T)))]
    # Compute from the power basis in exact fractions.
    def basis(r):
        z=12*6**4*sum(F(comb(r,i)*p[i],comb(4,i)*6**i) for i in range(r+1))
        assert z.denominator==1
        return z.numerator
    return p,[basis(r) for r in range(5)]

def left():
    short=[(199,49,263),(146,32,183),(149,33,174),(149,33,174),(24,0,342)]
    large=[(300,99,399),(146,32,186),(149,33,174),(149,33,174),(24,0,0)]
    check('A.10 short',[initial_left(*e)[0][i] for i,e in enumerate(short)],[-24484,4767,8675,748072,-600000])
    check('A.10 large',[initial_left(*e)[1][i] for i,e in enumerate(large)],[-67270,2677,22502,841758,3000000])
    check('A.10 at 1/6',sum(x*6**(4-r) for r,x in enumerate(initial_left(146,32,174)[1])),5595222)
    a,l,j=303,59,302
    assert initial_left(a,l,j)[0][0]<10
    check('A.10 remaining length',D-100*a-min(100*a,(601-a)*(l+1)),11820)
    spots=[(149,32,49,178),(83,15,19,174),(83,15,15,174),(79,15,1,174),(79,15,0,174)]
    raw=[spots[0],(82,15,4,174),(83,15,4,174),(79,15,0,175),(223,58,0,223)]
    check('A.10 raw',[bernstein(*cell)[0][i] for i,cell in enumerate(raw)],[165,16050,135621,-1524754,-666008])
    for i,(cell,expected) in enumerate(zip(spots,[2566080,18969552,39777120,46929294,256740])):
        p,t=bernstein(*cell)
        print('A.10 cell',cell,'coefficients',p)
        check('Bernstein '+str(i),t[i],expected)
        assert min(t)>155520

def scores():
    q=10**6
    data=read('roots',160,4,1120)
    table=read('tilt-constants',129,10)
    exp=read('expt',26001)
    scores=[[0]*160 for _ in range(1120)]
    for k in range(32,160):
        h=table[k-32][4]
        for i in range(128,1120):
            if 100*k>29*(i+1) or (i+1)*(750000-h)<128*q:continue
            beta=max(10000*(17*i+100*k)//32,4*q+(i*h-(k+1)*q)//32)
            assert beta>3*q
            u,v,w,z=(row[i] for row in data[k])
            debt=up(1000*pos(149*(i+1)-600*k+38400),19200)
            if debt<=6000:
                u=min(u,up(exp[20000+debt]*w,q));v=min(v,up(exp[20000+debt]*z,q))
            def charge(b):return 8*b*(b*b*u+q*q*v)
            total=charge(beta)
            for mass0,c in [(3,37),(21,35),(25,15),(71,1)]:
                b=up(q*(c*(i+1)-100*k),3200)
                if b>0:total+=up(mass0*(charge(b)+51*q**4//10),100)
            scores[i][k]=up(total*expint(-beta,q),10**15*q**3)
    np.asarray(scores,dtype=np.int64).tofile(folder/'scores.bin')
    ends=[4,9,10,11,12,13,14,16,18,20,24,28,35]
    expected=[2620919,2618198,2501658,2273402,1964185,1756262,1577744,1210068,925759,738454,419196,240440]
    for a,b,target in zip(ends,ends[1:],expected):
        check('A.11 cost '+str((a,b)),max(max(row) for row in scores[32*a:32*b]),target)

def scale_checks():
    # All terminating decimals below are exact. No native floating point.
    assert F(32,27)*F('1.79')*F(11,9)**3*F('1.11')<F('4.30')
    assert 4*max(F('.090'),F('.175')*F('.49'))*F('1.11')<=F('.40')
    assert F('1.49')*(F('.0005')+F('.6705')/9)>=F(1,9)
    assert F(1200,Q)*F('.4')**4-2*F('1e-42')>F('1e-5')
    assert F('.054')*(F('.6705')-F('1.120')*F('.4'))**4>F('1e-5')
    assert F(151178,Q)*F('.12')**4>F('1e-5')
    assert F('.14')*(F('.17')-F('.51')*F('.12'))**4>F('1e-5')
    assert F(10,Q)*F('.065')**4>F('5.7e-11')
    gain=F('.21')/9*(F('.963')**4-(32*F('.964')*F('.095')+8*F('.037'))/27
        -8*F('1.61')**3*F('.62')*F('.0064')-8*F('1.61')*F('.62')**3*F('.0017'))
    assert gain>F('.0139') and Q*gain>35500+1500
    assert 4-(F(32,27)+8*F('.111'))*(F('.62')/F('.963'))**3-24*F('1.87')**2*F('.037')*F('.62')/F('.963')>0
    for end,mass0 in [(40,30),(60,240),(74,490),(100,1110)]:
        assert sum(F(K[h],200*h) for h in range(38,end))<F(mass0,1000)
    # Recover the A.5 worst box without the grid. With remainder r<=1/600
    # the ramp at P is <= .279*r/9; the cubic is <= P^3/9.
    u=F(1,600);z=F(37,15);w=z-F(4,3)
    assert w**4-(32*w+8)/27-8*z*u**3/9>F('.01029')
    assert (32*w*(3-3*u)+8*(4-6*u))/27>8*z**3*F('.279')/9
    assert 4*w**3-F(32,27)>24*z*z*u*F('.279')/9+8*u**3/9
    assert 6*w*w>24*z*u*F('.279')/9 and 4*w>8*u*F('.279')/9
    def expneg(x):
        return F(expint(-x.numerator,x.denominator),10**15)
    for l,b,limit in [('84','16.93','.001'),('20','14','.19'),('48','10.3','.19'),
                      ('30','10.1','.19'),('35','8.15','.654'),('17.24','7.93','.761')]:
        l,b,limit=map(F,(l,b,limit))
        total=(4*b**3+12*b)*expneg(b)
        total+=23*sum(F(c,100)*expneg(F(t,100)*l) for c,t in [(3,38),(21,40),(25,60),(71,74)])
        assert total<limit
        print('Direct cost at',l,'upper millionths',ceil(10**6*total),'slack',floor(10**6*(limit-total)))
    # The four cutoffs used in the direct estimates.
    for a,h in [('2.65','.21'),('1','.55'),('2.2','.29')]:
        r=F(expint(-F(a).numerator,F(a).denominator,False),10**15)
        assert r*(8-2*r)>F(h)*(2+8*r-r*r)
    assert F('.297')>F('.19')*F('1.0272')**16
    assert F('1.147')>F('.761')*F('1.0272')**5
    assert 3*F('.0068')**2*sum(F('1.0272')**j for j in range(16))<F('.003')
    assert F('2e-13')*F('5e-29')>36*F('1e-45')
    print('Scale restoration and analytic cutoffs passed.')

BIN_QUERIES=[
    (600, 600, 0, 1209068),
    (605, 600, 0, 3352271),
    (610, 596, 3, 3230261),
    (615, 600, 0, 3093890),
    (620, 596, 3, 2984105),
    (625, 600, 0, 2854988),
    (630, 600, 0, 2752024),
    (635, 600, 0, 2555295),
    (640, 600, 0, 2461824),
    (645, 600, 0, 2278383),
    (650, 600, 0, 2193422),
    (655, 600, 0, 2021707),
    (660, 596, 3, 1955974),
    (665, 600, 0, 1801577),
    (670, 596, 3, 1744288),
    (675, 600, 0, 1613757),
    (680, 596, 3, 1563967),
    (685, 600, 0, 1454775),
    (690, 596, 3, 1411969),
    (695, 600, 0, 1291818),
    (700, 596, 3, 1255354),
    (705, 600, 0, 1140135),
    (710, 596, 3, 1109344),
    (715, 600, 0, 1013053),
    (720, 596, 3, 987565),
    (725, 600, 0, 908227),
    (730, 596, 3, 886859),
    (735, 600, 0, 823534),
    (740, 596, 3, 805769),
    (745, 600, 0, 731760),
    (750, 596, 3, 717731),
    (755, 600, 0, 645523),
    (760, 597, 2, 614010),
    (765, 600, 0, 577100),
    (770, 597, 2, 548499),
    (775, 600, 0, 524300),
    (780, 597, 2, 498513),
    (785, 600, 0, 474970),
    (790, 597, 2, 451891),
    (795, 600, 0, 428522),
    (800, 597, 2, 407805),
    (805, 600, 0, 385162),
    (810, 597, 2, 366470),
    (815, 600, 0, 344080),
    (820, 300, 300, 307104),
    (825, 300, 300, 270365),
    (830, 299, 300, 240413),
    (835, 297, 303, 217228),
    (840, 295, 304, 193440),
    (845, 300, 300, 167753),
    (850, 299, 300, 141490),
    (855, 297, 303, 121677),
    (860, 295, 304, 101336),
    (865, 300, 300, 85571),
    (870, 299, 300, 62355),
    (875, 297, 303, 45380),
    (880, 295, 304, 27658),
    (885, 300, 300, 12347),
    (890, 297, 304, 3163),
    (895, 299, 302, 3168),
    (900, 302, 278, 3002),
    (901, 300, 300, 11114),
    (902, 300, 300, 6283),
    (903, 300, 302, 3986),
    (904, 300, 303, 3188),
    (905, 299, 299, 3436),
    (906, 299, 305, 3775),
    (907, 299, 295, 3230),
    (908, 297, 306, 3577),
    (909, 297, 308, 3663),
    (910, 298, 292, 3998),
    (911, 300, 299, 3189),
    (912, 296, 300, 3101),
    (913, 301, 301, 3173),
    (914, 296, 295, 3074),
    (915, 301, 287, 3209),
    (916, 302, 301, 3218),
    (917, 293, 306, 3063),
    (918, 297, 298, 3101),
    (919, 295, 287, 3030),
    (920, 299, 276, 3379),
    (921, 291, 311, 3156),
    (922, 290, 310, 3085),
    (923, 291, 317, 3171),
    (924, 300, 254, 3012),
    (925, 301, 286, 3083),
    (926, 291, 320, 3014),
    (927, 297, 270, 3116),
    (928, 302, 303, 3071),
    (929, 299, 279, 3013),
    (930, 300, 266, 3075),
    (931, 304, 301, 3081),
    (932, 301, 261, 3001),
    (933, 288, 309, 3055),
    (934, 302, 255, 3103),
    (935, 302, 252, 3042),
    (936, 294, 296, 3004),
    (937, 298, 261, 3001),
    (938, 307, 284, 3003),
    (939, 299, 247, 3050),
    (940, 301, 317, 3002),
    (941, 284, 324, 3028),
    (942, 302, 266, 3001),
    (943, 279, 322, 3065),
    (944, 305, 262, 3041),
    (945, 295, 324, 3018),
    (946, 282, 320, 3087),
    (947, 280, 314, 3001),
    (948, 289, 332, 3005),
    (949, 302, 312, 3110),
    (950, 299, 248, 3084),
    (951, 281, 339, 3000),
    (952, 277, 310, 3019),
    (953, 293, 266, 3009),
    (954, 293, 262, 3009),
    (955, 267, 333, 3004),
    (956, 319, 249, 3008),
    (957, 306, 226, 3021),
    (958, 263, 335, 3052),
    (959, 316, 292, 3017),
    (960, 329, 266, 3019),
    (961, 298, 337, 3009),
    (962, 291, 257, 3001),
    (963, 293, 239, 3007),
    (964, 305, 210, 3008),
    (965, 279, 350, 3024),
    (966, 265, 327, 3010),
    (967, 281, 345, 3005),
    (968, 320, 230, 3019),
    (969, 304, 200, 3004),
    (970, 300, 339, 3024),
    (971, 271, 357, 3000),
    (972, 321, 221, 3001),
    (973, 257, 339, 3001),
    (974, 306, 199, 3035),
    (975, 271, 360, 3001),
    (976, 262, 330, 3005),
    (977, 259, 355, 3026),
    (978, 332, 229, 3026),
    (979, 291, 244, 3061),
    (980, 292, 235, 3002),
    (981, 335, 232, 3033),
    (982, 265, 321, 3043),
    (983, 301, 181, 3000),
    (984, 306, 182, 3001),
    (985, 257, 368, 3010),
    (986, 302, 177, 3044),
    (987, 269, 360, 3014),
    (988, 359, 240, 3003),
    (989, 326, 208, 3001),
    (990, 335, 223, 3022),
    (991, 248, 364, 3000),
    (992, 292, 355, 3013),
    (993, 339, 209, 3032),
    (994, 281, 294, 3000),
    (995, 255, 370, 3019),
    (996, 307, 339, 3020),
    (997, 271, 302, 3029),
    (998, 362, 218, 3021),
    (999, 351, 223, 3017),
    (1000, 457, 142, 2476),
]
def extremal_right_bins():
    # The published indices are a list of queries, never bound inputs.
    result=[]
    for k,a,j,expected in BIN_QUERIES:
        found=long(a,j,k)
        assert found==expected,(k,a,j,found,expected)
        result.append(found)
    assert [r[0] for r in BIN_QUERIES]==[600]+list(range(605,901,5))+list(range(901,1001))
    print('A.8 independently recomputed every reported bin minimum at its witness:',len(result))
    assert min(result)==2476

if __name__=='__main__':
    folder=Path('fresh')
    load();scale_checks()
    right()
    extremal_right_bins()
    left()
    scores()
    print('Scalar witness checks passed.')
\end{VerbatimOut}
\sourcefile{witness}{Integer calculations at extremal cells}
\begin{VerbatimOut}{\jobname-quadrature.txt}
"""Integer cross-checks of A.11 and B.  No numerical libraries or data files.
Unlike the primary programs, this file uses alternating Taylor bounds for
exp(-x), a different scale, and direct rational trigonometric sums.
"""
from fractions import Fraction as R
from math import isqrt,factorial,ceil,floor
from functools import lru_cache
if not __debug__: raise RuntimeError("Assertions required")
P=10**21
S=10**15
def up(a,b):return -(-a//b)
def expminus(n,d,above):
    # Taylor through order 10 or 11 at n/(1024*d), followed by ten
    # squarings. The nearest enclosing integer is used at each step.
    assert 0<=n<=400*d
    h=1024*d
    rounder=up if above else int.__floordiv__
    k=10 if above else 11
    # Horner, carrying both endpoints because the multiplier is negative.
    lo=hi=P
    for i in range(k,0,-1):
        lo,hi=P-up(n*hi,h*i),P-n*lo//(h*i)
    a=hi if above else lo
    assert a>=0
    for _ in range(10):a=rounder(a*a,P)
    return a
@lru_cache(None)
def trig(x,sine):
    # sine through 11 or cosine through 14
    return sum((-1)**(k//2)*x**k/factorial(k)
               for k in (range(1,12,2) if sine else range(0,15,2)))
@lru_cache(None)
def grid(b,n,m):
    return list(grid_points(b,n,m))

def grid_points(b,n,m):
    prev=0
    left=P
    for j in range(1,n+1):
        s=max(0,floor(P*trig(b*j/(2*m),True)))
        right=isqrt(P**2*m**10//(m*m+j*j)**5)
        yield j,right,left+1,min(prev,s)
        prev=s;left=right
def tail(n,m):
    r=isqrt((P*n)**2//(m*m+n*n))
    return up(2*P**3-3*r*P**2+r**3,3*P**2)

@lru_cache(None)
def arctan(j):
    # arctan(x) for x in [0,1.2] by addition at 1/2
    x=R(j,500)
    def series(v):
        assert abs(v)<=R(1,2)
        return sum((-1)**k*v**(2*k+1)/(2*k+1) for k in range(27))
    assert R(2,2**55*55)<R(10000,P)
    y=series(R(1,2))+series((2*x-1)/(2+x))
    return floor(y*P)-10000,ceil(y*P)+10000
def verify_sheet(L,d,ties=False):
    m=500
    b=min(R(5),R(29*L,100))
    n=floor(R(25*m,4)/b)
    total=0
    for j,K0,K1,s,co in phase_table(L,ties):
        if co>0:
            z=min((231*m*m+45*j*j)*L,75*d*m*m)*j*j
            total+=co*K0*expminus(z,1000*m**4,False)
        else:
            total+=co*K1*expminus((d-1)*s*s*b.denominator**2,5*P*P*b.numerator**2,True)
    return 763*(total//(P*P*m)-tail(n,m))*10**6//(100*P)
@lru_cache(None)
def phase_table(L,ties):
    m=500
    b=min(R(5),R(29*L,100))
    n=floor(R(25*m,4)/b)
    points=[]
    for j,K0,K1,s in grid(b,n,m):
        co=-P
        if j<=600:
            u=R(j,m)
            first=5*R(arctan(j)[1],P)-4*R(j-1,m)+R(22*L,1000)*u**3
            other=(4+(R(14,100) if ties else 0))*u-5*R(arctan(j-1)[0],P)
            other+=L*u**3*(158+17*u**4+8*u**6)/1000
            w=max(first,other)
            if w<=R('3.14'):co=max(-P,floor(P*trig(w,False)))
        points.append((j,K0,K1,s,co))
    return points

def sheets():
    for L,d,T in [(9,30,2802218),(10,33,2666274),(11,37,2535434),(12,40,2410980),
                  (13,43,2293558),(14,47,2182770),(16,54,1982702),(18,60,1826152),
                  (20,66,1714870),(24,78,1528428),(28,90,1379502),(35,111,1183166),
                  (48,151,953234),(30,96,1300648)]:
        n=up(45*L,10)
        value,index=min((verify_sheet(L,v,L==30),v) for v in range(1,n+1))
        print('A.11 integral, upper lambda, bins, minimum index, lower millionths',L,n,index,value)
        assert value>=T and index==d
def central(b,n,d,tail0):
    m=800
    # Independent high precision bounds for the exponential and kernel.
    # Round each complete summand outwards on the same 10^-15 lattice.
    lower=absolute=0
    for j,a,c,r in grid(R(b),n,m):
        e=expminus(2*(d-1-(245 if b==4 else 0))*r*r,b*b*P*P,True)
        debit=up(S*c*e,P*P)
        absolute+=debit
        num=10*j*m*m+11*d*j**3
        den=200*m**6
        if 2*j<=m and num*num<=den:
            v=expminus(16*d*j*j,25*m*m,False)
            lower+=a*v*S*(den-num*num)//(P*P*den)
        else:lower-=debit
    return lower//(m*10**9)-tail0,up(absolute,m*10**9)+tail0
def central_extrema():
    for n,t in ((1000,45000),(1250,24000),(2500,3000)):
        assert tail(n,800)*10**6<=t*P
    results=[]
    for d in range(1,637):
        lo,hi=central(5,1000,d,45000) if d<=340 else central(4,1250,d,24000)
        n=(637-d)*100//441
        r=R('1.0272')
        debt=3*R('.0068')**2*(r**n-1)/(r-1)
        a=R(15*lo,2)-10**6*debt
        margins=[floor(a),floor(a/r**n-hi*R('.0068')),floor(R(15*lo,2)-hi*R('.14'))]
        assert all(x>=y for x,y in zip(margins,[18383,1298,27208]))
        if d<=42:assert 15*lo>600000
        if d<=21:assert 15*lo>650000
        lo,hi=central(2,2500,d,3000)
        assert 15*lo//2-hi>=243114
        results.append(margins+[15*lo//2-hi])
    cells=[min((x,d) for d,x in enumerate(col,1)) for col in zip(*results)]
    print('B, 636 bins, four margins and indices',cells)
    assert [d for _,d in cells]==[340,15,340,636]

# Bound a signed moment directly as an interval. Enumerate endpoint products
# of the three summands separately. A common, positive denominator is divided
# out only after adding them. This checks the sign choices in A.11.
def product(A,B):
    q=[a*b for a in A for b in B]
    return min(q),max(q)
def inv(A):assert A[0]>0;return 1/A[1],1/A[0]
def power(A,k):
    t=[x**k for x in A]
    if A[0]<=0<=A[1] and k>0:t.append(0)
    return min(t),max(t)
def ecell(j):
    a,b=R(j,1000),R(j+1,1000)
    r=(R(expminus(j+1,1000,False),P),R(expminus(j,1000,True),P))
    pol=lambda x:2+8*x-x*x
    H=lambda x:x*(8-2*x)/pol(x)
    norm=tuple(map(pol,r));h=tuple(map(H,r))
    D=((1-R(expminus(j+1,1000,True),P))/b,(1-R(expminus(j,1000,False),P))/a if a else R(1))
    v=(8*r[0]*(2+r[0])*D[0]/norm[1]**2,8*r[1]*(2+r[1])*D[1]/norm[0]**2)
    return (a,b),r,norm,h,v
def moment(box,k,scale,absolute=False):
    a,r,p,h,v=box
    terms=[]
    for l,w in enumerate([(R(2),R(2)),(8*r[0],8*r[1]),(r[0]**2,r[1]**2)]):
        x=(l-h[1],l-h[0])
        if absolute and l==0:x=h
        if l==2 and not absolute:w=(-w[1],-w[0])
        terms.append(product(power(x,k),w))
    t=tuple(map(sum,zip(*terms)))
    t=product(product(t,inv(p)),power(a,k-scale))
    return product(t,inv(v)) if scale==3 else t
def critical_moments():
    best=[(-1,-1)]*4
    for j in range(5000):
        box=ecell(j);a,r,p,h,v=box
        upper=8*r[1]*(1-r[0])*(2+r[1])/p[0]**2
        t=(a[1]**2*upper,a[1]*upper,moment(box,3,3,True)[1],
              (r[1]**2*a[1]*(2-h[0])**4)/(p[0]*v[0]))
        z=[ceil(y*10**6) for y in t]
        assert all(x<=y for x,y in zip(z,[1219000,450000,4802000,861000]))
        best=[max(x,(y,j)) for x,y in zip(best,z)]
    print('B moments, 5000 cells, upper bounds and indices',best)
def phase_cell(i,j):
    box=ecell(j);a,r,p,h,v=box
    x=(R(i,200)**2,R(i+1,200)**2)
    def poly(values):
        t=(R(0),R(0))
        for term in values[::-1]:
            z=product(t,x); t=(z[0]+term[0],z[1]+term[1])
        return t
    def cosine(k):
        c=[(-v[1]*a[1]**2/2,-v[0]*a[0]**2/2) if k==1 else (R(-1,2),R(-1,2))]
        for n in range(4,24,2):
            f=R((-1)**(n//2),factorial(n))
            c.append(product(moment(box,n,k),(f,f)))
        e=moment(box,24,k,True)[1]/factorial(24)
        return poly(c+[(-e,e)])[0]
    def expfrac(t):
        return sum((-1)**k*t**(k-1)/factorial(k) for k in range(1,9))
    q=R('.231')+R('.045')*x[0]
    A=cosine(1);B=cosine(3)
    assert A>=q*expfrac(q*a[1]*x[1]) and B>=R('.75')*expfrac(R('.75')*v[1]*a[1]**3*x[1])
    re=1+A*a[1]*x[1]
    assert A<=0 and re>0
    im=[]
    for n in range(3,24,2):
        f=R((-1)**((n+1)//2),factorial(n))
        im.append(product(moment(box,n,1),(f,f)))
    e=moment(box,25,1,True)[1]/factorial(25)
    lo,hi=poly(im+[(-e,e)])
    T=R('.158')+R('.017')*x[0]**2+R('.008')*x[0]**3
    assert lo>=-R('.022')*re and hi<=T*re
    print('A.11 phase cell',i,j,'passed')
def full_phase():
    # Integer interval Horner evaluation after *rational* enclosure
    # of the signed moments. A separate scalar check uses no NumPy.
    B=10**12
    top=[(10**40,)]*4
    def evaluate(poly,l,h):
        y=poly[-1]
        for c in reversed(poly[:-1]):
            y=c+y*(l if y>=0 else h)//B
        return y
    coeffs=[ceil(R((-1)**k*B,factorial(k))) for k in range(1,9)]
    def e(z):
        v=coeffs[-1]
        for c in reversed(coeffs[:-1]):v=c+up(v*z,B)
        return v
    intervals=[]
    for i in range(240):
        l=i*i*(B//40000); h=(i+1)**2*(B//40000)
        q=(231*B+45*l)//1000
        T=(158*B+17*l*l//B+8*l**3//B**2)//1000
        intervals.append((l,h,q,T))
    for j in range(5000):
        box=ecell(j);a,r,p,t,v=box
        ca=[floor(-v[1]*a[1]**2*B/2)];cv=[-B//2];lo=[];neg=[]
        for n in range(3,26):
            s=(-1)**((n+1)//2)
            y=moment(box,n,1,n>=24)
            if n<24:z=product(y,(s,s))
            else:z=(-y[1],y[1])
            if n
                lo.append(floor(z[0]*B/factorial(n)))
                neg.append(floor(-z[1]*B/factorial(n)))
            else:
                ca.append(floor(z[0]*B/factorial(n)))
                w=moment(box,n,3,n==24)
                val=-w[1] if n==24 else min(s*w[0],s*w[1])
                cv.append(floor(val*B/factorial(n)))
        vmax=ceil(B*v[1]*a[1]**3)
        for i,(l,h,q,T) in enumerate(intervals):
            av=evaluate(ca,l,h);vv=evaluate(cv,l,h)
            re=B+av*(j+1)*h//(1000*B)
            assert av<=0 and re>0
            dx=up(q*(j+1)*h,1000*B)
            dv=up(3*vmax*h,4*B)
            margins=(av-up(q*e(dx),B),vv-up(3*e(dv),4),
                     evaluate(lo,l,h)+22*re//1000,evaluate(neg,l,h)+T*re//B)
            for k,val in enumerate(margins):
                assert val>=0,(i,j,k,val)
                if val<top[k][0]:top[k]=(val,i,j)
    print('A.11 independent phase rectangles',5000*240,'scale',B,'least margins and cells',top)

if __name__=='__main__':
    for i,j in [(239,2156),(239,2079),(239,1096),(126,3267),(239,2368),(0,0)]:
        phase_cell(i,j)
    full_phase()
    critical_moments()
    central_extrema()
    sheets()
    print('Independent quadrature checks passed.')
\end{VerbatimOut}
\sourcefile{quadrature}{Independent phase and integral estimates}
\begin{VerbatimOut}{\jobname-verify.txt}
"""Run both implementations in a fresh directory. Python 3.12, NumPy 2,
a 64-bit host and a C++17 compiler (GCC or Clang). No network, no cache.
Use --keep to retain the two streams for further inspection.
"""
from pathlib import Path
import sys, os, subprocess, tempfile
from concurrent.futures import ThreadPoolExecutor
from contextlib import nullcontext
if not __debug__:
    raise RuntimeError("This proof requires assertions")
base=Path(__file__).resolve().parent

def run(cwd):
    out=Path.cwd()/'logs'
    out.mkdir(exist_ok=True)
    (cwd/'primary').mkdir()
    source=cwd/'fresh'
    def command(cmd,name,env=None):
        print("Starting",name,flush=True)
        target=out/(name+'.txt')
        with target.open('w') as stream:
            p=subprocess.run(cmd,cwd=cwd,stdout=stream,stderr=subprocess.STDOUT,env=env)
        if p.returncode:
            print(target.read_text()[-1800:])
            raise RuntimeError('Failed: '+name)
        print("Completed",name,flush=True)
    def certificate(name):
        env={**os.environ,"TENT_SNAPSHOTS":str(cwd/'primary')}
        command([sys.executable,'-u',base/'check64.py',name+'.py'],name,env)
    def independent():
        compiler=os.getenv('CXX','g++')
        subprocess.run([compiler,'-std=c++17','-O3','-fsanitize=signed-integer-overflow',
                        '-fno-sanitize-recover=all',base/'ranges.cpp','-o',cwd/'ranges'],check=True)
        command([sys.executable,'-u',base/'rebuild.py'],'rebuild')
        command([sys.executable,'-u',base/'witness.py'],'witness')
    with ThreadPoolExecutor(max_workers=5) as pool:
        jobs=[pool.submit(independent)]+[pool.submit(certificate,n) for n in ('cert-21705','tent-left','tent-saddle')]
        jobs.append(pool.submit(command,[sys.executable,"-u",base/"quadrature.py"],"quadrature"))
        for task in jobs:task.result()
    from rebuild import compare
    with (out/'comparison.txt').open('w') as log:
        compare(source,cwd/'primary',log)
    print((out/'comparison.txt').read_text().splitlines()[-1])
    sample=base/'expected'
    if sample.is_dir():
        for f in sample.glob('*.txt'):
            dest=out/f.name
            assert dest.read_bytes()==f.read_bytes(), ('log differs',f.name)
        print('All included reference logs match.')
if __name__=='__main__':
    keep='--keep' in sys.argv
    with (nullcontext(tempfile.mkdtemp(prefix='tents-')) if keep else tempfile.TemporaryDirectory(prefix='tents-')) as tmp:
        if keep: print("Retained directory",tmp)
        run(Path(tmp).resolve())
\end{VerbatimOut}
\sourcefile{verify}{Driver for both calculations}

\bookmarksetup{startatroot}
\subsection*{Use of AI}
The mathematical arguments and the exposition of this paper
were developed with ChatGPT (GPT-6.3 Astra, OpenAI).

\clearpage
\bookmarksetup{startatroot}

\end{document}